\documentclass[12pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm,mathrsfs,bm}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{booktabs,array,longtable,enumitem,graphicx,xcolor,tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit,backgrounds}
\usepackage[bottom]{footmisc}
\usepackage[affil-it]{authblk}
\usepackage[backend=biber,style=alphabetic,sorting=nyt,maxnames=99,
  giveninits=true,doi=true,url=false,isbn=false,eprint=true]{biblatex}
\definecolor{linknavy}{HTML}{16325C}
\definecolor{citecrimson}{HTML}{7A1C1C}
\definecolor{urlslate}{HTML}{24476E}
\definecolor{panelblue}{HTML}{F3F6FA}
\definecolor{bordernavy}{HTML}{355C8A}
\definecolor{panelwarm}{HTML}{FAF6F2}
\definecolor{borderwarm}{HTML}{8C4A32}

\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{plain}

\newtheorem{problem}[theorem]{Problem}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cC}{\mathcal C}
\newcommand{\cD}{\mathcal D}
\newcommand{\cE}{\mathcal E}

\newcommand{\cH}{\mathcal H}

\newcommand{\cK}{\mathcal K}
\newcommand{\cL}{\mathcal L}

\newcommand{\cN}{\mathcal N}

\newcommand{\cS}{\mathcal S}

\newcommand{\cU}{\mathcal U}
\newcommand{\cV}{\mathcal V}

\newcommand{\cY}{\mathcal Y}

\newcommand{\Dom}{\operatorname{Dom}}

\newcommand{\id}{\mathbf{1}}
\newcommand{\ev}{\operatorname{ev}}
\newcommand{\coev}{\operatorname{coev}}
\newcommand{\Rep}{\operatorname{Rep}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\Diff}{\operatorname{Diff}}
\newcommand{\Bigon}{\operatorname{Bigon}}
\newcommand{\Vir}{\operatorname{Vir}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Ran}{\operatorname{Ran}}
\newcommand{\Inv}{\operatorname{Inv}}
\newcommand{\wt}{\operatorname{wt}}

\hypersetup{
  pdftitle={Connes fusion and sewing of conformal blocks in the SU(2)₁₀–E₆ boundary model},
  pdfauthor={Zhenyu Sun},
  pdfsubject={Boundary fields, charged multidiscs, and sewing of affine conformal blocks},
  pdfkeywords={Connes fusion, boundary conformal field theory, conformal net, vertex operator algebra, conformal block, Q-system, Knizhnik-Zamolodchikov equation},
  bookmarksdepth=2}

\title{Connes fusion and sewing of conformal blocks\\
  in the $\mathrm{SU}(2)_{10}$--$E_6$ boundary model}
\author{Zhenyu Sun}
\date{December 14, 2026}

\begin{document}
\maketitle
\thispagestyle{plain}

\begin{abstract}
We compare Connes fusion at a marked cut with sewing of chiral conformal blocks in the $\mathrm{SU}(2)_{10}$--$E_6$ boundary model. For any finite sum of the six simple boundaries, a linking algebra realizes the boundary sectors as corners of a single standard form. Its multiplication gives the relative fusion maps after an explicit dimension correction. We identify the closed boundary fields and compute the commutant correction that transports both seam actions when the cut moves.

For $\mathrm{SU}(2)_k$ at every positive integral level, we realize each charged multidisc block as a finite sum of matrix elements of a vacuum operator. A coloring of a fusion tree and a bound on the degrees of spectator descendants give a spanning family at every configuration. Disjoint closed input discs may touch the outer circle. At contact the operators and their adjoints vary strongly, but the distance of each operator to the compact operators equals its norm.

With positive collars and fixed lifts, the calibrated level-ten trinion operators sew in trace norm in any finite genus and for any partition of the ports. On a torus with one vacuum mark, the least energy cutoff separating all blocks is $2k$ at level $k$. For ordered boundary distributions we obtain sharp joint regulator rates and a necessary and sufficient one-sided energy criterion for determining scalar matrix coefficients from local data.

\vspace{6pt}
\end{abstract}

\tableofcontents

\section{Introduction}
\label{sec:introduction}

Consider a sequence of fields that change the boundary condition along an interval. Cutting the interval between two fields leaves a right action on one side of the cut and a left action on the other. In a conformal net these actions determine a Connes relative tensor product over a local von Neumann algebra \cite{BKLR,BDH,GuiExt}. In a vertex operator algebra (VOA), the corresponding boundary fields come from a Frobenius algebra object \cite{HK,KR}. Their correlation functions can be computed by sewing chiral blocks and summing over intermediate states \cite{HuangGenusZero,GZII,GZIII}.

The two compositions use different completions. In fact, a compact operator intertwining an unchanged type-III seam action must vanish, whereas a positive round collar in the affine theory acts by a nonzero trace-class operator. This leaves a concrete question. Which part of a sewn amplitude can one compute by relative fusion at the cut, and on which Hilbert space should the collar act?

We separate four issues in the comparison. We must
\begin{enumerate}[label=(\roman*),nosep,topsep=4pt]
\item match the prescribed Hilbert norms on all diagonal and off-diagonal boundary sectors with the natural-cone geometry of a linking standard form, tracking the dimension and vacuum-weight conversion factors that separate unitary relative fusion from enriched categorical composition;
\item identify the closures of unbounded smeared VOA boundary fields with operators affiliated with a noncommutative, nonlocal conformal-net extension on a common smooth core, without assuming commutativity or boundary Haag duality;
\item reconcile the physical positive-energy implementation of circle diffeomorphisms with the modular standard-form transport required to intertwine both left and right seam actions when a marked cut moves; and
\item calibrate the trivalent operator lines on every charged pair of pants within a single coherent central-charge and argument anomaly frame, so that the coefficients of a given block refer to the same trivalent normalization in each decomposition.
\end{enumerate}

We make this comparison for the exceptional $\mathrm{SU}(2)_{10}$--$E_6$ boundary model associated with the conformal embedding
\[
 V = L_{\mathfrak{sl}_2}(10,0) \subset U = L_{\mathfrak{so}_5}(1,0),
 \qquad A = U\downarrow_V = V_0 \oplus V_6.
\]
The six simple right $A$-modules $M_0,\ldots,M_5$ form the classical $E_6$ module category over $\cC=\Rep^u(V)$ \cite[Section~2.2]{BE}. We treat arbitrary finite sums of them, including repeated copies. To compare the normalizations of the fields and the four-point functions explicitly, we first work with the pair
\[
 M_0 = A = V_0 \oplus V_6, \qquad M_1 = M = V_1 \otimes A \cong V_1 \oplus V_5 \oplus V_7.
\]

Three features of the pair enter the comparison. First, $M_1$ is nonlocal. Its irreducible $V$-summands have conformal weights $1/16$, $35/48$, and $21/16$ and distinct ribbon twists. Its internal endomorphism object
\[
 E_{11} = [M_1,M_1] \cong V_0 \oplus V_2 \oplus V_4 \oplus 2V_6 \oplus V_8
\]
is a \emph{noncommutative} $C^*$-Frobenius algebra whose $V_2$ summand of weight $1/6$ prevents the associated boundary net from being local. Second, the summand $2V_6\subset E_{11}$ has multiplicity space $\Hom_{\cC}(V_6,E_{11})\cong\mathbb C^2$, with basis vectors corresponding to the two fusion paths through $V_5$ and $V_7$ in $(V_1 \otimes V_6)\otimes V_1$; distinguishing these two copies at the level of concrete operators and analytic correlation functions requires tracking multiplicity morphisms alongside charge labels throughout. Third, the fundamental generating charge $V_1$ is self-conjugate but \emph{pseudoreal} (with Frobenius--Schur indicator $\nu_2(V_1)=-1$), while the exceptional cubic coupling $V_6 \otimes V_6 \to V_6$ in $A$ carries a purely imaginary coefficient for the Racah vertices and summand phase fixed in Section~\ref{sec:boundary-algebras}. It lies on an integer-spaced resonant branch of the seven-channel Knizhnik--Zamolodchikov (KZ) system.

The algebraic description of open-string fields uses associative algebra objects \cite{HK}. Kong and Runkel relate Morita equivalence to full centers under their simplicity and nondegeneracy hypotheses \cite{KR}. On the net side finite-index extensions are described by $Q$-systems \cite{GLW,BKLR,GuiExt}. Strong locality associates a conformal net to a unitary VOA \cite{CKLW}. For the affine theory we use Gui's categorical equivalence and the energy and intertwining properties of the fields \cite{GuiUI,GuiUII,GuiUnbounded,GuiCompare}.

The analytic inputs for sewing are the Virasoro annulus representation and the vacuum multidisc operators \cite{Tener,HTAnn,HTVOA,HTPants}, together with convergence and factorization for VOA conformal blocks \cite{GuiPositive,GZI,GZII,GZIII}. The vacuum operators alone have no prescribed charged inputs. We obtain those inputs by branching to a diagonal current algebra and taking matrix elements in a commuting Virasoro representation. The multiplicity of a many-point block is addressed by the tree construction in Section~\ref{sec:charged-multidiscs}.

\subsection{From a cut to a pair of pants}

To place all four boundary sectors $E_{ij} = [M_i,M_j]$ ($i,j\in\{0,1\}$) on an equal footing without assuming boundary Haag duality, we form the noncommutative linking $Q$-system $Q = [M_0\oplus M_1, M_0\oplus M_1] = \bigoplus_{i,j=0}^1 E_{ij}$. In the reconstructed nonlocal extension $L_I = \cB_Q(\widetilde I)$ over an argument-marked interval $\widetilde I$, the two diagonal unit projections $P_0, P_1 \in L_I$ lie in the centralizer of the linking vacuum state with weights $t_0 = (1+d)^{-1}$ and $t_1 = d(1+d)^{-1}$, where $d = d(V_1) = \sqrt{2+\sqrt{3}}$, and modular conjugation maps them to the complementary source projections $R_i = J_I P_i J_I \in L_I'$. The Haagerup standard-form unitary $W_I : \cH_Q \to L^2(L_I)$ therefore identifies each physical boundary Hilbert space $\cH_{ij}$ isometrically with the rectangular corner $P_j L^2(L_I) P_i$, and simplicity of $A$ forces $L_I$ to be a factor so that each $P_i$ has full central support. Left multiplication of bounded right-module maps then yields canonical unitaries
\[
 \Phi^{\widetilde I}_{ijk} : \cH_{jk} \boxtimes_{\cB_{E_{jj}}(\widetilde I)} \cH_{ij} \xrightarrow{\ \cong\ } \cH_{ik},
\]
realizing fixed-cut Connes fusion directly as corner multiplication. For a finite unitary left $Q$-module $K$, neutral factorization over $\cA_V(I)$ gives closability of the compressed field $\psi_K=\mu_K\Gamma_K$ on smooth vectors and identifies its closure with the represented linking field, $\overline{\psi_K(u,f)} = \pi^Q_{K,I}(\overline{\psi_Q(u,f)})$, while Takesaki's conditional-expectation theorem and geometric modular dilation \cite{Takesaki,GuiBW} reconstruct $L_I$ from its quasi-primary VOA fields alone.

When the marked cut $\widetilde I$ is transported by a general lifted circle diffeomorphism $g$, the two seam actions require separate attention. Since $U_Q(g)$ need not fix the linking vacuum $\Omega_Q$, the physical unitary need not intertwine the modular right actions. On a diagonal sector with a unique vacuum, the positive-width collars of a nonscalar local implementer differ from its standard-form collars at every width. A spectral gap gives the large-width bounds in Proposition~\ref{prop:collar-obstruction}. Factoring the canonical standard-form implementer as $\mathsf W_{g,I} = c(g,I)U_Q(g)$ isolates an explicit unitary cocycle $c(g,I) \in L_{gI}'$ in the target commutant—constructible within the source natural cone and strongly continuous in $g$—that restores simultaneous transport of both seam actions and descends coherently across overlapping localization charts (Theorem~\ref{thm:main-local}).

This gives the order of operations at a seam. First evaluate bounded localized fields by Connes fusion. Then apply the collar $r^{L_0}$, $0<r<1$, to the resulting Hilbert vectors. To construct intrinsic charged three-point net operators for all $\binom{13}{3}=286$ admissible ordered triples $(a,b;c)$ of $\mathrm{SU}(2)_{10}$, we embed $V$ diagonally in $\cU=L_{\mathfrak{sl}_3}(1,0)^{\otimes 10}$. The difference of stress tensors generates a commuting Virasoro algebra of central charge $35/2$. For each $j$, an integer-weight ambient primary generates a copy of $V_j\otimes N_j$, with $N_j=L(35/2,j-h_j)$. Exhibiting an explicit nonvanishing vacuum coupling $\gamma_{abc} = (-1)^p/\sqrt{\binom{b}{p}}$, where $p=(a+b-c)/2$, for every admissible triple and invoking the one-dimensionality of three-point $\mathfrak{sl}_2$ current coinvariants, we show that branch compression of the Henriques--Tener vacuum trinion factors purely into a trace-class charged $V$-trinion operator and a trace-class spectator operator. Circular uniformization transports the resulting charged operator line to any smoothly rigged, strictly collared trinion.

For a specified conformal block, the coefficients in the factorization basis tell us which linear combination of trinion contractions to take. On the sphere this construction gives a trace-class operator for any number of inputs and one output (Theorem~\ref{thm:main-geometry}). For a noncommutative boundary word the channel row transforms by $t\mapsto t B_\gamma^{-1}$ under a change of basis. To attach a handle we must also contract two ports of the same piece. A bound in the projective tensor norm before choosing the output ports controls this operation. With the contragredient label at each output, the construction applies in every finite genus (Theorem~\ref{thm:main-genus}). On a torus the resulting one-point functional contains strictly more information than its value on the vacuum. We compute exactly how much of it is visible below each energy cutoff.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  >=Latex, font=\small, align=center,
  box/.style={draw=bordernavy,fill=panelblue,rounded corners=2pt,
    text width=0.275\linewidth,inner xsep=3pt,inner ysep=6pt,minimum height=17mm},
  test/.style={box,draw=borderwarm,fill=panelwarm},
  result/.style={draw=citecrimson,rounded corners=2pt,text width=0.216\linewidth,
    inner xsep=2pt,inner ysep=5pt,minimum height=16mm},
  arrow/.style={->,thin,color=bordernavy}]
  \node[box] (alg) at (-.343\linewidth,0)
    {\textbf{Boundary algebras}\\ Six simple modules\\ and their linking algebras};
  \node[test] (corr) at (0,0)
    {\textbf{Four-point amplitudes}\\ $V_1$, $V_6$, and mixed fields\\ Duality and multiplicities};
  \node[box] (spec) at (.343\linewidth,0)
    {\textbf{Ambient vacuum}\\ $V\otimes\Vir_{35/2}\subset\cU$\\ 286 trivalent witnesses};
  \node[box] (cut) at (-.343\linewidth,-2.6)
    {\textbf{Fixed-cut fusion}\\ Standard-form corners\\ and cut covariance};
  \node[box] (sew) at (0,-2.6)
    {\textbf{Boundary insertions}\\ Localized bigons and\\ collared graph sewing};
  \node[box] (surf) at (.343\linewidth,-2.6)
    {\textbf{Charged blocks}\\ Tree coefficients and\\ reflected sewing};
  \node[result] (B) at (-.38\linewidth,-5.05)
    {\textbf{Theorem~\ref{thm:main-local}}\\ Fields and\\ corner fusion};
  \node[result] (C) at (-.127\linewidth,-5.05)
    {\textbf{Theorem~\ref{thm:main-distributions}}\\ Ordered boundary\\ distributions};
  \node[result] (A) at (.127\linewidth,-5.05)
    {\textbf{Theorems~\ref{thm:main-geometry}, \ref{thm:main-genus}}\\ Sewing in\\ finite genus};
  \node[result] (D) at (.38\linewidth,-5.05)
    {\textbf{Theorem~\ref{thm:main-thin}}\\ Multidiscs and\\ contact};
  \draw[arrow] (alg) -- (corr);
  \draw[arrow] (alg) -- (cut);
  \draw[arrow] (spec.south west) -- (sew.north east);
  \draw[arrow] (spec) -- (surf);
  \draw[arrow] (cut) -- (sew);
  \draw[arrow] (cut) -- (B);
  \draw[arrow] (cut) -- (C);
  \draw[arrow] (sew) -- (C);
  \draw[arrow] (sew) -- (A);
  \draw[arrow] (surf) -- (A);
  \draw[arrow] (surf) -- (D);
\end{tikzpicture}
\caption{Dependencies of Theorems A--E. The four-point amplitudes test the normalization of the boundary fields. The two sewing theorems use the same calibrated trinion tensors.}
\label{fig:architecture}
\end{figure}

\subsection{Collar degenerations and explicit four-point calibrations}

There are two ways to remove a collar. For a fixed word of homogeneous fields we study convergence on energy Sobolev spaces. With $q>0$ extra derivatives the sharp heat and cutoff powers are $\min(q,1)$ and $q$, respectively. In cumulative angular coordinates a negative frequency forces the input energy to be at least its magnitude. This turns a one-sided Fourier uniqueness theorem into a criterion for local determination of boundary distributions. A Cartan current realizes the counterexamples when the logarithmic integral converges.

For a multidisc the inputs can instead vary over the full Hilbert tensor product. We allow the disjoint closed input discs to touch the outer circle. At any level $k$ a fusion tree specifies a collection of ambient vacuum matrix elements. Their leading collision tensors are independent. To handle possible zeros of a minor at special positions, we remove the common Knizhnik--Zamolodchikov connection along a line. Differentiating then produces only spectator descendants, whose required total grade is bounded by the degree of a polynomial. This yields a bounded operator for each block. Two Cartan insertions approaching a contact point recover every finite-energy matrix element along weakly null sequences. As a result the distance to the compact operators is exactly the operator norm.

Complementing these general theorems, we compute three families of four-point boundary amplitudes. First, the alternating four-spinor amplitude $A \to M \to A \to M \to A$ and its hypergeometric KZ connection detect the pseudoreal duality sign $\nu_2(V_1)=-1$ and verify the conversion factors between Morita relative fusion, enriched composition, and linking-vacuum weights. Second, realizing $L_{\mathfrak{so}_5}(1,0) \cong L_{\mathfrak{sp}_4}(1,0)$ via the principal four-dimensional embedding of $\mathfrak{sl}_2$, we derive the complete seven-component four-current Ward tensor of the exceptional $V_6$ currents, prove uniqueness for the stated rational pole bounds and vacuum normalization in the $7\times 7$ KZ system, recover the Michel--Stanev--Todorov polynomial $P_{64}$ \cite{MST92,HP}, and resolve the integer-spaced resonance between the vacuum descendant and exceptional primary branches to calibrate $m_{66}^6 = i\sqrt{1+\sqrt{3}}$. Third, solving the two-channel mixed $(6,1,6,1)$ KZ system and calibrating its overall scale via braided analytic continuation to the vacuum channel at infinity, we obtain two linearly independent boundary four-point blocks transforming by $F^{1,6,1}_6$, thereby separating the two copies of $V_6$ inside $E_{11} = [M_1,M_1]$.

\subsection{Organization of the paper}

Figure~\ref{fig:architecture} shows the dependencies of the main results. Section~\ref{sec:framework} fixes conventions and states Theorems~\ref{thm:main-geometry}--\ref{thm:main-genus}. Sections~\ref{sec:boundary-algebras} and~\ref{sec:local-fields-fusion} give the boundary normalizations, relative fusion maps and field comparison. Section~\ref{sec:four-point-correlators} checks the normalizations in correlation functions. Sections~\ref{sec:localized-bigons}--\ref{sec:cut-covariance} treat localized insertions, graph contractions and changes of cut.

Section~\ref{sec:ordered-distributions} studies joint regulator limits and the energy criterion for uniqueness. Section~\ref{sec:charged-trinions} constructs charged operators by vacuum compression and proves the compactness criterion. Section~\ref{sec:smooth-surfaces} identifies the genus-zero sewing maps. Section~\ref{sec:finite-genus-sewing} treats arbitrary splittings of the ports, self-sewing and finite-energy recovery on a torus. We conclude with open problems and a computational appendix.

\section{The boundary model and the comparison theorems}
\label{sec:framework}

\subsection{The affine category and the boundary objects}
\label{subsec:affine}

Unless a positive integral level $k$ is specified, $V = L_{\mathfrak{sl}_2}(10,0)$ denotes the simple unitary affine vertex operator algebra of $\mathfrak{sl}_2$ at level $10$, and $\cC = \Rep^u(V)$ denotes its unitary modular tensor category. The simple objects of $\cC$ are the eleven integrable highest-weight modules $V_j$ ($0 \leq j \leq 10$), labeled by twice the horizontal spin, with conformal weights, quantum dimensions, and central charge given by
\begin{equation}\label{eq:basic-data}
 h_j = \frac{j(j+2)}{48},\qquad
 d_j = d(V_j) = \frac{\sin((j+1)\pi/12)}{\sin(\pi/12)},\qquad
 c_V = \frac{5}{2}.
\end{equation}
The tensor unit is $\id = V_0$, and the fusion rules take the multiplicity-free truncated Clebsch--Gordan form
\begin{equation}\label{eq:fusion-rule}
 V_a \otimes V_b
 \cong \bigoplus_{\substack{|a-b|\leq c\leq\min(a+b,20-a-b)\\
                         c\equiv a+b\pmod 2}} V_c.
\end{equation}
An ordered triple $(a,b;c) \in \{0,\ldots,10\}^3$ satisfying the summation conditions in \eqref{eq:fusion-rule} is called \emph{admissible}; there are $\binom{13}{3} = 286$ admissible ordered triples at level ten, each occurring with multiplicity $N_{ab}^c = 1$. By a \emph{finite module} we mean a finite direct sum of simple modules $V_j$ (whose Hilbert-space completion is infinite dimensional whenever the module is nonzero); for direct sums and internal Homs we retain the finite-dimensional Hilbert spaces of multiplicity morphisms as explicit data.

Let us fix our tensor-product notation across categorical, VOA, and operator-algebraic contexts. A specified unitary tensorator identifies the unitary VOA fusion product on $\cC = \Rep^u(V)$ with Connes fusion of finite-index representations of the base conformal net $\cA_V$; all formulas in the paper use this fixed coherent braided $C^*$-tensor structure, with associators and unitors inserted accordingly. On objects of $\cC$, both $\otimes$ and (when emphasizing VOA or base-net sector fusion in multi-charge constructions) $\boxtimes$ denote this identified categorical tensor product. By contrast, relative Connes fusion of correspondences over a von Neumann algebra $N$ is always indicated with its balancing algebra subscript $\boxtimes_N$, while on Hilbert spaces $\otimes$ (and, to emphasize completion, $\widehat\otimes$ or $\widehat\otimes_2$) denotes the ordinary Hilbert-space tensor product. Likewise, we reserve $U = L_{\mathfrak{so}_5}(1,0)$ for the level-one orthogonal conformal extension of $V$, and calligraphic $\cU = L_{\mathfrak{sl}_3}(1,0)^{\otimes 10}$ for the ten-factor ambient auxiliary VOA introduced in Sections~\ref{sec:all-charge-bigons} and~\ref{sec:charged-trinions}.

Recall that a \emph{standard $C^*$-Frobenius algebra}, or \emph{$Q$-system}, in $\cC$ is an algebra object $(B, m_B, \eta_B)$ whose multiplication and unit adjoints satisfy the Frobenius and specialness relations with standard symmetric duality and normalization
\begin{equation}\label{eq:qsystem-normalization}
 \eta_B^*\eta_B = 1_{\id},\qquad m_B m_B^* = d(B)\,1_B,
\end{equation}
so that $(m_B\otimes 1_B)(1_B\otimes m_B^*) = m_B^* m_B = (1_B\otimes m_B)(m_B^*\otimes 1_B)$; a commutative $Q$-system additionally satisfies $m_B c_{B,B} = m_B$. Associated with the conformal embedding $V \subset U = L_{\mathfrak{so}_5}(1,0)$ is the commutative $Q$-system $A = V_0 \oplus V_6$, and we focus on the two right $A$-modules
\[
 M_0 = A = V_0 \oplus V_6,\qquad M_1 = M = V_1 \otimes A.
\]
Their internal-Hom objects $E_{ij} = [M_i, M_j]$ ($i,j\in\{0,1\}$) are characterized by the adjunction
\begin{equation}\label{eq:internal-hom}
 E_{ij} = [M_i,M_j],\qquad
 \Hom_{\cC}(X, E_{ij}) \cong \Hom_A(X \otimes M_i, M_j).
\end{equation}
Because the first subscript denotes the source boundary and the second the target boundary, enriched composition acts in chronological right-to-left order as $c_{ijk} : E_{jk} \otimes E_{ij} \to E_{ik}$. The direct sum $Q = [M_0\oplus M_1, M_0\oplus M_1] = \bigoplus_{i,j=0}^1 E_{ij}$ carries a canonical standard noncommutative $Q$-system structure, called the \emph{linking $Q$-system}. Table~\ref{tab:model-dictionary} summarizes the principal algebraic constants and conversion factors of the model; note that while $d = d_1 = \sqrt{2+\sqrt{3}}$ and $a = d(A) = 3+\sqrt{3}$ denote fixed quantum dimensions in the algebraic formulas, the letters $(a,b;c)$ in trivalent channel labels denote integer spin-twice indices in $\{0,\ldots,10\}$.

\begin{table}[t!]
\centering
\small
\setlength{\tabcolsep}{4.2pt}
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}ll>{\raggedright\arraybackslash}p{0.44\linewidth}@{}}
\toprule
Symbol & Definition / Value & Mathematical role \\
\midrule
$V,\; U,\; \cU$ & $L_{\mathfrak{sl}_2}(10,0),\; L_{\mathfrak{so}_5}(1,0),\; L_{\mathfrak{sl}_3}(1,0)^{\otimes 10}$ & Base VOA ($c_V=\tfrac{5}{2}$), $E_6$ extension, ambient VOA \\
$d,\; \rho,\; a,\; \delta$ & $\sqrt{2+\sqrt{3}},\; 1+\sqrt{3},\; 3+\sqrt{3},\; 1+d$ & $d(V_1)$, $d(V_2)$, $d(A)$, and linking scale $d(\id\oplus V_1)$ \\
$M_0,\; M_1$ & $A = V_0\oplus V_6,\quad V_1\otimes A \cong V_1\oplus V_5\oplus V_7$ & Local vacuum boundary and nonlocal spinor boundary \\
$E_{00},\; E_{11}$ & $A,\quad V_0\oplus V_2\oplus V_4\oplus 2V_6\oplus V_8$ & Diagonal internal-Hom $Q$-systems ($d(E_{11})=d^2 a$) \\
$m_{66}^0,\; m_{66}^6$ & $\sqrt{2+\sqrt{3}} = d,\quad i\sqrt{1+\sqrt{3}} = i\sqrt{\rho}$ & Couplings of $A$ in the chosen basis \\
$\nu_2(V_1)$ & $-1$ ($\ev = \sqrt{d}\,t_{11}^0,\; \coev = -\sqrt{d}\,(t_{11}^0)^*$) & Pseudoreal Frobenius--Schur indicator of $V_1$ \\
$t_0,\; t_1$ & $(1+d)^{-1},\quad d(1+d)^{-1}$ & Linking-vacuum weights $\varphi(P_i)$ of corners $P_0,P_1$ \\
$\alpha_{ij},\; \beta_{ijk}$ & $\alpha_{00}=\alpha_{01}=\alpha_{10}=\delta^{-1/2},\; \alpha_{11}=\sqrt{d/\delta}$ & Block maps $F_{ij}=\alpha_{ij}k_{ij}$ and $\beta_{ijk}=\frac{\alpha_{ik}}{\alpha_{jk}\alpha_{ij}}$ \\
\bottomrule
\end{tabular}
\caption{Principal objects, algebraic invariants, and normalization scalars of the $\mathrm{SU}(2)_{10}$--$E_6$ boundary model.}
\label{tab:model-dictionary}
\end{table}

The explicit Racah $6j$-conventions, oriented dualities, and fusion bases are fixed in Section~\ref{sec:boundary-algebras}. In particular, for our orthonormal vertices realizing the real Racah matrices and the chosen phase of $V_6\hookrightarrow A$, the cubic coefficient $m_{66}^6 = i\sqrt{1+\sqrt{3}}$ is purely imaginary; rephasing $t_{66}^6$ to make $m_{66}^6$ real and positive while holding the other vertices fixed requires a simultaneous diagonal gauge transformation of the $(6,6,6;6)$ recoupling matrix and every affected associator. Hilbert completions carry the prescribed unitary inner products of these objects.

\subsection{Hilbert spaces, fields, and relative fusion}
\label{subsec:operator-conventions}

All Hilbert-space inner products $\langle\cdot,\cdot\rangle$ are antilinear in the first variable and linear in the second. For a finite unitary $V$-module $X$, we denote by $\cH_X$ its Hilbert completion, by $H_X = L_{0,X} \geq 0$ its unshifted conformal Hamiltonian, and by
\begin{equation}\label{eq:energy-spaces}
 \cH_X^s = \Dom(1+H_X)^s,\qquad
 \|\xi\|_s = \|(1+H_X)^s\xi\|,\qquad
 \cH_X^\infty = \bigcap_{s\geq 0}\cH_X^s
\end{equation}
its energy Sobolev scale and Fr\'echet smooth domain (also written $\cD_X$ when no confusion arises). The algebraic finite-energy subspace is written $X$ or $\cH_X^{\mathrm{fin}}$; on each simple summand $V_j$, $\Spec(H_{V_j}) \subset h_j + \mathbb N_0$ with finite-dimensional eigenspaces. Geometric central-charge anomaly scalars are carried explicitly by the centrally lifted annular semigroup rather than absorbed into a shift of $L_{0,X}$. For Hilbert spaces $\cK,\cL$, $\cB(\cK,\cL)$ denotes the space of bounded linear operators and $S_p(\cK,\cL)$ the Schatten $p$-class with norm $\|\cdot\|_p$ ($S_2$ being Hilbert--Schmidt and $S_1$ trace class); trace-norm holomorphy means holomorphy as an $S_1$-valued map.

An \emph{argument-marked} (or \emph{arg-valued}) interval $\widetilde I = (I, \arg_I)$ is a proper open arc $I \subset S^1$ equipped with a continuous branch of the argument; its complementary interval $\widetilde I'$ is always taken clockwise in the associated argument convention. Smeared vertex operators of the strongly local VOA $V$ generate the base conformal net $\cA_V$, and the base comparison functor determines the normal representation of $\cA_V$ on each $\cH_X$. For a homogeneous charge vector $u$ and a test function $f \in C_c^\infty(\widetilde I)$, our circle smearing convention is
\begin{equation}\label{eq:smearing}
 \cY(u,f) = \int_{\arg_I(I)}
       \cY(u,e^{i\theta})f(e^{i\theta})
                  e^{i\theta}\frac{d\theta}{2\pi}
 \qquad\text{on }\cH_{\mathrm{source}}^{\infty}.
\end{equation}
In cylinder coordinates, where a homogeneous charge of weight $H u = \Delta u$ is inserted as $e^{i\Delta\theta}\cY(u,e^{i\theta})$, test functions convert by the corresponding smooth phase and Jacobian factor.

Given a finite unitary left $Q$-module $(K,\mu_K)$, let $\Gamma_K$ denote the universal VOA intertwining operator corresponding to the identity morphism of $Q \otimes K$. Compressing $\Gamma_K$ with the module multiplication defines the VOA boundary field on smooth vectors:
\begin{equation}\label{eq:field-definition}
 \psi_K(u,f) = \mu_K \Gamma_K(u,f)\big|_{\cH_K^\infty}.
\end{equation}
Whenever a closed densely defined operator $T$ is affiliated with a von Neumann algebra $N$ and $\pi$ is a normal unital $*$-representation of $N$, we denote by $\pi(T)$ the closed affiliated operator reconstructed by applying $\pi$ to the polar partial isometry and spectral projections of $|T|$. This functional-calculus convention gives precise meaning to the unbounded module-representation identity \eqref{eq:main-field} in Theorem~\ref{thm:main-local}.

Writing $\cH_{ij} = \cH_{E_{ij}}$, let $k_{ij} : E_{ij} \to Q$ be the isometric direct-summand inclusions, let $\eta_i : \id \to E_{ii}$ be the normalized units of the diagonal algebras, and set $t_0 = (1+d)^{-1}$ and $t_1 = d(1+d)^{-1}$. The rescaled unit components and target block projections
\[
 a_i = \sqrt{t_i}\,k_{ii}\eta_i,\qquad
 P_i = m_Q(a_i \otimes 1_Q) \qquad (i=0,1)
\]
partition the linking extension into its physical boundary corners; Section~\ref{sec:fixed-cut} shows that $P_i \in L_I = \cB_Q(\widetilde I)$ while the source projections $R_i = m_Q(1_Q \otimes a_i) = J_I P_i J_I$ lie in the commutant $L_I'$.

Throughout, Connes fusion of normal unital correspondences is taken in the standard-form realization \cite[Appendix~A]{BDH}. Given a right $N$-module $\cK$ and a left $N$-module $\cL$, let $\cD_N(\cK) = \Hom_{-N}(L^2(N),\cK)$ denote the space of bounded right-$N$-linear maps from the Haagerup standard form $L^2(N)$. The Connes relative tensor product $\cK \boxtimes_N \cL$ is the Hilbert completion of $\cD_N(\cK) \odot \cL$ modulo the null space of the positive semidefinite sesquilinear form
\begin{equation}\label{eq:connes-definition}
 \langle T \odot \xi, S \odot \eta \rangle
       = \langle \xi, (T^* S)\eta \rangle,
\end{equation}
where $T^* S \in \End_{-N}(L^2(N)) \cong N$ acts on $\cL$ via its given left $N$-action; commuting outer actions pass canonically to $\cK \boxtimes_N \cL$. For a noncommutative $Q$-system $B$, the algebra $\cB_B(I')$ assigned to the complementary interval need not coincide with the commutant $\cB_B(\widetilde I)'$ (which is instead described by the clockwise dual $Q$-system \cite{GuiExt}); defining right seam actions via modular conjugation on the standard form $L^2(L_I)$ avoids any reliance on Haag duality for the nonlocal extension.

\subsection{Ordered field words and their test spaces}
\label{subsec:ordered-conventions}

To analyze zero-collar limits and collision behavior for fixed charges, consider an ordered word $\mathsf A_m \cdots \mathsf A_1$ of length $m$ composed of fixed homogeneous charge vectors $u_j$ of conformal weights $\Delta_j = \wt(u_j)$, equipped with their multiplicity morphisms and argument branches, acting across physical sectors $\cH_0 \to \cH_1 \to \cdots \to \cH_m$ with Hamiltonians $H_j = L_{0,\cH_j}$. In cylindrical normalization, each factor expands into energy-shifting Fourier modes as
\begin{equation}\label{eq:cylinder-modes}
 \begin{split}
 \mathsf A_j(\theta)
 &= e^{i\Delta_j\theta}\cY_j(u_j,e^{i\theta})
   = \sum_{\nu} \mathsf A_j[\nu]e^{-i\nu\theta},\\
 H_j \mathsf A_j[\nu] - \mathsf A_j[\nu] H_{j-1}
 &= -\nu \mathsf A_j[\nu].
 \end{split}
\end{equation}
By polynomial energy boundedness of the affine intertwiners, for each fixed $u_j$ there exist nonnegative integers $r_j, b_j$ and constants $C_j > 0$ such that $\|\mathsf A_j[\nu]\xi\| \leq C_j (1+|\nu|)^{b_j}\|\xi\|_{r_j}$. Accumulating the input energy losses from right to left, we define the total Sobolev loss $R$ and the per-factor frequency-weight exponents $\kappa_j(s)$ by
\begin{equation}\label{eq:loss-exponents}
 R = \sum_{j=1}^m r_j,\qquad
 \kappa_j(s) = b_j + s + \sum_{\ell=j+1}^m r_\ell.
\end{equation}
Because every conformal weight in $\Rep^u(L_{\mathfrak{sl}_2}(10,0))$ lies in $\frac{1}{48}\mathbb Z$, all active mode frequencies $\nu_j$ lie in $\frac{1}{48}\mathbb Z$. Working on the $48$-fold angular cover $\mathbb T_{48} = \mathbb R/(96\pi\mathbb Z)$ with normalized Haar measure $d\mu_{48}(\theta)=d\theta/(96\pi)$, let $\widehat F(\boldsymbol\nu)$ denote the Fourier integral of $F \in C^\infty(\mathbb T_{48}^m)$ against $e^{-i\sum_j \nu_j \theta_j}$, and introduce the continuous Fr\'echet seminorms
\begin{equation}\label{eq:test-seminorms}
 \begin{split}
 p_s(F) &= \sum_{\boldsymbol\nu} |\widehat F(\boldsymbol\nu)|
                 \prod_{j=1}^m (1+|\nu_j|)^{\kappa_j(s)},\\
 p_{s,q}(F) &= \sum_{\boldsymbol\nu} |\widehat F(\boldsymbol\nu)|
                 \prod_{j=1}^m (1+|\nu_j|)^{\kappa_j(s)+q}.
 \end{split}
\end{equation}
Here the mode words at inactive frequency tuples vanish, compactly supported test functions on an argument chart are extended smoothly by zero, and a physical joint test $f$ integrated against the circle measure \eqref{eq:smearing} corresponds to $F = 48^m e^{i\sum_j(1-\Delta_j)\theta_j} f$ on $\mathbb T_{48}^m$.

In Theorem~\ref{thm:main-distributions}, the joint-test boundary distribution is realized by the mode series
\begin{equation}\label{eq:word-series}
 \mathsf B(F) = \sum_{\boldsymbol\nu} \widehat F(\boldsymbol\nu)\,
           \mathsf A_m[\nu_m]\cdots \mathsf A_1[\nu_1],
\end{equation}
whose absolute convergence in $\cB(\cH_0^{s+R}, \cH_m^s)$ is established directly from \eqref{eq:test-seminorms}. Inserting heat and spectral regulators $e^{-\tau_j H_j}\mathbf{1}_{[0,N_j]}(H_j)$ ($\tau_j \geq 0$, $0 \leq N_j \leq \infty$, with $\mathbf{1}_{[0,\infty]}(H_j) = 1$ and $(1+\infty)^{-q} = 0$) on every sector $0 \leq j \leq m$ defines the regulated operator $\mathsf B_{\boldsymbol\tau,\mathbf N}(F)$; external legs may optionally remain unregulated ($\tau_0=\tau_m=0$, $N_0=N_m=\infty$). Note that the joint-rate estimate in Theorem~\ref{thm:main-distributions} governs these heat widths and $L_0$-cutoffs, whereas the auxiliary polar and modular smoothings used to represent individual unbounded fields inside a local Connes product retain their prescribed nested order.

Between external $L_0$-eigenvectors of energies $E_0$ and $E_m$, passing to the global rotation angle $t = \theta_m$ and successive angular gaps $s_j = \theta_j - \theta_{j+1}$ ($1 \leq j \leq m-1$) reveals the \emph{ordered spectral condition}: every active Fourier phase takes the form
\begin{equation}\label{eq:ordered-cone}
 \exp\!\left(i(E_m - E_0)t +
                i\sum_{j=1}^{m-1}(E_j - E_0)s_j\right),
 \qquad E_j \in \Spec(H_j),\quad E_j \geq 0.
\end{equation}
Dividing out the fixed external character $e^{i(E_m-E_0)t - i E_0 \sum_j s_j}$ thus leaves a translation-invariant distribution in $t$ whose frequencies in all gap coordinates $s_1,\ldots,s_{m-1}$ are nonnegative; for general finite-energy external vectors this condition holds componentwise across their finite energy decompositions. When comparing with fixed-cut Connes fusion, joint tests are taken inside a common argument chart over $\widetilde I$ so that all bounded local approximants reside in $L_I$, with chart overlaps glued via the canonical common-Gram unitaries.

\subsection{Geometric data and conformal blocks}
\label{subsec:geometric-conventions}

A \emph{smoothly rigged surface} is a compact bordered Riemann surface equipped with disjoint smooth boundary circles and smooth orientation-compatible parametrizations from $S^1$: an \emph{outgoing} parametrization preserves the boundary orientation induced from the surface, whereas an \emph{incoming} parametrization reverses it. Theorem~\ref{thm:main-geometry} concerns connected genus-zero surfaces $\Sigma$ with one outgoing boundary and $n \geq 0$ ordered incoming boundaries, each admitting a \emph{strict collar} (an embedded annular neighborhood of positive conformal modulus, chosen pairwise disjoint across the $n+1$ ports). A \emph{trinion} (pair of pants) has $n=2$ ordered inputs and one output, and every finite pants decomposition of $\Sigma$ is rooted at the unique outgoing boundary; in Theorem~\ref{thm:main-genus} we allow any genus and any partition of the ports. A \emph{marked} decomposition specifies the smooth internal seam parametrizations, matching argument branches, and compatible central lifts of the sewing arrows.

When the boundary parametrizations of a surface $C$ extend holomorphically to two-sided annular neighborhoods, we say that $C$ is \emph{analytically rigged}. Capping its boundary circles with standard coordinate discs produces a compact pointed Riemann surface $\widehat C$ with marked points $\mathbf p = (p_0,p_1,\ldots,p_n)$ and local coordinate germs. Assigning finite unitary $V$-modules $(X_0; X_1,\ldots,X_n)$ to the ports—with the contragredient module $X_0'$ placed at the outgoing puncture $p_0$—the conformal-block space $\cB_V(C;\mathbf X)$ consists of all multilinear functionals on $X_0' \otimes X_1 \otimes \cdots \otimes X_n$ invariant under the global chiral action on $\widehat C$. For $V = L_{\mathfrak{sl}_2}(10,0)$ in genus zero, this invariance is equivalently expressed by the global affine current Ward identity
\begin{equation}\label{eq:current-ward}
 \beta\!\left(\sum_{i=0}^{n} (x \otimes f)^{(i)} \mathbf w\right) = 0,
 \qquad x \in \mathfrak{sl}_2,\quad
 f \in \mathscr M(\widehat C; *\mathbf p),
\end{equation}
where $\mathscr M(\widehat C; *\mathbf p)$ denotes the space of meromorphic functions on $\widehat C$ regular outside $\mathbf p$, each Laurent expansion at $p_i$ acts by current modes on the $i$-th factor, and the residue theorem ensures cancellation of the central terms. In genus zero, with the induced Virasoro and local-coordinate covariance and the central-charge anomaly line understood, the dimension is
\[
 \dim \cB_V(C;\mathbf X)
 = \dim \Hom_{\cC}(X_n \otimes \cdots \otimes X_1, X_0)
\]
in any chosen marked fusion frame. Smooth conformal-block fibers $\cB_V(\Sigma;\mathbf X)$ are constructed intrinsically in Section~\ref{sec:genus-zero-sewing} as directed colimits over internal analytic cores and normalized annular two-point sewings prior to their comparison with net surface operators.

Intrinsically, every scalar operator identity on a marked surface lives in the anomaly fiber determined by compatible central-charge-$c_V$ and argument lifts over the surface and its sewing diagram; changing the anomaly frame acts equivariantly by the central representation. We write $\Pi_X(\widetilde A)$ for the integrated physical representation of a lifted annulus $\widetilde A$ on $\cH_X$, which includes thin diffeomorphism annuli: if $U_X(g)$ is a unitary lift of $g \in \Diff_+(S^1)$, any general central lift acts as $\Pi_X(\widetilde A) = \lambda U_X(g)$ ($\lambda \in \mathbb C^\times$), while deck shifts of the argument marking record the fractional-spin twists $e^{2\pi i h_j}$. For local field comparisons in an interval $I$, we use \emph{localized bigons}—partially thin annuli whose incoming and outgoing parametrizations agree identically on $I'$—with lifts chosen in the identity component $\Bigon_c(I)$ of the localized annular extension \cite[Section~7]{HTAnn} (see Sections~\ref{sec:bigons} and~\ref{sec:charged-extension-bigons}).

Finally, for a noncommutative boundary algebra, a surface amplitude carries an explicit channel coefficient vector $t$ in the finite direct sum over internal simple charges and multiplicity spaces (kept distinct from the infinite analytic sums over descendant energy levels). Under any framed braid or associator move $\gamma$ acting on the channel space by $B_\gamma$, coefficient rows transform contragrediently via $t \mapsto t B_\gamma^{-1}$, fixing unambiguously what it means for two pants decompositions to represent the \emph{same} decorated conformal block.

\subsection{Inputs from the existing theory}
\label{subsec:external-inputs}

The proofs use the following results for the affine models above.
\begin{enumerate}[label=(I\arabic*),leftmargin=*]
\item\label{input:base-comparison}
\emph{Affine complete unitarity and base VOA--net equivalence.}
The affine VOA $V = L_{\mathfrak{sl}_2}(10,0)$ is completely unitary and strongly local, its integrable unitary modules are strongly integrable, and the fixed Hilbert-completion functor equipped with its unitary tensorator yields a braided $C^*$-tensor equivalence between $\cC = \Rep^u(V)$ and the category of finite-index representations of $\cA_V$. Moreover, every irreducible unitary intertwining operator of $V$ satisfies polynomial energy bounds and the strong intertwining property on disjoint intervals (\cite[Definition~4.15, Condition~I, and Example~6.19(b)]{GuiCompare}; \cite[Theorems~3.40--3.41]{GuiUnbounded}). Unless uniformity in the charge is proved separately, polynomial energy bounds always refer to a fixed homogeneous charge vector.

\item\label{input:extension}
\emph{Unbounded categorical fields and noncommutative $Q$-system extensions.}
In Gui's closed categorical extension $\mathscr E_V$, the closure of any smeared universal VOA intertwiner coincides with the corresponding unbounded categorical field, with $\cH^\infty$ as an operator core \cite[Theorem~4.42]{GuiCompare}. Every finite (not necessarily commutative) $C^*$-Frobenius algebra in $\cC$ defines a reconstructed nonlocal conformal-net extension and normal module representations via the bounded-charge formulas of \cite[Theorems~2.6 and~2.10, Remark~2.7]{GuiExt}. Locality hypotheses for unbounded categorical fields are applied exclusively in the amended form of \cite{GuiUnboundedErrata}: unitary sector transport utilizes the full complementary interval $I'$, and localizability is invoked for finite linear combinations rather than inferred for arbitrary operator products from domain smoothness alone.

\item\label{input:annuli-vacuum}
\emph{Integrated Virasoro annuli and vacuum-sector cobordism operators.}
Positive-energy unitary Virasoro representations integrate to the centrally extended annular semigroup with exact semigroup composition, preservation of all energy Sobolev spaces, strong holomorphy, and norm holomorphy on the strictly thick locus \cite[Theorems~4.8, 5.5, and~6.4]{HTAnn}, including localized bigons in the local Virasoro algebra \cite[Lemma~7.1 and Theorem~7.4]{HTAnn}. For the strongly local affine vacuum nets $\cA_U$ and $\cA_{\cU}$, Henriques and Tener's conformal-multidisc construction provides bounded vacuum operations (allowing outgoing-boundary contact), presentation-independent operator lines on genus-zero cobordisms, and trace-class operators for strictly interior embeddings \cite[Theorem~3.6, Proposition~3.11, Corollaries~3.13, 3.15, and~4.2]{HTPants}, whose finite-energy matrix coefficients match the VOA point-insertion formulas \cite[Corollaries~A.1--A.2]{HTPants} via canonical VOA recovery \cite[Lemmas~6.4, 6.10, 6.12, Proposition~6.19, and Theorem~8.9(ii)]{HTVOA}.

\item\label{input:analytic-sewing}
\emph{Analytic VOA sewing and rational factorization.}
Because $V$ is rational and $C_2$-cofinite, analytic conformal-block sewing converges absolutely on the strict interior of the coordinate-radius plumbing domain \cite[Definition~4.5, Theorem~4.9, and Remark~4.10]{GZII}, and in the semisimple rational setting the sewing-factorization map over the finite direct sum of simple internal charges is an isomorphism satisfying sewing transitivity \cite[Theorems~3.7 and~3.13--3.15]{GZIII}. We adhere strictly to the amended convergence-radius and unsewn-marked-point hypotheses recorded in \cite{GZIIIErrata}: all plumbing parameters lie strictly inside slightly enlarged coordinate discs, and whenever a normalized component lacks an external puncture we insert and propagate an unsewn vacuum spectator outside the sewing discs. Conjugate blocks follow \cite[Definition~4.11 and~(4.5)]{GuiPositive}, and genus-zero coordinate/frame transformations follow \cite[Theorem~4.2]{HuangGenusZero}.

\item\label{input:standard-geometry}
\emph{Haagerup standard forms and finite-connectivity circle uniformization.}
Uniqueness, natural-cone positivity, and norm-to-cone continuity of canonical standard implementations follow Haagerup \cite{HaagerupSF}, while geometric Bisognano--Wichmann modular flows for local nets and standard $Q$-systems are supplied by \cite{GLW,GuiBW} (with the split property from \cite{MTW}). Existence and Möbius rigidity of circle-domain uniformizations are used solely in finite connectivity (three boundary circles) \cite[Theorems~0.1--0.2]{HeSchramm93}. Topological conformal-block spaces of finite-index nets \cite{BDHII} provide projective topological context, whereas our scalar central factors are governed analytically by the integrated annular representation of \ref{input:annuli-vacuum}.
\end{enumerate}

\subsection{Main comparison theorems}
\label{subsec:main-results}

Theorems~\ref{thm:main-geometry} and~\ref{thm:main-genus} concern a specified conformal block with fixed lifts. In the boundary applications we use the internal Homs $E_{ij}$ or their finite summands at the ports, retaining their multiplicity morphisms. Theorems~\ref{thm:main-local} and~\ref{thm:main-distributions} concern the local fields of the level-ten boundary model. The multidisc result, Theorem~\ref{thm:main-thin}, applies at every positive integral level.

\begin{maintheorem}[Trace-class realization of conformal blocks by genus-zero pants sewing]
\label{thm:main-geometry}
Let $\Sigma$ be a connected, smoothly rigged, strictly collared genus-zero Riemann surface with one outgoing boundary and $n \geq 0$ ordered incoming boundaries, equipped with compatible central-charge and argument lifts in a coherent anomaly frame. There exists an injective linear realization map
\begin{equation}\label{eq:main-realization}
 \cE_\Sigma : \cB_V(\Sigma;\mathbf X)
 \longrightarrow
 S_1\!\left(\widehat\bigotimes_{j=1}^{n}\cH_{X_j},\,
                                      \cH_{X_0}\right)
\end{equation}
that is independent of auxiliary internal analytic cores and their analytic riggings, natural under marked conformal isomorphisms, and covariant under external annular sewing via the physical operators $\Pi_{X_j}$.

For $n \geq 2$ and every finite marked smooth pants decomposition $D$ of $\Sigma$ with compatible seam parametrizations and lifts, conformal-block sewing in the common annular normalization defines a full sewing-factorization isomorphism
\begin{equation}\label{eq:main-factorization}
 \mathsf{SF}_D :
 \bigoplus_{\mathbf a}\bigotimes_{v\in D}
       \cB_V(P_v;\mathbf X_v(\mathbf a))
 \xrightarrow{\ \cong\ } \cB_V(\Sigma;\mathbf X).
\end{equation}
For every block $\beta \in \cB_V(\Sigma;\mathbf X)$, contracting the block-calibrated charged net trinion operators along $D$ with the physical annular propagators and channel coefficient vector $\mathsf{SF}_D^{-1}\beta$ converges in trace norm and satisfies
\begin{equation}\label{eq:main-equality}
 \operatorname{Contr}^{\mathrm{net}}_D
       (\mathsf{SF}_D^{-1}\beta) = \cE_\Sigma(\beta).
\end{equation}
More precisely, absorbing each internal annular propagator into its outgoing trinion vertex yields a diagonal state sum over internal descendant bases that converges absolutely in $S_1$ in the strict-collar sewing domain (Theorem~\ref{ctx-graph-sewing}); in particular, every marked pants decomposition of the same conformal block produces the identical trace-class operator. The base cases $n=0$ and $n=1$ are realized by the capped disc and the integrated annulus, and Hilbert tensor products extend $\cE$ to finite disjoint unions of one-output genus-zero surfaces.
\end{maintheorem}

\begin{proof}
Charged round trinion operators are constructed for all $286$ admissible triples by $\mathfrak{sl}_3^{\oplus 10}$ vacuum compression and Ward-identity slicing in Theorem~\ref{thm:independent-net-pants}, transported to smooth strictly collared trinions via circular uniformization in Theorem~\ref{thm:actual-charged-pants-lines}, and calibrated against their analytic trivalent blocks in Lemma~\ref{lem:analytic-pants-membership}. Independently, reflected sewing on analytic cores constructs the Hilbert--Schmidt and trace-class realizations in Theorem~\ref{thm:reflected-block-HS} and Corollary~\ref{cor:reflected-block-trace}, while Theorem~\ref{thm:analytic-block-sewing} identifies analytic block sewing with completed Hilbert contraction. Extension across the directed system of analytic cores to smoothly rigged surfaces and decomposition independence across all smooth pants decompositions are established in Theorems~\ref{thm:core-extension} and~\ref{thm:all-decompositions}.
\end{proof}

\begin{maintheorem}[Boundary fields, standard-form corners, and covariant relative fusion]
\label{thm:main-local}\label{finite-comparison-summary}
Let $S$ be a nonzero finite direct sum of the six simple boundaries, with individual copies indexed by $i,j,k$. Let $Q=[S,S]$ be the standard linking $Q$-system and $L_I = \cB_Q(\widetilde I)$ its reconstructed nonlocal extension on $\widetilde I$. For every finite unitary left $Q$-module $K$, every homogeneous charge $u \in Q$, and every test function $f \in C_c^\infty(\widetilde I)$, the smeared VOA boundary field $\psi_K(u,f)$ is closable with core $\cH_K^\infty$, the regular closure $\overline{\psi_Q(u,f)}$ is affiliated with $L_I$, and
\begin{equation}\label{eq:main-field}
 \overline{\psi_K(u,f)}
 = \pi^Q_{K,I}\bigl(\overline{\psi_Q(u,f)}\bigr).
\end{equation}

The Haagerup standard-form unitary of $(L_I,\Omega_Q)$ identifies the physical boundary sectors isometrically with the rectangular corners $\cH_{ij} \cong P_j L^2(L_I) P_i$ together with their left $\cB_{E_{jj}}(\widetilde I)$-actions and modular right $\cB_{E_{ii}}(\widetilde I)$-actions, and multiplication of bounded right-module maps induces associative, unital Connes-fusion unitaries
\begin{equation}\label{eq:main-fusion}
 \Phi^{\widetilde I}_{ijk} :
 \cH_{jk} \boxtimes_{\cB_{E_{jj}}(\widetilde I)}
 \cH_{ij} \xrightarrow{\ \cong\ } \cH_{ik}.
\end{equation}
For any homogeneous vector in a finite charge object $q$, both one-sided smeared insertions for the localized left factors $D$ in \eqref{charged-annular-factor}--\eqref{charged-thick-support} and point insertions in the reflected open locus of $D^\dagger D$ (Theorems~\ref{all-charge-smear} and~\ref{all-charge-point}) yield bounded recognized categorical fields whose $Q$-compressions along any channel $q \to E_{jk}$ lie in $P_k L_I P_j$ and evaluate under $\Phi^{\widetilde I}_{ijk}$ by corner operator multiplication.

Under a geometric change of marked cut $\widetilde I \to g\widetilde I$ with unitary lift $g$, the canonical standard-form implementer factors as $\mathsf W_{g,I} = c(g,I)U_Q(g)$ with commutant correction $c(g,I) \in L_{gI}'$ given by \eqref{cut-correction}. These corrected unitaries transport both left and right seam actions and intertwine the fusion maps \eqref{eq:main-fusion} coherently, descending across overlapping localization charts with the prescribed stabilizer holonomy and central lift.
\end{maintheorem}

\begin{proof}
The normalization for individual copies and the reduction of the full family to the same corner argument are given in Theorem~\ref{thm:finite-boundary-link} and Corollary~\ref{cor:finite-boundary-fusion}. Proposition~\ref{prop:finite-boundary-cut} accounts for the ground-state multiplicities in cut comparisons. Neutral factorization and normal graph-projection preservation yield \eqref{eq:main-field} in Theorem~\ref{comparison}, while Theorem~\ref{thm:fixedcut} establishes the full-corner standard-form identifications and Connes-fusion unitaries \eqref{eq:main-fusion}. One-sided bounds for bigon-regularized smeared insertions and reflected point insertions for all eleven simple charges are proved via the $\mathfrak{sl}_3^{\oplus 10}$ spectator construction in Theorems~\ref{all-charge-smear} and~\ref{all-charge-point}. Cut covariance and the commutant cocycle follow from Theorem~\ref{cut-standard-theorem} and Corollary~\ref{cut-corrected-physical}; simultaneous transport of both seam actions on buffered overlaps and global descent across localization atlases are proved in Theorems~\ref{thm:both-actions}, \ref{thm:common-core-naturality}, and~\ref{thm:finite-atlas-descent}.
\end{proof}

\begin{maintheorem}[Ordered boundary distributions, joint regulator limits, and spectral rigidity]
\label{thm:main-distributions}
Fix a composable word of length $m$ of homogeneous boundary fields with multiplicity morphisms and argument branches as in Section~\ref{subsec:ordered-conventions}, and let $R$ and $\kappa_j(s)$ be the exponents in \eqref{eq:loss-exponents}. For every integer $s \geq 0$, the Fourier series \eqref{eq:word-series} defines a continuous operator-valued distribution on smooth joint tests (including tests meeting collision diagonals),
\begin{equation}\label{eq:main-distribution}
 F \longmapsto \mathsf B(F) \in
 \cB(\cH_{\mathrm{in}}^{s+R}, \cH_{\mathrm{out}}^{s}),
 \qquad \|\mathsf B(F)\|_{\cB(\cH_{\mathrm{in}}^{s+R}, \cH_{\mathrm{out}}^{s})} \leq C_s\, p_s(F),
\end{equation}
with $p_s$ given by \eqref{eq:test-seminorms}. The VOA and conformal-net field constructions yield the identical distribution, and for tests supported in a common argument chart on compatible linking corners $\mathsf B(F)$ agrees on smooth inputs with the evaluated Connes-fusion distribution of Corollary~\ref{cor:Connes-distribution}. The estimate \eqref{eq:main-distribution} gives the unique continuous extension of that evaluation to $\cH_{\mathrm{in}}^{s+R}$.

When heat and spectral regulators $e^{-\tau_j H_j}\mathbf{1}_{[0,N_j]}(H_j)$ are inserted across the sectors, every integer $q \geq 1$ yields the quantitative joint convergence rate
\begin{equation}\label{eq:main-regulator-rate}
 \begin{split}
 &\|\mathsf B_{\boldsymbol\tau,\mathbf N}(F) - \mathsf B(F)\|
 _{\cB(\cH_{\mathrm{in}}^{s+R+q}, \cH_{\mathrm{out}}^{s})}
 \\
 &\qquad\leq C_{s,q}\, p_{s,q}(F)
 \left(\sum_{j=0}^m \tau_j + \sum_{j=0}^m (1+N_j)^{-q}\right),
 \end{split}
\end{equation}
allowing all heat widths $\tau_j \downarrow 0$ and spectral cutoffs $N_j \to \infty$ to be removed simultaneously at arbitrary relative rates (and strongly on $\cH_{\mathrm{in}}^{s+R}$ without the $q$ extra derivatives). Between finite-energy external states, $\mathsf B(F)$ is the distributional boundary value of the radially ordered VOA product; any channel expression agreeing with that product on a nonempty complex sewing overlap gives the same terminal boundary distribution after continuation along the same marked path into the ordered-product tube, with its channel row transported by $t \mapsto t B_\gamma^{-1}$. Between homogeneous external states (and componentwise on finite-energy states), $\mathsf B(F)$ is uniquely determined across all collision diagonals from its restriction to any nonempty collision-free open set within the class of distributions sharing its external rotation character and ordered spectral cone \eqref{eq:ordered-cone}.

More generally, for every real $q>0$ the sharp uniform heat and cutoff powers on this scale are $\min(q,1)$ and $q$ with the frequency weights in \eqref{eq:fractional-joint-rates}. Let $\omega\geq0$ be finite and nondecreasing. For arbitrary words and every input satisfying $e^{\omega(H_0)}(1+H_0)^{s+R}\xi\in\cH_0$, a single scalar matrix coefficient $\langle\eta,\mathsf B(\cdot)\xi\rangle$ with unrestricted output $\eta\in\cH_m$ is determined by its values on any nonempty open set within the class \eqref{eq:weighted-fourier-class} precisely when
\[
                       \int_1^\infty\omega(t)t^{-2}\,dt=\infty .
\]
Necessity is a statement about the whole class and already holds for scalar matrix coefficients of one current.
\end{maintheorem}

\begin{proof}
Modewise Sobolev lifting is established in Lemma~\ref{lem:sobolev-lift}, yielding the joint operator-valued distribution and the quantitative regulator rate \eqref{eq:main-regulator-rate} in Theorems~\ref{thm:joint-distribution} and~\ref{thm:joint-Abel}. Compatibility with iterated fixed-cut Connes fusion is proved in Corollary~\ref{cor:Connes-distribution}, radial boundary values and continued OPE channel identities follow from Proposition~\ref{prop:radial-boundary} and Theorem~\ref{thm:OPE-boundary}, spectral uniqueness across collision diagonals is Theorem~\ref{thm:spectral-contact-rigidity}, and braided channel-coefficient transport is Proposition~\ref{prop:charged-comparison}. The sharp estimates and local determination follow from Theorem~\ref{thm:weighted-energy-rigidity}, Corollary~\ref{cor:local-energy-span} and Proposition~\ref{prop:fractional-joint-rates}.
\end{proof}

\begin{maintheorem}[Charged multidiscs and the compactness threshold]
\label{thm:main-thin}
At any positive integral level $k$, let $f_i:\overline{\mathbb D}\to\overline{\mathbb D}$, $1\leq i\leq n$, $n\geq1$, be smooth conformal embeddings with nonvanishing derivatives and pairwise disjoint closed images. Fix integrable input labels $a_i$, output $c$, the standard outgoing chart and compatible argument lifts. Each affine sphere block $\beta$ in these coordinates determines a bounded operator
\[
 P_f(\beta):\widehat\bigotimes_i\cH_{a_i}\longrightarrow\cH_c .
\]
It is a finite sum of matrix elements of vacuum multidisc operators of $L_{\mathfrak{sl}_3}(1,0)^{\otimes k}$. For continuous sections of the block spaces it varies strongly together with its adjoint under $C^\infty$ variation of the embeddings. It varies in trace norm where all images are strictly interior. If even one input meets the outer circle, then $\|P_f(\beta)\|_{\rm ess}=\|P_f(\beta)\|$.

For $f_i^{\mathbf r,t}(z)=t f_i(r_i z)$ with $0<r_i,t<1$, transport $\beta$ by positive round collars. The trace-class operators
\begin{equation}\label{eq:main-thin}
 P_{f^{\mathbf r,t}}(\beta_{\mathbf r,t})
       =t^{H_c}P_f(\beta)\Big(\bigotimes_i r_i^{H_{a_i}}\Big)
\end{equation}
converge strongly together with their adjoints as all parameters tend to $1$. For a nonzero block this convergence holds in operator norm exactly when there is no contact. Substituting one multidisc into another realizes the affine sewing map by ordinary bounded composition, even at contact.
\end{maintheorem}

\begin{proof}
Theorem~\ref{thm:finite-spectators} constructs a basis with the grade bound \eqref{eq:spectator-degree} for $n\geq2$. Theorem~\ref{thm:multi-contact} gives the realization and continuity, including the unary case. The double pole of a Cartan current yields the essential norm in Theorem~\ref{thm:essential-contact}. Apply Corollary~\ref{cor:multi-collars} to the transported block and Theorem~\ref{thm:thin-substitution} to a substitution.
\end{proof}

\begin{maintheorem}[Finite genus and recovery at a vacuum port]
\label{thm:main-genus}
In the level-ten theory let $\Sigma$ be a connected smoothly rigged surface of finite genus with a nonempty finite set of strictly collared ports. Fix the central and argument lifts. Every chiral block has a faithful realization by a tensor in the completed projective tensor product of the continuous duals of its testing spaces. Every partition into inputs and outputs, with the corresponding contragredient labels, gives a trace-class operator. Contracting the calibrated trinion tensors with the factorization coefficients of that block gives the same operator for every marked pants decomposition, including nonseparating sewings. In analytic seam coordinates the error of simultaneous energy truncation decays exponentially in the cutoffs.

A closed surface gives a vacuum scalar, which can lose information. On a torus with one vacuum mark, at every integral level $k\geq1$, testing through energy $D$ gives rank $\min(k+1,\lfloor D/2\rfloor+1)$. In particular, eleven explicit tests through energy $20$ recover the full level-ten block, and no smaller energy cutoff suffices.
\end{maintheorem}

\begin{proof}
Use Theorems~\ref{thm:all-port-tensor} and~\ref{thm:finite-genus-sewing} for the tensor and its contractions, Proposition~\ref{prop:closed-sewing} for vacuum evaluation, and Theorem~\ref{thm:torus-recovery} for the finite-energy rank.
\end{proof}

\begin{remark}[Three operator topologies]
\label{rem:limiting-topologies}
Theorem~\ref{thm:main-local} composes bounded module maps over the seam algebra. In Theorem~\ref{thm:main-distributions} the inserted charges are fixed and the energy loss is measured on one input. Theorem~\ref{thm:main-thin} varies the full Hilbert tensor input and identifies the obstruction to compact approximation. With positive collars Theorems~\ref{thm:main-geometry} and~\ref{thm:main-genus} give trace-norm contraction for a specified conformal block. They do not identify the higher-genus mapping-class action with one constructed independently from a conformal net.
\end{remark}

\section{Normalized boundary algebras and the Morita context}
\label{sec:boundary-algebras}

The standard Frobenius multiplication, enriched internal-Hom composition, and unitary relative tensor product use different normalizations. We compute their dimension factors in a common Racah gauge for the two boundaries $A$ and $M$. In the linking $Q$-system these factors also determine the vacuum weights of the diagonal corners. We use juxtaposition for tensor products when the parenthesization is clear.

\subsection{Exact \texorpdfstring{$E_6$}{E6} boundary algebra data}
\label{sec:e6}

The conformal embedding $L_{\mathfrak{sl}_2}(10,0)\subset L_{\mathfrak{so}_5}(1,0)$ realizes the $E_6$ module category over $\mathcal C=\operatorname{Rep}(\mathrm{SU}(2)_{10})$ \cite[Section~2.2]{BE}. Because explicit trivalent vertex conventions vary across the literature (compare \cite[Section~4.3]{Diatlyk}), we fix a complete orthonormal Racah gauge below. Write $V_j$ ($0\le j\le 10$) for the simple object of $\mathcal C$ of twice-spin label $j$. The fusion rules and categorical dimensions are
\[
 V_i\otimes V_j=\bigoplus_{\substack{|i-j|\le k\le
          \min(i+j,20-i-j)\\ k\equiv i+j\pmod{2}}}V_k,
 \qquad
 d(V_j)=\frac{\sin((j+1)\pi/12)}{\sin(\pi/12)}.
\]
Set
\[
 A=V_0\oplus V_6,\qquad x=V_1,\qquad
 d=d(x)=\sqrt{2+\sqrt3},\qquad a=d(A)=3+\sqrt3.
\]
The induced free boundary module $M=x\otimes A$ and its internal-endomorphism object $E=x\otimes A\otimes\bar x$ decompose in $\mathcal C$ as
\begin{align*}
 M&=V_1\oplus V_5\oplus V_7,\\
 E&=V_0\oplus V_2\oplus V_4\oplus 2V_6\oplus V_8,\\
 d(M)&=3\sqrt2+2\sqrt6,\qquad d(E)=9+5\sqrt3.
\end{align*}
By free-module adjunction, $\operatorname{End}_A(M)\simeq\operatorname{Hom}_{\mathcal C}(V_1,V_1\otimes A)=\mathbb C$, so $M$ is simple as a right $A$-module. On any local (dyslectic) $A$-module the ribbon twist acts as an $A$-module endomorphism, and hence as a scalar whenever the module is simple. Since the summands $V_1,V_5,V_7$ of $M$ have conformal weights $1/16$, $35/48$, and $21/16$ with distinct ribbon twists, $M$ is not a local $A$-module. Likewise, the summand $V_2\subset E$ carries conformal weight $1/6$ and nontrivial ribbon twist, so the boundary extension associated with $E$ cannot be an ordinary local extension.

\subsubsection{Multiplication of \texorpdfstring{$A$}{A} in an orthonormal Racah gauge}
\label{subsec:e6-qsystem-data}

Put $[n]=\sin(n\pi/12)/\sin(\pi/12)$ and $q=e^{\pi i/12}$, and define the unitary $F$-matrices by
\[
 (F^{abc}_d)_{ef}=(-1)^{(a+b+c+d)/2}
 \sqrt{[e+1][f+1]}
 \left\{\begin{matrix}a/2&b/2&e/2\\c/2&d/2&f/2\end{matrix}\right\}_q.
\]
To specify the phase convention completely, set $[0]!=1$, $[n]!=\prod_{j=1}^n[j]$ for $n\ge 1$, and, for each admissible fusion triple $(a,b,c)$,
\[
 \Delta(a,b,c)=
 \sqrt{\frac{[(a+b-c)/2]!\,[(a-b+c)/2]!\,[(-a+b+c)/2]!}
 {[(a+b+c)/2+1]!}}.
\]
The $q$-$6j$ symbol in the expression for $(F^{abc}_d)_{ef}$ is given by the Racah sum
\[
 \Delta(a,b,e)\Delta(e,c,d)\Delta(b,c,f)\Delta(a,f,d)
 \sum_{z=\max\alpha_i}^{\min\beta_j}
 \frac{(-1)^z[z+1]!}
 {\prod_{i=1}^4[z-\alpha_i]!\prod_{j=1}^3[\beta_j-z]!},
\]
where
\[
 \begin{split}
 \boldsymbol\alpha&=\tfrac12(a+b+e,\,e+c+d,\,b+c+f,\,a+f+d),\\
 \boldsymbol\beta&=\tfrac12(a+b+c+d,\,a+c+e+f,\,b+d+e+f),
 \end{split}
\]
with any inadmissible trivalent vertex interpreted as zero.

Choose orthonormal trivalent coisometries realizing these Racah matrices. The matrices alone do not fix the phases: multiplying the vertex $ab\to c$ by $s_a s_b/s_c$, with $|s_a|=1$ and $s_0=1$, preserves them. Take the canonical inclusion as the unit $\eta:V_0\to A$ and choose the phase of the $V_6$ summand so that the nonzero coefficients of $m:A\otimes A\to A$ are
\[
 m_{00}^{0}=m_{06}^{6}=m_{60}^{6}=1,\qquad
 m_{66}^{0}=\sqrt{2+\sqrt3}=d,\qquad
 m_{66}^{6}=i\sqrt{1+\sqrt3}.
\]
Associativity on three $V_6$ inputs with output $V_6$ reduces to the requirement that the Racah matrix $F^{666}_6$, indexed by the intermediate channels $(0,2,4,6,8)$, fix the vector
\[
 \bigl(m_{66}^{0},0,0,(m_{66}^{6})^2,0\bigr)^t
 =d\,(1,0,0,-\sqrt2,0)^t.
\]
Writing $\rho=1+\sqrt3$ and $u=d^{-2}=2-\sqrt3$, the two relevant columns of $F^{666}_6$ in the channel order $(0,2,4,6,8)$ are
\begin{align*}
 F^{666}_6[-,0]
 &=(u,-\sqrt\rho\,u,d^{-1},-d^{-1},\sqrt\rho\,u)^t,\\
 F^{666}_6[-,6]
 &=\frac1{\sqrt2}
 (u-1,-\sqrt\rho\,u,d^{-1},\sqrt2-d^{-1},\sqrt\rho\,u)^t.
\end{align*}
Subtracting $\sqrt2$ times the second column from the first yields $(1,0,0,-\sqrt2,0)^t$, confirming associativity in output channel $V_6$. In output channel $V_0$ one has $(F^{666}_0)_{66}=1$, while all associativity relations involving a $V_0$ input follow immediately from the unitors.

In the same trivalent basis, the dagger-Frobenius identity takes the component form
\[
 \overline{m_{kl}^{g}}\,m_{ij}^{g}
 =\sum_{u\in\{0,6\}}
       \overline{m_{u l}^{j}}\,m_{i u}^{k}
       (F^{i,u,l}_{g})_{k,j},
 \qquad i,j,k,l\in\{0,6\}.
\]
Direct evaluation of the Racah sum shows that both sides coincide on every simple summand $V_g$ of $A\otimes A$, with input pairs $(i,j)$ indexing columns and output pairs $(k,l)$ indexing rows: for total charge $g=0$ in the pair order $(0,0),(6,6)$, and for total charge $g=6$ in the pair order $(0,6),(6,0),(6,6)$, both sides equal respectively
\[
 \begin{pmatrix}1&d\\d&d^2\end{pmatrix}
 \qquad\text{and}\qquad
 \begin{pmatrix}
 1&1&i\sqrt\rho\\
 1&1&i\sqrt\rho\\
 -i\sqrt\rho&-i\sqrt\rho&\rho
 \end{pmatrix},
\]
whereas for total charges $g\in\{2,4,8\}$ (the summands of $A\otimes A$ absent from $A$) both sides vanish identically. An independent symbolic verification of these finite Racah identities is summarized in Appendix~\ref{sec:reproducibility}. Finally, the specialness constants on the two simple summands of $A$ coincide,
\[
 1+|m_{66}^{0}|^2=a,\qquad 2+|m_{66}^{6}|^2=a,
\]
and both braiding eigenvalues entering $m\circ c_{A,A}$ equal $1$, so $(A,m,\eta)$ is a commutative standard special symmetric $C^*$-Frobenius algebra. Rephasing the single trivalent coisometry $t_{66}^6\mapsto i t_{66}^6$ renders $m_{66}^6=\sqrt{1+\sqrt3}$ real and positive while conjugating $F^{666}_6$ to $D_6 F^{666}_6 D_6$ with $D_6=\operatorname{diag}(1,1,1,-1,1)$.

\subsubsection{The two-dimensional exceptional multiplicity space}
\label{subsec:e6-multiplicity-matrix}

In the internal-endomorphism object $E=x\otimes A\otimes\bar x$, the two copies of $V_6$ inside $x\otimes V_6\otimes\bar x$ arise from the intermediate channels $V_5$ and $V_7$ in $(V_1\otimes V_6)\otimes V_1$ (and symmetrically in $V_1\otimes(V_6\otimes V_1)$). Equipped with the corresponding orthonormal tree bases in channel order $(5,7)$, the recoupling matrix between the two parenthesizations is
\[
 F^{1,6,1}_{6}=
 \begin{pmatrix}
 -(2-\sqrt3)&\sqrt{4\sqrt3-6}\\
 \sqrt{4\sqrt3-6}&2-\sqrt3
 \end{pmatrix}.
\]
This matrix is real, symmetric, and orthogonal. Because none of the four trivalent vertices entering $F^{1,6,1}_6$ has type $(6,6;6)$, it is unaffected by the rephasing $t_{66}^6\mapsto it_{66}^6$ noted above. It provides the exact multiplicity-space change of basis required in the mixed four-point Knizhnik--Zamolodchikov analysis of Section~\ref{sec:mixed-kz}.

\subsubsection{Internal-Hom spectra of all six \texorpdfstring{$E_6$}{E6} boundary modules}
\label{subsec:e6-internal-homs}

Label the six simple objects $M_0,\ldots,M_5$ of the right module category $\mathcal C_A$ by the vertices of the $E_6$ Dynkin graph, with main branch $0\text{--}1\text{--}2\text{--}3\text{--}4$ and exceptional edge $2\text{--}5$, so that $G$ denotes its $6\times 6$ adjacency matrix representing fusion with the fundamental generator $V_1$. The fusion-action matrices $N_j$ of all simple objects $V_j\in\mathcal C$ on $\mathcal C_A$ are uniquely determined by the Chebyshev recurrence
\[
 N_0=1,\qquad N_1=G,\qquad N_{j+1}=GN_j-N_{j-1}\quad(1\le j\le 9),
\]
and encode the internal-Hom decompositions in $\mathcal C_A$ via
\[
 [M_i,M_\ell]_{\mathcal C_A}
 =\bigoplus_{j=0}^{10}(N_j)_{i\ell}V_j.
\]
While the categorical associators of $\mathcal C_A$ are inherited from the conformal embedding $L_{\mathfrak{sl}_2}(10,0)\subset L_{\mathfrak{so}_5}(1,0)$, all Grothendieck-ring and quantum-dimension identities follow directly from the recurrence. Indeed, writing $U_j$ for the $j$-th Chebyshev polynomial of the second kind, one has $N_j=U_j(G/2)$. Since the characteristic polynomial of $G$ divides $U_{11}(t/2)$,
\[
 \det(t-G)=t^6-5t^4+5t^2-1,\qquad
 U_{11}(t/2)=(t^6-5t^4+5t^2-1)(t^5-5t^3+6t),
\]
it follows that $N_{11}=0$, and reducing the Chebyshev product identity modulo $U_{11}(t/2)$ recovers the $\mathrm{SU}(2)_{10}$ fusion relations for all products $N_iN_j$.

Furthermore, the 36 internal-Hom quantum-dimension identities take the rank-one factorized form
\[
 \sum_{j=0}^{10}(N_j)_{i\ell}d(V_j)=a r_i r_\ell,
 \qquad (r_0,\ldots,r_5)=(1,d,1+\sqrt3,d,1,\sqrt2).
\]
To verify this for all pairs $(i,\ell)$, put $r=(r_0,\ldots,r_5)^t$. Direct multiplication gives $Gr=dr$ with $r_i>0$, and the Perron--Frobenius eigenvalue $d$ of $G$ is simple because the $E_6$ graph is connected. On the other hand, the symmetric matrix $K=\sum_{j=0}^{10}d(V_j)N_j$ satisfies $GK=dK$ by combining the Chebyshev recurrences for $N_j$ and $d(V_j)=[j+1]$ with the boundary conditions $N_{11}=0$ and $[12]=0$. Simplicity of the $d$-eigenspace forces $K=\lambda rr^t$ for some scalar $\lambda$; evaluating the $(0,0)$ entry gives $K_{00}=1+d(V_6)=a=\lambda r_0^2=\lambda$, establishing all 36 identities at once. Table~\ref{tab:e6-boundaries} summarizes the six simple right $A$-modules and their relative dimensions $r_i=d(M_i)/a$ (machine-readable tabulations of all 36 internal-Hom spectra are documented in Appendix~\ref{sec:reproducibility}).

\begin{table}[htbp]
\centering
\begin{tabular}{@{}clc@{}}
\toprule
Boundary & Underlying $V$-module & Relative dimension $r_i$ \\
\midrule
$M_0$ & $V_0\oplus V_6$ & $1$ \\
$M_1$ & $V_1\oplus V_5\oplus V_7$ & $d$ \\
$M_2$ & $V_2\oplus V_4\oplus V_6\oplus V_8$ & $1+\sqrt3$ \\
$M_3$ & $V_3\oplus V_5\oplus V_9$ & $d$ \\
$M_4$ & $V_4\oplus V_{10}$ & $1$ \\
$M_5$ & $V_3\oplus V_7$ & $\sqrt2$ \\
\bottomrule
\end{tabular}
\caption{Simple right $A$-modules in the $\mathrm{SU}(2)_{10}$--$E_6$ boundary category, their underlying $V$-module decompositions, and relative dimensions $r_i = d(M_i)/a$.}
\label{tab:e6-boundaries}
\end{table}

Among these six simple boundaries, $M_0$, $M_4$, and $M_5$ are the three local $A$-modules forming the $\mathrm{SO}(5)_1$ modular tensor category, whereas $M_1$, $M_2$, and $M_3$ are nonlocal. In calculations specialized to the two-boundary system, indices $i,j,k\in\{0,1\}$ refer exclusively to the first two rows $M_0=A$ and $M_1=M$ of Table~\ref{tab:e6-boundaries}.

\subsection{A normalized matrix Morita context}
\label{sec:morita}

In the matrix construction of $Q$-system Morita theory \cite{BKLR}, unitary identifications for relative tensor products and categorical enriched compositions differ by explicit dimension factors. To prevent normalization ambiguities when comparing operator-algebraic fusion with vertex-operator-algebraic compositions, we derive both structures from a single fixed choice of duality maps.

Let $\mathcal C$ be a rigid unitary fusion category equipped with its canonical spherical structure; by unitary coherence we suppress categorical associators and unitors. Let $(A,m,\eta)$ be a standard special symmetric $C^*$-Frobenius algebra in $\mathcal C$, normalized so that
\[
 \eta^*\eta=1,\qquad mm^*=a\,1_A,\qquad a=d(A).
\]
Fix a nonzero object $x\in\mathcal C$, a conjugate object $\bar x$, and standard solutions $R:\mathbf1\to\bar x\otimes x$ and $\bar R:\mathbf1\to x\otimes\bar x$ of the conjugate equations. Put $d=d(x)$, $\mathrm{ev}=R^*$, and $\mathrm{coev}=\bar R$, so that $\mathrm{ev}\,\mathrm{ev}^*=d$ and $\mathrm{coev}^*\mathrm{coev}=d$. We retain the distinction between $x$ and its oriented conjugate $\bar x$ even when $x$ is self-conjugate; in particular, no identification between $R$ and $\bar R$ is assumed.

Set
\[
 M=x\otimes A,\qquad Y=A\otimes\bar x,\qquad E=x\otimes A\otimes\bar x,
\]
and define the unscaled structural morphisms
\begin{align*}
 t&=1_x\otimes m\otimes1_{\bar x}:M\otimes Y\longrightarrow E,\\
 s&=m(1_A\otimes\mathrm{ev}\otimes1_A):Y\otimes M\longrightarrow A,\\
 m_0&=t(1_x\otimes1_A\otimes\mathrm{ev}\otimes1_A\otimes1_{\bar x}):E\otimes E\longrightarrow E,\\
 \eta_0&=(1_x\otimes\eta\otimes1_{\bar x})\mathrm{coev}:\mathbf1\longrightarrow E.
\end{align*}

\begin{lemma}[Normalized matrix $Q$-system]
\label{lem:morita-matrix-algebra}
The rescaled morphisms
\[
 \eta_E=d^{-1/2}\eta_0,\qquad m_E=d^{1/2}m_0
\]
equip $E=x\otimes A\otimes\bar x$ with a standard special symmetric $C^*$-Frobenius structure satisfying
\[
 \eta_E^*\eta_E=1,\qquad m_Em_E^*=d^2a\,1_E,\qquad d(E)=d^2a,
\]
and the algebra object $E$ represents the internal endomorphism $[M,M]_{\mathcal C_A}$.
\end{lemma}

\begin{proof}
The unscaled pair $(m_0,\eta_0)$ is the standard categorical matrix algebra over $A$: its unit laws follow from the conjugate equations for $(R,\bar R)$, its associativity follows from that of $m$ upon contracting the two adjacent $\bar x\otimes x$ pairs, and the dagger-Frobenius identity follows by applying the dagger-Frobenius relation of $A$ between those same contractions. Standardness of $(R,\bar R)$ together with symmetry of $A$ ensures that $(E,m_0,\eta_0)$ is symmetric. Direct contractions yield $\eta_0^*\eta_0=d$ and $m_0m_0^*=da\,1_E$, so rescaling by $d^{\mp 1/2}$ preserves the unit, associativity, symmetry, and dagger-Frobenius identities while achieving $\eta_E^*\eta_E=1$ and $m_Em_E^*=d^2a\,1_E$. Finally, rigidity and free-module adjunction give natural isomorphisms
\[
 \operatorname{Hom}_{\mathcal C}(W,xA\bar x)
 \simeq\operatorname{Hom}_{\mathcal C}(Wx,xA)
 \simeq\operatorname{Hom}_{\mathcal C_A}(WxA,xA).
\]
Passing from $(m_0,\eta_0)$ to the normalized pair $(m_E,\eta_E)$ multiplies this adjunction identification by $\sqrt d$, so $\eta_E$ represents the identity endomorphism $1_M$.
\end{proof}

\begin{proposition}[Normalized bimodule actions]
\label{subsec:morita-module-actions}
Define the right $A$-action on $M$, the left $A$-action on $Y$, and the rescaled $E$-actions by
\begin{align*}
 \rho_M&=1_x\otimes m:M\otimes A\longrightarrow M,\qquad
 \lambda_Y=m\otimes1_{\bar x}:A\otimes Y\longrightarrow Y,\\
 \lambda_M&=\sqrt d\,(1_x\otimes m)
   (1_x\otimes1_A\otimes\mathrm{ev}\otimes1_A):E\otimes M\longrightarrow M,\\
 \rho_Y&=\sqrt d\,(m\otimes1_{\bar x})
   (1_A\otimes\mathrm{ev}\otimes1_A\otimes1_{\bar x}):Y\otimes E\longrightarrow Y.
\end{align*}
These morphisms equip $M$ with the structure of a unitary $(E,A)$-bimodule and $Y$ with that of a unitary $(A,E)$-bimodule, satisfying
\[
 \rho_M\rho_M^*=a\,1_M,\qquad \lambda_Y\lambda_Y^*=a\,1_Y,\qquad
 \lambda_M\lambda_M^*=d^2a\,1_M,\qquad \rho_Y\rho_Y^*=d^2a\,1_Y.
\]
\end{proposition}

\begin{proof}
The module and dagger-module identities for $\lambda_M$ and $\rho_Y$ over $(E,m_E,\eta_E)$ follow from the conjugate equations and the Frobenius identities of $A$, with the factor $\sqrt d$ matching $m_E=\sqrt d\,m_0$ and $\eta_E=d^{-1/2}\eta_0$. Associativity of $m$ implies that the left and right actions on each of $M$ and $Y$ commute, while contracting each action with its adjoint produces the four stated constants from $mm^*=a\,1_A$ and $\mathrm{ev}\,\mathrm{ev}^*=d$.
\end{proof}

\begin{lemma}[Relative tensor products in the Morita context]
\label{lem:morita-relative-product}
For any standard special $C^*$-Frobenius algebra $Q$ with $m_Qm_Q^*=q\,1_Q$, write
\[
 e_Q=q^{-1}m_Q^*\eta_Q,\qquad
 p_Q=(\rho\otimes\lambda)(1\otimes e_Q\otimes1)
\]
for its separability idempotent and the resulting orthogonal balancing projection on the tensor product of a unitary right $Q$-module $(X,\rho)$ with a unitary left $Q$-module $(Z,\lambda)$. In the Morita context above, the balancing projections take the form
\[
 p_A=a^{-1}t^*t\quad\text{on }M\otimes Y,\qquad
 p_E=(da)^{-1}s^*s\quad\text{on }Y\otimes M.
\]
Consequently, the rescaled morphisms
\[
 q_A=a^{-1/2}t:M\otimes Y\longrightarrow E,\qquad
 q_E=(da)^{-1/2}s:Y\otimes M\longrightarrow A
\]
are coisometries with initial projections $p_A$ and $p_E$, and induce unitary bimodule isomorphisms
\[
 M\otimes_A Y\simeq E,\qquad Y\otimes_E M\simeq A.
\]
\end{lemma}

\begin{proof}
The formula $p_A=a^{-1}t^*t$ is the dagger-Frobenius identity of $A$ tensored on the outside with $1_x$ and $1_{\bar x}$. For $p_E$, substituting $m_E=\sqrt d\,m_0$, $\eta_E=d^{-1/2}\eta_0$, and the rescaled actions $\rho_Y,\lambda_M$ produces the scalar prefactor $(\sqrt d)^2/(d^2a)=(da)^{-1}$, while the conjugate equations contract the two outer $\bar x\otimes x$ pairs to leave $(da)^{-1}s^*s$. Since $tt^*=a\,1_E$ and $ss^*=da\,1_A$, the operators $q_A$ and $q_E$ satisfy $q_Aq_A^*=1_E$, $q_Eq_E^*=1_A$, $q_A^*q_A=p_A$, and $q_E^*q_E=p_E$. Finally, associativity of $m$ and the commutation of disjoint contractions imply that $q_A$ is an $(E,E)$-bimodule morphism and $q_E$ is an $(A,A)$-bimodule morphism.
\end{proof}

\begin{proposition}[Coherent triangle normalization]
\label{subsec:morita-triangle}
Realizing the relative tensor products via the ranges of the balancing projections $q_A^*q_A$ and $q_E^*q_E$ in Lemma~\ref{lem:morita-relative-product}, the left unitor $E\otimes_E M\xrightarrow{\sim} M$ is induced by $(d\sqrt a)^{-1}\lambda_M$ and the right unitor $M\otimes_A A\xrightarrow{\sim} M$ by $a^{-1/2}\rho_M$. The two Morita triangle composites from $M\otimes Y\otimes M$ to $M$, and likewise from $Y\otimes M\otimes Y$ to $Y$, agree; hence $(M,Y,q_A,q_E)$ defines a coherent unitary Morita equivalence between $A$ and $E$.
\end{proposition}

\begin{proof}
Composing $q_A\otimes 1_M$ with $(d\sqrt a)^{-1}\lambda_M$ on $M\otimes Y\otimes M$ carries the scalar prefactor $a^{-1/2}\cdot(d\sqrt a)^{-1}\cdot\sqrt d=(\sqrt d\,a)^{-1}$, multiplying the contraction of the middle $\bar x\otimes x$ pair followed by the iterated product $m(m\otimes 1_A)$. Composing $1_M\otimes q_E$ with $a^{-1/2}\rho_M$ carries the identical prefactor $(da)^{-1/2}\cdot a^{-1/2}=(\sqrt d\,a)^{-1}$ multiplying $m(1_A\otimes m)$ after the same contraction. Associativity of $m$ equates the two composites, and the symmetric calculation proves the triangle identity on $Y\otimes M\otimes Y$.
\end{proof}

\begin{proposition}[Enriched composition and relative-product normalization]
\label{subsec:morita-composition}
Retain the standard Frobenius normalizations of $A$ and $E$ from Lemma~\ref{lem:morita-matrix-algebra} and the original Hilbert norms on $M=x\otimes A$ and $Y=A\otimes\bar x$. Then the internal-Hom adjunctions in $\mathcal C_A$ can be chosen coherently so that the enriched composition morphisms on $[M,M]_{\mathcal C_A}=E$, $[A,M]_{\mathcal C_A}=M$, $[M,A]_{\mathcal C_A}=Y$, and $[A,A]_{\mathcal C_A}=A$ are given off-diagonally by
\[
 c_{MAM}=d^{-1/2}t:M\otimes Y\longrightarrow E,\qquad
 c_{AMA}=s:Y\otimes M\longrightarrow A.
\]
Under the unitary relative-product identifications $q_A^*:E\xrightarrow{\sim} M\otimes_A Y$ and $q_E^*:A\xrightarrow{\sim} Y\otimes_E M$, these enriched compositions correspond respectively to the scalar multiples
\[
 c_{MAM}q_A^*=\sqrt{a/d}\,1_E,\qquad c_{AMA}q_E^*=\sqrt{da}\,1_A.
\]
\end{proposition}

\begin{proof}
Starting from the unscaled matrix algebra $(E_0,m_0,\eta_0)$, where internal-Hom compositions are given directly by $t$, $s$, and the unscaled actions, pass to the standard normalized algebra $(E,m_E,\eta_E)$ via the algebra isomorphism $E\to E_0$, $v\mapsto\sqrt d\,v$. Under this rescaling, compositions with target $E$ acquire the factor $d^{-1/2}$ (giving $c_{MAM}=d^{-1/2}t$), whereas compositions with an input in $E$ acquire $\sqrt d$ (matching $m_E=\sqrt d\,m_0$, $\lambda_M$, and $\rho_Y$). Composing with $q_A^*=a^{-1/2}t^*$ and $q_E^*=(da)^{-1/2}s^*$ and using $tt^*=a\,1_E$ and $ss^*=da\,1_A$ yields the two stated dimension scalars.
\end{proof}

These explicit dimension factors govern the passage between categorical OPE composition and the unitary categorical relative products, and thus enter directly into the normalization of boundary correlation functions.

\subsection{The linking algebra and its vacuum weights}
\label{sec:linking}
\label{eq:linking-weights-summary}

We now specialize the matrix construction of Section~\ref{sec:morita} to the two-boundary direct sum. Put $z=\mathbf1\oplus x$, so that $\delta=d(z)=1+d$, and form the linking right $A$-module $S=z\otimes A=A\oplus M$. Applying Lemma~\ref{lem:morita-matrix-algebra} with $z$ in place of $x$ produces the standard linking $Q$-system
\[
 Q_S=[S,S]_{\mathcal C_A}=z\otimes A\otimes\bar z,\qquad d(Q_S)=\delta^2a.
\]
Write $x_0=\mathbf1$ and $x_1=x$, so $M_0=A$ and $M_1=M$, and let $k_{ij}:x_j\otimes A\otimes\bar x_i\to z\otimes A\otimes\bar z$ ($i,j\in\{0,1\}$) denote the four direct-summand isometries. For $i\in\{0,1\}$, define the diagonal unit components
\[
 \eta_i^Q=\delta^{-1/2}k_{ii}(1_{x_i}\otimes\eta\otimes1_{\bar x_i})
                 \mathrm{coev}_{x_i}.
\]
Then $\eta_Q=\eta_0^Q+\eta_1^Q$, and left or right multiplication in $Q_S$ by $\eta_i^Q$ acts as the orthogonal projection onto the corresponding target or source summands. The squared norm of $\eta_i^Q$ determines the weight of the $i$-th diagonal corner in the linking vacuum state:
\[
 \omega(P_i)=\|\eta_i^Q\|^2=\frac{d(x_i)}{\delta},
\]
and in particular, for our two boundaries $A$ and $M$,
\[
 \omega(P_A)=\frac{1}{1+d},\qquad
 \omega(P_M)=\frac{d}{1+d}.
\]
Restricting the linking vacuum state to either diagonal corner therefore yields the normalized vacuum state of that boundary algebra multiplied by its relative categorical weight $d(x_i)/\delta$.

To compare multiplication in $Q_S$ with the individually normalized blocks $X_{ij}=[M_i,M_j]_{\mathcal C_A}=x_j\otimes A\otimes\bar x_i$, observe first that when each diagonal block $E_i=X_{ii}$ carries its own standard Frobenius normalization from Lemma~\ref{lem:morita-matrix-algebra}, the algebra embedding onto the $i$-th diagonal corner of $Q_S$ is
\[
 f_i=\sqrt{\frac{d(x_i)}{\delta}}\,k_{ii},
\]
which preserves multiplication and maps $\eta_{E_i}$ to the corner unit $\eta_i^Q$, whereas $k_{ii}$ itself is the isometric Hilbert-space inclusion. Extending $(f_0,f_1)$ to the off-diagonal blocks normalized as in Proposition~\ref{subsec:morita-composition}, define
\[
 F_{00}=\delta^{-1/2}k_{00},\qquad
 F_{11}=\sqrt{d/\delta}\,k_{11},\qquad
 F_{01}=\delta^{-1/2}k_{01},\qquad
 F_{10}=\delta^{-1/2}k_{10}.
\]
With the index convention $X_{ij}=[M_i,M_j]_{\mathcal C_A}$, enriched composition acts in right-to-left chronological order as $c_{ijk}:X_{jk}\otimes X_{ij}\to X_{ik}$, and the block embeddings satisfy the exact coherence identity
\[
 m_Q(F_{jk}\otimes F_{ij})=F_{ik}c_{ijk}\qquad(i,j,k\in\{0,1\}).
\]
Indeed, restricting $m_Q=\sqrt\delta\,m_{Q,0}$ to each of the eight composable block pairs verifies the identity immediately: on the diagonal pairs $X_{00}\otimes X_{00}$ and $X_{11}\otimes X_{11}$ both sides carry the prefactors $\delta^{-1/2}$ and $d\delta^{-1/2}$, respectively; on $X_{10}\otimes X_{01}\to X_{00}$ both sides equal $\delta^{-1/2}k_{00}s$; on $X_{01}\otimes X_{10}\to X_{11}$ the left-hand side $\delta^{-1/2}k_{11}t$ coincides with $\sqrt{d/\delta}\,k_{11}(d^{-1/2}t)=F_{11}c_{MAM}$; and on the remaining four mixed products, substituting the actions $\rho_M,\lambda_Y,\lambda_M,\rho_Y$ from Proposition~\ref{subsec:morita-module-actions} gives identical scalar coefficients on both sides.

\subsection{The linking algebra of a finite family of boundaries}
\label{sec:finite-boundary-link}

Let $n=(n_0,\ldots,n_5)^t$ be a nonzero vector of nonnegative integers.
Write $S=\bigoplus_{i=0}^5 M_i^{\oplus n_i}$ and index its individual
summands by $x=(i,\alpha)$, $1\leq\alpha\leq n_i$. Put
$M_x=M_i$, $r_x=r_i$ and $E_{xy}=[M_x,M_y]_{\mathcal C_A}$.
The sum of the relative dimensions, counted with multiplicity, is
$R=\sum_i n_i r_i$. Thus $Q_S=[S,S]_{\mathcal C_A}$ has an orthogonal
decomposition with isometries $k_{xy}:E_{xy}\to Q_S$.

\begin{theorem}[Finite boundary linking algebras]
\label{thm:finite-boundary-link}
The standard algebra $Q_S$ has dimension $aR^2$ and is Morita equivalent
to $A$. The unit component of each copy $x$ is
$\sqrt{t_x}\,k_{xx}\eta_x$, where $\eta_x$ is the isometric unit of
$E_{xx}$ and $t_x=r_x/R$. For every triple of copies there is a coisometry
$u_{xyz}:E_{yz}\otimes E_{xy}\to E_{xz}$ which induces a unitary
$E_{yz}\otimes_{E_{yy}}E_{xy}\simeq E_{xz}$. In the isometric block
inclusions, the standard linking multiplication satisfies
\begin{equation}\label{eq:finite-isometric-product}
 m_S(k_{yz}\otimes k_{xy})
   =\sqrt{aRr_y}\;k_{xz}u_{xyz}.
\end{equation}
Products with different middle copies vanish.
\end{theorem}

\begin{proof}
Use the finite-index factor realization of the module category.
For the inclusion $\iota:N\to M$ associated with $A$, a standard
right $A$-module is represented by a homomorphism
$X_x:M\to N$, with underlying sector $X_x\iota$
\cite[Sections~3.4--3.6]{BKLR}. Frobenius reciprocity identifies
$E_{xy}$ with $X_y\bar X_x$: for $b\in\mathcal C$ the maps
$b\to X_y\bar X_x$ correspond to intertwiners $bX_x\to X_y$,
hence to right-module maps $b\otimes M_x\to M_y$. We suppress identity
arrows and associators in horizontal compositions.
Let $R_x:\mathbf1_M\to\bar X_x X_x$ and
$\bar R_x:\mathbf1_N\to X_x\bar X_x$ be a standard solution of the
conjugate equations. Their squared norms equal
$s_x=d(X_x)=\sqrt{d(E_{xx})}=\sqrt a\,r_x$, by
Subsection~\ref{subsec:e6-internal-homs}.

For $X=\bigoplus_x X_x$, use the direct-sum standard solution
$(R_X,\bar R_X)$ of \cite[Lemma~2.1 and Corollary~2.2]{BKLR}, so that
$D=d(X)=\sum_x s_x=\sqrt a\,R$. The induced algebra on $X\bar X$ is
Morita equivalent to $A$ by \cite[Proposition~3.31]{BKLR}. In our
isometric-unit convention its structure maps are
\[
 \eta_S=D^{-1/2}\bar R_X,\qquad
 m_S=\sqrt D\,(1_X\otimes R_X^*\otimes1_{\bar X}).
\]
The conjugate equations give the unit and associativity identities.
Contraction of the middle pair gives $m_Sm_S^*=D^2\,1$, and the
direct-sum formula for $\bar R_X$ gives the $x$-component
$D^{-1/2}k_{xx}\bar R_x=\sqrt{s_x/D}\,k_{xx}\eta_x$.
On a composable pair the middle contraction is $R_y^*$, whereas on
different middle copies it vanishes by orthogonality. Put
\[
 u_{xyz}=s_y^{-1/2}(1_{X_z}\otimes R_y^*\otimes1_{\bar X_x}).
\]
Then $u_{xyz}u_{xyz}^*=1$. Its initial projection inserts
$s_y^{-1}R_yR_y^*$ into the middle pair $\bar X_y X_y$.
This is the $E_{yy}$-balancing projection: the separability idempotent
of the standard algebra $X_y\bar X_y$ is
$d(E_{yy})^{-1}m_{yy}^*\eta_y$, and applying its two legs to the
adjacent modules cancels the two outer duality pairs by the conjugate
equations, leaving $s_y^{-1}R_yR_y^*$.
Restriction to its range gives the asserted unitary, and multiplication
by $\sqrt{D s_y}$ gives \eqref{eq:finite-isometric-product}.
\end{proof}

\paragraph{Enriched composition and the two-boundary convention.}
The internal-Hom adjunction permits a scalar choice on each block.
For copies $x,y$ set $\sigma_{xy}=\sqrt{r_x}$ if $x,y$ have the same
simple type, and $\sigma_{xy}=1$ otherwise. Choose the identifications
with $X_y\bar X_x$ by multiplying the Frobenius-reciprocity map from
$\operatorname{Hom}(b,E_{xy})$ to
$\operatorname{Hom}(b X_x,X_y)$ by $a^{1/4}\sigma_{xy}$.
The composition of two such maps has two input factors and one inverse
output factor. Therefore the enriched composition $c_{xyz}$ and the
embeddings $F_{xy}$ in this convention are
\begin{align}
 c_{xyz}
 &=\sqrt{a r_y}\,\frac{\sigma_{yz}\sigma_{xy}}{\sigma_{xz}}\,
                 u_{xyz},&
 F_{xy}&=\frac{\sigma_{xy}}{\sqrt R}\,k_{xy},\notag\\
 m_S(F_{yz}\otimes F_{xy})&=F_{xz}c_{xyz},&
 \beta_{xyz}&=\sqrt R\,\frac{\sigma_{xz}}{\sigma_{yz}\sigma_{xy}}.
 \label{eq:finite-enriched-product}
\end{align}
Here $\beta_{xyz}$ converts enriched composition to the product in
isometric blocks. On a diagonal $c_{xxx}=s_x u_{xxx}$ is the standard
multiplication. For one copy each of $M_0$ and $M_1$ the two opposite
pair compositions are $\sqrt{a/d}\,u_{101}$ and
$\sqrt{ad}\,u_{010}$, as in Proposition~\ref{subsec:morita-composition}.
Restricting to a subfamily of total relative dimension $R'$ gives an
algebra map from its independently normalized linking algebra into
$Q_S$ by multiplying the orthogonal inclusion by $\sqrt{R'/R}$.
Its vacuum state is the linking vacuum conditioned on the subfamily
projection.

\begin{corollary}[Fixed-cut fusion for finite families]
\label{cor:finite-boundary-fusion}
At any marked cut set $L^S_I=\cB_{Q_S}(\widetilde I)$. For each copy
$x$, the corresponding vacuum-centralizer projection $P_x$ has full
central support and vacuum weight $t_x$. On $\cH_{xy}$ the left and
right actions identify with those on $P_yL^2(L^S_I)P_x$, and
\begin{equation}\label{eq:finite-boundary-fusion}
 \cH_{yz}\boxtimes_{P_y L^S_I P_y}\cH_{xy}
    \xrightarrow{\ \simeq\ } \cH_{xz},\qquad
 T_b\boxtimes\xi\longmapsto b\xi
 \quad (b\in P_z L^S_I P_y).
\end{equation}
With $\Omega_y=t_y^{-1/2}P_y\Omega_S$, the bounded map labeled by the
creation vector $b\Omega_S$ is $\sqrt{t_y}\,T_b$.
These statements also hold for nonempty groups of copies, with projection the
sum of their projections and weight the sum of their weights.
\end{corollary}

\begin{proof}
By Morita equivalence the regular $Q_S$-bimodule has the same scalar
endomorphism algebra as the regular $A$-bimodule. Hence $L^S_I$ is a
factor \cite[Corollary~3.40]{BKLR}, of type~III by finite index over the
type~III base factor. The unit components in
Theorem~\ref{thm:finite-boundary-link} act on the left and right as the
target and source projections. They give the same vectors on
$\Omega_S=\eta_S\Omega_V$; the centralizer argument of
Lemma~\ref{lem:JPJ} therefore identifies the right projections with
$J_I P_xJ_I$. Compression on the diagonal uses the algebra embedding
$\sqrt{t_x}\,k_{xx}$ and gives
$P_xL^S_I P_x\simeq\cB_{E_{xx}}(\widetilde I)$ as in
\eqref{eq:iota}. Every nonzero projection of $L^S_I$ has full central
support, so Lemma~\ref{lem:cornerfusion} applies also to sums of these
projections. Evaluating $T_b$ on $\Omega_y$ gives
$t_y^{-1/2} b\Omega_S$. Associativity on all finite fusion chains
follows from associativity of bounded operator multiplication.
\end{proof}

For boundaries $T=\bigoplus_i M_i^{\oplus m_i}$ and
$U=\bigoplus_j M_j^{\oplus l_j}$, choose disjoint groups of copies
in a common family. With the matrix units orthonormal for the
Hilbert--Schmidt inner product, the rectangular sector is
\[
 [T,U]_{\mathcal C_A}\simeq
 \bigoplus_{i,j} [M_i,M_j]_{\mathcal C_A}
                 \otimes\operatorname{Hom}(\mathbb C^{m_i},\mathbb C^{l_j}),
 \qquad
 d([T,U]_{\mathcal C_A})=a\Bigl(\sum_i m_i r_i\Bigr)
                            \Bigl(\sum_j l_j r_j\Bigr).
\]
The unitary equivalence does not depend on the chosen multiplicity
bases, provided the matrices are transported by their source and target
unitaries. The fixed-charge field theorem (Theorem~\ref{comparison})
applies to $Q_S$ and every finite unitary left $Q_S$-module. On the
regular columns, \eqref{eq:finite-enriched-product} gives exactly the
factor multiplying the smeared field in \eqref{eq:betafield}.
The corner projections preserve every energy Sobolev space, so the
support, adjoint bounds and order of limits of Theorem~\ref{core-sobolev}
and Proposition~\ref{core-fusion} apply to each composable corner word
under their stated hypotheses. The standard cut implementers transport
\eqref{eq:finite-boundary-fusion} by the same bounded-map identity
as \eqref{cut-fusion-naturality}. Indeed, every $P_x$ commutes with the
physical covariance representation and its modular right projection
is carried to the right projection at the target cut.

For one copy of each simple boundary, $R=3+2d+\sqrt3+\sqrt2$.
In order $V_0,\ldots,V_{10}$ the multiplicities of $Q_S$ are
\[
 (6,10,14,18,20,20,20,18,14,10,6).
\]
They follow by summing all entries of each fusion matrix $N_j$ in
Subsection~\ref{subsec:e6-internal-homs}.

\section{Boundary fields and local relative fusion}
\label{sec:local-fields-fusion}

At a fixed cut $\widetilde I$, the four boundary Hilbert spaces are rectangular corners of the standard form of $L_I=\cB_Q(\widetilde I)$. Corner multiplication computes their Connes fusion. We identify the closed smeared VOA fields in these corners, approximate them on their domains by bounded polar truncations, and compute the trace-norm limit after inserting a positive heat collar. A reflected sewing estimate controls both inputs of a collared trinion. Local smoothing gives a common domain for ordered products at the fixed cut.

\subsection{Standard-form corners and Connes fusion at a fixed cut}
\label{sec:fixed-cut}

Fix an argument-marked interval $\widetilde I$ and let $L_I=\cB_Q(\widetilde I)$ be the nonlocal interval von Neumann algebra on $\cH_Q$ associated with the linking $Q$-system $Q=Q_S$. The bounded charged-operator construction of $L_I$, its normal module representations, and the description of its commutant $L_I'$ via the clockwise dual extension are established in \cite[Theorems~2.6 and~2.10; Remark~2.7]{GuiExt}. In particular, the linking vacuum vector $\Omega_Q=\eta_Q\Omega_0$ is cyclic and separating for $L_I$. By identifying each block Hilbert space $\cH_{ij}$ with a rectangular corner of $L^2(L_I)$ together with its left and right diagonal actions, we obtain an explicit multiplication model for fixed-cut Connes fusion.

\subsubsection{Centralizer projections}

As in Section~\ref{sec:linking}, put $\delta=1+d$, $d_0=1$, $d_1=d$, and $t_i=d_i/\delta$ for $i\in\{0,1\}$. Write $E_{ij}=X_{ij}=[M_i,M_j]_{\mathcal C_A}$ and $k_{ij}:E_{ij}\to Q$ for the direct-summand isometries. Letting $\eta_i$ denote the normalized unit of the diagonal $Q$-system $E_{ii}$, define
\begin{equation}
 a_i=\sqrt{t_i}\,k_{ii}\eta_i,\qquad
 P_i=m_Q(a_i\otimes1),\qquad R_i=m_Q(1\otimes a_i).
\end{equation}
The conjugate equations and the block decomposition of $m_Q$ imply that $\{P_0,P_1\}$ and $\{R_0,R_1\}$ are commuting pairs of complementary orthogonal projections isolating the four block subspaces:
\begin{gather}
 P_i=P_i^*=P_i^2,\qquad R_i=R_i^*=R_i^2,\qquad
 \sum_iP_i=\sum_iR_i=1,\qquad [P_i,R_j]=0,\nonumber\\
 P_jR_i\cH_Q=k_{ij}\cH_{ij}.
 \label{eq:actualblock}
\end{gather}
By naturality of bounded categorical fields, $P_i$ belongs to the linking algebra while $R_i$ belongs to its clockwise dual commutant:
\begin{equation}
 P_i\in L_I,\qquad R_i\in L_I',\qquad
 P_i\Omega_Q=R_i\Omega_Q=a_i\Omega_0.
 \label{eq:prvac}
\end{equation}
Throughout this paper $L_I'$ denotes the true Hilbert-space commutant on $\cH_Q$ characterized by the clockwise dual extension, which remains valid even when the nonlocal boundary net fails Haag duality. With respect to the linking vacuum state $\varphi(z)=\langle\Omega_Q,z\Omega_Q\rangle$, the corner projections have weights $\varphi(P_i)=\|a_i\Omega_0\|^2=t_i$.

\begin{lemma}\label{lem:JPJ}
If $J_I$ denotes the modular conjugation of $(L_I,\Omega_Q)$, then $J_IP_iJ_I=R_i$ for $i\in\{0,1\}$.
\end{lemma}

\begin{proof}
For every $z\in L_I$, equation~\eqref{eq:prvac} and $[R_i,z]=0$ give
\[
 \varphi(P_i z)=\langle P_i\Omega_Q,z\Omega_Q\rangle
 =\langle R_i\Omega_Q,z\Omega_Q\rangle
 =\langle\Omega_Q,zR_i\Omega_Q\rangle=\varphi(zP_i).
\]
Hence $P_i$ lies in the centralizer of $\varphi$, which implies $\Delta_I^{1/2}P_i\Omega_Q=P_i\Omega_Q$ and therefore $J_IP_i\Omega_Q=P_i\Omega_Q=R_i\Omega_Q$. Since both $J_IP_iJ_I$ and $R_i$ belong to $L_I'$ and agree on $\Omega_Q$, they agree on the dense subspace $L_I\Omega_Q$ and hence on $\cH_Q$.
\end{proof}

Let $W_I:\cH_Q\to L^2(L_I)$ be the canonical standard-form unitary fixing the positive cone associated with $\Omega_Q$. Because $W_I$ intertwines the left $L_I$-action and the modular conjugation $J_I$, Lemma~\ref{lem:JPJ} and~\eqref{eq:actualblock} identify each block subspace unitarily with a rectangular corner of $L^2(L_I)$:
\begin{equation}
 W_I k_{ij}\cH_{ij}=P_jL^2(L_I)P_i.
 \label{eq:standardblock}
\end{equation}
In particular, each corner inherits the Hilbert norm of $\cH_{ij}$, and the normalized vacuum vector and vacuum state of the $i$-th diagonal algebra $P_iL_IP_i$ are related to $\Omega_Q$ and $\varphi$ by
\begin{equation}
 k_{ii}\Omega_i=t_i^{-1/2}P_i\Omega_Q,
 \qquad \varphi_i=t_i^{-1}\varphi|_{P_iL_IP_i}.
 \label{eq:cornerstate}
\end{equation}

\subsubsection{The diagonal algebras and both actions}

For bounded localized charges $\xi\in\cH_Q(I)$ and $\xi_i\in\cH_{ii}(I)$, write $T_Q(\xi)=m_QL(\xi,\widetilde I)$ and $T_i(\xi_i)=m_{E_{ii}}L(\xi_i,\widetilde I)$ for the corresponding generators of $L_I$ and $\cB_i(\widetilde I)=\cB_{E_{ii}}(\widetilde I)$. The exact-set reconstruction of \cite{GuiExt} satisfies $T_Q(\xi)\Omega_Q=\xi$. Because $R_i\in L_I'$ commutes with $T_Q(\xi)$ and $P_i\Omega_Q=R_i\Omega_Q$, separatingness of $\Omega_Q$ yields
\begin{equation}
 P_iT_Q(\xi)P_i=T_Q(P_iR_i\xi).
\end{equation}
Moreover, the direct-summand morphisms preserve bounded localized-charge spaces, and the diagonal multiplication normalization $f_i=\sqrt{t_i}\,k_{ii}$ of Section~\ref{sec:linking} implies that on the $i$-th diagonal block,
\begin{equation}
 k_{ii}^*T_Q(k_{ii}\xi_i)k_{ii}=t_i^{-1/2}T_i(\xi_i).
\end{equation}
By the exact-set characterization of \cite[Remark~2.7]{GuiExt}, the corner $P_iL_IP_i$ is therefore canonically isomorphic to the independently reconstructed diagonal boundary algebra $\cB_i=\cB_{E_{ii}}(\widetilde I)$, with inverse normal $*$-isomorphism $\iota_i:\cB_i\xrightarrow{\sim} P_iL_IP_i$ given on generators by
\begin{equation}
 \iota_i\bigl(T_i(\xi_i)\bigr)=\sqrt{t_i}\,T_Q(k_{ii}\xi_i).
 \label{eq:iota}
\end{equation}
Transported back through $k_{ij}$ via~\eqref{eq:actualblock}, the left $\cB_j$-action and right $\cB_i$-action on $\cH_{ij}$ take the standard-form corner form
\begin{equation}
 \lambda_j(b)=\iota_j(b)\big|_{P_jR_i\cH_Q},\qquad
 \rho_i(c)=J_I\iota_i(c)^*J_I\big|_{P_jR_i\cH_Q}.
 \label{eq:actions}
\end{equation}
Because $J_IL_IJ_I=L_I'$, $\rho_i$ defines a normal unital right action of $\cB_i$ commuting with $\lambda_j(\cB_j)$, making $\cH_{ij}$ a $\cB_j$--$\cB_i$ von Neumann correspondence.

\subsubsection{A direct full-corner fusion argument}

We adopt the bounded-intertwiner definition and standard-form conventions of Connes relative tensor products; see \cite[Appendix~A]{BDH}.

\begin{lemma}\label{lem:cornerfusion}
Let $L$ be a von Neumann algebra in standard form on $L^2(L)$, and let $p,q,r\in L$ be projections such that $p$ has full central support in $L$. Then there is a canonical unitary isomorphism
\begin{equation}
 qL^2(L)p\boxtimes_{pLp}pL^2(L)r\longrightarrow qL^2(L)r
 \label{eq:cornerfusion}
\end{equation}
of $qLq$--$rLr$ correspondences. Explicitly, if $T_b:L^2(pLp)\to qL^2(L)p$ denotes left multiplication by $b\in qLp$, then~\eqref{eq:cornerfusion} maps each elementary vector $T_b\boxtimes\eta$ ($\eta\in pL^2(L)r$) to $b\eta$.
\end{lemma}

\begin{proof}
Under the canonical identification $L^2(pLp)=pL^2(L)p$, one has $T_b^*T_c=b^*c\in pLp$ for all $b,c\in qLp$. Consequently, the defining Connes inner product on elementary tensors satisfies
\begin{equation}
 \langle T_b\boxtimes\eta,T_c\boxtimes\zeta\rangle
 =\langle\eta,b^*c\zeta\rangle
 =\langle b\eta,c\zeta\rangle.
 \label{eq:connesgram}
\end{equation}
We verify next that every bounded right-$pLp$ module map $T:pL^2(L)p\to qL^2(L)p$ equals $T_b$ for some $b\in qLp$. Because $p$ has full central support in $L$, one can choose a family of partial isometries $\{v_\alpha\}\subset qLp$ with pairwise orthogonal final projections such that $\sum_\alpha v_\alpha v_\alpha^*=q$ in the strong operator topology. For each $\alpha$, the composite $v_\alpha^*T:pL^2(L)p\to pL^2(L)p$ is a bounded right-$pLp$ endomorphism of the standard form $L^2(pLp)$, and is therefore given by left multiplication by a unique element $c_\alpha\in pLp$ satisfying $c_\alpha=e_\alpha c_\alpha$, where $e_\alpha=v_\alpha^*v_\alpha\le p$. For finite subsets $F$ of indices, the partial sums $b_F=\sum_{\alpha\in F}v_\alpha c_\alpha\in qLp$ satisfy
\[
 b_F^*b_F=\sum_{\alpha\in F}c_\alpha^*c_\alpha\le\|T\|^2p,
\]
and since the ranges $v_\alpha L^2(L)$ are pairwise orthogonal, the net $(b_F)$ converges strongly to an operator $b\in qLp$ for which $T_b=T$. Thus~\eqref{eq:connesgram} defines an isometry on the entire dense subspace of elementary bounded-map tensors. Finally, for any $\xi\in qL^2(L)r$,
\[
 \xi=\lim_F\sum_{\alpha\in F}v_\alpha(v_\alpha^*\xi),\qquad v_\alpha^*\xi\in pL^2(L)r,
\]
showing that the isometry has dense range and is independent of the auxiliary family $\{v_\alpha\}$.
\end{proof}

\begin{theorem}[Fixed-cut boundary fusion]\label{thm:fixedcut}
Equipped with the correspondences~\eqref{eq:actions}, there are canonical unitary bimodule isomorphisms
\begin{equation}
 \Phi^{\widetilde I}_{ijk}:
 \cH_{jk}\boxtimes_{\cB_j(\widetilde I)}\cH_{ij}
 \xrightarrow{\;\simeq\;}\cH_{ik},\qquad i,j,k\in\{0,1\}.
 \label{eq:fixedfusion}
\end{equation}
They satisfy the categorical unit and associativity coherence identities at the fixed cut $\widetilde I$, and are covariant under the universal covering M\"obius group.
\end{theorem}

\begin{proof}
The connected $E_6$ algebra $A=V_0\oplus V_6$ is simple as a regular $(A,A)$-bimodule: evaluating any bimodule endomorphism $f\in\operatorname{End}_{A\text{-}A}(A)$ on the unit embeds $\operatorname{End}_{A\text{-}A}(A)$ into $\operatorname{Hom}_{\mathcal C}(\mathbf1,A)=\mathbb C\eta$, and the unit law forces $f$ to be a scalar multiple of $1_A$. By Morita equivalence, its matrix partner $Q=Q_S$ is likewise simple as a regular $(Q,Q)$-bimodule. The $Q$-system extension criterion of \cite[Corollary~3.40]{BKLR} therefore implies that $L_I=\cB_Q(\widetilde I)$ is a factor. Since $\varphi(P_i)=t_i>0$, each projection $P_i\in L_I$ is nonzero and hence has full central support $1$ in the factor $L_I$. Applying Lemma~\ref{lem:cornerfusion} with $(q,p,r)=(P_k,P_j,P_i)$ and transporting back through the standard-form block unitary~\eqref{eq:standardblock} yields~\eqref{eq:fixedfusion}. On dense elementary bounded-map vectors, both parenthesizations of a threefold relative product reduce to associative operator multiplication in $L_I$, and the left and right unitors coincide with the standard Connes unitors.

For M\"obius covariance, every block projection is a categorical morphism and hence commutes with the M\"obius representation $U_Q(g)$. For $g$ in the universal covering M\"obius group, $U_Q(g)\Omega_Q=\Omega_Q$ and $\Ad U_Q(g)(L_I)=L_{gI}$, so uniqueness of the standard form implies $U_Q(g)J_IU_Q(g)^*=J_{gI}$. The corner-multiplication formula for $\Phi^{\widetilde I}_{ijk}$ then immediately yields
\[
 U_Q(g)\Phi^{\widetilde I}_{ijk}
 =\Phi^{g\widetilde I}_{ijk}\bigl(U_Q(g)\boxtimes U_Q(g)\bigr),
\]
where the balanced intermediate algebra $\cB_j(\widetilde I)$ is transported to $\cB_j(g\widetilde I)$ by $\Ad U_Q(g)$.
\end{proof}

Written in terms of the normalized corner vacuum~\eqref{eq:cornerstate}, if $b\in P_kL_IP_j$ and $c\in P_jL_IP_i$, then
\begin{equation}
 \Phi^{\widetilde I}_{ijk}
 \bigl(T_b\boxtimes t_i^{-1/2}c\Omega_Q\bigr)
 =t_i^{-1/2}bc\Omega_Q.
 \label{eq:normalfusion}
\end{equation}
The first slot of~\eqref{eq:normalfusion} takes the bounded right-module map $T_b$, whose value on the normalized intermediate vacuum vector $\Omega_j$ is $T_b\Omega_j=t_j^{-1/2}b\Omega_Q$; passing from the operator label $T_b$ to its vacuum creation vector therefore introduces the corner-weight factor $t_j^{-1/2}$.

Finally, modular conjugation $J_I$ exchanges $\cH_{ij}$ with $\cH_{ji}$, while the standard-$Q$-system Bisognano--Wichmann theorem \cite[Theorem~6.12 and Corollary~6.13]{GuiBW} identifies the modular automorphism group of $(L_I,\Omega_Q)$ with geometric dilations of $I$. For a general localized diffeomorphism $g$, comparing the physical projective implementer $U_Q(g)$ with the canonical standard-form implementation on $L^2(L_I)$ may require a commutant correction, which we establish in Section~\ref{sec:canonical-cut}.

\subsection{VOA fields and the nonlocal extension}
\label{sec:fields}

\subsubsection{Analytic hypotheses}
\label{subsec:analytic-hypotheses}

To identify unbounded vertex-operator-algebraic boundary intertwiners with closed operators affiliated with the nonlocal net $\cB_Q$, we work in the general setting of a finite $Q$-system over a completely unitary VOA $V$ satisfying Condition~I of \cite[Definition~4.15]{GuiCompare}. For our model $V=L_{\mathfrak{sl}_2}(10,0)$, all of these hypotheses hold by \cite[Example~0.2 and Example~6.19(b)]{GuiCompare}, resting on the affine energy-bound and strong-intertwining theorems of \cite{GuiUnbounded}.

Explicitly, Condition~I requires that $V$ be a rational, $C_2$-cofinite unitary VOA of CFT type whose modules carry unitary structures and whose fusion products carry positive-definite invariant Hermitian forms (complete unitarity), and that every irreducible unitary intertwining operator satisfy polynomial energy bounds together with the strong intertwining property relative to vertex operators of $V$ on disjoint intervals. These properties pass automatically to finite direct sums. In particular, $V$ is strongly local and generates a local conformal net $\cA=\cA_V$ with Gui's categorical extension $\mathscr E_V$. We also assume that the local algebras $\cA(I)$ are type~III factors, as they are for $L_{\mathfrak{sl}_2}(10,0)$. Taking the Hilbert completions of VOA fusion modules as the realization of the tensor product $\boxtimes$ in $\operatorname{Rep}^u(V)$, the unitary tensorator of the base VOA--net equivalence identifies $\boxtimes$ with Connes fusion over $\cA$, whereas Section~\ref{sec:fixed-cut} constructs relative fusion over the nonlocal extension $\cB_Q$.

Let $Q=(W_q,\mu,\iota)$ be a finite $C^*$-Frobenius algebra object in $\operatorname{Rep}^u(V)$ with normalized unit $\iota^*\iota=1$ (no commutativity or haploidity is assumed), and let $(W_K,\mu_K)$ be a finite unitary left $Q$-module. Denote by $\cH_K$ the Hilbert completion of $W_K$ and by
\[
 \cD_K=\bigcap_{n\geq0}\Dom(1+L_0)^n
\]
its smooth $L_0$-Sobolev core. Because every bounded $V$-module morphism intertwines $L_0$, all categorical morphisms and their adjoints preserve these smooth domains; moreover, each $\cH_K$ is separable because $W_K$ has finite-dimensional homogeneous subspaces and a discrete positive-energy spectrum. Whenever fractional conformal weights occur, intervals of the circle carry a specified continuous argument lift $\widetilde I=(I,\arg_I)$.

For a homogeneous charge vector $u\in W_q$ and a smooth test function $f\in C_c^\infty(\widetilde I)$, let
\[
 \Gamma_K(u,f):\cD_K\longrightarrow\cD_{q\boxtimes K}
\]
denote the smearing of the universal VOA intertwining operator corresponding to the identity morphism of $W_q\boxtimes W_K$. To apply the weak-to-strong comparison of \cite[Theorem~4.42]{GuiCompare}, set the auxiliary second charge equal to the VOA vacuum $\Omega$ and choose $g\in C_c^\infty(I)$ normalized so that
\[
 \int_{\arg_I(I)}g(e^{i\theta})e^{i\theta}\frac{d\theta}{2\pi}=1,
\]
for which the smeared vacuum vertex operator $Y_K(\Omega,g)$ reduces to the identity. Theorem~4.42 of \cite{GuiCompare} then identifies the closure of $\Gamma_K(u,f)$ with the unbounded universal categorical field $\mathscr L(\xi,\widetilde I)$ of $\mathscr E_V$:
\begin{equation}\label{universal}
 \overline{\Gamma_K(u,f)}
 =\mathscr L(\xi,\widetilde I)\big|_{\cH_K},\qquad
 \xi=\Gamma_0(u,f)\Omega.
\end{equation}
In particular, $\cD_K$ is an operator core for $\overline{\Gamma_K(u,f)}$. Compressing the output with the $Q$-action $\mu_K$, we define the VOA boundary field on $\cD_K$ by
\begin{equation}\label{psi-def}
 \psi_K(u,f)=\mu_K\Gamma_K(u,f)\big|_{\cD_K},
\end{equation}
which expands concretely as a finite linear combination of unitary VOA intertwining operators weighted by the module-action coefficients of $\mu_K$.

On the operator-algebraic side, for any object $X\in\operatorname{Rep}^u(V)$ the space of bounded charges localized in $I$ is
\[
 \cH_X(I)=\operatorname{Hom}_{\cA(I')}(\cH_0,\cH_X)\Omega,
\]
where evaluation at $\Omega$ is injective on $\operatorname{Hom}_{\cA(I')}(\cH_0,\cH_X)$ by cyclicity of $\Omega$ for $\cA(I')$. Letting $\cB_Q$ and $\pi^Q_K$ denote the nonlocal net extension and normal module representation associated with $Q$ and $(W_K,\mu_K)$, Theorems~2.6 and~2.10 of \cite{GuiExt} give
\begin{align}
 \cB_Q(\widetilde I)
 &=\bigl\{\mu L(\zeta,\widetilde I)\big|_{\cH_q}:
                           \zeta\in\cH_q(I)\bigr\},\label{B-formula}\\
 \pi^Q_{K,I}\bigl(\mu L(\zeta,\widetilde I)\big|_{\cH_q}\bigr)
 &=\mu_K L(\zeta,\widetilde I)\big|_{\cH_K},\label{rep-formula}
\end{align}
both valid for general finite $C^*$-Frobenius algebras without commutativity assumptions.

\subsubsection{Two operator lemmas}

To pass from the unbounded categorical field~\eqref{universal} to operators affiliated with~\eqref{B-formula}--\eqref{rep-formula}, we factor out a bounded unitary charge transporter over the local base net $\cA$ and record how normal representations act on closable products.

\begin{lemma}[Neutral factorization of an unbounded charged field]
\label{lem:neutral-factorization}
There exists a bounded localized charge $\zeta\in\cH_q(I)$ such that $U_0=L(\zeta,\widetilde I)|_{\cH_0}:\cH_0\to\cH_q$ is unitary. For any such $\zeta$, the operator $U_K=L(\zeta,\widetilde I)|_{\cH_K}$ maps $\cH_K$ unitarily onto $\cH_{q\boxtimes K}$ in every nonzero sector $K$. Furthermore, setting $T_K=\mathscr L(\xi,\widetilde I)|_{\cH_K}$ and $a=U_0^*T_0$, the operator $a$ is closed, densely defined, and affiliated with the local base algebra $\cA(I)$, and satisfies
\begin{equation}\label{neutral}
 T_K=U_K\pi^\cA_{K,I}(a).
\end{equation}
\end{lemma}

\begin{proof}
Because $\cA(I')$ is a type~III factor and $\cH_0,\cH_q$ are nonzero separable normal $\cA(I')$-modules, they are unitarily equivalent over $\cA(I')$, yielding $\zeta\in\cH_q(I)$ with $U_0$ unitary (see the proof of \cite[Proposition~2.6]{GuiUnbounded}). By \cite[Lemma~2.5]{GuiUnbounded}, $U_K$ is then unitary in every sector $K$. Since both $T_0$ and $U_0$ intertwine the complementary algebra $\cA(I')$, the closed densely defined product $a=U_0^*T_0$ is affiliated with $\cA(I')'=\cA(I)$ by Haag duality of the base net.

To establish~\eqref{neutral}, choose a complementary unitary localized vector $\eta\in\cH_K(I')$ and set $V_0=R(\eta,\widetilde I')|_{\cH_0}$ and $V_q=R(\eta,\widetilde I')|_{\cH_q}$. Strong locality of the universal unbounded fields of $\mathscr E_V$, together with locality of bounded categorical fields on disjoint intervals, gives the exact operator equalities
\[
 T_K V_0=V_qT_0,\qquad U_KV_0=V_qU_0.
\]
Consequently $U_K^*T_K=V_0aV_0^*$, and because the unitary $V_0:\cH_0\to\cH_K$ intertwines the local $\cA(I)$-actions, $V_0aV_0^*=\pi^\cA_{K,I}(a)$, following the unitary transport argument of \cite[Theorem~2.10]{GuiUnbounded}. The strong-locality step uses the categorical extension $\mathscr E_V$ of the local base net $\cA$.
\end{proof}

\begin{lemma}[Normal representations preserve closable bounded-left products]
\label{lem:normal-representation-product}
Let $N$ be a von Neumann algebra, let $a$ be a closed densely defined operator affiliated with $N$, and let $b\in N$. Suppose that $ba$ is closable, and let $\pi$ be a normal unital $*$-representation of $N$ such that $\pi(b)\pi(a)$ is also closable, where $\pi(a)$ is defined via polar decomposition and normal Borel functional calculus. Then
\begin{equation}\label{graph-product}
 \pi(\overline{ba})=\overline{\pi(b)\pi(a)}.
\end{equation}
\end{lemma}

\begin{proof}
Let $P_a\in M_2(N)$ denote the orthogonal projection onto the graph of $a$, and set $C=\operatorname{diag}(\id,b)\in M_2(N)$. Because $ba$ is closable, the closure of $C\operatorname{Ran}P_a$ is the graph of $\overline{ba}$, so its orthogonal projection is the range (support) projection of the positive operator $CP_aC^*\in M_2(N)$. The normal amplification $\pi_2$ on $M_2(N)$ preserves range projections and maps $P_a$ to the graph projection $P_{\pi(a)}$ (as follows either from the bounded resolvent formula for $P_a$ or from polar decomposition). Applying $\pi_2$ therefore maps the graph projection of $\overline{ba}$ to the range projection of $\pi_2(C)P_{\pi(a)}\pi_2(C)^*$, which by closability of $\pi(b)\pi(a)$ is the graph projection of $\overline{\pi(b)\pi(a)}$. Equality of graph projections yields~\eqref{graph-product}.
\end{proof}

\subsubsection{Noncommutative field comparison}

\begin{theorem}[Fixed-charge field comparison]\label{comparison}
Under the hypotheses of Section~\ref{subsec:analytic-hypotheses}---for any finite $C^*$-Frobenius algebra $Q$ and finite unitary left $Q$-module $W_K$, without requiring commutativity of $Q$ or locality of $W_K$---the smeared VOA field $\psi_K(u,f)$ is closable on $\cD_K$, which forms a core for its closure. Moreover, $\overline{\psi_q(u,f)}$ is affiliated with $\cB_Q(\widetilde I)$, $\overline{\psi_K(u,f)}$ is affiliated with $\pi^Q_{K,I}(\cB_Q(\widetilde I))$, and
\begin{equation}\label{comparison-eq}
 \overline{\psi_K(u,f)}
 =\pi^Q_{K,I}\bigl(\overline{\psi_q(u,f)}\bigr).
\end{equation}
\end{theorem}

\begin{proof}
The energy bounds for the formal adjoint give $\cD_{q\boxtimes K}\subset\Dom\Gamma_K(u,f)^*$. Since $\mu_K^*\cD_K\subset\cD_{q\boxtimes K}$, every $y\in\cD_K$ satisfies
\[
 \langle\mu_K\Gamma_K(u,f)x,y\rangle
 =\langle x,\Gamma_K(u,f)^*\mu_K^*y\rangle,
 \qquad x\in\cD_K,
\]
so $\Dom\psi_K(u,f)^*$ contains the dense subspace $\cD_K$ and $\psi_K(u,f)$ is closable, with $\cD_K$ as a defining core for $\overline{\psi_K(u,f)}$.

Write $T_K=\overline{\Gamma_K(u,f)}$. Since $\cD_K$ is a core for $T_K$ by~\eqref{universal} and $\mu_K$ is bounded, graph approximation gives the operator inclusions
\[
 \psi_K(u,f)\subset\mu_KT_K\subset\overline{\psi_K(u,f)},
\]
showing that $\mu_KT_K$ is closable and satisfies
\begin{equation}\label{compression-core}
 \overline{\psi_K(u,f)}=\overline{\mu_KT_K}.
\end{equation}
Now choose a unitary transporter $U_K=L(\zeta,\widetilde I)|_{\cH_K}$ and affiliated neutral operator $a=U_0^*T_0$ as in Lemma~\ref{lem:neutral-factorization}, and set $b=\mu U_q\in\cB_Q(\widetilde I)$ via~\eqref{B-formula}. Combining~\eqref{neutral}, \eqref{rep-formula}, and~\eqref{compression-core} yields
\begin{equation}\label{product-form}
 \overline{\psi_K(u,f)}
 =\overline{\pi^Q_{K,I}(b)\,\pi^\cA_{K,I}(a)}.
\end{equation}
Specializing~\eqref{product-form} to the regular module $K=q$ expresses $\overline{\psi_q(u,f)}=\overline{b\,\pi^\cA_{q,I}(a)}$ as the closure of the product of $b\in\cB_Q(\widetilde I)$ with an operator affiliated with the base subnet $\pi^\cA_{q,I}(\cA(I))\subset\cB_Q(\widetilde I)$; hence $\overline{\psi_q(u,f)}$ is affiliated with $\cB_Q(\widetilde I)$. Applying Lemma~\ref{lem:normal-representation-product} to the normal representation $\pi^Q_{K,I}$ and using the compatibility $\pi^Q_{K,I}\circ\pi^\cA_{q,I}=\pi^\cA_{K,I}$ maps $\overline{\psi_q(u,f)}$ to the right-hand side of~\eqref{product-form}, proving~\eqref{comparison-eq}.
\end{proof}

\begin{remark}\label{rem:auxiliary-transporter}
In the proof of Theorem~\ref{comparison}, the auxiliary localized charge $\zeta\in\cH_q(I)$ enters only through the bounded unitary transporter $L(\zeta,\widetilde I)$, so $\zeta$ need not have finite energy or belong to $\cD_q$. Regardless of the choice of $\zeta$, the product~\eqref{product-form} recovers the closure of the intrinsic VOA operator~\eqref{psi-def}.
\end{remark}

\subsubsection{Reconstruction of the nonlocal extension}

For each argument-marked interval $\widetilde I$, let $\cN_Q(\widetilde I)$ denote the von Neumann algebra generated in the affiliation sense by the closed smeared VOA fields $\overline{\psi_q(u,f)}$ as $u$ ranges over homogeneous vectors in $W_q$ and $f$ over $C_c^\infty(\widetilde I)$ (equivalently, generated by their polar partial isometries and the spectral projections of their moduli). Charges of the form $u=\iota(v)$ ($v\in V$) recover the smeared vertex operators of $V$, so $\cN_Q(\widetilde I)$ automatically contains the base subnet $\pi^\cA_{q,I}(\cA(I))$.

\begin{theorem}[Standard noncommutative $Q$-system field reconstruction]
\label{thm:field-reconstruction}
If the finite $C^*$-Frobenius algebra $Q$ is standard with respect to its Frobenius duality, then
\begin{equation}\label{reconstruct}
 \cN_Q(\widetilde I)=\cB_Q(\widetilde I)
\end{equation}
for every argument-marked interval $\widetilde I$.
\end{theorem}

\begin{proof}
Theorem~\ref{comparison} implies the inclusion $\cN_Q(\widetilde I)\subset\cB_Q(\widetilde I)$. To prove the reverse inclusion, consider the subalgebra $\cN_Q^{\mathrm{qp}}(\widetilde I)\subset\cN_Q(\widetilde I)$ generated by fields $\overline{\psi_q(u,f)}$ with $u\in W_q$ quasi-primary. Because $\mu$ intertwines the M\"obius representation and M\"obius unitaries preserve the smooth core $\cD_q$, the exact M\"obius covariance formula for smeared intertwining operators \cite[Proposition~4.14]{GuiCompare} extends by closure from $\cD_q$ to every closed quasi-primary field $\overline{\psi_q(u,f)}$, making the family $\{\cN_Q^{\mathrm{qp}}(\widetilde I)\}$ M\"obius covariant. We show that $\cN_Q^{\mathrm{qp}}(\widetilde I)$ already exhausts $\cB_Q(\widetilde I)$.

First, let $\Omega_Q=\iota\Omega$, which is a unit vector by $\iota^*\iota=1$. The unit law of $Q$ and naturality of $\Gamma$ yield
\begin{equation}\label{creation}
 \psi_q(u,f)\Omega_Q=\Gamma_0(u,f)\Omega.
\end{equation}
We claim that as $u$ ranges over quasi-primary vectors in $W_q$ and $f$ ranges over $C_c^\infty(\widetilde I)$ for a fixed nonempty interval $I$, the vectors~\eqref{creation} span a dense subspace of $\cH_q$. Suppose that $\chi\in\cH_q$ is orthogonal to all such vectors. For each fixed $(u,f)$, rotation covariance on the universal cover multiplies the charge by a nonzero conformal-weight phase and shows that $t\mapsto\langle\chi,e^{itL_0}\Gamma_0(u,f)\Omega\rangle$ vanishes on a neighborhood of $t=0$. By positivity of $L_0$, this matrix coefficient extends to a bounded holomorphic function on the upper half-plane that is continuous up to the real axis; by the Schwarz reflection principle, it vanishes identically for all $t\in\mathbb R$. A smooth partition of unity on $S^1$ then implies that $\chi$ is orthogonal to $\Gamma_0(u,f)\Omega$ for arbitrary smooth test functions $f$ on the full circle (note that although general intertwiners require an argument lift, the vacuum creation series $\Gamma_0(u,z)\Omega=e^{zL_{-1}}u$ involves only nonnegative integer powers $z^n$ and is single-valued on $S^1$). Under Gui's smearing measure $e^{i\theta}d\theta/(2\pi)$, testing against the Fourier modes $f_n(z)=z^{-n-1}$ ($n\ge 0$) extracts $L_{-1}^n u/n!$, whence $\langle\chi,L_{-1}^n u\rangle=0$ for all $n\ge 0$ and all quasi-primary $u\in W_q$. Since $(L_{-1})^*=L_1$ decomposes each finite-dimensional $L_0$-eigenspace orthogonally into $\ker L_1\oplus\Ran L_{-1}$, downward induction on the conformal weight shows that the $L_{-1}$-descendants of quasi-primary vectors span the entire finite-energy subspace $W_q$, forcing $\chi=0$.

For any closed operator $T$ affiliated with $\cN_Q^{\mathrm{qp}}(\widetilde I)$ satisfying $\Omega_Q\in\Dom T$, bounded spectral truncations of $T$ show that $T\Omega_Q\in\overline{\cN_Q^{\mathrm{qp}}(\widetilde I)\Omega_Q}$. Together with~\eqref{creation} and the density just proved, this establishes that $\Omega_Q$ is cyclic for $\cN_Q^{\mathrm{qp}}(\widetilde I)$; since $\Omega_Q$ is separating for $\cB_Q(\widetilde I)$ by the $Q$-system construction, it is also separating for $\cN_Q^{\mathrm{qp}}(\widetilde I)$.

Finally, by the nonlocal Bisognano--Wichmann theorem of \cite[Theorem~6.12]{GuiBW}, the modular operator $D_{Q,I}$ of $(\cB_Q(\widetilde I),\Omega_Q)$ satisfies
\[
 D_{Q,I}^{it}=(\epsilon^*\epsilon)^{it}\delta_I(-2\pi t),
\]
where $\epsilon$ is unitary precisely when $Q$ is standard. Thus the modular automorphism group of $(\cB_Q(\widetilde I),\Omega_Q)$ acts by geometric dilations $\delta_I(-2\pi t)$ of $I$, which belong to the M\"obius group and therefore leave $\cN_Q^{\mathrm{qp}}(\widetilde I)$ globally invariant. By Takesaki's theorem \cite{Takesaki}, there exists a $\varphi$-preserving normal conditional expectation $E:\cB_Q(\widetilde I)\to\cN_Q^{\mathrm{qp}}(\widetilde I)$ characterized by $E(x)\Omega_Q=e_{\cN_Q^{\mathrm{qp}}}x\Omega_Q$. Cyclicity of $\Omega_Q$ for $\cN_Q^{\mathrm{qp}}(\widetilde I)$ forces the Jones projection $e_{\cN_Q^{\mathrm{qp}}}$ to be $\id$, and separatingness of $\Omega_Q$ implies $E(x)=x$ for all $x\in\cB_Q(\widetilde I)$. Hence $\cN_Q^{\mathrm{qp}}(\widetilde I)=\cB_Q(\widetilde I)$, and the inclusions $\cN_Q^{\mathrm{qp}}(\widetilde I)\subset\cN_Q(\widetilde I)\subset\cB_Q(\widetilde I)$ yield~\eqref{reconstruct}.
\end{proof}

\begin{remark}\label{rem:mobius-dilation-scope}
The Takesaki conditional-expectation step in Theorem~\ref{thm:field-reconstruction} relies only on invariance under the one-parameter group of geometric dilations of $I$, which is a subgroup of the vacuum-fixing M\"obius group. General localized diffeomorphisms need not fix $\Omega_Q$, and comparing their physical representation with standard-form unitaries requires the separate analysis of Section~\ref{sec:canonical-cut}.
\end{remark}

\subsubsection{Boundary fields and their matrix coefficients}

To apply Theorem~\ref{comparison} to boundary-changing fields, let $A$ be a separable unitary Frobenius algebra object in $\operatorname{Rep}^u(V)$ and let $M_1,\ldots,M_s$ be right $A$-modules containing a chosen reference source boundary $R$ (enlarging the finite family if necessary). Form $S=\bigoplus_i M_i$ and the standard linking $Q$-system $Q=[S,S]_{\mathcal C_A}$ equipped with isometric block inclusions. Let $X_R$ denote the $R$-column of the regular left $Q$-module, equipped with the Hilbert norm inherited from $\cH_q$ and the restricted multiplication $\mu$ as its left $Q$-action, so that $X_R\simeq\bigoplus_i[R,M_i]_{\mathcal C_A}$ in $\operatorname{Rep}^u(V)$. Its block VOA boundary fields are
\[
 \Psi^R_{MN}(u,f):\cD_{[R,M]}\longrightarrow\cD_{[R,N]},\qquad
 u\in[M,N]_{\mathcal C_A},
\]
normalized by the linking multiplication $\mu$ (when comparing with enriched compositions or individually normalized diagonal algebras, one uses the rescaling of the chosen family on the common smooth core, given for the pair by Section~\ref{sec:linking} and for arbitrary sums in this model by \eqref{eq:finite-enriched-product}).

Applying Theorem~\ref{comparison} to the left $Q$-module $X_R$ identifies the closure of each $\Psi^R_{MN}(u,f)$ with the corresponding rectangular block $\pi^Q_{X_R}(T_{MN}(u,f))$ of the closed regular affiliated field $T_{MN}(u,f)$, because the orthogonal block projections commute with $L_0$ and preserve the smooth core $\cD_{X_R}$. In particular, for fixed smooth external states $\eta\in\cD_{[R,M]}$ and $\phi\in\cD_{[R,N]}$, we obtain the three-point matrix-coefficient identity
\begin{equation}\label{threepoint}
 \langle\phi,\Psi^R_{MN}(u,f)\eta\rangle
 =\bigl\langle\phi,\pi^Q_{X_R}\bigl(T_{MN}(u,f)\bigr)\eta\bigr\rangle.
\end{equation}
Likewise, because every smeared block field maps $\cD_{X_R}$ into itself, evaluating two successive insertions in fixed operator order on the common smooth core yields the four-point Gram identity
\begin{align}\label{fourpoint}
 &\bigl\langle
   \Psi^R_{NP}(v,g)\Psi^R_{MN}(u,f)\eta,
   \Psi^R_{N'P}(v',g')\Psi^R_{MN'}(u',f')\eta'
 \bigr\rangle\nonumber\\
 &\quad=\bigl\langle
   \pi^Q_{X_R}\bigl(T_{NP}(v,g)\bigr)\pi^Q_{X_R}\bigl(T_{MN}(u,f)\bigr)\eta,
   \pi^Q_{X_R}\bigl(T_{N'P}(v',g')\bigr)
   \pi^Q_{X_R}\bigl(T_{MN'}(u',f')\bigr)\eta'
 \bigr\rangle
\end{align}
for compatible charges, test functions, and smooth states $\eta,\eta'\in\cD_{[R,M]}$, without any reordering of nonlocal fields; matrix coefficients involving adjoint fields are expressed analogously on $\cD_{X_R}$ via formal adjoint intertwiners.

For each fixed charge $u$ and smearing $f$, polynomial energy bounds furnish an estimate
\[
 \|\Psi^R_{MN}(u,f)\eta\|
 \le C_{u,f}\|(1+L_0)^{s_{u,f}}\eta\|,\qquad \eta\in\cD_{[R,M]},
\]
together with higher Sobolev bounds in every output norm $\|(1+L_0)^m\Psi^R_{MN}(u,f)\eta\|$. Consequently, for each fixed finite product $T$ of these fields and each $t>0$, the operator $T e^{-tL_0}$ is bounded on the input Hilbert space. Here the constant $C_{u,f}$ and Sobolev exponent $s_{u,f}$ depend on the chosen charge and test function; obtaining a continuous bilinear map jointly on two completed Hilbert-space inputs requires an estimate uniform in the charge leg, which we establish by conformal-block sewing in Section~\ref{sec:pants}.

\subsection{Polar truncations of smeared fields at a fixed cut}
\label{sec:bridge}

Returning to the two-boundary linking extension $L_I=\cB_Q(\widetilde I)$ of Section~\ref{sec:fixed-cut}, identify $\cH_{ij}$ with the standard-form corner $P_jL^2(L_I)P_i$ via~\eqref{eq:standardblock}. For a closed unbounded field affiliated with $L_I$ and supported in a single rectangular corner, polar spectral truncations produce bounded operators in the same corner. Each truncation defines an admissible bounded-map label in Connes relative fusion, and the Connes inner product translates strong domain convergence directly into norm convergence inside the relative tensor product.

\begin{theorem}[Spectral-truncation bridge]\label{thm:spectral}
Let $T$ be a closed densely defined operator affiliated with $L_I$ and supported in the rectangular corner $(k,j)$, in the sense that $T$ maps $\Dom T\cap P_j\cH_Q$ into $P_k\cH_Q$ and vanishes on $(1-P_j)\cH_Q$. Let $T=v|T|$ be its polar decomposition and define the bounded spectral truncations
\begin{equation}
 b_n=v|T|\mathbf1_{[0,n]}(|T|)P_j\in P_kL_IP_j\qquad(n\ge 1).
\end{equation}
Then for every $\eta\in\cH_{ij}\cap\Dom T$, the sequence $\{T_{b_n}\boxtimes\eta\}_{n\ge 1}$ converges in norm in the fixed-cut Connes fusion space:
\begin{equation}
 \Sigma_T^{I}(\eta)=\lim_{n\to\infty}T_{b_n}\boxtimes\eta
 \quad\text{in }\cH_{jk}\boxtimes_{\cB_j(\widetilde I)}\cH_{ij},
 \label{eq:sigmadef}
\end{equation}
and its image under the fixed-cut fusion unitary~\eqref{eq:fixedfusion} is
\begin{equation}
 \Phi^{\widetilde I}_{ijk}\Sigma_T^I(\eta)=T\eta.
 \label{eq:spectralbridge}
\end{equation}
In particular, for any two such $(k,j)$-supported affiliated operators $T,S$ and vectors $\eta\in\cH_{ij}\cap\Dom T$, $\zeta\in\cH_{ij}\cap\Dom S$,
\begin{equation}
 \langle\Sigma_T^I(\eta),\Sigma_S^I(\zeta)\rangle
 =\langle T\eta,S\zeta\rangle.
 \label{eq:spectralgram}
\end{equation}
\end{theorem}

\begin{proof}
Affiliation of $T$ with $L_I$ and its rectangular support imply that $v$ and the spectral projections of $|T|$ belong to $L_I$ with $b_n\in P_kL_IP_j$. By the Connes inner-product identity~\eqref{eq:connesgram},
\[
 \|(T_{b_n}-T_{b_m})\boxtimes\eta\|^2
 =\langle\eta,(b_n-b_m)^*(b_n-b_m)\eta\rangle
 =\|(b_n-b_m)\eta\|^2.
\]
For $\eta\in\cH_{ij}\cap\Dom T$, the spectral theorem for $|T|$ gives $b_n\eta\to T\eta$ in norm as $n\to\infty$, so $\{T_{b_n}\boxtimes\eta\}$ is Cauchy in $\cH_{jk}\boxtimes_{\cB_j(\widetilde I)}\cH_{ij}$. Passing to the limit in $\Phi^{\widetilde I}_{ijk}(T_{b_n}\boxtimes\eta)=b_n\eta$ yields~\eqref{eq:spectralbridge}. Taking inner products of the two limits gives~\eqref{eq:spectralgram}.
\end{proof}

\begin{corollary}\label{cor:rectangular-block-bridge}
Let $T$ be a rectangular block component of a closed smeared VOA field in the standard linking $Q$-system. Then for every smooth external state $\eta$ in the matching boundary column, equation~\eqref{eq:spectralbridge} realizes the VOA field insertion $T\eta$ as the norm limit~\eqref{eq:sigmadef} in the fixed-cut Connes fusion space.
\end{corollary}

\begin{proof}
By Theorem~\ref{comparison}, the closed smeared VOA field is affiliated with $L_I$ and agrees with the VOA intertwiner expression on the smooth core. For a charge in the $(k,j)$ block, regular $Q$-multiplication gives rectangular support on the smooth domain. The corner projections preserve that domain. Taking the closure gives the rectangular affiliated field of Theorem~\ref{thm:spectral}.
\end{proof}

\subsubsection{Operator labels, creation-vector labels, and OPE scalars}

Two distinct scalar normalizations arise when translating~\eqref{eq:sigmadef}--\eqref{eq:spectralbridge} into VOA correlation-function conventions: one from corner vacuum weights, and a second from categorical Morita rescalings. First, if $\Omega_Q\in\Dom T$, put $\xi_n=b_n\Omega_Q$ and $\xi=T\Omega_Q$. In view of~\eqref{eq:cornerstate}, the bounded right-$\cB_j$ module map whose evaluation on the normalized intermediate vacuum $\Omega_j$ produces the creation vector $\xi_n$ is
\begin{equation}
 R_{\xi_n}=\sqrt{t_j}\,T_{b_n},
 \qquad R_{\xi_n}\Omega_j=\xi_n.
\end{equation}
Accordingly, a Connes fusion tensor whose first factor is labeled by the creation vector $\xi_n$ (via $R_{\xi_n}$) rather than by the left-multiplication map $T_{b_n}$ maps under $\Phi^{\widetilde I}_{ijk}$ to $\sqrt{t_j}\,b_n\eta$, with $n\to\infty$ limit $\sqrt{t_j}\,T\eta$.

Second, to convert from the individually normalized enriched compositions $c_{ijk}:E_{jk}\otimes E_{ij}\to E_{ik}$ of Sections~\ref{sec:morita}--\ref{sec:linking} to the linking multiplication $m_Q$, recall from Section~\ref{sec:linking} the block embeddings
\begin{equation}
 \alpha_{00}=\alpha_{01}=\alpha_{10}=\delta^{-1/2},\qquad
 \alpha_{11}=\sqrt{d/\delta},\qquad F_{ij}=\alpha_{ij}k_{ij},
\end{equation}
which satisfy the coherence relation
\begin{equation}
 m_Q(F_{jk}\otimes F_{ij})=F_{ik}c_{ijk}.
\end{equation}
On the regular block included isometrically by $k_{ij}$, inserting a charge included isometrically by $k_{jk}$ therefore introduces on the smooth core (with the base VOA tensorator understood) the scalar ratio
\begin{equation}
 \beta_{ijk}=\frac{\alpha_{ik}}{\alpha_{jk}\alpha_{ij}}:
 \qquad
 k_{ik}^*\,m_Q\Gamma(k_{jk}u,f)\,k_{ij}
 =\beta_{ijk}\,c_{ijk}\Gamma(u,f),
 \label{eq:betafield}
\end{equation}
and all operator closures respect these nonzero scalar factors. Explicitly, compositions into $E_{11}$ across intermediate boundary $0$ ($\beta_{101}$), into $E_{00}$ across boundary $1$ ($\beta_{010}$), and within $E_{11}$ ($\beta_{111}$) carry the conversion scalars $\sqrt{\delta d}$, $\sqrt\delta$, and $\sqrt{\delta/d}$, respectively.

The domain convergence in Theorem~\ref{thm:spectral} and the Gram identity~\eqref{eq:spectralgram} concern fixed fields at one cut. Upgrading fixed-field domain convergence to trace-norm control across positive collars and to joint continuity on completed input tensor products is the subject of Sections~\ref{sec:heat} and~\ref{sec:pants}.

\subsection{Compactness, localization, and the trace-norm bridge}
\label{sec:heat}

In the affine model, inserting a positive round heat collar $e^{-sL_0}$ ($\Re s > 0$) renders smeared boundary fields trace class. A nonzero compact operator cannot intertwine the unchanged complementary type-III action. Positive collars therefore propagate vectors after evaluation. Section~\ref{sec:localized-bigons} constructs localized insertions using partially thin bigons.

\begin{proposition}[Vanishing of compact type-III intertwiners]\label{prop:compact-nogo}
Let $N$ be a type-$\mathrm{III}$ factor and let $\rho_1,\rho_2$ be normal unital $*$-representations of $N$ on Hilbert spaces $\cH_1,\cH_2$. Any compact operator $K:\cH_1\to\cH_2$ satisfying $K\rho_1(n)=\rho_2(n)K$ for all $n\in N$ vanishes identically. The analogous conclusion holds for normal right $N$-modules.
\end{proposition}

\begin{proof}
The intertwining relation and its adjoint place the compact positive operator $K^*K$ in the commutant $\rho_1(N)'$. If $K\neq 0$, then $K^*K$ admits a strictly positive eigenvalue whose spectral projection $e\in\rho_1(N)'$ is nonzero and finite rank. Restricting $\rho_1$ to $e\cH_1$ would then define a nonzero finite-dimensional normal representation of $N$; since $N$ is a factor, its kernel would be a proper central ideal and hence zero, embedding the infinite-dimensional type-$\mathrm{III}$ factor $N$ into a finite-dimensional matrix algebra—a contradiction. Applying the same argument to the opposite factor $N^{\mathrm{op}}$ yields the statement for right modules.
\end{proof}

Proposition~\ref{prop:compact-nogo} remains valid after composing $\rho_1$ or $\rho_2$ with any normal $*$-isomorphism and is invariant under unitary equivalence. Moreover, even without compactness, any bounded right-$N$-module endomorphism of the standard form $L^2(N)$ lies in the left action of $N$ and is therefore forced to be the identity whenever it fixes a cyclic and separating vector $\Omega$. Consequently, while fully thick heat collars supply the trace-class propagators needed for Hilbert-space surface sewing, any nonzero operator that intertwines the local type-$\mathrm{III}$ factor action along a retained thin boundary arc is necessarily noncompact.

\subsubsection{Heat traces in the affine model}

For each level-ten simple module $W_j=L_{\mathfrak{sl}_2}(10,j)$ ($0\le j\le 10$), negative current modes generate $W_j$ from its $(j+1)$-dimensional horizontal ground space of conformal weight $h_j$. Dominance by the Poincar\'e--Birkhoff--Witt spanning set of the universal affine module bounds the heat trace on its Hilbert completion $\widehat W_j$ by
\begin{equation}\label{eq:pbw-trace}
 \Tr(e^{-uL_0}|_{\widehat W_j})
 \le (j+1)e^{-u h_j}
       \prod_{n\ge 1}(1-e^{-un})^{-3}<\infty,\qquad u>0,
\end{equation}
since quotienting by null vectors only reduces the graded dimensions and $\sum_{n\ge 1}e^{-un}<\infty$. Because every boundary internal Hom $E_{ij}$ and the linking object $Q$ are finite direct sums of the simple modules $W_j$, all boundary and linking Hilbert spaces inherit finite positive-width heat traces.

\begin{theorem}[Trace-class strengthening of the spectral bridge]
\label{thm:heat-bridge}
Let $T$ be a closed rectangular field affiliated with $L_I$ as in Theorem~\ref{thm:spectral}, acting from $\cH_{ij}$ to $\cH_{ik}$, and put $H=L_0|_{\cH_{ij}}$. Assume that $T$ obeys a fixed-charge polynomial energy estimate
\[
 \|T\eta\|\le C\|(1+H)^p\eta\|,\qquad \eta\in\cH_{ij}^\infty,
\]
for some $C,p\ge 0$, and let $b_n=v|T|\mathbf1_{[0,n]}(|T|)P_j$ be its polar spectral truncations. Then:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item The heat-regularized operator $C_s=Te^{-sH}$ belongs to $S_1(\cH_{ij},\cH_{ik})$ and depends holomorphically on $s$ in trace norm on the open right half-plane $\Re s>0$.
\item For every $s_0>0$, the polar truncations converge uniformly in trace norm:
\begin{equation}\label{eq:uniform-trace-cutoff}
 \sup_{\Re s\ge s_0}\|(b_n-T)e^{-sH}\|_1\longrightarrow 0\qquad(n\to\infty).
\end{equation}
\item The bounded maps into the fixed-cut Connes fusion space defined by
\[
 \cS_{n,s}:\cH_{ij}\longrightarrow
 \cH_{jk}\boxtimes_{\cB_j(\widetilde I)}\cH_{ij},
 \qquad
 \cS_{n,s}\eta=T_{b_n}\boxtimes e^{-sH}\eta,
\]
converge in $S_1$ norm, uniformly on every closed half-plane $\Re s\ge s_0>0$, to a trace-norm holomorphic family $\cS_s$ satisfying
\begin{equation}\label{eq:heat-fusion}
 \Phi^{\widetilde I}_{ijk}\cS_s=Te^{-sH}.
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Spectral truncation of $H$ and closedness of $T$ extend the energy bound to $\Dom(1+H)^p$, ensuring that $K=T(1+H)^{-p}$ is bounded on $\cH_{ij}$. Combining the factorization $Te^{-sH}=K(1+H)^p e^{-sH}$ with the character bound~\eqref{eq:pbw-trace} shows that $C_s\in S_1(\cH_{ij},\cH_{ik})$ for $\Re s>0$; the same trace-norm majorants apply locally uniformly to all formal derivatives $(-1)^m T H^m e^{-sH}$, establishing $S_1$-holomorphy.

Next, set $E_n=\mathbf1_{[0,n]}(|T^*|)$ on the target space. Polar decomposition gives $b_n=E_n T$ on $\Dom T$ with $E_n\to 1$ strongly and $\|E_n\|\le 1$. Because a uniformly bounded strongly convergent sequence converges in norm on every finite-dimensional subspace, approximating the trace-class operator $C_{s_0}$ in $S_1$ by finite-rank operators yields $\|(E_n-1)C_{s_0}\|_1\to 0$. Factoring $(b_n-T)e^{-sH}=(E_n-1)C_{s_0}e^{-(s-s_0)H}$ and noting that $\|e^{-(s-s_0)H}\|\le 1$ whenever $\Re s\ge s_0$ proves~\eqref{eq:uniform-trace-cutoff}.

Finally, each $\cS_{n,s}$ is well defined by the bounded-map construction of Connes fusion and maps under the unitary $\Phi^{\widetilde I}_{ijk}$ to $b_n e^{-sH}$. Unitary invariance of the $S_1$ norm gives $\|\cS_{n,s}-\cS_{m,s}\|_1=\|(b_n-b_m)e^{-sH}\|_1$, so $\{\cS_{n,s}\}_{n\ge 1}$ is uniformly $S_1$-Cauchy on $\Re s\ge s_0$, and its limit $\cS_s$ is $S_1$-holomorphic and obeys~\eqref{eq:heat-fusion}.
\end{proof}

The heat factor acts on the external input: $\cS_{s+t}=\cS_s e^{-tH}$ for $\Re s,\Re t>0$. For $\eta\in\cH_{ij}^\infty$, energy-graph continuity gives $\cS_s\eta\to\Sigma_T^I(\eta)$ as real $s\downarrow0$. For $\Re s>0$, both $\cS_s$ and $C_s=\Phi^{\widetilde I}_{ijk}\cS_s$ are trace class. By Proposition~\ref{prop:compact-nogo}, either can intertwine the full right factor action only if it vanishes.

\begin{corollary}[Separated fixed-field products]\label{cor:heat-products}
Let $T_\ell:\cH_{\ell-1}\to\cH_\ell$ ($1\le\ell\le m$) be a composable chain of fixed rectangular affiliated fields satisfying the polynomial-energy and heat-trace hypotheses of Theorem~\ref{thm:heat-bridge}. For $\Re s_\ell>0$, the heat-separated composition
\[
 T_m e^{-s_m L_0^{(m-1)}}\cdots
 T_1 e^{-s_1 L_0^{(0)}}
\]
lies in $S_1(\cH_0,\cH_m)$ and depends holomorphically in trace norm on $(s_1,\ldots,s_m)$. Replacing every $T_\ell$ simultaneously by its polar spectral truncation $b_{\ell,n_\ell}$ yields convergence in $S_1$ norm, locally uniformly while $\Re s_\ell>0$; in particular, for any closed cycle ($\cH_m=\cH_0$), its operator trace and cyclic rearrangements are well defined and continuous under simultaneous polar truncation.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:heat-bridge}, each heat-regularized factor $b_{\ell,n_\ell}e^{-s_\ell L_0^{(\ell-1)}}$ converges in $S_1$ norm (and is hence uniformly bounded in operator norm) locally uniformly on $\Re s_\ell>0$. Expanding the difference of products as a finite telescoping sum and applying the $S_1$ ideal inequality establishes locally uniform trace-norm convergence and holomorphy; cyclic invariance follows from the standard trace identity $\Tr(AB)=\Tr(BA)$ for $A\in S_1(\cH_a,\cH_b)$ and $B\in\cB(\cH_b,\cH_a)$.
\end{proof}

\subsection{A joint Hilbert estimate for fully collared charged pants}
\label{sec:pants}

Theorem~\ref{thm:heat-bridge} and Corollary~\ref{cor:heat-products} treat each smeared charge vector as fixed. To sew boundary amplitudes over complete intermediate Hilbert spaces, we require a bilinear operator bound jointly continuous on the completed Hilbert tensor product of \emph{both} incoming legs. We obtain this joint estimate by sewing an analytic trinion conformal block to its PCT conjugate double across all three boundary circles.

Let $V$ be a unitary $C_2$-cofinite VOA, let $W_a,W_b,W_c$ be ordinary unitary positive-energy $V$-modules with finite-dimensional $L_0$-eigenspaces and Hamiltonians $H_j=L_{0,W_j}\ge 0$, and let
\[
 \cY\in\cV\binom{W_c}{W_a\;W_b}
\]
be a VOA intertwining operator under the standard genus-zero intertwiner--conformal-block correspondence (all of which hold for $V=L_{\mathfrak{sl}_2}(10,0)$). On $\mathbb P^1$, place the two incoming punctures at $1$ and $0$ and the outgoing puncture at $\infty$ with standard local coordinates $\zeta-1$, $\zeta$, and $1/\zeta$. A triple of positive collar scales $(r,s,t)$ is called \emph{admissible} if
\begin{equation}\label{admissible}
 r+s<1,\qquad t(1+r)<1.
\end{equation}
Because~\eqref{admissible} also forces $st<t(1-r)<1$, the closed coordinate discs $|\zeta-1|\le r$, $|\zeta|\le s$, and $|\zeta|\ge t^{-1}$ remain pairwise disjoint even after a small simultaneous enlargement of $(r,s,t)$, carving out a pair of pants with a strictly positive annular collar at each of its three boundary components.

\begin{theorem}[Positive-pants Hilbert--Schmidt estimate]\label{hs}
For every admissible positive triple $(r,s,t)$, the finite-energy matrix coefficients of the collared intertwiner
\begin{equation}\label{K}
 K_{r,s,t}(u\otimes v)
 =t^{H_c}\cY(r^{H_a}u,1)s^{H_b}v
\end{equation}
extend uniquely to a Hilbert--Schmidt operator
\[
 K_{r,s,t}:\cH_a\mathbin{\widehat\otimes}_2\cH_b\longrightarrow\cH_c.
\]
Specifically, for any orthonormal homogeneous eigenbases $\{e_\alpha\}\subset W_a$, $\{f_\beta\}\subset W_b$, and $\{g_\gamma\}\subset W_c$ with $L_0$-eigenvalues $E_\alpha,F_\beta,G_\gamma$, one has
\begin{equation}\label{hsformula}
 \|K_{r,s,t}\|_2^2
 =\sum_{\alpha,\beta,\gamma}
 r^{2E_\alpha}s^{2F_\beta}t^{2G_\gamma}
 \bigl|\bigl\langle g_\gamma,\cY(e_\alpha,1)f_\beta\bigr\rangle\bigr|^2
 <\infty.
\end{equation}
Prior to Hilbert completion, formula~\eqref{K} is understood via its finite-energy pairings with $W_c'$ (so no assumption is needed that the uncollared formal series $\cY(u,1)v$ already lies in $\cH_c$).
\end{theorem}

\begin{proof}
Writing $W_c'$ for the contragredient module, view $\cY(\cdot,1)$ as the genus-zero trivalent conformal block $\varphi(u\otimes v\otimes w')=\langle w',\cY(u,1)v\rangle$. Equipping each module with its invariant unitary inner product, the antiunitary Riesz identifications $A_j:W_j\to W_j'$ preserve $L_0$-gradings, and Gui's block conjugation \cite[Definition~4.11 and~(4.5)]{GuiPositive} produces a conjugate block $\varphi^*$ on the reflected sphere labeled by $(W_a',W_b',W_c)$ satisfying
\[
 \varphi^*(A_a u\otimes A_b v\otimes A_{c'}w')
 =\overline{\varphi(u\otimes v\otimes w')}.
\]

Choose slightly enlarged radii $R_a>r$, $R_b>s$, and $R_c>t$ still obeying~\eqref{admissible}, so that the three closed discs on each sphere remain pairwise disjoint and define simultaneous holomorphic plumbing charts. On each sphere, pick an exterior point avoiding all three enlarged closed discs, propagate an additional vacuum-labeled puncture there, and evaluate both auxiliary punctures on the vacuum $\Omega$; propagation of vacua leaves every block coefficient unchanged while ensuring that each connected component retains an unsewn marked point, as required by \cite[Theorem~4.9 and Remark~4.10]{GZII}.

Applying \cite[Theorem~4.9]{GZII} to $\varphi\otimes\varphi^*$ on the disjoint union of the two spheres and sewing each port to its reflected contragredient partner with plumbing parameters $q_a=r^2$, $q_b=s^2$, and $q_c=t^2$—which lie strictly inside the convergence polydisc $0<|q_j|<R_j^2$—yields an absolutely convergent genus-two sewing series. Because $L_0$ acts semisimply without logarithmic terms on ordinary unitary modules, the coefficient contracted at each energy triple $(E,F,G)$ is precisely the finite sum of squared moduli $|\langle g_\gamma,\cY(e_\alpha,1)f_\beta\rangle|^2$ over that triple. Nonnegativity of all summands gives~\eqref{hsformula}. Since $\{e_\alpha\otimes f_\beta\}$ is an orthonormal basis of $\cH_a\widehat\otimes_2\cH_b$ and finite-energy simple tensors are dense, square-summability of the matrix coefficients defines $K_{r,s,t}\in S_2(\cH_a\widehat\otimes_2\cH_b,\cH_c)$ uniquely.
\end{proof}

\begin{remark}[Concrete genus-two double geometry]\label{rem:genus-two-double-example}
As an explicit admissible instance, one may take $r=s=t=1/4$ inside enlarged coordinate discs of radii $R_a=R_b=R_c=1/3$, placing the unsewn vacuum spectator at $\zeta=2$ on each sphere. Sewing all three port pairs produces a compact genus-two surface whose convergent reflected-block sum bounds both input variables $(u,v)$ simultaneously, whereas a fixed-charge polynomial energy estimate controls only $v$ for fixed smeared $u$.
\end{remark}

\begin{corollary}[Trace-class strengthening and Schatten holomorphy]\label{trace}
If in addition $\Tr(e^{-uH_c})<\infty$ for every $u>0$, then $K_{r,s,t}\in S_1(\cH_a\widehat\otimes_2\cH_b,\cH_c)$ for every admissible positive triple $(r,s,t)$. More precisely, whenever $t<t_0$ with $(r,s,t_0)$ still admissible,
\begin{equation}\label{tracebound}
 \|K_{r,s,t}\|_1
 \leq\bigl[\Tr\bigl((t/t_0)^{2H_c}\bigr)\bigr]^{1/2}
       \|K_{r,s,t_0}\|_2.
\end{equation}
Furthermore, on any argument cover of the complex admissible domain
\[
 |r|+|s|<1,\qquad |t|(1+|r|)<1\qquad(r,s,t\neq 0),
\]
the coefficient series~\eqref{K} defines a locally $S_2$-holomorphic operator family, which is locally $S_1$-holomorphic as well under the output heat-trace hypothesis.
\end{corollary}

\begin{proof}
Comparing finite-energy matrix coefficients gives the factorization $K_{r,s,t}=(t/t_0)^{H_c}K_{r,s,t_0}$. Since $(t/t_0)^{H_c}\in S_2(\cH_c)$ by the heat-trace hypothesis and $K_{r,s,t_0}\in S_2$ by Theorem~\ref{hs}, the Cauchy--Schwarz Schatten inequality $\|AB\|_1\le\|A\|_2\|B\|_2$ yields~\eqref{tracebound}. For nonzero complex scales $(r,s,t)$ equipped with chosen argument branches, each homogeneous matrix coefficient is holomorphic, and on a sufficiently small compact neighborhood of each point one can choose slightly larger positive real radii $(R,S,T)$ still satisfying~\eqref{admissible}. Because the convergent positive series~\eqref{hsformula} at $(R,S,T)$ dominates the squared moduli uniformly on the neighborhood, finite-rank energy truncations converge locally uniformly in $S_2$, proving $S_2$-holomorphy. Factoring out $(t/t_0)^{H_c}$ for a fixed real $t_0>|t|$ preserving admissibility with $(|r|,|s|)$ and using continuity of $S_2\times S_2\to S_1$ upgrades $S_2$-holomorphy to $S_1$-holomorphy.
\end{proof}

\subsubsection{Application to the finite linking \texorpdfstring{$Q$}{Q}-system}

Specialize now to a completely unitary rational VOA $V$ and any finite (not necessarily commutative) $C^*$-Frobenius algebra $Q=(W_q,\mu,\iota)$ in $\Rep^u(V)$. Because the universal VOA intertwiner $\Gamma$ into $W_q\boxtimes W_q$ is a finite direct sum of intertwiners among ordinary unitary modules, Theorem~\ref{hs} applies to $\Gamma$ and to each of its rectangular block components. Since the bounded $V$-module morphism $\mu$ intertwines $L_0$, the collared algebra multiplication
\begin{equation}\label{q-pants}
 K^Q_{r,s,t}
 =t^{H_q}\mu\Gamma(r^{H_q}\,\cdot\,,1)s^{H_q}
 =\mu K^\Gamma_{r,s,t}
\end{equation}
is Hilbert--Schmidt with $\|K^Q_{r,s,t}\|_2\le\|\mu\|\,\|K^\Gamma_{r,s,t}\|_2$ (where $\|\mu\|=\sqrt{d(Q)}$ in standard $Q$-system normalization), and the same holds on every finite unitary left $Q$-module $(W_K,\mu_K)$ upon replacing $(\mu,H_q)$ by $(\mu_K,H_K)$. For $V=L_{\mathfrak{sl}_2}(10,0)$, the PBW trace bound~\eqref{eq:pbw-trace} and Corollary~\ref{trace} ensure that every fully collared multiplication block of~\eqref{q-pants}—including all rectangular corners of the linking $Q$-system for $A=V_0\oplus V_6$ and $M=V_1\otimes A$, as well as its column modules—is trace class on its completed Hilbert input tensor product, with any nonunitary rescalings to individually normalized enriched compositions entering via~\eqref{eq:betafield}.

\subsection{A local analytic core for fixed-cut fusion}
\label{core-section}

While positive heat collars provide trace-class control across separated boundaries, proving associativity of multi-fold fixed-cut Connes fusion and comparing ordered products of unbounded smeared fields at a single cut $\widetilde I$ require bounded local approximants that simultaneously lie in $L_I$, preserve the smooth energy domain $\cD=\cH_Q^\infty$, and behave analytically under the modular group. We construct such a local Tomita--Sobolev $*$-algebra by combining smooth Möbius convolution with Gaussian modular smoothing.

Fix the argument-marked interval $\widetilde I$ and the standard linking extension $L=L_I$ on $\cH_Q$ with cyclic and separating vacuum $\Omega=\Omega_Q$, modular operators $(J_I,\Delta_I)$, and vacuum-centralizer corner projections $p_i=P_i$ ($i=0,1$), so that
\[
 \cB_i=p_i L p_i,\qquad
 \cH_{ij}=p_j L^2(L) p_i,\qquad
 \Omega_i=\frac{p_i\Omega}{\|p_i\Omega\|}.
\]
Write $H=L_0$, $\cD=\bigcap_{s\ge 0}\Dom(1+H)^s$ with norms $\|\eta\|_s=\|(1+H)^s\eta\|$, and $\alpha_g=\Ad U(g)$ for the positive-energy representation $U$ of the universal covering Möbius group $G=\widetilde{\mathrm{PSU}}(1,1)$, which commutes with every $p_i$. Because $Q$ is a standard $Q$-system, the nonlocal Bisognano--Wichmann theorem \cite[Theorem~6.12 and Corollary~6.13]{GuiBW} identifies the modular automorphism group of $(L_I,\Omega)$ with geometric interval dilation: $\sigma_t=\Ad\Delta_I^{it}=\alpha_{\delta_I(-2\pi t)}$.

\subsubsection{Bounded local analytic elements}

Given a compactly contained subinterval $J\Subset I$, choose a small identity neighborhood $\cU\subset G$ such that $gJ\Subset I$ for all $g\in\cU$. For $f\in C_c^\infty(\cU)$, $\epsilon>0$, and $a\in L(J)=\cB_Q(\widetilde J)$, define the weak-operator integrals
\begin{equation}
 F_f(a)=\int_G f(g)\alpha_g(a)\,dg,\qquad
 G_\epsilon(a)=\int_{\mathbb R}h_\epsilon(t)\sigma_t(a)\,dt,\qquad
 h_\epsilon(t)=\frac{e^{-t^2/(4\epsilon)}}{\sqrt{4\pi\epsilon}}.
 \label{core-smearings}
\end{equation}
Since $gJ\Subset I$ on the support of $f$ and $\delta_I(-2\pi t)$ preserves $I$ for all real $t$, both $F_f(a)$ and $G_\epsilon(F_f(a))$ belong to $L(I)$. The smoothing maps preserve each rectangular corner and do not increase the operator norm when $f\ge0$ has unit Haar integral.

Fix a basis of the three-dimensional Möbius Lie algebra and let $q_m(b)$ denote the sum of the operator norms of all iterated Möbius conjugation derivatives of $b$ up to order $m$. Denote by $\mathfrak T_I\subset L(I)$ the subspace of elements $a\in L(I)$ for which $z\mapsto\sigma_z(a)$ extends to an entire function on $\mathbb C$ with respect to every seminorm $q_m$ ($m\ge 0$).

\begin{proposition}[Local Tomita--Sobolev analytic $*$-algebra]
\label{core-algebra}
The space $\mathfrak T_I$ is a unital $*$-subalgebra of $L(I)$ containing the corner projections $p_i$ and every smoothed operator $G_\epsilon(F_f(a))$ from~\eqref{core-smearings}. It is strongly-$*$ dense in $L(I)$ via norm-bounded approximants, its elements and their adjoints map $\cD$ continuously into $\cD$, and $\mathfrak T_I\Omega$ forms a core for the Tomita operator of $(L(I),\Omega)$ as well as for $\Delta_I^s$ for every $s\in\mathbb R$.
\end{proposition}

\begin{proof}
Left-invariance of Haar measure transfers each Lie-algebra conjugation derivative from $\alpha_g(a)$ onto the smooth kernel $f$, yielding $\|D^\alpha F_f(a)\|\le\|D^\alpha f\|_1\|a\|$ even when $g\mapsto\alpha_g(a)$ is not norm continuous. Bounding iterated commutators with the Möbius generator $H$ then gives $\|F_f(a)\eta\|_s\le C_{f,s}\|a\|\,\|\eta\|_s$ for all $\eta\in\cD$ and $s\ge 0$.

Because the adjoint action of the dilation subgroup $\delta_I(-2\pi t)$ on the Möbius Lie algebra grows at most exponentially in $|t|$, any Möbius-smooth element $b$ satisfies $q_m(\sigma_t(b))\le C_m e^{c_m|t|}q_m(b)$. Convolving against the Gaussian $h_\epsilon$ therefore defines an entire analytic continuation
\begin{equation}
 \sigma_z(G_\epsilon(b))
 =\int_{\mathbb R}h_\epsilon(t-z)\sigma_t(b)\,dt
 \label{core-entire}
\end{equation}
in every seminorm $q_m$. The Leibniz rule together with $\sigma_z(ab)=\sigma_z(a)\sigma_z(b)$ and $\sigma_z(a^*)=\sigma_{\bar z}(a)^*$ shows that $\mathfrak T_I$ is a $*$-algebra, and $p_i\in\mathfrak T_I$ because $\sigma_t(p_i)=p_i$ and all Möbius derivatives of $p_i$ vanish.

To verify strong-$*$ density with norm control, pass to projective real-line coordinates identifying $I$ with $(-1,1)$ and shrink $I$ slightly via $g_n(x)=e^{-1/n}x$, so that $g_n I\Subset I$ and $\alpha_{g_n}(a)\to a$ strongly-$*$ with $\|\alpha_{g_n}(a)\|=\|a\|$. Applying a nonnegative normalized approximate identity in $F_f$ followed by $G_\epsilon$ as $\epsilon\downarrow 0$ yields a diagonal sequence in $\mathfrak T_I$ converging strongly-$*$ to $a$ with norm at most $\|a\|$. Strong-$*$ convergence of $a_k$ implies simultaneous norm convergence of $a_k\Omega$ and $a_k^*\Omega$, showing that $\mathfrak T_I\Omega$ is a Tomita core. Finally, for any $s\in\mathbb R$, $G_\epsilon(b)\Omega=e^{-\epsilon(\log\Delta_I)^2}b\Omega$ lies in $\Dom\Delta_I^s$ because $\Delta_I^s e^{-\epsilon(\log\Delta_I)^2}$ is bounded; approximating $\xi\in\Dom\Delta_I^s$ first at fixed $\epsilon>0$ and then sending $\epsilon\downarrow 0$ in the graph norm of $\Delta_I^s$ proves the modular-core claim.
\end{proof}

\subsubsection{Sobolev approximation of a fixed affiliated field}

Now let $T$ be a closed linking field affiliated with $L(J)$ for a compactly contained subinterval $J\Subset I$ and supported in the rectangular corner $(k,j)$ (that is, extended by zero outside $p_j\cH_Q$ with range in $p_k\cH_Q$). Suppose that for this fixed smeared charge, $T$ and $T^*$ preserve $\cD$ with polynomial energy bounds:
\begin{equation}
 \cD\subset\Dom T\cap\Dom T^*,\qquad
 T\cD,\,T^*\cD\subset\cD,\qquad
 \|T\eta\|_s+\|T^*\eta\|_s\leq C_s\|\eta\|_{r_s}
 \qquad(\eta\in\cD,\ s\ge 0).
 \label{core-energy}
\end{equation}
Form the polar spectral truncations and their doubly smoothed local regularizations
\begin{equation}
 b_n=T\mathbf1_{[0,n]}(|T|)p_j\in p_k L(J) p_j,\qquad
 A_{n,\delta,\epsilon}
 =G_\epsilon\bigl(F_{f_\delta}(b_n)\bigr),
 \label{core-field-approx}
\end{equation}
where $\{f_\delta\}_{\delta>0}\subset C_c^\infty(\cU)$ is a nonnegative normalized approximate identity shrinking toward the group identity.

\begin{theorem}[Local analytic Sobolev approximation]
\label{core-sobolev}
Each $A_{n,\delta,\epsilon}$ belongs to the analytic corner $p_k\mathfrak T_I p_j$. For every smooth vector $\eta\in\cD$ and every integer $s\ge 0$, the nested limit
\begin{equation}
 \lim_{\epsilon\downarrow 0}\lim_{\delta\downarrow 0}\lim_{n\to\infty}
 \|(A_{n,\delta,\epsilon}-T)\eta\|_s=0
 \label{core-nested-limit}
\end{equation}
holds, together with the identical nested limit for $A_{n,\delta,\epsilon}^*$ converging to $T^*$. On any prescribed countable subset of $\cD$, a single diagonal sequence $\{A_{n_m,\delta_m,\epsilon_m}\}_{m\ge 1}$ converges to $T$ (and its adjoints to $T^*$) in all Sobolev norms $\|\cdot\|_s$ simultaneously.
\end{theorem}

\begin{proof}
Polar decomposition places $b_n\in p_k L(J) p_j$, with $b_n\xi\to T\xi$ and $\|b_n\xi\|\le\|T\xi\|$ on $\Dom T$, and similarly $b_n^*\xi=\mathbf1_{[0,n]}(|T|)T^*\xi\to T^*\xi$ with $\|b_n^*\xi\|\le\|T^*\xi\|$ on $\Dom T^*$.

Fix $\delta>0$ and $\epsilon>0$ while sending $n\to\infty$ first. Commuting $H^s$ through the group convolution $F_{f_\delta}(b_n)\eta$ expresses $H^s F_{f_\delta}(b_n)\eta$ as a finite linear combination of integrals
\[
 \int_G (D f_\delta)(g)\,
 U(g)b_n U(g)^* H^\ell\eta\,dg\qquad(0\le\ell\le s),
\]
so that all derivatives fall on the smooth kernel $f_\delta$ rather than on the spectral cutoff $b_n$. Because $U(g)^*H^\ell\eta\in\cD$ varies smoothly over the compact support of $f_\delta$, the uniform bound $\|b_n U(g)^*H^\ell\eta\|\le\|T U(g)^*H^\ell\eta\|$ together with~\eqref{core-energy} at $s=0$ provides an $n$-independent integrable majorant, allowing dominated convergence to pass to the limit $T_{f_\delta}\eta=\int_G f_\delta(g)U(g)T U(g)^*\eta\,dg$ in $\|\cdot\|_s$ and yielding $\|F_{f_\delta}(b_n)\eta\|_s\le C_{\delta,s}\|\eta\|_{r_0+s}$ uniformly in $n$. Moreover, because $L_{\pm 1}$ obey first-order $L_0$ bounds and conjugation by $\delta_I(t)$ scales the Möbius Lie algebra at most exponentially, the positive-energy representation satisfies
\begin{equation}
 \|U(\delta_I(t))\zeta\|_s
 \leq C_s e^{c_s|t|}\|\zeta\|_s\qquad(\zeta\in\cD,\ t\in\mathbb R).
 \label{core-dilation-bound}
\end{equation}
The Gaussian kernel $h_\epsilon(t)$ dominates the exponential growth~\eqref{core-dilation-bound}, so dominated convergence passes the $n\to\infty$ limit through $G_\epsilon$ in $\|\cdot\|_s$.

Next, Fr\'echet continuity of $T:\cD\to\cD$ and of the Möbius action on $\cD$ ensures that $T_{f_\delta}\eta\to T\eta$ in $\|\cdot\|_s$ as $\delta\downarrow 0$ with bounds uniform for small $\delta$, justifying the $\delta\downarrow 0$ limit inside the Gaussian integral $G_\epsilon$. Finally, concentration of $h_\epsilon$ at $t=0$ together with~\eqref{core-dilation-bound} yields $\int h_\epsilon(t) U(\delta_I(-2\pi t)) T U(\delta_I(-2\pi t))^*\eta\,dt\to T\eta$ in $\|\cdot\|_s$ as $\epsilon\downarrow 0$. Since both kernels $f_\delta$ and $h_\epsilon$ are real-valued, taking adjoints commutes with $F_{f_\delta}$ and $G_\epsilon$, giving the adjoint statement by the identical proof, and diagonalization over a countable family of test vectors and Sobolev indices $s\in\mathbb N_0$ completes the theorem.
\end{proof}

In~\eqref{core-nested-limit} the smoothing parameters $\delta,\epsilon$ stay positive as $n\to\infty$. A spectral projection $\mathbf1_{[0,n]}(|T|)$ need not preserve $\cH_Q^s$. Convolution with $f_\delta$ transfers the energy derivatives to the kernel before this limit.

\subsubsection{A common core for threefold Connes fusion}

Write $\mathfrak T_{kj}=p_k\mathfrak T_I p_j$ and define the local analytic vector subspace of $\cH_{ij}$ by
\[
 \cD_{ij}^{\mathrm{an}}
 =\operatorname{span}\{a\Omega_i : a\in\mathfrak T_{ji}\}\subset\cD\cap\cH_{ij}.
\]
For $b\in p_k L p_j$, recall that $T_b\in\Hom_{-\cB_j}(L^2(\cB_j),\cH_{jk})$ denotes left multiplication by $b$, evaluated by $\Phi^{\widetilde I}_{ijk}(T_b\boxtimes\eta)=b\eta$.

\begin{proposition}[Analytic fusion core and ordered unbounded products]
\label{core-fusion}
For every $i,j,k\in\{0,1\}$, the linear span of $\{T_b\boxtimes\eta : b\in\mathfrak T_{kj},\ \eta\in\cD_{ij}^{\mathrm{an}}\}$ is dense in $\cH_{jk}\boxtimes_{\cB_j(\widetilde I)}\cH_{ij}$. On the corresponding threefold analytic core, the two parenthesizations of iterated Connes fusion are associative and map to the same operator product $b(c\eta)=(bc)\eta$. Furthermore, for any three composable closed fields $T_1,T_2,T_3$ satisfying~\eqref{core-energy}, each affiliated with $L(J_\ell)$ for some $J_\ell\Subset I$, their local analytic approximants from Theorem~\ref{core-sobolev} admit nested Sobolev product limits agreeing across both Connes parenthesizations with $T_3 T_2 T_1\eta$ ($\eta\in\cD$).
\end{proposition}

\begin{proof}
Cyclicity of $\Omega$ makes $p_j L p_i\Omega_i$ dense in $\cH_{ij}$, and bounded strong-$*$ density of $\mathfrak T_I$ in $L$ (Proposition~\ref{core-algebra}) implies density of $\cD_{ij}^{\mathrm{an}}$ in $\cH_{ij}$. Approximating an arbitrary $b\in p_k L p_j$ strongly by a norm-bounded sequence $b_m\in\mathfrak T_{kj}$ gives $\|(T_{b_m}-T_b)\boxtimes\zeta\|^2=\|(b_m-b)\zeta\|^2\to 0$, and subsequently approximating $\zeta\in\cH_{ij}$ by $\eta\in\cD_{ij}^{\mathrm{an}}$ at fixed $b_m$ proves density of the analytic core in $\cH_{jk}\boxtimes_{\cB_j(\widetilde I)}\cH_{ij}$.

Because $\mathfrak T_I$ is closed under multiplication, both parenthesizations of a threefold analytic tensor $(T_b, T_c, \eta)$ remain within the analytic core and evaluate under the iterated fusion unitaries to $b(c\eta)=(bc)\eta$, matching the canonical Connes associator on a dense subspace and hence everywhere. Finally, given $T_1,T_2,T_3$ as above and smooth $\eta\in\cD$, replace each $T_\ell$ by its approximant $A_\ell\in\mathfrak T_I$ from~\eqref{core-field-approx}: sending $A_1\to T_1$ first in Sobolev topology while holding the Sobolev-continuous bounded operators $A_3,A_2\in\mathfrak T_I$ fixed, then sending $A_2\to T_2$ on the smooth vector $T_1\eta\in\cD$, and finally sending $A_3\to T_3$ on $T_2 T_1\eta\in\cD$ yields the same nested limit $T_3 T_2 T_1\eta$ (and, by isometry of $\Phi$, the same nested limit in the threefold Connes product) in both parenthesizations. These limiting Connes vectors are determined by the closed operators $(T_3,T_2,T_1)$ and the right-to-left nested limit prescription, rather than by their unbounded creation vectors $T_\ell\Omega$ alone.
\end{proof}

\begin{remark}[Modular Gaussian smoothing directly on Connes fusion]
\label{core-modular-remark}
One can also regularize vectors directly inside $\cH_{jk}\boxtimes_{\cB_j(\widetilde I)}\cH_{ij}$ via the modular unitary flow $V(t)(T_b\boxtimes\eta)=T_{\sigma_t(b)}\boxtimes\Delta_I^{it}\eta$, whose Gaussian average $\int_{\mathbb R}h_\epsilon(t)V(t)\,dt$ defines a positive contraction semigroup commuting with the Connes associator and intertwining via $\Phi^{\widetilde I}_{ijk}$ with $e^{-\epsilon(\log\Delta_I)^2}$. Whereas this modular regularizer and the analytic core $\mathfrak T_I$ control ordered products of fixed smeared fields at a single cut, obtaining trace-class surface contractions jointly continuous in completed charge inputs uses the geometric conformal-block estimates of Section~\ref{sec:pants}.
\end{remark}

\section{Explicit boundary correlation functions}
\label{sec:four-point-correlators}

Three four-point calculations fix the normalizations used below. For four alternating spinors, the Frobenius--Schur sign and a specified two-point pairing relate the categorical $F$-matrix to the hypergeometric KZ connection. The level-one current algebra of $U=L_{\mathfrak{so}_5}(1,0)$ determines the exceptional cubic coupling in the chosen Racah gauge and singles out the rational four-current solution of the seven-component KZ system. Mixed spinor--current blocks distinguish the two copies of $V_6$ in $E=[M,M]$.

\subsection{Four-\texorpdfstring{$V_1$}{V1} boundary tensors and their normalization}
\label{sec:four-v1-test}

We begin with the lowest-charge boundary-changing test: four alternating insertions of $x=V_1$ switching between the local $E_6$ boundary condition $A$ and the defect boundary condition $M=xA$. Because every fusion vertex appearing in this amplitude involves only charges in $\{0,1,2\}$, the calculation isolates the pseudoreal rigidity of $x$ and the vacuum-to-$E$ recoupling without depending on the exceptional $V_6$ cubic vertex.

\subsubsection{Conventions and source--target labels}

Throughout, we work in $\mathcal C=\Rep(\mathrm{SU}(2)_{10})$, labeling simple objects by twice their spin, and set
\[
 x=V_1,\qquad d=d(x)=\sqrt{2+\sqrt3},\qquad
 r=d(V_2)=1+\sqrt3,\qquad a=d(A)=3+\sqrt3,
\]
where the lowest primary of $x$ has conformal weight $h_x=1/16$. For the boundary objects $A=V_0\oplus V_6$ and $M=xA$, the four internal Hom algebras and bimodules are
\[
 [A,M]=M=xA,\qquad [M,A]=Y=A\bar x,\qquad
 [A,A]=A,\qquad [M,M]=E=xA\bar x,
\]
whose $\mathrm{SU}(2)_{10}$ charge decompositions read
\[
 M\simeq Y\simeq V_1\oplus V_5\oplus V_7,
 \qquad E\simeq V_0\oplus V_2\oplus V_4\oplus 2V_6\oplus V_8.
\]
In particular, each off-diagonal sector $M$ and $Y$ carries a unique lowest-charge summand $V_1$. Since $x\otimes x\simeq V_0\oplus V_2$, a pair of lowest-charge fields fusing into $A$ propagates exclusively through the vacuum channel $V_0$, whereas a pair fusing into $E$ propagates through both channels $0$ and $2$.

Let $t_{ab}^c:V_a\otimes V_b\to V_c$ denote a fixed system of orthonormal coisometries in the real quantum Racah gauge
\begin{gather*}
 F^{abc}_d[e,f]=(-1)^{(a+b+c+d)/2}
  \sqrt{[e+1][f+1]}
  \left\{\begin{matrix}a/2&b/2&e/2\\c/2&d/2&f/2\end{matrix}\right\}_q,\\
 q=e^{\pi i/12},\qquad [n]=\frac{\sin(n\pi/12)}{\sin(\pi/12)}.
\end{gather*}
With respect to the channel ordering $(0,2)$, the quantum Racah sum yields the symmetric involutive recoupling matrix
\begin{equation}
 F:=F^{111}_1
 =\frac1d\begin{pmatrix}-1&\sqrt r\\\sqrt r&1\end{pmatrix},
 \qquad F^T=F,\quad F^2=1.
 \label{eq:four-v1-F}
\end{equation}
Our convention for recoupling trivalent compositions is
\[
 t_{e1}^1(t_{11}^e\otimes 1_x)
 =\sum_{f=0,2}F[e,f]\,t_{1f}^1(1_x\otimes t_{11}^f),
\]
with the categorical associator inserted on the right whenever $\mathcal C$ is not strictified. Since every vertex in the present four-$V_1$ calculation carries charge labels in $\{0,1,2\}$, any rephasing of the exceptional vertex $t_{66}^6$ leaves all formulas in this subsection unchanged.

\subsubsection{The pseudoreal duality sign}

To track pseudoreal signs unambiguously, we keep the dual object $\bar x$ oriented until a specific self-dual identification $\bar x\simeq x$ is invoked. Under that identification, we fix the evaluation and coevaluation morphisms by
\begin{equation}
 \ev=\sqrt d\,t_{11}^0,
 \qquad \coev=-\sqrt d\,(t_{11}^0)^*.
 \label{eq:four-v1-duality}
\end{equation}
Both morphisms have categorical squared norm $d$, and the snake contraction evaluates to
\[
 (\sqrt d)(-\sqrt d)F[0,0]=1,
\]
with the complementary snake identity taking the exact same form in this symmetric gauge. Choosing equal positive signs for the cup and cap would instead produce $-1$, reflecting the Frobenius--Schur indicator $\nu_2(x)=-1$ of the pseudoreal spin-$1/2$ object. Indeed, the general modular-data indicator formula~\cite{Bantay}, which distinguishes orthogonal and symplectic self-conjugate objects in a modular tensor category, independently confirms
\[
 \nu_2(x)=\frac1{\operatorname{Dim}(\mathcal C)}
  \sum_{i,j=0}^{10}N_{ij}^{1}d_i d_j
       \left(\frac{\theta_i}{\theta_j}\right)^2=-1,
 \qquad
 \theta_j=e^{2\pi i j(j+2)/48}.
\]

\subsubsection{Pair coefficients and the intermediate action}

Retaining the standard Frobenius-algebra normalization of $A$ together with the off-diagonal Hilbert norms of the matrix Morita context, the two off-diagonal pair compositions are given by
\[
 c_{AMA}=s=m(1_A\otimes\ev\otimes 1_A),
 \qquad
 c_{MAM}=d^{-1/2}t,
 \qquad t=1_x\otimes m\otimes 1_{\bar x}.
\]
Define the isometric lowest-charge embeddings into $M$, $Y$, and $E$ by
\[
 u_M=1_x\otimes\eta_A:x\longrightarrow M,
 \qquad u_Y=\eta_A\otimes 1_{\bar x}:\bar x\longrightarrow Y,
 \qquad J=1_x\otimes\eta_A\otimes 1_{\bar x},
\]
together with the $E$-sector channel isometries
\[
 j_0=\eta_E=-J(t_{11}^0)^*,\qquad j_2=J(t_{11}^2)^*,
\]
where the minus sign in $j_0$ is dictated by the normalized unit $\eta_E$ of $E$. Using the unit relation $m(\eta_A\otimes\eta_A)=\eta_A$, we obtain the lowest-charge pair expansions
\begin{align}
 c_{AMA}(u_Y\otimes u_M)&=\sqrt d\,\eta_A t_{11}^0,
 \label{eq:four-v1-pair-A}\\
 c_{MAM}(u_M\otimes u_Y)
 &=\frac1{\sqrt d}\bigl(-j_0t_{11}^0+j_2t_{11}^2\bigr),
 \label{eq:four-v1-pair-E}
\end{align}
so that the reduced categorical pair coefficients are
\[
 C_A^{(0)}=\sqrt d,\qquad
 C_E^{(0)}=-d^{-1/2},\qquad C_E^{(2)}=d^{-1/2}.
\]
These reduced coefficients refer to the orthonormal coisometric fusion vertices $t_{11}^c$; an analytic VOA intertwiner basis normalized by unit leading asymptotic coefficients differs by the ground-space conversion factors calibrated in Section~\ref{subsubsec:voa-block-gauge} below.

Next, consider the normalized left $E$-action on $M$,
\[
 \lambda_M=\sqrt d\,(1_x\otimes m)
      (1_x\otimes 1_A\otimes\ev\otimes 1_A),
\]
and write its restrictions to the lowest-charge summands as
\[
 \lambda_M(j_c\otimes u_M)=\mu_c\,u_M t_{c1}^1\qquad(c=0,2).
\]
Applying the recoupling contraction identity
\[
 (1_x\otimes t_{11}^0)\bigl((t_{11}^c)^*\otimes 1_x\bigr)
      =F[c,0]\,t_{c1}^1
\]
yields the action eigenvalues
\begin{equation}
 \mu_0=-dF[0,0]=1,\qquad
 \mu_2=dF[2,0]=\sqrt r.
 \label{eq:four-v1-action}
\end{equation}
In particular, the unitality condition $\mu_0=1$ independently confirms the minus sign in $j_0=\eta_E$.

\subsubsection{The four-field tensor and its two factorizations}

Consider now the chronological boundary transition sequence
\[
 A\xrightarrow{u_1\in M}M
  \xrightarrow{u_2\in Y}A
  \xrightarrow{u_3\in M}M
  \xrightarrow{u_4\in Y}A,
\]
composed in latest-first tensor order $Y_4\otimes M_3\otimes Y_2\otimes M_1$. Projecting the final output in $A$ onto the vacuum $\mathbf 1=V_0$ defines an invariant four-field morphism $G:x^{\otimes 4}\to\mathbf 1$. On the ordered inputs $(4,3,2,1)$ (with associators left implicit), the $s$-channel and $t$-channel orthonormal fusion-tree bases are
\begin{align*}
 T_s^e&=t_{11}^0(1_x\otimes t_{1e}^1)
              (1_x\otimes 1_x\otimes t_{11}^e),\\
 T_t^f&=t_{11}^0(1_x\otimes t_{f1}^1)
              (1_x\otimes t_{11}^f\otimes 1_x),
              \qquad e,f\in\{0,2\},
\end{align*}
which transform according to $T_s^e=\sum_f F[f,e]T_t^f$ by~\eqref{eq:four-v1-F}.

Fusing the earliest pair $(2,1)$ first produces two consecutive $A$-vacuum contractions $(C_A^{(0)})^2=d$, and hence
\begin{equation}
 G=dT_s^0.
 \label{eq:four-v1-s}
\end{equation}
Conversely, fusing the middle pair $(3,2)$ first factors through the intermediate $E$-channels $c\in\{0,2\}$; combining~\eqref{eq:four-v1-pair-A}--\eqref{eq:four-v1-action} gives
\[
 C_t^{(c)}=C_A^{(0)}C_E^{(c)}\mu_c,
 \qquad
 (C_t^{(0)},C_t^{(2)})=(-1,\sqrt r).
\]
Consistency of the two parenthesizations therefore expresses the four-field associativity identity
\begin{equation}
 d(1,0)F=(-1,\sqrt r),\qquad
 G=-T_t^0+\sqrt r\,T_t^2.
 \label{eq:four-v1-result}
\end{equation}
Passing to the unit-norm categorical tensor $\widehat G=G/d$ (equivalently, rescaling each external boundary-changing embedding by $d^{-1/4}$ so that the reduced $AA$-vacuum pair coefficient equals $1$), the crossed-channel amplitude vector becomes
\begin{equation}
 v_t=\left(-\frac1d,\frac{\sqrt r}{d}\right),\qquad
 \frac{v_t^{(2)}}{v_t^{(0)}}=-\sqrt{1+\sqrt3},\qquad
 |v_t^{(0)}|^2=2-\sqrt3,\quad |v_t^{(2)}|^2=\sqrt3-1.
 \label{eq:four-v1-normalized}
\end{equation}
While this rescaling fixes all reduced categorical channel ratios, the absolute analytic amplitude still requires fixing the two-point annihilation pairing in Section~\ref{subsubsec:voa-block-gauge}.

\subsubsection{Relative fusion and the linking-vacuum check}

Let us verify compatibility with the relative-product coisometries of Section~\ref{sec:morita},
\[
 q_A=t/\sqrt a,\qquad q_E=s/\sqrt{da},
\]
whose reduced coefficients on the lowest external charges are
\[
 (q_A^{(0)},q_A^{(2)})=a^{-1/2}(-1,1),\qquad q_E^{(0)}=a^{-1/2}.
\]
Rescaling by the Morita dimension factors,
\begin{equation}
 c_{MAM}=\sqrt{a/d}\,q_A,\qquad
 c_{AMA}=\sqrt{da}\,q_E,
 \label{eq:four-v1-morita-scales}
\end{equation}
recovers~\eqref{eq:four-v1-pair-A} and~\eqref{eq:four-v1-pair-E} directly without any auxiliary sign convention.

Similarly, in the linking algebra $Q=A\oplus M\oplus Y\oplus E$, put $\delta=1+d$ so that the corner vacuum weights are $t_A=1/\delta$ and $t_M=d/\delta$, with corner algebra embeddings $F_{00}=\delta^{-1/2}k_{00}$ and $F_{11}=\sqrt{d/\delta}\,k_{11}$ satisfying $\eta_Q^*F_{00}\eta_A=t_A$ and $\eta_Q^*F_{11}\eta_E=t_M$. The two oriented linking-vacuum pair coefficients are consequently
\[
 t_AC_A^{(0)}=\frac{\sqrt d}{\delta},\qquad
 t_MC_E^{(0)}=-\frac{\sqrt d}{\delta}.
\]
Their equal magnitudes and opposite signs reflect the pseudoreality of $x$: at the operator level, taking adjoints intertwines charge conjugation with local-coordinate phases and linking-corner weights, and because the $\mathrm{SU}(2)$-equivariant antiunitary map $v\mapsto\epsilon\overline v$ on the spin-$1/2$ ground space (with $\epsilon=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$) has square $-1$, orientation must be maintained explicitly rather than collapsed through an unoriented involutive PCT map.

\subsubsection{VOA block gauge and a conditional absolute calibration}
\label{subsubsec:voa-block-gauge}

Transporting the orthonormal Racah vertices through the unitary tensor equivalence between $\mathcal C$ and the VOA module category determines a fusion-normalized VOA intertwiner basis. An analytic conformal-block basis normalized instead by leading asymptotic coefficient $1$ generally differs from this categorical gauge by channel-dependent scalars: if $L_e=\sum_f F[e,f]R_f$ and
\[
 \mathscr F_e^s=\lambda_e^s\mathscr F(L_e),\qquad
 \mathscr F_f^t=\lambda_f^t\mathscr F(R_f),
\]
then the analytic fusing matrix takes the diagonally conjugated form
\[
 F_{\mathrm{VOA}}=D_sFD_t^{-1},\qquad
 D_s=\operatorname{diag}(\lambda^s),\quad
 D_t=\operatorname{diag}(\lambda^t).
\]
To combine the categorical prefactor $d$ in~\eqref{eq:four-v1-s} with a leading-normalized KZ solution, one must therefore determine the conversion factor on the vacuum tree $T_s^0$.

\begin{lemma}[Calibration by the two-point pairing]\label{lem:four-v1-calibration}
Fix orthonormal spinor ground states together with the $\mathfrak{sl}_2$-invariant antisymmetric bilinear form $\epsilon(u,v)=u_+v_--u_-v_+$. Choose the self-dual identification $\bar x\simeq x$ and the local-coordinate and adjoint phases so that the ordered $AA$ annihilation two-point function is $\epsilon(u,v)z^{-2h_x}$, using the compatible covector convention at infinity. Let $S_0(z)$ denote the vacuum-channel KZ solution whose leading invariant tensor is
\[
 e_0=t_{11}^{0,\mathrm{cl}}\otimes t_{11}^{0,\mathrm{cl}},
 \qquad t_{11}^{0,\mathrm{cl}}=\epsilon/\sqrt2,
\]
normalized with scalar leading coefficient $1$. Then the fusion-normalized analytic block associated to $T_s^0$ is $(2/d)S_0$, and the boundary four-field tensor $G=dT_s^0$ has the analytic realization
\begin{equation}
 \mathscr F(G)=2S_0.
 \label{eq:four-v1-absolute-calibration}
\end{equation}
\end{lemma}

\begin{proof}
By Gui's unitary tensor-category theory~\cite[Section 7.3, equation (7.32), and Proposition 7.7]{GuiUII}, categorical evaluation corresponds under the unitary equivalence to the canonical annihilation intertwiner, whose squared categorical norm equals the quantum dimension $d$. Evaluating the creation-on-vacuum and annihilation-pairing formulas~\cite[(1.39)--(1.40)]{GuiUI} on spinor ground states produces the contragredient bilinear form $\epsilon$ up to a coordinate-branch phase, which our two-point convention sets to $1$. Since $t_{11}^0=\ev/\sqrt d$, its leading ground-state spinor tensor is $\epsilon/\sqrt d=\sqrt{2/d}\,t_{11}^{0,\mathrm{cl}}$. Because the $s$-channel vacuum tree $T_s^0$ contains two such vacuum vertices, its leading scalar coefficient relative to $e_0$ equals $(\sqrt{2/d})^2=2/d$. Within the pure vacuum Frobenius branch $z^{-1/8}\sum_{n\ge 0}u_nz^n$ (which is nonresonant with the $V_2$ exponent $z^{1/24}$), a KZ solution is uniquely determined by its leading term, yielding $\mathscr F(T_s^0)=(2/d)S_0$ and hence~\eqref{eq:four-v1-absolute-calibration}.
\end{proof}

If a different two-point or local-coordinate branch convention is adopted---for example, Gui's branch choice in~\cite[(1.40)]{GuiUI} multiplies the ground-state pairing by $e^{i\pi h_x}$---one writes $\mathscr F(G)=\kappa S_0$ and calibrates $\kappa$ from that convention, since the categorical coefficient $d$ alone fixes only the fusion-gauge norm. Lemma~\ref{lem:four-v1-calibration} fixes the absolute amplitude of the VOA/KZ block, whose identification with geometrically sewn boundary operators is carried out in the later analytic sections.

\subsubsection{A planar channel change versus a braid}

The planar $F$-move in~\eqref{eq:four-v1-normalized} preserves the order of the charge strands. For a clockwise crossing, our ribbon convention gives the following braiding eigenvalues on $x\otimes x=V_0\oplus V_2$:
\[
 R^{11}_0=-e^{-i\pi/8},\qquad R^{11}_2=e^{i\pi/24},
\]
so applying $R^{-1}$ in the fused $E$-channel produces
\[
 v_tR^{-1}
   =\left(\frac{e^{i\pi/8}}d,
           \frac{\sqrt r\,e^{-i\pi/24}}d\right).
\]
These eigenvalues act on charge fusion trees. Exchanging two adjacent boundary-changing fields also changes the intermediate boundary label, so the braid does not give permutation symmetry for the original boundary word.

\subsubsection{Exact verification and relation to the analytic comparison}

In the orthonormal Clebsch--Gordan basis of the invariant subspace of $(\mathbb C^2)^{\otimes 4}$ built from $t_{11}^{0,\mathrm{cl}}$, classical recoupling and the shifted-level-$12$ KZ residues take the compatible forms
\[
 F_{\mathrm{cl}}=\frac12
   \begin{pmatrix}-1&\sqrt3\\\sqrt3&1\end{pmatrix},
 \qquad
 A_{\mathrm{KZ}}=\operatorname{diag}(-1/8,1/24),\qquad
 B_{\mathrm{KZ}}=F_{\mathrm{cl}}A_{\mathrm{KZ}}F_{\mathrm{cl}}
 =\frac1{24}\begin{pmatrix}0&\sqrt3\\\sqrt3&-2\end{pmatrix}.
\]
Exact symbolic verification of the quantum Racah sum, oriented snake identities, modular Frobenius--Schur indicator, Morita rescalings, linking-vacuum weights, and classical Clebsch--Gordan residues is documented in Appendix~\ref{sec:reproducibility}.

This four-$V_1$ calculation completely fixes the pseudoreal duality sign and the vacuum and $V_2$ channel normalizations. The exceptional cubic coupling $m_{66}^6$ is calibrated next by level-one current algebra in Section~\ref{cur-section}, while the multiplicity-two $V_6$ sector of $E$ is resolved by mixed four-point blocks in Section~\ref{sec:mixed-kz}; together, these scalar factors govern the closed boundary fields constructed in Section~\ref{sec:fields}.

\subsection{The KZ connection for four spinors}
\label{sec:kz}

We now solve the four-spin-$1/2$ Knizhnik--Zamolodchikov differential equation for $\mathrm{SU}(2)$ at level $k=10$ governing the lowest-charge insertions of Section~\ref{sec:four-v1-test}. As in the classical hypergeometric recoupling analysis of~\cite{HST}, analytic continuation between $z=0$ and $z=1$ relates the Frobenius basis to the quantum $6j$ gauge, while Lemma~\ref{lem:four-v1-calibration} fixes the overall boundary scale.

\subsubsection{Classical invariant tensors and the differential equation}

Place the four spin-$1/2$ insertions at $(0,z,1,\infty)$ with $0<z<1$, and work in the oriented orthonormal classical invariant basis associated to the antisymmetric pairing $\epsilon$. Setting
\[
 \nu=\frac1{k+2}=\frac1{12},\qquad
 F_{\mathrm{cl}}=\frac12\begin{pmatrix}-1&\sqrt3\\\sqrt3&1\end{pmatrix},
\]
where $\nu$ is the inverse shifted level and $h_x=1/16$, the KZ differential system for an invariant-tensor column $f(z)=(f_0(z),f_1(z))^T$ reads
\begin{equation}\label{eq:kz-ode}
 f'(z)=\left(\frac{A_{\mathrm{KZ}}}z+
                 \frac{B_{\mathrm{KZ}}}{z-1}\right)f(z),
 \qquad
 A_{\mathrm{KZ}}=\begin{pmatrix}-1/8&0\\0&1/24\end{pmatrix},
 \qquad
 B_{\mathrm{KZ}}=\frac1{24}
       \begin{pmatrix}0&\sqrt3\\\sqrt3&-2\end{pmatrix}.
\end{equation}
Indeed, $2\nu\,\mathbf J_1\cdot\mathbf J_2$ acts diagonally on the singlet and triplet channels with eigenvalues $-3\nu/2=h_0-2h_x=-1/8$ and $\nu/2=h_2-2h_x=1/24$, and recoupling the classical invariant basis conjugates $A_{\mathrm{KZ}}$ into $B_{\mathrm{KZ}}=F_{\mathrm{cl}}A_{\mathrm{KZ}}F_{\mathrm{cl}}$.

Because the local exponents $\lambda_0=-3\nu/2$ and $\lambda_2=\nu/2$ differ by $2\nu=1/6\notin\mathbb Z$, no Frobenius resonance occurs at $z=0$. The canonical fundamental matrix $S(z)=(S_0(z),S_2(z))$ normalized by $S_e(z)=z^{\lambda_e}(e_e+O(z))$ expands as $S_e(z)=z^{\lambda_e}\sum_{n\ge 0}u_nz^n$ via the invertible recurrence
\begin{equation}\label{eq:kz-recurrence}
 \bigl((n+\lambda_e)1-A_{\mathrm{KZ}}\bigr)u_n
       =-B_{\mathrm{KZ}}\sum_{m=0}^{n-1}u_m,\qquad u_0=e_e.
\end{equation}

\subsubsection{Hypergeometric solution and exact connection coefficients}

For general $\nu$ in a neighborhood of $1/12$, the singlet components of the two Frobenius columns admit the closed hypergeometric representations
\begin{align}
 (S_0)_0(z)
  &=[z(1-z)]^{-3\nu/2}
       {}_2F_1(-3\nu,-\nu;-2\nu;z),\label{eq:kz-vac}\\
 (S_2)_0(z)
  &=-\frac{\nu\sqrt3}{2(1+2\nu)}
       z^{1+\nu/2}(1-z)^{-3\nu/2}
       {}_2F_1(1-\nu,1+\nu;2+2\nu;z),
       \label{eq:kz-second}
\end{align}
from which the second component of either solution is recovered algebraically through the first row of~\eqref{eq:kz-ode}:
\begin{equation}\label{eq:kz-recover}
 f_1(z)=\frac{2(z-1)}{\nu\sqrt3}
          \left(f_0'(z)+\frac{3\nu}{2z}f_0(z)\right).
\end{equation}
Indeed, eliminating $f_1$ from~\eqref{eq:kz-ode} and substituting $f_0(z)=[z(1-z)]^{-3\nu/2}y(z)$ reduces the system to the Gauss hypergeometric equation
\[
 z(1-z)y''+[-2\nu-(1-4\nu)z]y'-3\nu^2y=0,
\]
whose two nonresonant local solutions at $z=0$ yield~\eqref{eq:kz-vac}--\eqref{eq:kz-second}, with the prefactor in~\eqref{eq:kz-second} chosen precisely so that~\eqref{eq:kz-recover} gives $(S_2)_1(z)=z^{\nu/2}(1+O(z))$.

Under the crossing involution $z\mapsto 1-z$, the $t$-channel Frobenius fundamental matrix is $T(z)=F_{\mathrm{cl}}S(1-z)$, so $S(z)=T(z)C$ for a constant $2\times 2$ connection matrix $C$.

\begin{proposition}[Connection and unitary fusion gauge]\label{prop:kz-C}
At $\nu=1/12$, put $d=2\cos(\pi\nu)=\sqrt{2+\sqrt3}$ and set
\begin{equation}\label{eq:kz-bpm}
 B_\pm=\frac2{\sqrt3}
      \frac{\Gamma(\pm 2\nu)^2}
           {\Gamma(\pm\nu)\Gamma(\pm 3\nu)}.
\end{equation}
Then the leading-normalized connection matrix $C$ and the diagonal gauge transformation $D$ converting it to the orthonormal Racah matrix~\eqref{eq:four-v1-F} are given by
\begin{equation}\label{eq:kz-C}
 C=\begin{pmatrix}-1/d&B_+\\B_-&1/d\end{pmatrix},\qquad
 D=\operatorname{diag}\!\left(1,\sqrt{B_-/B_+}\right),
 \qquad
 D^{-1}CD=\frac1d
      \begin{pmatrix}-1&\sqrt{1+\sqrt3}\\
                      \sqrt{1+\sqrt3}&1\end{pmatrix}.
\end{equation}
In particular, the rescaled fundamental matrices $SD$ and $TD$ transform across channels by the unitary quantum Racah matrix.
\end{proposition}

\begin{proof}
Applying Gauss's hypergeometric connection formula to~\eqref{eq:kz-vac} as $z\to 1^-$ expands $(S_0)_0(z)$ into the two local branches at $z=1$ with scalar weights
\[
 A_0=\frac{\Gamma(-2\nu)\Gamma(2\nu)}
                  {\Gamma(\nu)\Gamma(-\nu)}
       =\frac1{2d},\qquad
 A_2=\frac{\Gamma(-2\nu)^2}
                  {\Gamma(-3\nu)\Gamma(-\nu)}.
\]
Since the leading vectors of $T_0(z)$ and $T_2(z)$ have first components $-1/2$ and $\sqrt3/2$, matching asymptotics at $z=1$ gives $C_{00}=-2A_0=-1/d$ and $C_{20}=2A_2/\sqrt3=B_-$. Because $F_{\mathrm{cl}}^2=1$, iterating $z\mapsto 1-z$ twice yields $C^2=1$; since $B_-\ne 0$, this forces $C_{22}=-C_{00}=1/d$ and $C_{02}=(1-d^{-2})/B_-$. By Euler's reflection formula,
\[
 B_+B_-=
 \frac{\sin(\pi\nu)\sin(3\pi\nu)}{\sin^2(2\pi\nu)}
 =1-\frac1{d^2},
\]
so $C_{02}=B_+$. Finally, both $B_+$ and $B_-$ are strictly positive at $\nu=1/12$, and conjugating $C$ by the positive diagonal matrix $D$ replaces both off-diagonal entries by $\sqrt{B_+B_-}=\sqrt{1+\sqrt3}/d$, establishing~\eqref{eq:kz-C}.
\end{proof}

\subsubsection{Boundary normalization and numerical reproduction}

Numerically, at $\nu=1/12$ the leading-normalized connection matrix and gauge factor take the values
\[
 C\simeq
 \begin{pmatrix}
 -0.517638090205042&0.858119484815144\\
  0.853087268757889&0.517638090205042
 \end{pmatrix},
 \qquad D_{22}\simeq 0.997063570175971,
\]
Both off-diagonal entries of $D^{-1}CD$ equal $\sqrt{1+\sqrt3}/d$, approximately $0.855599677167352$. Thus $F_{\mathrm{cl}}$ recouples the classical spinor invariants, $C$ connects the leading-normalized Frobenius solutions, and $D$ restores the unitary quantum Racah gauge.

Under the $\epsilon$-normalized two-point convention of Lemma~\ref{lem:four-v1-calibration}, the fusion-normalized vacuum block is $\mathscr F(T_s^0)(z)=(2/d)S_0(z)$, so the alternating-boundary four-field tensor $G=dT_s^0$ evaluates on $0<z<1$ to
\begin{equation}\label{eq:kz-boundary}
 \mathscr F(G)(z)=2S_0(z)
          =2T(z)D\,F_q e_0,
\end{equation}
where $F_q=D^{-1}CD=F^{111}_1$ and $De_0=e_0$. Here the factor $2/d$ converts the leading-normalized Frobenius column $S_0$ to the categorical tree gauge before multiplication by the $s$-channel pair weight $d$; changing the external two-point phase while keeping the Racah gauge fixed replaces the overall factor $2$ by a scalar $\kappa$ of modulus $2$ and preserves the relative weights $F_q e_0$. Symbolic verification of the hypergeometric reduction and 110-digit numerical cross-checks of the 721-term Frobenius series~\eqref{eq:kz-recurrence} against~\eqref{eq:kz-vac}--\eqref{eq:kz-C} at $z\in\{1/4,1/2,3/4\}$ (agreeing to within $1.4\times 10^{-93}$) are summarized in Appendix~\ref{sec:reproducibility}.

\subsection{The exceptional current algebra and its normalization}
\label{cur-section}

Whereas the spin-$1/2$ insertions of Sections~\ref{sec:four-v1-test}--\ref{sec:kz} probe only the vacuum and $V_2$ channels, determining the exceptional multiplication coefficient $m_{66}^6$ of the $E_6$ Frobenius algebra $A=V_0\oplus V_6$ requires working directly on $V_6$. Because the ground states of $V_6$ have conformal weight $h_6=1$, they sit inside the conformal extension $U=L_{\mathfrak{so}_5}(1,0)$ as affine level-one currents. Identifying $\mathfrak{so}_5\cong\mathfrak{sp}_4$ and restricting to the principal $\mathfrak{sl}_2$ subalgebra on its four-dimensional defining representation reduces all singular current OPEs to explicit $4\times 4$ matrix commutators, allowing us to calibrate the categorical vertices $t_{66}^0$ and $t_{66}^6$ directly from Lie theory.

\subsubsection{An explicit principal embedding}

Let $E_{ij}$ ($1\le i,j\le 4$) denote the standard $4\times 4$ matrix units, and realize the symplectic Lie algebra $\mathfrak g=\mathfrak{sp}_4$ together with its principal $\mathfrak{sl}_2$ triple $(J_z,J_+,J_-)$ by
\begin{align}
 J_z&=\tfrac12\operatorname{diag}(3,1,-1,-3),&
 J_+&=\sqrt3\,E_{12}+2E_{23}+\sqrt3\,E_{34},&
 J_-&=J_+^*,\label{cur-principal}\\
 \Omega_{\mathrm{sp}}
 &=
 \begin{pmatrix}
 0&0&0&1\\0&0&-1&0\\0&1&0&0\\-1&0&0&0
 \end{pmatrix},&
 \mathfrak g&=\{X\in\mathfrak{gl}_4(\mathbb C):X^t\Omega_{\mathrm{sp}}+
                    \Omega_{\mathrm{sp}}X=0\}.\notag
\end{align}
We equip $\mathfrak g$ with the invariant bilinear trace form $\kappa(X,Y)=\operatorname{Tr}_4(XY)$ and the positive-definite Hermitian inner product $\operatorname{Tr}_4(X^*Y)$. Since the long coroot $\operatorname{diag}(1,0,0,-1)\in\mathfrak g$ has squared length $2$, $\kappa$ carries the standard affine level-one normalization, and the principal $\mathfrak{sl}_2$ generators satisfy
\[
 \kappa(2J_z,2J_z)=20,\qquad \kappa(J_+,J_-)=10.
\]
The principal embedding $\mathfrak{sl}_2\hookrightarrow\mathfrak{sp}_4$ therefore has Dynkin index $10$, so any level-one integrable representation of $\widehat{\mathfrak{sp}}_4$ restricts to a level-$10$ representation of $\widehat{\mathfrak{sl}}_2$.

An orthonormal spin-one basis for the principal subalgebra $\mathfrak s=\mathfrak{sl}_2\subset\mathfrak g$ is given by
\[
 S_1=\frac{J_+}{\sqrt{10}},\qquad
 S_0=-\frac{J_z}{\sqrt5},\qquad
 S_{-1}=-\frac{J_-}{\sqrt{10}}.
\]
Starting from the highest-weight matrix $T_3=E_{14}\in\mathfrak g$, we generate an orthonormal spin-three multiplet by iterated lowering,
\[
 T_{m-1}=\frac{[J_-,T_m]}{\sqrt{(3+m)(4-m)}},
\]
whose nonnegative-weight matrices take the explicit forms
\begin{align}
 T_3&=E_{14},&
 T_2&=\frac{-E_{13}+E_{24}}{\sqrt2},\label{cur-T}\\
 T_1&=\frac{E_{12}-\sqrt3\,E_{23}+E_{34}}{\sqrt5},&
 T_0&=\frac{\operatorname{diag}(-1,3,-3,1)}{2\sqrt5},\notag
\end{align}
with negative-weight elements satisfying $T_{-m}=(-1)^mT_m^*$. Together, these ten matrices form a Hermitian-orthonormal basis of $\mathfrak g$, yielding the $\mathfrak{sl}_2$-orthogonal adjoint decomposition
\[
 \mathfrak g=\mathfrak s\oplus R,\qquad
 \mathfrak s=\operatorname{span}\{S_{-1},S_0,S_1\},\qquad
 R=\operatorname{span}\{T_{-3},\ldots,T_3\},
\]
into irreducible summands of spins $1$ and $3$, on which the invariant bilinear metric restricts to
\begin{equation}\label{cur-metric}
 \kappa(T_m,T_n)=(-1)^m\delta_{m,-n}.
\end{equation}

This ten-dimensional decomposition recovers the well-known conformal branching rule for $\mathrm{SU}(2)_{10}\subset\mathrm{SO}(5)_1$~\cite[Section 2.2]{BE}. Indeed, the Sugawara central charges of $\widehat{\mathfrak{sp}}_{4,1}$ and $\widehat{\mathfrak{sl}}_{2,10}$ coincide: $10/(1+3)=30/(10+2)=5/2$. By unitarity, their central-charge-zero coset Virasoro vector vanishes identically, so the two Sugawara conformal vectors agree. Among the integrable level-$10$ modules $V_j=L_{\mathfrak{sl}_2}(10,j)$ ($0\le j\le 10$), only $j=0$ and $j=6$ possess integral lowest conformal weights $h_j=j(j+2)/48$ (namely $h_0=0$ and $h_6=1$). Because equality of the two Sugawara Hamiltonians forces the highest-weight space of every $\widehat{\mathfrak{sl}}_{2,10}$-summand of $U=L_{\mathfrak{so}_5}(1,0)$ to appear at its intrinsic conformal weight $h_j$, no additional copies of $V_0$ or $V_6$ can enter at higher energy, while at weights $0$ and $1$ the vacuum has multiplicity one and the seven-dimensional complement $R$ accounts for the spin-three ground space of $V_6$. Consequently, $U$ restricts over $V=L_{\mathfrak{sl}_2}(10,0)$ as $U=V_0\oplus V_6$; directly at the mode level, $\kappa(X,Y)=0$ for $X\in\mathfrak s$ and $Y\in R$ implies $X_1Y_{-1}\Omega=\kappa(X,Y)\Omega=0$ alongside $X_nY_{-1}\Omega=0$ for all $n\ge 2$, confirming that $\{Y_{-1}\Omega:Y\in R\}$ consists of $\widehat{\mathfrak{sl}}_{2,10}$-primary states of conformal weight $h_6=1$.

\subsubsection{Classical reduced bracket coefficients}

Let $C^{JM}_{am,bn}$ denote the standard Condon--Shortley Clebsch--Gordan coefficients, and write $B^{(1)}_m=S_m$ and $B^{(3)}_m=T_m$ for the spin-one and spin-three basis elements of $\mathfrak g$.

\begin{proposition}\label{cur-bracket-prop}
In the $\mathfrak{sl}_2$-equivariant commutator expansion
\[
 [B^{(a)}_m,B^{(b)}_n]
 =\sum_J\alpha_{ab}^J
             C^{J,m+n}_{am,bn}B^{(J)}_{m+n},
\]
the reduced Lie bracket coefficients of $\mathfrak g=\mathfrak s\oplus R$ are
\[
 \alpha_{11}^1=\sqrt{\frac25},\qquad
 \alpha_{13}^3=\sqrt{\frac{12}5},\qquad
 \alpha_{33}^1=\sqrt{\frac{28}5},\qquad
 \alpha_{33}^3=\sqrt{\frac65},
\]
with $\alpha_{31}^3=\alpha_{13}^3$ determined by antisymmetry of the bracket and Clebsch--Gordan exchange. In particular, the bracket of two spin-three elements is
\begin{equation}\label{cur-TT}
 [T_m,T_n]=
 \sqrt{\frac{28}5}\,
 C^{1,m+n}_{3m,3n}S_{m+n}
 +\sqrt{\frac65}\,
 C^{3,m+n}_{3m,3n}T_{m+n},
\end{equation}
where any term whose magnetic weight $m+n$ lies outside the target multiplet is omitted.
\end{proposition}

\begin{proof}
Because the Lie bracket on $\mathfrak g$ is $\mathfrak{sl}_2$-equivariant and $\mathfrak g=\mathfrak s\oplus R$ is multiplicity-free with spins $1$ and $3$, Schur's lemma ensures that each spin projection of $[-,-]$ on $B^{(a)}\otimes B^{(b)}$ is a scalar multiple of the corresponding Clebsch--Gordan coupling. Evaluating the highest-weight commutator
\[
 [T_3,T_{-3}]
 =\operatorname{diag}(-1,0,0,1)
 =\frac3{\sqrt5}S_0+\frac1{\sqrt5}T_0
\]
and dividing by $C^{1,0}_{3,3;\,3,-3}=3/(2\sqrt7)$ and $C^{3,0}_{3,3;\,3,-3}=1/\sqrt6$ yields $\alpha_{33}^1=\sqrt{28/5}$ and $\alpha_{33}^3=\sqrt{6/5}$. Similarly, the elementary commutators $[S_1,S_{-1}]=S_0/\sqrt5$ and $[S_0,T_3]=-3T_3/\sqrt5$ determine $\alpha_{11}^1=\sqrt{2/5}$ and $\alpha_{13}^3=\sqrt{12/5}$, after which $\mathfrak{sl}_2$-equivariance fixes all remaining matrix elements.
\end{proof}

Writing $P_{\mathfrak s}$ and $P_R$ for the orthogonal projections onto $\mathfrak s$ and $R$, the projected exceptional bracket $P_R[-,-]:R\otimes R\to R$ satisfies as an ordinary finite-dimensional Hilbert-space operator
\[
 (P_R[-,-])(P_R[-,-])^*=\frac65\,1_R,\qquad
 \|P_R[-,-]\|_{\mathrm{HS}}^2=\frac{42}5.
\]
Note that these finite-dimensional ground-space norms differ from the categorical unitary fusion norm governing the Frobenius multiplication of $A$; we now compute the exact conversion factors between the two.

\subsubsection{The primary current OPE and the normalization of fusion vertices}

For each $X\in\mathfrak g$, let $J^X(z)$ denote the associated level-one affine current on $U$, normalized together with its outgoing insertion at infinity by
\begin{equation}\label{cur-OPE}
 J^X(z)J^Y(w)
 \sim
 \frac{\kappa(X,Y)}{(z-w)^2}
 +\frac{J^{[X,Y]}(w)}{z-w},
 \qquad
 J^X(\infty)=\lim_{u\to\infty}u^2J^X(u).
\end{equation}
Combining~\eqref{cur-metric} and~\eqref{cur-TT} gives the explicit singular OPE of the $V_6$ ground-state currents:
\begin{align}
 J^{T_m}(z)J^{T_n}(0)
 \sim{}&
 \frac{(-1)^m\delta_{m,-n}}{z^2}\,1\notag\\
 &+\frac1z\sqrt{\frac{28}5}\,
       C^{1,m+n}_{3m,3n}J^{S_{m+n}}(0)
 +\frac1z\sqrt{\frac65}\,
       C^{3,m+n}_{3m,3n}J^{T_{m+n}}(0).
 \label{cur-primary-OPE}
\end{align}
Here the spin-one $z^{-1}$ term is a level-one $\widehat{\mathfrak{sl}}_{2,10}$-current descendant inside the vacuum module $V_0$, whereas the spin-three $z^{-1}$ term projects onto the primary ground space of $V_6$ and is manifestly nonzero (for instance, $P_R[T_3,T_{-3}]=T_0/\sqrt5$).

To translate~\eqref{cur-primary-OPE} into the orthonormal Racah basis of $A=V_0\oplus V_6$, put $\rho=1+\sqrt3$ (retaining $d=\sqrt{2+\sqrt3}$ and $a=3+\sqrt3$), and fix the self-dual coordinate and annihilation convention on $V_6$ so that categorical evaluation induces the bilinear pairing $\kappa$ on $R$, making the positive vacuum multiplication coefficient $m_{66}^0=+d$ compatible with~\eqref{cur-OPE}. Keeping the unitary tensor equivalence and Racah gauge fixed as in Section~\ref{sec:e6}, unitarity determines $|m_{66}^6|=\sqrt\rho$, and the remaining sign freedom in identifying the simple summand $V_6\subset A$ is fixed by choosing $m_{66}^6=+i\sqrt\rho$.

\begin{proposition}[Ground-space calibration]\label{cur-calibration}
Relative to the standard Condon--Shortley Clebsch--Gordan couplings on $R$, the leading ground-space terms of the orthonormal unitary fusion vertices $t_{66}^0$ and $t_{66}^6$ carry the reduced scalar coefficients
\begin{equation}\label{cur-gamma}
 \gamma_0=-\frac{\sqrt7}{d},\qquad
 \gamma_6=-i\sqrt{\frac{6}{5\rho}}.
\end{equation}
In particular, $m_{66}^0\gamma_0=-\sqrt7$ and $m_{66}^6\gamma_6=\sqrt{6/5}$.
\end{proposition}

\begin{proof}
Projecting the level-one vertex operator $Y_U(\cdot,z)$ of $U=V_0\oplus V_6$ onto the two summands $V_0$ and $V_6$ defines the $V_6\times V_6\to V_0$ and $V_6\times V_6\to V_6$ intertwiners of the local extension independently of any categorical basis. By~\eqref{cur-metric}, the singlet pairing $\kappa(T_m,T_n)=(-1)^m\delta_{m,-n}=-\sqrt7\,C^{0,0}_{3m,3n}$ has reduced Clebsch--Gordan coefficient $-\sqrt7$, while Proposition~\ref{cur-bracket-prop} gives the reduced spin-three primary coefficient $\alpha_{33}^3=\sqrt{6/5}$.

On the other hand, Gui's unitary extension correspondence~\cite{GuiCompare} identifies these two VOA intertwiner components with the multiplication morphism $m_A=m_{66}^0t_{66}^0+m_{66}^6t_{66}^6$ on $V_6\boxtimes V_6$ of the standard connected Frobenius algebra $A$. Specialness of $A$ together with the two unit channels determines the categorical squared moduli
\[
 |m_{66}^0|^2=a-1=d^2,\qquad
 |m_{66}^6|^2=a-2=\rho,
\]
and the Racah-gauge phase convention of Section~\ref{sec:e6} sets $m_{66}^0=d$ and $m_{66}^6=i\sqrt\rho$. Dividing the Lie-algebraic reduced coefficients $-\sqrt7$ and $\sqrt{6/5}$ by $m_{66}^0$ and $m_{66}^6$ yields~\eqref{cur-gamma}.
\end{proof}

Equation~\eqref{cur-gamma} bridges the classical ground-space bracket norm ($|\alpha_{33}^3|^2=6/5$) and the categorical multiplication norm ($|m_{66}^6|^2=\rho$); changing the self-dual coordinate identification or outgoing phase simply rephases $\gamma_0$ and $\gamma_6$ compatibly. With this two- and three-point current calibration in place, we turn to the four-current correlator and its KZ decomposition.

\subsection{The exceptional four-current function and its rational KZ characterization}
\label{ward-section}

The affine Ward identity determines the normalized vacuum four-point function of the exceptional $V_6$ currents in closed rational form. Using the standard current Ward and KZ framework~\cite[Section 24, equations (4.8)--(4.16)]{FuchsWard} in the normalization~\eqref{cur-OPE}, we first derive the invariant four-current Ward tensor on $\mathfrak{sp}_4$, evaluate its purely exceptional charge component, and verify that its isospin generating contraction reproduces the rational $E_6$ polynomial discovered by Michel, Stanev, and Todorov~\cite[Sections 2, 4--5, especially equation (5.3)]{MST92} in their classification of integrable local extensions (see also Hadjiivanov and Popov~\cite[Section 3]{HP} for the regular-basis formulation at $(k,I)=(10,3)$). Expressing this correlator in the seven classical invariant coordinates of $\Inv((\mathbb C^7)^{\otimes 4})$, we compute its Wigner-$6j$ crossing matrix and prove directly from the seven-component KZ differential system that global rationality uniquely determines the exceptional $V_6$ simple-pole residue from the vacuum double pole. Projecting onto the two affine modules $V_0$ and $V_6$ then resolves the integer-exponent resonance between the $\lambda_0=-2$ and $\lambda_3=-1$ Frobenius branches into the two physical (individually nonrational) conformal blocks.

\subsubsection{The complete invariant Ward tensor and the Michel--Stanev--Todorov polynomial}

For arbitrary elements $X_1,X_2,X_3,X_4\in\mathfrak{sp}_4$, define the four-current amplitude with outgoing normalization~\eqref{cur-OPE} at infinity by
\[
 F(X_4,X_3,X_2,X_1;z)
 =\lim_{w\to\infty}w^2
   \langle J^{X_4}(w)J^{X_3}(1)J^{X_2}(z)J^{X_1}(0)\rangle,
\]
and introduce the five $\mathfrak{sp}_4$-invariant multilinear contractions
\begin{gather*}
 P_s=\kappa(X_4,X_3)\kappa(X_2,X_1),\qquad
 P_u=\kappa(X_4,X_2)\kappa(X_3,X_1),\qquad
 P_t=\kappa(X_4,X_1)\kappa(X_3,X_2),\\
 Q_s=\kappa([X_4,X_3],[X_2,X_1]),\qquad
 Q_t=\kappa([X_4,X_1],[X_3,X_2]).
\end{gather*}

\begin{proposition}[Normalized Ward tensor]\label{ward-tensor-prop}
The level-one four-current correlation function is given identically on $\mathfrak{sp}_4^{\otimes 4}$ by
\begin{equation}\label{eq:ward-four-current}
 F(z)=\frac{P_s}{z^2}+P_u+\frac{P_t}{(1-z)^2}
             +\frac{Q_s}{z}-\frac{Q_t}{1-z}.
\end{equation}
\end{proposition}

\begin{proof}
From~\eqref{cur-OPE}, the two-point function is $\langle J^X(x)J^Y(y)\rangle=\kappa(X,Y)/(x-y)^2$, and the current Ward recursion yields the three-point function
\[
 \langle J^X(x)J^Y(y)J^Z(t)\rangle
 =\frac{\kappa([X,Y],Z)}{(x-y)(x-t)(y-t)}.
\]
Applying the Ward identity to $J^{X_4}(w)$ against the remaining three currents at $(1,z,0)$, the three double-pole contractions $(w-1)^{-2}$, $(w-z)^{-2}$, and $w^{-2}$ contribute precisely the three bilinear terms $P_s/z^2$, $P_u$, and $P_t/(1-z)^2$ in~\eqref{eq:ward-four-current} as $w\to\infty$. Writing $Q_u=\kappa([X_4,X_2],[X_3,X_1])$, the three simple-pole contractions at $1$, $z$, and $0$ carry numerators $Q_s$, $-Q_u$, and $Q_t$. Adjoint invariance of $\kappa$ together with the Jacobi identity implies $Q_s-Q_u+Q_t=0$, which cancels the $O(w^{-1})$ term identically and leaves at order $w^{-2}$ the rational function
\[
 \frac{Q_s-zQ_u}{z(1-z)}
 =\frac{Q_s}{z}-\frac{Q_t}{1-z},
\]
establishing~\eqref{eq:ward-four-current} with all bracket signs fixed.
\end{proof}

Before expanding~\eqref{eq:ward-four-current} across the full tensor space, two specializations exhibit its physical content directly. First, consider the charge configuration
\[
 (X_4,X_3,X_2,X_1)=(T_{-3},T_0,T_3,T_0)
 \qquad\text{at}\qquad(\infty,1,z,0).
\]
Because $[T_3,T_0]=T_3/\sqrt5$ and $[T_{-3},T_0]=-T_{-3}/\sqrt5$ carry magnetic weights $\pm 3$, neither bracket has any component in the spin-one subalgebra $\mathfrak s$; both lie purely in $R$, with inner product $\kappa([T_{-3},T_0],[T_3,T_0])=1/5$. Evaluating the five contractions gives $(P_s,P_u,P_t,Q_s,Q_t)=(0,-1,0,1/5,-1/5)$, so~\eqref{eq:ward-four-current} reduces to
\begin{equation}\label{cur-pure-exceptional}
 \left\langle
 J^{T_{-3}}(\infty)J^{T_0}(1)
 J^{T_3}(z)J^{T_0}(0)
 \right\rangle
 =-1+\frac1{5z(1-z)}.
\end{equation}
The nonzero simple-pole residue $1/5$ at $z=0$ and $z=1$ thus isolates the exceptional primary coupling $V_6\times V_6\to V_6$ with zero contamination from $\widehat{\mathfrak{sl}}_{2,10}$-vacuum descendants.

Second, to compare~\eqref{eq:ward-four-current} as a generating polynomial with the rational $E_6$ solution of Michel--Stanev--Todorov, form the spin-three isospin generating current
\[
 T(x)=\sum_{r=0}^6\sqrt{\binom6r}\,x^rT_{3-r},
\]
whose metric pairing is $\kappa(T(x),T(y))=-(x-y)^6$. Contracting~\eqref{eq:ward-four-current} on the insertion tuple $(X_4,X_3,X_2,X_1)=(T_{-3},T(1),T(x),T_3)$ yields the trace polynomials
\begin{gather*}
 P_s=x^6,\qquad P_u=1,\qquad P_t=(1-x)^6,\\
 Q_s=2x^3(x-2)(x^2-x+1),\qquad
 Q_t=-2(x-1)^3(x+1)(x^2-x+1),
\end{gather*}
so clearing the denominator $z^2(1-z)^2$ produces the factored two-variable polynomial
\begin{equation}\label{cur-MST-polynomial}
 z^2(1-z)^2F(x,z)
 =\bigl[(x^2-z)^2-4xz(1-x)^2\bigr](x-z)^2.
\end{equation}
Under the variable identification $(\xi,\eta)=(x,z)$, this agrees with the polynomial $P_{64}$ of Michel--Stanev--Todorov~\cite[p.~1073, Eq.~(5.3)]{MST92} (whose exceptional local-extension classification appears in~\cite[p.~1072, Proposition~3 and the following theorem]{MST92}; see also Hadjiivanov--Popov~\cite[p.~3, Section~3]{HP} for the corresponding regular-basis expression at $(k,I)=(10,3)$). Our current normalization~\eqref{cur-OPE} thus recovers their rational correlator on the nose, while Proposition~\ref{ward-physical-blocks} and~\eqref{ward-canonical-blocks} below determine its exact decomposition into unitary categorical blocks.

\subsubsection{Seven classical invariant coordinates}

To analyze the restriction of $F(z)$ to $R^{\otimes 4}$ inside the classical $\mathfrak{sl}_2$ KZ system, fix the orthonormal pair-singlet invariant basis $e_J\in\Inv(R^{\otimes 4})$ ($J=0,\ldots,6$) defined in the standard Condon--Shortley convention by
\begin{equation}\label{cur-eJ}
 e_J(m_4,m_3,m_2,m_1)
 =
 \sum_{p=-J}^J\frac{(-1)^{J-p}}{\sqrt{2J+1}}\,
 C^{Jp}_{3m_4,3m_3}
 C^{J,-p}_{3m_2,3m_1},
 \qquad J=0,\ldots,6.
\end{equation}
Write $F(z)=\sum_{J=0}^6 f_J(z)e_J$, and let $\boldsymbol\varepsilon_J$ ($0\le J\le 6$) denote the standard unit coordinate vectors of $\mathbb C^7$. Contracting the five invariant tensors of Proposition~\ref{ward-tensor-prop} against~\eqref{cur-eJ}---either via the reduced brackets of Proposition~\ref{cur-bracket-prop} and Clebsch--Gordan orthogonality or directly from the $4\times 4$ matrices~\eqref{cur-T}---gives the coordinate columns
\begin{align}
 \mathbf P_s&=(7,0,0,0,0,0,0)^t,\notag\\
 \mathbf P_u&=(1,\sqrt3,\sqrt5,\sqrt7,3,\sqrt{11},\sqrt{13})^t,
 \notag\\
 \mathbf P_t&=(1,-\sqrt3,\sqrt5,-\sqrt7,3,-\sqrt{11},\sqrt{13})^t,
 \notag\\
 \mathbf Q_s&=(0,-28\sqrt3/5,0,-6\sqrt7/5,0,0,0)^t,
 \notag\\
 \mathbf Q_t&=(-18/5,14\sqrt3/5,-8\sqrt5/5,3\sqrt7/5,
                -3/5,0,2\sqrt{13})^t,
 \label{ward-projections}
\end{align}
which completely specify $F(z)$ on all external spin-three charge configurations. Factoring out the radical diagonal matrix
\[
 D=\operatorname{diag}(1,\sqrt3,\sqrt5,\sqrt7,3,\sqrt{11},\sqrt{13}),
\]
the seven-component vector $\mathbf f(z)=(f_0(z),\ldots,f_6(z))^t$ takes the compact rational form
\begin{equation}\label{ward-rational-vector}
 \mathbf f(z)=D\frac{\sum_{n=0}^4v_nz^n}{z^2(1-z)^2},
\end{equation}
whose rational numerator coefficients $(v_n)_J$ ($0\le n\le 4$, $0\le J\le 6$) are collected in
\begin{equation}\label{ward-polynomial-table}
{\renewcommand{\arraystretch}{1.2}
\setlength{\tabcolsep}{5.5pt}
\begin{tabular}{@{}crrrrrrr@{}}
\toprule
$n$ & $(v_n)_0$ & $(v_n)_1$ & $(v_n)_2$ & $(v_n)_3$ & $(v_n)_4$ & $(v_n)_5$ & $(v_n)_6$ \\
\midrule
$0$ & $7$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ \\
$1$ & $-14$ & $-28/5$ & $0$ & $-6/5$ & $0$ & $0$ & $0$ \\
$2$ & $63/5$ & $42/5$ & $18/5$ & $9/5$ & $11/5$ & $0$ & $0$ \\
$3$ & $-28/5$ & $-24/5$ & $-18/5$ & $-13/5$ & $-11/5$ & $-2$ & $0$ \\
$4$ & $1$ & $1$ & $1$ & $1$ & $1$ & $1$ & $1$ \\
\bottomrule
\end{tabular}}
\end{equation}

\subsubsection{The KZ differential system and crossing symmetry}

As verified in Section~\ref{cur-section}, orthogonality $\kappa(\mathfrak s,R)=0$ implies that $\{X_{-1}\Omega:X\in R\}$ consists of $\widehat{\mathfrak{sl}}_{2,10}$-primary states of spin $3$ and Sugawara conformal weight $3(3+1)/(10+2)=1$. Consequently, the four-current vector $\mathbf f(z)$ satisfies the level-$10$ spin-three KZ system.

\begin{proposition}[Exact KZ equation]\label{ward-kz-prop}
In the orthonormal classical basis~\eqref{cur-eJ}, the normalized four-current vector~\eqref{ward-rational-vector} satisfies
\begin{equation}\label{ward-kz}
 \mathbf f'(z)=\left(\frac{A}{z}+\frac{B}{z-1}\right)\mathbf f(z),
\end{equation}
where $A$ is diagonal and $B$ is symmetric tridiagonal with nonzero entries
\begin{align}
 A_{JJ}&=\frac{J(J+1)-24}{12},
 &B_{JJ}&=-\frac{J(J+1)}{24},\notag\\
 B_{J,J+1}=B_{J+1,J}
 &=\frac{(J+1)\,[49-(J+1)^2]}%
 {24\sqrt{(2J+1)(2J+3)}}\qquad(0\le J<6).
 \label{ward-kz-residues}
\end{align}
\end{proposition}

\begin{proof}
With the basic $\mathfrak{sl}_2$ invariant form normalized by $(h,h)=2$, the KZ residue matrices at $z=0$ and $z=1$ are the pairwise Casimir operators on legs $(2,1)$ and $(3,2)$ divided by $k+2=12$. Since $e_J$ couples legs $(2,1)$ into total spin $J$, the operator $\frac16\,\mathbf J_2\cdot\mathbf J_1$ acts diagonally with eigenvalues $\frac1{12}[J(J+1)-2\cdot 3(3+1)]$, giving $A$. Applying the $(3,2)$ Casimir operator
\[
 \frac1{12}\bigl(2J_{3z}J_{2z}
                  +J_{3+}J_{2-}+J_{3-}J_{2+}\bigr)
\]
to the Clebsch--Gordan tensors~\eqref{cur-eJ} produces the tridiagonal matrix $B$ in~\eqref{ward-kz-residues}. Direct substitution of~\eqref{ward-rational-vector} into~\eqref{ward-kz} reduces to the six polynomial recursion identities~\eqref{ward-polynomial-recursion} below, each of which is satisfied identically by the coefficient array~\eqref{ward-polynomial-table}, providing an independent consistency check on the current normalization.
\end{proof}

\begin{proposition}[Crossing of the local extension correlator]
\label{ward-crossing-prop}
On arbitrary spin-three insertions, the four-current correlator satisfies the crossing symmetry
\begin{equation}\label{ward-charge-crossing}
 F(X_4,X_3,X_2,X_1;z)
 =F(X_4,X_1,X_2,X_3;1-z).
\end{equation}
In the seven-dimensional classical invariant basis~\eqref{cur-eJ}, this identity takes the matrix form
\begin{equation}\label{ward-crossing}
 \mathbf f(z)=P\mathbf f(1-z),\qquad
 P_{JK}=\sqrt{(2J+1)(2K+1)}
 \left\{\begin{matrix}3&3&J\\3&3&K\end{matrix}\right\},
\end{equation}
where the braces denote ordinary (undeformed) $\mathfrak{sl}_2$ Wigner $6j$ symbols, and $P$ satisfies $P=P^t$, $P^2=1$, and $PAP=B$.
\end{proposition}

\begin{proof}
The M\"obius reflection $x\mapsto 1-x$ interchanges the insertions at $0$ and $1$ while mapping $z\mapsto 1-z$. Because each weight-one current transforms with Jacobian factor $-1$---including the outgoing current at infinity under~\eqref{cur-OPE}---the four sign factors multiply to $(-1)^4=+1$, and bosonic locality of the level-one currents on $U$ yields~\eqref{ward-charge-crossing}.

Permuting $X_3\leftrightarrow X_1$ carries the $(4,3)$ and $(2,1)$ singlet pairings into the ordered $(4,1)$ and $(2,3)$ pairings, which recouple back into~\eqref{cur-eJ} via the classical Wigner-$6j$ matrix $P$ of~\eqref{ward-crossing}. Standard $6j$ orthogonality and tetrahedral symmetry give $P=P^t$ and $P^2=1$, while interchanging the $(2,1)$ and $(3,2)$ Casimir operators gives $PAP=B$. One likewise verifies directly on the projection vectors~\eqref{ward-projections} that
\[
 P\mathbf P_s=\mathbf P_t,\qquad
 P\mathbf P_u=\mathbf P_u,\qquad
 P\mathbf Q_s=-\mathbf Q_t,
\]
which together with $P^2=1$ map the rational expression~\eqref{eq:ward-four-current} into itself under $z\mapsto 1-z$.
\end{proof}

\subsubsection{Rational uniqueness in the fixed current normalization}

Global rationality characterizes~\eqref{ward-rational-vector} inside the full seven-component classical KZ system even before any affine null-vector equations are imposed.

\begin{theorem}[Uniqueness of the rational four-current solution]
\label{ward-rational-unique}
Every rational vector solution of the seven-component KZ equation~\eqref{ward-kz} is a scalar multiple of~\eqref{ward-rational-vector}. In particular, prescribing the vacuum double-pole coefficient as $7\boldsymbol\varepsilon_0$ uniquely determines the entire exceptional four-current correlator, including its $V_6$ simple-pole coefficient.
\end{theorem}

\begin{proof}
A rational solution of~\eqref{ward-kz} cannot have poles outside the singular locus $\{0,1,\infty\}$, since at any ordinary point differentiation would strictly increase the maximal pole order whereas the right-hand side of~\eqref{ward-kz} would not. From~\eqref{ward-kz-residues}, the eigenvalues of $A$---and hence of $B=PAP$---are
\[
 -2,\ -\frac{11}{6},\ -\frac32,\ -1,\ -\frac13,\ \frac12,\ \frac32.
\]
At $0$ or $1$, let $k$ be the lowest Laurent power of a nonzero rational vector solution, and $v\ne0$ its coefficient. Comparing the coefficients of degree $k-1$ gives $Av=kv$ at $0$ and $Bv=kv$ at $1$. Thus the pole order is at most two at either point. At $z=\infty$, either a direct total-Casimir calculation on legs $(1,2,3)$ against leg $4$ or evaluation of the characteristic polynomial of $A+B$ from~\eqref{ward-kz-residues} gives
\[
 \Spec(A+B)
 =\left\{-\frac{J(J+1)}{12}:0\le J\le 6\right\}.
\]
If a rational solution grew like $z^r$ ($r\in\mathbb Z$) as $z\to\infty$, its leading coefficient vector would be an eigenvector of $A+B$ with eigenvalue $r$; since $\Spec(A+B)$ contains no positive integers, any rational solution is regular (indeed bounded) at infinity and therefore has the form
\[
 \mathbf f(z)=D\frac{N(z)}{z^2(1-z)^2},\qquad
 N(z)=\sum_{m=0}^4v_mz^m.
\]

Conjugating $B$ by $D$ produces a rational matrix $\widetilde B=D^{-1}BD$ whose off-diagonal entries are, with $q=J+1$,
\[
 \widetilde B_{J,J+1}=\frac{q(49-q^2)}{24(2J+1)},\qquad
 \widetilde B_{J+1,J}=\frac{q(49-q^2)}{24(2J+3)}.
\]
Clearing denominators in~\eqref{ward-kz} and equating coefficients of $z^{m-1}$ ($0\le m\le 5$, with $v_{-1}=v_5=0$) yields the six linear relations
\begin{equation}\label{ward-polynomial-recursion}
 \bigl[(m-5)1-A-\widetilde B\bigr]v_{m-1}
 +\bigl[A+(2-m)1\bigr]v_m=0,
 \qquad 0\le m\le 5.
\end{equation}
At $m=0$, $(A+2\cdot 1)v_0=0$ forces $v_0=\alpha\boldsymbol\varepsilon_0$ for a scalar $\alpha$. At $m=1$, the matrix $A+1$ has a one-dimensional kernel spanned by $\boldsymbol\varepsilon_3$ (corresponding to the eigenvalue $A_{33}=-1$); because $\widetilde B_{30}=0$, the inhomogeneous term $(4\cdot 1+A+\widetilde B)v_0$ has zero $J=3$ component, so the $m=1$ equation is compatible and leaves $(v_1)_3=\beta$ as a single free parameter. For $m=2,3,4$, the matrices $A+(2-m)1$ are invertible, uniquely expressing $v_2,v_3,v_4$ as linear functions of $(\alpha,\beta)$.

Finally, at $m=5$ the terminal constraint reads $(A+\widetilde B)v_4=0$, whose $J=5$ coordinate evaluates explicitly to
\[
 \bigl[(A+\widetilde B)v_4\bigr]_5
 =\frac{25}{252}\left(\beta+\frac{6\alpha}{35}\right).
\]
Vanishing of this coordinate forces $\beta=-6\alpha/35$, and substituting $\beta=-6\alpha/35$ annihilates all seven coordinates of $(A+\widetilde B)v_4$ simultaneously, reproducing $\alpha/7$ times the coefficient array~\eqref{ward-polynomial-table}. (Equivalently, the full $42\times 35$ rational linear system~\eqref{ward-polynomial-recursion} on $(v_0,\ldots,v_4)$ has exact rank $34$.)
\end{proof}

Theorem~\ref{ward-rational-unique} determines the exceptional $V_6$ simple-pole residue purely from global rationality: setting $\alpha=7$ fixes $(v_1)_3=-6/5$, and multiplying by $D_{33}=\sqrt7$ yields the $z^{-1}e_3$ coefficient $-6\sqrt7/5$, in exact agreement with the Lie-bracket projection $\mathbf Q_s$ in~\eqref{ward-projections}.

\subsubsection{Intrinsic resonant affine-channel decomposition}

To separate the rational four-current function $\mathbf f(z)$ into physical $\mathrm{SU}(2)_{10}$ conformal blocks, let $P_0$ and $P_6$ denote the orthogonal $V$-module projections in $U=V_0\oplus V_6$. Letting $\ell_{X_4}$ denote the outgoing current covector fixed by~\eqref{cur-OPE} (so that $\ell_{X_4}(Y)=\kappa(X_4,Y)$ on weight-one states), we define the channel-projected amplitudes
\[
 F_e(z)=
 \ell_{X_4}\!\left(
 J^{X_3}(1)P_eJ^{X_2}(z)X_1
 \right),\qquad e\in\{0,6\},
\]
by their convergent intertwiner series on the punctured disc $0<|z|<1$. Then $F(z)=F_0(z)+F_6(z)$, and projecting the singular current OPE~\eqref{cur-OPE} onto $V_0$ and $V_6$ gives the intrinsic leading Laurent terms
\begin{align}
 F_0(z)&=
 z^{-2}\kappa(X_4,X_3)\kappa(X_2,X_1)
 +z^{-1}\kappa(P_{\mathfrak s}[X_4,X_3],
                       P_{\mathfrak s}[X_2,X_1])
 +O(1),\label{cur-block0}\\
 F_6(z)&=
 z^{-1}\kappa(P_R[X_4,X_3],P_R[X_2,X_1])
 +O(1).\label{cur-block6}
\end{align}
Expressed in the classical invariant basis~\eqref{cur-eJ} for $X_i\in R$, equations~\eqref{cur-block0}--\eqref{cur-block6} read
\begin{align}
 F_0(z)&=7z^{-2}e_0-\frac{28\sqrt3}{5}z^{-1}e_1+O(1),
 \label{cur-block0-initial}\\
 F_6(z)&=-\frac{6\sqrt7}{5}z^{-1}e_3+O(1),
 \label{cur-block6-initial}
\end{align}
separating the spin-one $\widehat{\mathfrak{sl}}_{2,10}$-current descendant in $V_0$ from the spin-three affine primary in $V_6$.

This operator-level separation is essential because the local KZ exponents of the $V_0$ and $V_6$ channels at $z=0$ differ by an integer: among the seven residue eigenvalues $\lambda_J=\frac{J(J+1)}{12}-2$ ($0\le J\le 6$) of $A$, precisely $\lambda_0=-2$ and $\lambda_3=-1$ are integers, so adding any multiple of a $\lambda_3=-1$ Frobenius solution to a $\lambda_0=-2$ solution leaves its leading $z^{-2}e_0$ term unaltered. The absence of a $z^{-1}e_3$ term in~\eqref{cur-block0-initial} supplies the canonical resonance condition resolving this ambiguity. Specifically, we define the two ordinary (logarithm-free) Frobenius vector solutions $S_0(z)$ and $S_3(z)$ of~\eqref{ward-kz} on $0<|z|<1$ by
\begin{align}
 S_0(z)&=z^{-2}\sum_{n\ge 0}u_nz^n,
 &u_0&=\boldsymbol\varepsilon_0,&(u_1)_3&=0,\notag\\
 S_3(z)&=z^{-1}\sum_{n\ge 0}w_nz^n,
 &w_0&=\boldsymbol\varepsilon_3,
 \label{ward-resonant-def}
\end{align}
where the subscript $3$ on $S_3$ records classical intermediate spin $J=3$ (corresponding to the affine label $2J=6$). Under the Frobenius recurrence for exponent $\lambda\in\{-2,-1\}$,
\begin{equation}\label{ward-frobenius-recursion}
 \bigl[(n+\lambda)1-A\bigr]c_n
 =-B\sum_{r=0}^{n-1}c_r\qquad(n\ge 1),
\end{equation}
the only resonant step for $S_0$ occurs at $(n,J)=(1,3)$, which is compatible without logarithmic terms because $B_{30}=0$ by the tridiagonal spin-one selection rule, and whose free parameter is fixed by $(u_1)_3=0$; for $S_3$, $n-1-\lambda_J$ never vanishes for $n\ge 1$, so all steps are invertible and both series converge on $0<|z|<1$.

Setting $\widehat u_n=D^{-1}u_n$ and $\widehat w_n=\sqrt7\,D^{-1}w_n$ to remove constant radicals, the first five Frobenius coefficient vectors are given explicitly by
\begin{equation}\label{ward-vac-coefficients}
{\renewcommand{\arraystretch}{1.25}
\setlength{\tabcolsep}{4.8pt}
\begin{tabular}{@{}crrrrrrr@{}}
\toprule
$n$ & $\widehat u_{n,0}$ & $\widehat u_{n,1}$ & $\widehat u_{n,2}$ & $\widehat u_{n,3}$ & $\widehat u_{n,4}$ & $\widehat u_{n,5}$ & $\widehat u_{n,6}$ \\
\midrule
$0$ & $1$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ \\
$1$ & $0$ & $-4/5$ & $0$ & $0$ & $0$ & $0$ & $0$ \\
$2$ & $4/5$ & $-2/5$ & $2/5$ & $0$ & $0$ & $0$ & $0$ \\
$3$ & $4/5$ & $-54/85$ & $2/5$ & $-1/7$ & $0$ & $0$ & $0$ \\
$4$ & $78/85$ & $-64/85$ & $2046/4165$ & $-3/14$ & $11/294$ & $0$ & $0$ \\
\bottomrule
\end{tabular}}
\end{equation}
and
\begin{equation}\label{ward-six-coefficients}
{\renewcommand{\arraystretch}{1.25}
\setlength{\tabcolsep}{4.2pt}
\begin{tabular}{@{}crrrrrrr@{}}
\toprule
$n$ & $\widehat w_{n,0}$ & $\widehat w_{n,1}$ & $\widehat w_{n,2}$ & $\widehat w_{n,3}$ & $\widehat w_{n,4}$ & $\widehat w_{n,5}$ & $\widehat w_{n,6}$ \\
\midrule
$0$ & $0$ & $0$ & $0$ & $1$ & $0$ & $0$ & $0$ \\
$1$ & $0$ & $0$ & $-2/3$ & $1/2$ & $-11/6$ & $0$ & $0$ \\
$2$ & $0$ & $5/17$ & $-2/3$ & $4/3$ & $-11/6$ & $5/3$ & $0$ \\
$3$ & $-5/34$ & $15/34$ & $-691/714$ & $7/4$ & $-617/252$ & $5/2$ & $-5/6$ \\
$4$ & $-5/17$ & $255/406$ & $-151/119$ & $16381/7497$ & $-193/63$ & $415/126$ & $-5/3$ \\
\bottomrule
\end{tabular}}
\end{equation}
(Unscaled coefficients through $n=6$ are archived in the accompanying symbolic dataset; see Appendix~\ref{sec:reproducibility}.)

\begin{proposition}[Intrinsic affine-channel decomposition]
\label{ward-physical-blocks}
In the classical basis~\eqref{cur-eJ}, the $V_0$- and $V_6$-projected four-current blocks~\eqref{cur-block0}--\eqref{cur-block6} and their sum $\mathbf f(z)$ decompose in terms of the Frobenius basis~\eqref{ward-resonant-def} as
\begin{align}
 F_0(z)&=7S_0(z),\qquad
 F_6(z)=-\frac{6\sqrt7}{5}S_3(z),
 \label{cur-current-two-blocks}\\
 \mathbf f(z)&=F_0(z)+F_6(z)
 =7S_0(z)-\frac{6\sqrt7}{5}S_3(z).
 \label{ward-block-decomposition}
\end{align}
Moreover, neither $F_0$ nor $F_6$ is a rational function of $z$.
\end{proposition}

\begin{proof}
Each projected intertwiner composition $F_0$ and $F_6$ satisfies the $\widehat{\mathfrak{sl}}_{2,10}$ KZ differential equation~\eqref{ward-kz} on $0<|z|<1$. By~\eqref{cur-block0-initial}, $F_0(z)$ has leading double pole $7z^{-2}\boldsymbol\varepsilon_0$, spin-one descendant term $-\frac{28\sqrt3}{5}z^{-1}\boldsymbol\varepsilon_1$, and vanishing $z^{-1}\boldsymbol\varepsilon_3$ coefficient because the weight-one subspace of $V_0$ carries spin $1$ exclusively; similarly,~\eqref{cur-block6-initial} shows that $F_6(z)$ has leading simple pole $-\frac{6\sqrt7}{5}z^{-1}\boldsymbol\varepsilon_3$. Uniqueness of the Frobenius recurrence~\eqref{ward-frobenius-recursion} under the initial conditions~\eqref{ward-resonant-def} forces $F_0=7S_0$ and $F_6=-\frac{6\sqrt7}{5}S_3$, and their sum reproduces the Laurent expansion of the rational solution $\mathbf f(z)$.

Finally, if either nonzero block $F_0$ or $F_6$ were rational, Theorem~\ref{ward-rational-unique} would force it to be a nonzero scalar multiple of $\mathbf f(z)$, contradicting both the absence of a double pole in $F_6$ and the vanishing of the $z^{-1}\boldsymbol\varepsilon_3$ coefficient in $F_0$.
\end{proof}

Combining Proposition~\ref{ward-physical-blocks} with the calibrated unitary Racah vertices of Proposition~\ref{cur-calibration}, we obtain the analytic realizations of the canonical $s$-channel fusion trees $T_s^0,T_s^6:V_6^{\otimes 4}\to\mathbf 1$ and of the categorical local-extension four-$V_6$ tensor $G=d^2T_s^0-\rho d\,T_s^6$:
\begin{align}
 \mathscr F(T_s^0)&=\frac{7}{d^2}S_0,\qquad
 \mathscr F(T_s^6)=\frac{6\sqrt7}{5\rho d}S_3,
 \qquad \rho=1+\sqrt3,
 \label{ward-canonical-blocks}\\
 \mathscr F(G)&=\mathscr F(d^2T_s^0-\rho d\,T_s^6)
 =\mathscr F\bigl(d^2(T_s^0-\sqrt2\,T_s^6)\bigr)
 =F_0+F_6=\mathbf f.
 \label{cur-categorical-blocks}
\end{align}
Indeed, contracting the ground-space Clebsch--Gordan trees of $T_s^0$ and $T_s^6$ via
\[
 \sum_{p,q}C^{3p}_{3m_2,3m_1}
             C^{3q}_{3m_3,3p}C^{00}_{3m_4,3q}
 =e_3(m_4,m_3,m_2,m_1)
\]
gives the leading reduced scalars $\gamma_0^2=7/d^2$ on $T_s^0$ and $\gamma_6^2\gamma_0=(-i\sqrt{6/(5\rho)})^2(-\sqrt7/d)=6\sqrt7/(5\rho d)$ on $T_s^6$, while the categorical multiplication of $A$ assigns $G$ the five-channel coefficient vector $d^2(1,0,0,-\sqrt2,0)$ (using $\rho/d=\sqrt2$) across the admissible $\mathrm{SU}(2)_{10}$ channels $(0,2,4,6,8)$, whose image under $\mathscr F$ matches~\eqref{ward-block-decomposition} with all signs intact.

\subsubsection{Classical invariant coordinates versus physical affine fusion channels}

There are two different dimensions here. The seven-dimensional classical invariant space $\Inv((\mathbb C^7)^{\otimes 4})$ underlying~\eqref{ward-kz}---indexed by ordinary intermediate spins $J=0,\ldots,6$ (twice-spin labels $0,2,\ldots,12$)---contains the horizontal restrictions of the five-dimensional space of physical $\mathrm{SU}(2)_{10}$ blocks. The latter dimension follows from the integrable fusion rule
\[
 V_6\boxtimes V_6\simeq V_0\oplus V_2\oplus V_4\oplus V_6\oplus V_8,
\]
which excludes the classical spin-five and spin-six channels (affine labels $10$ and $12$) via affine null-vector relations~\cite[Section 24]{FuchsWard}. Although those two highest-spin affine primary channels are absent, the corresponding classical coordinate components of $\mathbf f(z)$,
\[
 f_5(z)=\sqrt{11}\left(1-\frac1{(1-z)^2}\right),\qquad
 f_6(z)=\frac{\sqrt{13}\,z^2}{(1-z)^2},
\]
do not vanish: they encode $\widehat{\mathfrak{sl}}_{2,10}$-descendant contributions generated within the admissible $V_0$ and $V_6$ blocks and are therefore indispensable coordinates of the classical KZ vector. Moreover, additional integer differences among the eigenvalues of $A$---for example, the spin-two exponent $\lambda_2=-3/2$ differs from $\lambda_5=1/2$ and $\lambda_6=3/2$ by $2$ and $3$---preclude identifying every physical affine block by a naive leading-power prescription without imposing null-vector constraints; for our purposes, the explicit module projections $P_0$ and $P_6$ completely resolve the sole resonance entering the local-extension correlator. Accordingly, the classical $7\times 7$ Wigner-$6j$ matrix $P$ in~\eqref{ward-crossing} acts on classical spin coordinates rather than as the $5\times 5$ quantum fusion matrix on physical affine blocks, while the calibrated projections~\eqref{ward-canonical-blocks} supply the exact exceptional vertex data required for the mixed boundary analysis below.

Exact symbolic verification of the $4\times 4$ current matrices, the brackets for all $49$ ordered pairs of exceptional current basis elements, the invariant tensor projections across all $231$ zero-weight charge configurations, the seven KZ residuals, classical Wigner-$6j$ crossing, the rank-$34$ rational system~\eqref{ward-polynomial-recursion}, and the Frobenius expansions~\eqref{ward-vac-coefficients}--\eqref{ward-six-coefficients} is documented in Appendix~\ref{sec:reproducibility}.

\subsection{Mixed boundary four-point functions and the exceptional multiplicity}
\label{sec:mixed-kz}

We finally analyze the mixed four-point functions with ordered $\mathrm{SU}(2)_{10}$ charges $(6,1,6,1)$ placed at $(\infty,1,z,0)$. Both the $s$-channel and $t$-channel fusion decompositions consist of the two admissible odd charges $(5,7)$, placing the differential equation in the classical two-channel step-operator KZ family of~\cite{HST} (see also~\cite[Section 24]{FuchsWard}). After computing the exact hypergeometric connection matrix and fixing its common absolute scale via the vacuum channel at $z=\infty$, we evaluate the categorical boundary compositions for the two orthogonal copies of $V_6$ inside $E=[M,M]\simeq V_0\oplus V_2\oplus V_4\oplus 2V_6\oplus V_8$ and verify that they map to linearly independent conformal blocks.

Throughout this subsection, we retain the spinor duality and two-point conventions of~\eqref{eq:four-v1-duality} and Lemma~\ref{lem:four-v1-calibration} (keeping the two spinor strands oriented until the self-dual identification is applied) together with the $V_6$ current and Racah calibration of~\eqref{cur-OPE} and Proposition~\ref{cur-calibration}.

\subsubsection{Classical tensors and the two-channel equation}

For $e\in\{5,7\}$, put $j_e=e/2$ and define in the standard Condon--Shortley convention the two orthonormal classical invariant bases on $\mathbb C^7\otimes\mathbb C^2\otimes\mathbb C^7\otimes\mathbb C^2$:
\begin{align}
 e_s^e(m_4,m_3,m_2,m_1)
 &=\sum_{p,r}
 C^{j_ep}_{3m_2,\,\frac12m_1}
 C^{3r}_{\frac12m_3,\,j_ep}
 C^{00}_{3m_4,\,3r},\notag\\
 e_t^e(m_4,m_3,m_2,m_1)
 &=\sum_{p,r}
 C^{j_ep}_{\frac12m_3,\,3m_2}
 C^{3r}_{j_ep,\,\frac12m_1}
 C^{00}_{3m_4,\,3r}.
 \label{mixed-classical-trees}
\end{align}
Here the two-dimensional classical invariant space has the same dimension as the physical $\mathrm{SU}(2)_{10}$ block space, and the classical recoupling matrix between the two bases is
\[
 F_{\mathrm{cl}}^{\mathrm{mix}}
 =\frac17
 \begin{pmatrix}-1&4\sqrt3\\4\sqrt3&1\end{pmatrix},
 \qquad e_s^e=\sum_{f\in\{5,7\}}(F_{\mathrm{cl}}^{\mathrm{mix}})_{fe}e_t^f.
\]

Setting $\nu=1/(k+2)$ (with $\nu=1/12$ at level $10$), the coordinate column $f(z)=(f_5(z),f_7(z))^t$ in the $e_s$ basis satisfies the mixed KZ system
\begin{equation}\label{mixed-kz-system}
 f'(z)=\left(\frac{A_{\mathrm{mix}}}z+
                   \frac{B_{\mathrm{mix}}}{z-1}\right)f(z),
 \qquad
 A_{\mathrm{mix}}=\nu\begin{pmatrix}-4&0\\0&3\end{pmatrix},
 \qquad
 B_{\mathrm{mix}}=\frac{\nu}{7}
            \begin{pmatrix}20&4\sqrt3\\4\sqrt3&-27\end{pmatrix}.
\end{equation}
Indeed, $2\nu\,\mathbf J_2\cdot\mathbf J_1$ acts diagonally on total spins $5/2$ and $7/2$ with Casimir eigenvalues $-4\nu$ and $3\nu$, while $2\nu\,\mathbf J_3\cdot\mathbf J_2$ acts in the $e_s$ basis as $B_{\mathrm{mix}}=F_{\mathrm{cl}}^{\mathrm{mix}}A_{\mathrm{mix}}F_{\mathrm{cl}}^{\mathrm{mix}}$. At $\nu=1/12$, the local exponents $\lambda_5=-1/3$ and $\lambda_7=1/4$ have nonintegral difference $7/12$, so no Frobenius resonance occurs. Consequently, the fundamental matrix $S(z)=(S_5(z),S_7(z))$ at $z=0$ normalized by $S_e(z)=z^{\lambda_e}(\varepsilon_e+O(z))$ is uniquely determined by the convergent recurrence
\begin{equation}\label{mixed-frobenius}
 \bigl[(n+\lambda_e)1-A_{\mathrm{mix}}\bigr]u_n
 =-B_{\mathrm{mix}}\sum_{r<n}u_r,\qquad u_0=\varepsilon_e,
\end{equation}
and $T(z)=F_{\mathrm{cl}}^{\mathrm{mix}}S(1-z)$ furnishes the corresponding leading-normalized $t$-channel fundamental matrix in the $e_t$ basis.

\subsubsection{Hypergeometric solutions and the connection}

For $\nu$ in a neighborhood of $1/12$ and $0<z<1$, the first components of $S_5$ and $S_7$ admit the explicit Gauss hypergeometric expressions
\begin{align}
 (S_5)_5(z)
 &=[z(1-z)]^{-4\nu}
       {}_2F_1(-8\nu,-6\nu;-7\nu;z),\label{mixed-S5}\\
 (S_7)_5(z)
 &=-\frac{4\sqrt3\,\nu}{7(1+7\nu)}
 z^{1+3\nu}(1-z)^{-4\nu}
       {}_2F_1(1-\nu,1+\nu;2+7\nu;z),
 \label{mixed-S7}
\end{align}
while the second component of either column is recovered from the first equation of~\eqref{mixed-kz-system} via
\begin{equation}\label{mixed-recovery}
 f_7(z)=\frac{7(z-1)}{4\sqrt3\,\nu}
           \left(f_5'(z)+\frac{4\nu}{z}f_5(z)\right)
           -\frac5{\sqrt3}f_5(z).
\end{equation}
Eliminating $f_7$ and setting $f_5(z)=[z(1-z)]^{-4\nu}y(z)$ reduces~\eqref{mixed-kz-system} to the scalar hypergeometric equation
\[
 z(1-z)y''+[-7\nu-(1-14\nu)z]y'-48\nu^2y=0,
\]
whose two nonresonant local solutions at $z=0$ yield~\eqref{mixed-S5}--\eqref{mixed-S7}, with the prefactor in~\eqref{mixed-S7} calibrated so that $(S_7)_7(z)=z^{3\nu}(1+O(z))$.

Writing $[n]_\nu=\sin(n\pi\nu)/\sin(\pi\nu)$ (which specializes at $\nu=1/12$ to the quantum integer $[n]$ of Section~\ref{sec:e6}), analytic continuation to $z=1$ takes the following exact form.

\begin{proposition}[Mixed connection and the fixed Racah gauge]
\label{mixed-connection-prop}
Set
\[
 B_\pm^{\mathrm{mix}}
 =\frac7{4\sqrt3}
    \frac{\Gamma(\pm 7\nu)^2}
         {\Gamma(\pm 8\nu)\Gamma(\pm 6\nu)}.
\]
Then $S(z)=T(z)C_{\mathrm{mix}}$ on $0<z<1$, where
\begin{equation}\label{mixed-C}
 C_{\mathrm{mix}}
 =\begin{pmatrix}
 -1/[7]_\nu&B_+^{\mathrm{mix}}\\
 B_-^{\mathrm{mix}}&1/[7]_\nu
 \end{pmatrix}.
\end{equation}
At $\nu=1/12$, both $B_+^{\mathrm{mix}}$ and $B_-^{\mathrm{mix}}$ are strictly positive, and conjugating by
\[
 D_{\mathrm{mix}}
 =\operatorname{diag}(1,\tau),\qquad
 \tau=\sqrt{B_-^{\mathrm{mix}}/B_+^{\mathrm{mix}}},
\]
converts $C_{\mathrm{mix}}$ into the unitary quantum Racah matrix $F^{1,6,1}_6$:
\begin{equation}\label{mixed-unitary-conversion}
 D_{\mathrm{mix}}^{-1}C_{\mathrm{mix}}D_{\mathrm{mix}}
 =F^{1,6,1}_6
 =\begin{pmatrix}
 -(2-\sqrt3)&\sqrt{4\sqrt3-6}\\
 \sqrt{4\sqrt3-6}&2-\sqrt3
 \end{pmatrix}.
\end{equation}
\end{proposition}

\begin{proof}
Gauss continuation of~\eqref{mixed-S5} as $z\to 1^-$ expands $(S_5)_5(z)$ into the two local branches at $z=1$ with first-component weights
\[
 a_5=\frac{\Gamma(-7\nu)\Gamma(7\nu)}
             {\Gamma(\nu)\Gamma(-\nu)},\qquad
 a_7=\frac{\Gamma(-7\nu)^2}
             {\Gamma(-8\nu)\Gamma(-6\nu)}.
\]
Because the leading vectors of $T_5(z)$ and $T_7(z)$ have first components $-1/7$ and $4\sqrt3/7$, matching asymptotics yields $(C_{\mathrm{mix}})_{55}=-7a_5=-1/[7]_\nu$ and $(C_{\mathrm{mix}})_{75}=7a_7/(4\sqrt3)=B_-^{\mathrm{mix}}$. Since $(F_{\mathrm{cl}}^{\mathrm{mix}})^2=1$, iterating $z\mapsto 1-z$ gives $C_{\mathrm{mix}}^2=1$, which forces $(C_{\mathrm{mix}})_{77}=1/[7]_\nu$ and determines $(C_{\mathrm{mix}})_{57}=(1-[7]_\nu^{-2})/B_-^{\mathrm{mix}}=B_+^{\mathrm{mix}}$ via Euler's reflection identity
\[
 B_+^{\mathrm{mix}}B_-^{\mathrm{mix}}
 =\frac{\sin(6\pi\nu)\sin(8\pi\nu)}{\sin^2(7\pi\nu)}
 =1-\frac1{[7]_\nu^2}.
\]
At $\nu=1/12$, inspection of the gamma-function signs shows $B_\pm^{\mathrm{mix}}>0$, so conjugation by $D_{\mathrm{mix}}$ symmetrizes both off-diagonal entries to $\sqrt{[6]_\nu[8]_\nu}/[7]_\nu$; substituting $[7]=2+\sqrt3$ and $[6][8]/[7]^2=4\sqrt3-6$ gives~\eqref{mixed-unitary-conversion}.
\end{proof}

Numerically at $\nu=1/12$, the leading-normalized connection matrix and relative column scale evaluate to
\[
 C_{\mathrm{mix}}\simeq
 \begin{pmatrix}
 -0.267949192431123&0.983774927904353\\
  0.943511776878454&0.267949192431123
 \end{pmatrix},
 \qquad \tau\simeq 0.979322624184578,
\]
confirming again the three-step hierarchy: $F_{\mathrm{cl}}^{\mathrm{mix}}$ recouples classical invariants, $C_{\mathrm{mix}}$ connects leading-normalized Frobenius solutions, and $D_{\mathrm{mix}}$ restores the unitary Racah gauge.

\subsubsection{Absolute calibration from the vacuum channel at infinity}

While Proposition~\ref{mixed-connection-prop} fixes the relative column scaling $\tau$, determining the common scalar factor between categorical trees and analytic blocks requires matching against the $u$-channel vacuum fusion at $z=\infty$, where the two $V_6$ legs fuse to $V_0$ and the two $V_1$ legs fuse to $V_0$ across an intervening braid.

Put $d_x=[2]=d$ and $d_q=[7]=d^2$, and define the orthonormal $s$- and $t$-channel categorical fusion trees on the ordered inputs $(6,1,6,1)$ by
\begin{align}
 T_s^e&=t_{66}^0(1_6\otimes t_{1e}^6)
           (1_6\otimes 1_1\otimes t_{61}^e),\notag\\
 T_t^e&=t_{66}^0(1_6\otimes t_{e1}^6)
           (1_6\otimes t_{16}^e\otimes 1_1),
 \qquad e\in\{5,7\},
 \label{mixed-categorical-trees}
\end{align}
so that $T_s^e=\sum_f (F^{1,6,1}_6)_{fe}T_t^f$. Because the local exponents at $0$ and $1$ are nonresonant and $D_{\mathrm{mix}}$ already matches the full $2\times 2$ connection matrix $F^{1,6,1}_6$ (whose diagonal and off-diagonal entries are all nonzero), the canonical analytic realizations of~\eqref{mixed-categorical-trees} necessarily share a single overall scalar $\kappa_{\mathrm{mix}}$:
\[
 \mathscr F(T_s^e)=\kappa_{\mathrm{mix}}(D_{\mathrm{mix}})_{ee}S_e,
 \qquad
 \mathscr F(T_t^e)=\kappa_{\mathrm{mix}}(D_{\mathrm{mix}})_{ee}T_e.
\]

To determine $\kappa_{\mathrm{mix}}$, consider first the classical vacuum pairing of the two $V_6$ spins and the two spinors,
\[
 U_0^{\mathrm{cl}}(m_4,m_3,m_2,m_1)
 =C^{00}_{3m_4,3m_2}
  C^{00}_{\frac12m_3,\frac12m_1},
\]
which in the $e_s$ basis has coordinate vector $u_0=(\sqrt{3/7},2/\sqrt7)^t$; completing $u_0$ with the orthogonal eigenvector $u_2=(-2/\sqrt7,\sqrt{3/7})^t$ diagonalizes $A_{\mathrm{mix}}+B_{\mathrm{mix}}$ with $z\to\infty$ growth exponents $0$ and $-2\nu$ (corresponding to $V_0$ and $V_2$ exchange at infinity). On the categorical side, exchanging the middle $V_1$ and $V_6$ strands via the ribbon braiding $c_{1,6}$---whose eigenvalues on $(V_5,V_7)$ in our fixed ribbon gauge are $R=\operatorname{diag}(-e^{-4\pi i\nu},e^{3\pi i\nu})$---defines the unit-norm categorical vacuum pairing (with unitors suppressed)
\[
 U_0^{\mathrm{cat}}=(t_{66}^0\otimes t_{11}^0)
       (1_6\otimes c_{1,6}\otimes 1_1).
\]
Expanding $U_0^{\mathrm{cat}}$ in the $T_s$ basis via the vacuum column $v$ of $F^{6,1,1}_6$ and elementary sine identities gives the unit row vector ($pp^*=1$)
\begin{equation}\label{mixed-u-vacuum-row}
 \begin{split}
 p&=vRF^{1,6,1}_6,\\
 v&=\left(-\sqrt{\frac{[6]}{[2][7]}},
              \sqrt{\frac{[8]}{[2][7]}}\right),\\
 p&=\left(
 \sqrt{\frac{[6]}{[2][7]}}\,e^{4\pi i\nu},
 \sqrt{\frac{[8]}{[2][7]}}\,e^{-3\pi i\nu}
 \right),
 \end{split}
\end{equation}
which governs continuation of the analytic blocks from $(0,1)$ to $(1,\infty)$ through the upper half-plane.

\begin{proposition}[Absolute mixed-block normalization]
\label{mixed-absolute-calibration}
Under the stated two-point annihilation and outgoing-coordinate conventions, define at $\nu=1/12$ the positive constant
\begin{equation}\label{mixed-eta}
 \eta_\infty=
 \sqrt{\frac{7[2][7]}{3[6]}}\,
 \frac{\Gamma(-7\nu)\Gamma(2\nu)}
      {\Gamma(-6\nu)\Gamma(\nu)}
 >0.
\end{equation}
Then the common analytic calibration scalar is
\begin{equation}\label{mixed-kappa}
 \kappa_{\mathrm{mix}}
 =-\frac{\sqrt{14/([2][7])}}{\eta_\infty}
 \simeq -1.340926847273586,
\end{equation}
which together with $D_{\mathrm{mix}}$ fixes the absolute analytic realization of both categorical trees in~\eqref{mixed-categorical-trees}.
\end{proposition}

\begin{proof}
Analytically continuing~\eqref{mixed-S5}--\eqref{mixed-S7} through the upper half-plane to $z>1$ (where $\arg(1-z)=\arg(-z)=-\pi$), Gauss's connection formula at $z=\infty$ expresses the coefficients of the exponent-zero eigenvector $u_0$ in $(S_5,S_7)$ as
\begin{align*}
 \chi_5&=\sqrt{\frac73}\,
 \frac{\Gamma(-7\nu)\Gamma(2\nu)}
      {\Gamma(-6\nu)\Gamma(\nu)}e^{-4\pi i\nu},\\
 \chi_7&=\frac{\sqrt7}{2}\,
 \frac{\Gamma(7\nu)\Gamma(2\nu)}
      {\Gamma(8\nu)\Gamma(\nu)}e^{3\pi i\nu}.
\end{align*}
Applying Euler's reflection identity $\Gamma(t)\Gamma(-t)=-\pi/(t\sin\pi t)$ shows that the real prefactors have squared ratio $[8]/[6]$ after removing phases, and positivity at $\nu=1/12$ yields
\begin{equation}\label{mixed-infinity-normalization}
 (\chi_5,\chi_7)D_{\mathrm{mix}}
       =\eta_\infty\,\overline p
\end{equation}
with $\eta_\infty$ given by~\eqref{mixed-eta}. Likewise, the asymptotic coefficients of the $u_2z^{-2\nu}$ branch at $z=\infty$,
\begin{align*}
 \psi_5&=-\frac{\sqrt7}{2}\,
 \frac{\Gamma(-7\nu)\Gamma(-2\nu)}
      {\Gamma(-8\nu)\Gamma(-\nu)}e^{-2\pi i\nu},\\
 \psi_7&=\sqrt{\frac73}\,
 \frac{\Gamma(7\nu)\Gamma(-2\nu)}
      {\Gamma(6\nu)\Gamma(-\nu)}e^{5\pi i\nu},
\end{align*}
satisfy $(\psi_5,\psi_7)D_{\mathrm{mix}}p^t=0$ by the same reflection identity. Consequently, the linear combination $S(z)D_{\mathrm{mix}}p^t$ isolates the pure vacuum Frobenius branch at $z=\infty$ with leading asymptotic $\eta_\infty u_0$.

On the other hand, the ground-space Clebsch--Gordan factor of $t_{11}^0$ is $\sqrt{2/d_x}$ by Lemma~\ref{lem:four-v1-calibration}, while that of $t_{66}^0$ is $-\sqrt{7/d_q}$ by Proposition~\ref{cur-calibration}, so the decoupled two-pair vacuum contraction $U_0^{\mathrm{cat}}$ carries leading coefficient $-\sqrt{14/(d_xd_q)}\,u_0$ along the upper-half-plane braid continuation (which tracks the strand exchange while preserving the oriented spinor pairing). Equating this with the leading coefficient $\kappa_{\mathrm{mix}}\eta_\infty u_0$ of $\mathscr F(U_0^{\mathrm{cat}})=\kappa_{\mathrm{mix}}SD_{\mathrm{mix}}p^t$ yields~\eqref{mixed-kappa}.
\end{proof}

The scalar $\kappa_{\mathrm{mix}}$ incorporates our fixed two-point and outgoing-coordinate phase choices, whereas the positive gauge ratio $\tau$ in $D_{\mathrm{mix}}$ depends only on the intrinsic KZ connection.

\subsubsection{The two boundary tensors and their analytic blocks}

We now insert the two orthogonal copies of $q=V_6$ inside $E=[M,M]$ into a four-point boundary correlator. Consider the chronological boundary transition sequence
\[
 A\xrightarrow{x\subset M}M
  \xrightarrow{q\subset E,\ a}M
  \xrightarrow{\bar x\subset Y}A
  \xrightarrow{q\subset A}A.
\]
The insertions at $0$ and $1$ are $u_M:x\to M$ and $u_Y:\bar x\to Y$ from Section~\ref{sec:four-v1-test}, respectively. At $\infty$ insert the summand inclusion $i_6:q\to A$. At $z$ use one of the two orthonormal left-tree multiplicity isometries
\begin{equation}\label{mixed-E-isometries}
 e_a=
 \left[t_{a1}^6(t_{16}^a\otimes 1_x)\right]^*
 :q\longrightarrow xq\bar x\subset E,
 \qquad a\in\{5,7\}.
\end{equation}
Let $G_a:q\otimes\bar x\otimes q\otimes x\to\mathbf 1$ denote the vacuum-projected four-field morphism obtained by composing these four enriched boundary transitions in latest-first tensor order.

\begin{proposition}[Multiplicity-resolved boundary four-field tensors]
\label{mixed-boundary-tensors}
For the two orthonormal $V_6$-multiplicity embeddings~\eqref{mixed-E-isometries} into $E$, the vacuum-projected boundary tensors are
\begin{equation}\label{mixed-boundary-tensor-value}
 G_a=-d^{3/2}T_s^a,\qquad a\in\{5,7\},
\end{equation}
and their analytic VOA conformal blocks on $0<z<1$ are
\begin{equation}\label{mixed-boundary-functions}
 \mathcal B_a(z):=\mathscr F(G_a)(z)
 =\frac{\sqrt{14}}{\eta_\infty}
       (D_{\mathrm{mix}})_{aa}S_a(z),
\end{equation}
where the common positive amplitude prefactor is $\sqrt{14}/\eta_\infty\simeq 3.600524303173122$. In matrix form, setting $\mathcal B_s=(\mathcal B_5,\mathcal B_7)$ and $\mathcal B_t=(\sqrt{14}/\eta_\infty)TD_{\mathrm{mix}}$ gives the exact crossing relation
\begin{equation}\label{mixed-boundary-crossing}
 \mathcal B_s=\mathcal B_t F^{1,6,1}_6.
\end{equation}
\end{proposition}

\begin{proof}
Recall that the normalized left $E$-action on $M=xA$ is $\lambda_M=\sqrt d\,(1_x\otimes m_A)(1_x\otimes 1_A\otimes\ev_x\otimes 1_A)$ and the off-diagonal composition $Y\otimes M\to A$ is $m_A(1_A\otimes\ev_x\otimes 1_A)$. Restricting the spinor inputs to $u_M$ and $u_Y$ eliminates both unit insertions of $A$, thereby bending the two outer spinor legs of $e_a$ via $\ev_x$ while contributing an overall factor $\sqrt d$ from $\lambda_M$.

In the fixed real Racah gauge, the left and right spinor-bend factors on channel $a\in\{5,7\}$ are
\[
 \ell_a=\sqrt d\,F^{1,1,6}_6[0,a],\qquad
 r_a=\sqrt d\,F^{a,1,1}_a[6,0],
\]
whose explicit values from the zero-channel quantum Racah sum are
\[
 {\renewcommand{\arraystretch}{1.25}
 \setlength{\tabcolsep}{7pt}
 \begin{tabular}{@{}ccc@{}}
 \toprule
 $a$ & $\ell_a$ & $r_a$ \\
 \midrule
 $5$ & $-\sqrt{[6]/[7]}$ & $\sqrt{[7]/[6]}$ \\
 $7$ & $\sqrt{[8]/[7]}$ & $-\sqrt{[7]/[8]}$ \\
 \bottomrule
 \end{tabular}}
 \qquad\Longrightarrow\qquad \ell_ar_a=-1.
\]
(Equivalently, $\ell_ar_a=-1$ follows directly from two oriented rigidity moves, the common minus sign being the spinor Frobenius--Schur indicator $\nu_2(x)=-1$.) Bending both spinor legs of $e_a$ therefore yields $-t_{1a}^6(1_x\otimes t_{61}^a):q\otimes x\to x\otimes q$ up to the $\bar x$ evaluation, and multiplying the resulting $V_6$ charge in $A$ against the $V_6$ insertion at $\infty$ contributes $m_{66}^0=d$, which combines with $\sqrt d$ to prove~\eqref{mixed-boundary-tensor-value}.

Since $[2][7]=d\cdot d^2=d^3$, Proposition~\ref{mixed-absolute-calibration} gives $-d^{3/2}\kappa_{\mathrm{mix}}=\sqrt{14}/\eta_\infty$, establishing~\eqref{mixed-boundary-functions}. Finally, Proposition~\ref{mixed-connection-prop} gives $SD_{\mathrm{mix}}=TD_{\mathrm{mix}}F^{1,6,1}_6$, proving~\eqref{mixed-boundary-crossing}.
\end{proof}

The crossed $t$-channel blocks $\mathcal B_t$ are themselves realized directly within the same boundary chronology by replacing~\eqref{mixed-E-isometries} with the right-tree multiplicity isometries
\[
 e_b^{\,t}
 =\left[t_{1b}^6(1_x\otimes t_{61}^b)\right]^*
 =\sum_{a\in\{5,7\}} (F^{1,6,1}_6)_{ab}e_a,
 \qquad b\in\{5,7\}.
\]
Indeed, linearity and $(F^{1,6,1}_6)^2=1$ yield $G(e_b^{\,t})=-d^{3/2}T_t^b$, whose analytic images are precisely the two columns of $\mathcal B_t$. Because $\mathcal B_5(z)$ and $\mathcal B_7(z)$ carry distinct leading exponents $\lambda_5=-1/3$ and $\lambda_7=1/4$ with nonzero leading coefficients in~\eqref{mixed-boundary-functions}, the two $V_6$ channels of $E$ give linearly independent four-point boundary blocks.

\subsubsection{Linking-vacuum normalization and reproducibility}

Passing from the normalized $A$-corner vacuum to the linking algebra $Q=A\oplus M\oplus Y\oplus E$ via the scaled corner embeddings $F_{ij}$---including $F_{11}=\sqrt{d/(1+d)}\,k_{11}$ for the intermediate $E$-field at $z$---exact compatibility of $F_{ij}$ with the enriched boundary compositions implies that the linking-vacuum four-point block for the above chronology is
\begin{equation}\label{mixed-linking-vacuum}
 \mathcal B_a^{\,Q}
 =t_A\mathcal B_a,\qquad t_A=\frac1{1+d}.
\end{equation}
Thus~\eqref{mixed-boundary-functions} records the physical amplitude in the normalized $A$-corner state (obtained by dividing by $t_A$), while~\eqref{mixed-linking-vacuum} records its exact weight in the linking vacuum, in complete agreement with the independent two-point $V_6$ corner Gram calibration of Corollary~\ref{charged-two-v6-gram}.

Symbolic verification of the classical trees~\eqref{mixed-classical-trees} across all $26$ zero-weight charge configurations, the KZ residue matrices, quantum Racah bends, and hypergeometric reductions, together with 110-digit numerical cross-checks of the 721-term Frobenius expansions against their analytic continuations at $z\in\{1/4,1/2,3/4\}$ and $z\in\{2,4\}$ (agreeing to within $10^{-75}$), is documented in Appendix~\ref{sec:reproducibility}.

\section{Localized bigons and charged insertions}
\label{sec:localized-bigons}

A round heat collar regularizes a field, but its compact operator cannot intertwine the retained complementary factor unless it vanishes (Proposition~\ref{prop:compact-nogo}). A localized bigon leaves the complementary arc $I'$ thin. We use the damping in its thick part to obtain bounded charged insertions localized in $I$.

Subsection~\ref{sec:bigons} identifies the neutral bigon action on $Q$-modules and gives a criterion for recognizing a bounded charged family from a vector in $\cH_q(I)$. For a closed smeared intertwiner between localized bigons, complementary unitary transport identifies the full product closure $S_K=\overline{b_KT_Kd_K}$ with its vacuum representative. Subsection~\ref{sec:charged-bigon-regularization} applies this observation to spectral cutoffs and gives ten recognition identities involving the single generating sector $V_1$.

For a localized left factor $D$ of a round annulus, we prove one-sided bounds on its thick outgoing part and construct point insertions on the reflected bigon $D^\dagger D$. The conformal embedding $L_{\mathfrak{sl}_2}(10,0)\subset L_{\mathfrak{so}_5}(1,0)$ gives these bounds for $V_6$ and distinguishes its two multiplicity channels (Subsection~\ref{sec:charged-extension-bigons}). For all eleven simple charges, the diagonal embedding into $\mathcal U=L_{\mathfrak{sl}_3}(1,0)^{\otimes10}$ pairs $V_j$ with a Virasoro spectator of weight $\Delta_j=j-h_j$. The total weight is integral, and a spectator matrix coefficient recovers the affine insertion (Subsection~\ref{sec:all-charge-bigons}).

\subsection{Neutral bigons and recognition of charged fields}
\label{sec:bigons}

The incoming and outgoing parametrizations of a bigon localized in $I$ agree on the complementary arc $I'$. We take $C\in\Bigon_c(I)$, the identity component of the inverse image of $\Bigon(I)$ in the full Virasoro annular extension. This component includes the central $\mathbb C^\times$ fiber. An extra full turn acts trivially on the vacuum and by $e^{2\pi i/16}$ on $V_1$, so its sector action cannot be recovered from the local vacuum element in \eqref{bigon}. The Virasoro subnet $\cA_c\subset\cA_V$ has central charge $c=5/2$.

For every $C\in\Bigon_c(I)$, Henriques--Tener's annular integration
theorem \cite[Lemma~7.1 and Theorem~7.4]{HTAnn} constructs bounded
annular operators on every positive-energy representation of the
Virasoro net $\cA_c$, determined by the local vacuum element
$\Pi_{c,0}(C)\in\cA_c(I)$ through the exact representation formula
\begin{equation}\label{bigon}
 \Pi_K(C)=\rho_{K,I}\bigl(\Pi_{c,0}(C)\bigr),\qquad
 \Pi_{c,0}(C)\in\cA_c(I).
\end{equation}
This representation is holomorphic in the strong operator topology, and
on the graded positive-energy sectors considered here its restriction to
the strictly thick locus is norm-holomorphic
\cite[Theorem~6.4]{HTAnn}. In the vacuum sector of a local net, the
companion construction of \cite[Theorem~3.6 and Proposition~3.9]{HTPants}
similarly assigns bounded operators on Hilbert tensor products to
conformal multidisc embeddings that permit boundary contact; its
Corollary~4.2 establishes the trace-class property for strictly interior
inputs, and Corollary~A.2 identifies $Y(r^{L_0}v,z)s^{L_0}u$ with the
associated geometric two-disc operator. Extending bigon-damped
operations beyond the vacuum of a local net to charged sectors and
noncommutative $Q$-systems requires the sector-transfer and recognition
criteria developed below, while general charged pair-of-pants bounds and
mixed-label geometric surfaces are established in
Sections~\ref{sec:pants} and~\ref{sec:ambient-coset-trinions}.

\subsubsection{Neutral localized bigons on \texorpdfstring{$Q$}{Q}-modules}

\begin{proposition}[Localized bigon operators on noncommutative $Q$-modules and corners]
\label{neutral-bigons}
Assume that $\cA_V$ contains the Virasoro subnet $\cA_c\subset\cA_V$ and
that all base representations under consideration restrict to the given
normal representations of $\cA_c$. Let $Q$ be any finite $Q$-system and
$(K,\mu_K)$ a unitary left $Q$-module. For every centrally lifted
localized bigon $C\in\Bigon_c(I)$, the associated annular operators
satisfy
\begin{equation}\label{bigon-q}
 \Pi_q(C)\in\cB_Q(\widetilde I),\qquad
 \Pi_K(C)=\pi^Q_{K,I}\bigl(\Pi_q(C)\bigr).
\end{equation}
Consequently, for every $b\in\cB_Q(\widetilde I)$ and any two localized
bigons $C,D\in\Bigon_c(I)$,
\begin{equation}\label{sandwich}
 \pi^Q_{K,I}\bigl(\Pi_q(C)b\Pi_q(D)\bigr)
 =\Pi_K(C)\pi^Q_{K,I}(b)\Pi_K(D).
\end{equation}

In the setting of a standard linking $Q$-system, put
$L=\cB_Q(\widetilde I)$, $B_j=p_jLp_j$, $r_i=J_Lp_iJ_L$, and
$\cH_{ij}=p_jr_i\cH_q$, and suppose that the linking projections
commute with the base-net representation (as they do for the regular
linking algebra). Then
\[
 c_j(C):=p_j\Pi_q(C)p_j\in B_j,\qquad
 \Pi_{ij}(C)=\lambda_{ij}\bigl(c_j(C)\bigr),
\]
where $\Pi_{ij}$ denotes the restriction of the annular representation
to the physical corner Hilbert space $\cH_{ij}$ and $\lambda_{ij}$ is
its left $B_j$-corner action; in particular, $\Pi_{ij}(C)$ is
right-$B_i$-linear. Under the independently constructed fixed-cut Connes
fusion unitary $\Phi$, one has
\begin{align}
 \Phi\bigl(T_{c_k(C)b}\boxtimes_{B_j}\eta\bigr)
   &=\Pi_{ik}(C)\Phi\bigl(T_b\boxtimes_{B_j}\eta\bigr),\label{bigon-fusion}\\
 \Phi\bigl(T_{b c_j(D)}\boxtimes_{B_j}\eta\bigr)
   &=\Phi\bigl(T_b\boxtimes_{B_j}\Pi_{ij}(D)\eta\bigr)
\end{align}
for all $b\in p_kLp_j$ and $\eta\in\cH_{ij}$. Because these identities
involve only neutral localized bigons, they hold prior to any charged
insertion and do not rely on the complementary charged-intertwining
condition \eqref{cross} introduced in Section~6.1.2 below.
\end{proposition}

\begin{proof}
Set $a_C=\Pi_{c,0}(C)\in\cA_c(I)$ using
\cite[Lemma~7.1 and Theorem~7.4]{HTAnn}, so that
$\Pi_q(C)=\pi_q^{\cA}(a_C)$ and $\Pi_K(C)=\pi_K^{\cA}(a_C)$ by
\eqref{bigon}. Because the $Q$-module representation $\pi^Q_{K,I}$
restricts on $\cA_V(I)$ to the prescribed base-net representation, it
follows that
\[
 \pi^Q_{K,I}\bigl(\pi_q^{\cA}(a_C)\bigr)
 =\pi_K^{\cA}(a_C),
\]
which gives \eqref{bigon-q}, and homomorphism multiplicativity of
$\pi^Q_{K,I}$ immediately yields \eqref{sandwich}. When the linking
projections $p_j$ are base-net module morphisms (as in the regular
linking representation), $\Pi_q(C)\in\pi_q^{\cA}(\cA_c(I))\subset L$
commutes both with every $p_j$ and with every right projection
$r_i\in L'$. Its restriction to $\cH_{ij}=p_jr_i\cH_q$ is therefore
given by left multiplication by $c_j(C)=p_j\Pi_q(C)p_j\in B_j$, which
manifestly commutes with the right $B_i$-action. Finally, since
$\Phi(T_b\boxtimes_{B_j}\eta)=b\eta$, both equalities in
\eqref{bigon-fusion} follow from associativity of bounded operator
multiplication and $B_j$-balancing.
\end{proof}

Formula \eqref{sandwich} already applies whenever $b$ is a bounded polar
truncation of an affiliated VOA boundary field placed between two
partially thin collars; removing that spectral truncation, however,
requires a dedicated operator bound on the insertion, whereas the
retained thin arc forces every nonzero bigon corner operator $c_j(C)$ to
be noncompact by Proposition~\ref{prop:compact-nogo}. Note also that
once a bounded charged family $Z_K:\cH_K\to\cH_{q\boxtimes K}$ satisfies
the complementary charged-intertwining condition \eqref{cross}
introduced in Section~6.1.2 below, flanking it by neutral localized
bigons $C,D\in\Bigon_c(I)$ via
\[
 \widetilde Z_K:=\Pi_{q\boxtimes K}(C)Z_K\Pi_K(D)
\]
automatically preserves \eqref{cross}, because the local representation
\eqref{bigon} commutes $\Pi_{q\boxtimes K}(C)$ and $\Pi_K(D)$ past every
complementary right creation operator $R(\eta,\widetilde I')$.

\subsubsection{Recognition and transfer of bounded charged families}

Fix the categorical extension of the base local net $\cA_V$ and an
arg-valued interval $\widetilde I$, denoting its bounded left and right
charged creation operators by $L$ and $R$. Any fixed tensorator
identifying the representation category with literal Connes fusion of
$\cA_V$-modules may be inserted coherently throughout; no
boundary-fusion tensorator on nonlocal $Q$-modules is assumed anywhere
in this section.

\begin{lemma}[Recognition from complementary charged vectors]\label{recognize}
Fix a charge object $q$, and suppose that for every sector $K$ a bounded
operator
\[
 Z_K:\cH_K\longrightarrow\cH_{q\boxtimes K}
\]
has been given such that $Z_0$ intertwines the complementary base
algebra $\cA(I')$ and, for every $\eta\in\cH_K(I')$,
\begin{equation}\label{cross}
 Z_K R(\eta,\widetilde I')|_{\cH_0}
 =R(\eta,\widetilde I')|_{\cH_q}Z_0.
\end{equation}
Then $\xi:=Z_0\Omega$ belongs to $\cH_q(I)$ and
\begin{equation}\label{recognition}
 Z_K=L(\xi,\widetilde I)|_{\cH_K}
 \quad\text{for every }K.
\end{equation}
Moreover, it suffices to verify \eqref{cross} after evaluation on the
vacuum vector $\Omega$, provided the resulting vector identity holds for
a family of bounded-localized vectors $\eta\in\cH_K(I')$ with dense
linear span in each $\cH_K$.
\end{lemma}

\begin{proof}
Intertwining of $\cA(I')$ by the bounded operator $Z_0:\cH_0\to\cH_q$
means precisely that $Z_0$ is a bounded-localized intertwiner over $I$;
by the Reeh--Schlieder property of the vacuum, $\xi=Z_0\Omega\in\cH_q(I)$
and $Z_0=L(\xi,\widetilde I)|_{\cH_0}$. Evaluating \eqref{cross} on
$\Omega$ for $\eta\in\cH_K(I')$ and invoking the state--field relation
together with categorical locality of $L$ and $R$ gives
\[
 Z_K\eta=R(\eta,\widetilde I')\xi
        =L(\xi,\widetilde I)\eta.
\]
Since bounded-localized vectors in $\cH_K(I')$ span a dense subspace of
$\cH_K$ and both $Z_K$ and $L(\xi,\widetilde I)|_{\cH_K}$ are bounded,
\eqref{recognition} follows on all of $\cH_K$, and the same argument
establishes the sufficiency of testing \eqref{cross} on $\Omega$ across
a dense span.
\end{proof}

\begin{corollary}[Noncommutative $Q$-compression transfer]\label{transfer}
Let $Q=(q,\mu,\iota)$ be any finite $C^*$-Frobenius algebra in the same
tensor category, and let $(K,\mu_K)$ be a unitary left $Q$-module. If
the family $Z_K$ satisfies the hypotheses of Lemma~\ref{recognize}, then
\[
 z:=\mu Z_q\in\cB_Q(\widetilde I),\qquad
 \mu_KZ_K=\pi^Q_{K,I}(z).
\]
This transfer holds for an arbitrary finite $Q$-system, requiring
neither commutativity nor dyslecticness of $Q$ nor locality of the
extension $\cB_Q$.
\end{corollary}

\begin{proof}
By Lemma~\ref{recognize}, $Z_K=L(\xi,\widetilde I)|_{\cH_K}$ for a
single bounded-localized vector $\xi\in\cH_q(I)$. The noncommutative
$Q$-system extension and module-representation formulas of
\cite[Theorems~2.6 and~2.10]{GuiExt} directly give
\[
 \pi^Q_{K,I}\bigl(\mu L(\xi,\widetilde I)|_{\cH_q}\bigr)
 =\mu_KL(\xi,\widetilde I)|_{\cH_K},
\]
which yields the stated identities.
\end{proof}

Observe that for a partially thin insertion, sectorwise complementary
intertwining $Z_K\in\Hom_{\cA(I')}(\cH_K,\cH_{q\boxtimes K})$ combined
with global $V$-module naturality does not by itself imply
\eqref{cross}: pinpointing a single generating vector $\xi\in\cH_q(I)$
across all sectors genuinely requires compatibility with the
sector-changing complementary operators $R(\eta,\widetilde I')$.

\subsection{Smeared charged insertions between bigons}
\label{sec:charged-bigon-regularization}

We now couple neutral localized bigons to unbounded smeared VOA
intertwining operators. Throughout this subsection we work with the base
categorical extension and the VOA--net tensorator fixed in
Section~\ref{sec:fields}, using that identification for all module
tensor products and suppressing associators and unitors coherently; all
analytic hypotheses invoked below hold for
$V=L_{\mathfrak{sl}_2}(10,0)$. The central analytic issue is that
complementary localized unitaries transporting $\cH_0$ to a charged
sector $\cH_K$ do not preserve energy-smooth vectors. Defining the
bigon-sandwiched smeared field on its \emph{full natural domain} rather
than only on smooth vectors resolves this domain mismatch: the resulting
closed operator $S_K$ is unitarily conjugate to its vacuum
representative $S_0$, allowing us both to construct recognized bounded
families by spectral functional calculus and to reduce unregularized
sectorwise boundedness entirely to the vacuum sector.

To fix notation, let $q$ be a finite charge object, $u\in W_q$ a
homogeneous vector, and $f\in C_c^\infty(\widetilde I)$. Denote by
\[
 T_K=\overline{\Gamma_K(u,f)}:
 \cH_K\longrightarrow\cH_{q\boxtimes K},
 \qquad \cD_K=\bigcap_{m\geq0}\Dom(1+L_0)^m,
\]
the closure of the universal smeared intertwining operator of
\eqref{universal}. By \cite[Theorem~4.42]{GuiCompare} (equipped with its
vacuum second field and energy-bounded formal adjoint, so that the VOA
intertwiner is fixed prior to passing between sectors), the smooth
subspace $\cD_K$ is a core for $T_K$ and
$\cD_{q\boxtimes K}\subset\Dom T_K^*$. Fix also two centrally lifted
localized bigons $C,D\in\Bigon_c(I)$ and set
\[
 b_K=\Pi_{q\boxtimes K}(C),\qquad d_K=\Pi_K(D).
\]
Their locality and sector naturality were established in
Proposition~\ref{neutral-bigons}, while their Sobolev regularity follows
from \cite[Theorem~5.5]{HTAnn}: the annular representation is a
$*$-representation preserving every energy Sobolev space, so
$b_K,d_K,b_K^*,d_K^*$ leave the smooth spaces $\cD_\bullet$ invariant
and act boundedly on each Sobolev space by the closed graph theorem.

\subsubsection{Unitary transport of the full product}

Define the sandwiched product on its full natural domain by
\begin{equation}\label{charged-full-product}
 \begin{split}
 P_K&=b_KT_Kd_K,\\
 \Dom P_K&=\{v\in\cH_K:d_Kv\in\Dom T_K\},
 \qquad S_K=\overline{P_K}.
 \end{split}
\end{equation}
Note that $\Dom P_K$ is taken as the maximal domain of the composition
without assuming that $\cD_K$ forms a core for $P_K$; the next lemma
verifies that $P_K$ is densely defined and closable, and shows that its
closure $S_K$ is unitarily transported from the vacuum sector.

\begin{lemma}[Closed full products are transported from the vacuum]
\label{charged-product-transport}
The operator $P_K$ is densely defined and closable. Moreover, for every
nonzero finite sector $K$ there exists a vector $\nu\in\cH_K(I')$, with
$\widetilde I'$ chosen clockwise to $\widetilde I$, such that
\[
 V_0=R(\nu,\widetilde I')|_{\cH_0}:
       \cH_0\longrightarrow\cH_K
\]
is unitary. For any such $\nu$, the companion operator
\[
 V_q=R(\nu,\widetilde I')|_{\cH_q}:
       \cH_q\longrightarrow\cH_{q\boxtimes K}
\]
is likewise unitary, and one has the exact closed-operator identity
\begin{equation}\label{charged-closed-transport}
 S_K=V_qS_0V_0^*,
\end{equation}
including equality of the full closed-operator domains. Furthermore,
$S_0$ strongly intertwines the representations of $\cA(I')$ on $\cH_0$
and $\cH_q$.
\end{lemma}

\begin{proof}
Since $d_K\cD_K\subset\cD_K\subset\Dom T_K$, the natural domain
$\Dom P_K$ contains $\cD_K$ and is therefore dense in $\cH_K$. Although
left multiplication of a closable operator by an arbitrary bounded
operator need not preserve closability, here Sobolev invariance gives
$b_K^*y\in\cD_{q\boxtimes K}\subset\Dom T_K^*$ for every
$y\in\cD_{q\boxtimes K}$, whence $y\in\Dom P_K^*$ and
\[
 P_K^*y=d_K^*T_K^*b_K^*y.
\]
Consequently $\Dom P_K^*$ contains the dense subspace
$\cD_{q\boxtimes K}$, proving that $P_K$ is closable.

Existence of a unitary right intertwiner $V_0$ follows from the spatial
equivalence of all nonzero separable normal representations of the local
type~III factor $\cA(I)$, as in the proof of
\cite[Proposition~2.6]{GuiUnbounded}. Since the vacuum left and right
creation operators associated to the same localized vector coincide,
\cite[Lemma~2.5]{GuiUnbounded} implies that $V_q$ is unitary as well.
The transport calculation in the proof of
\cite[Theorem~2.10, equation~(2.22)]{GuiUnbounded}, followed by operator
closure, yields the exact identity of closed operators
\begin{equation}\label{charged-T-transport}
 T_KV_0=V_qT_0,
\end{equation}
and hence the full domain equality $\Dom T_K=V_0\Dom T_0$ (not merely
agreement on a smooth core). By neutral locality \eqref{bigon},
\[
 d_KV_0=V_0d_0,\qquad b_KV_q=V_qb_0.
\]
For any $v\in\cH_0$, these commutation relations give the equivalences
\[
 \begin{split}
 V_0v\in\Dom P_K
 &\Longleftrightarrow d_KV_0v\in\Dom T_K\\
 &\Longleftrightarrow V_0d_0v\in V_0\Dom T_0\\
 &\Longleftrightarrow v\in\Dom P_0,
 \end{split}
\]
and on this entire domain $P_KV_0v=V_qP_0v$. Because taking the graph
closure commutes with unitary equivalence on source and target spaces,
\eqref{charged-closed-transport} follows.

Finally, for every unitary $a\in\cA(I')$, strong complementary
intertwining of $T_0$ together with commutation of the neutral local
factors $b_0,d_0\in\cA_V(I)$ with $\cA(I')$ implies
\[
 a\Dom P_0=\Dom P_0,\qquad
 P_0a=\pi_q^{\cA}(a)P_0,
\]
and passing to closures yields strong $\cA(I')$-intertwining for $S_0$.
\end{proof}

\begin{remark}[The smooth-domain issue]\label{rem:smooth-domain-issue}
Because the complementary unitaries $V_0$ and $V_q$ need not preserve
energy-smooth vectors, the transport identity
\eqref{charged-closed-transport} relies on defining $P_K$ on its full
natural domain in \eqref{charged-full-product}, whereas identifying
$S_K$ directly with $\overline{P_K|_{\cD_K}}$ would require a separate
core proof. Nevertheless, whenever an independent geometric construction
produces an everywhere-defined bounded operator $G_K$ agreeing with
$P_K$ on $\cD_K$, one automatically obtains
$G_K=\overline{P_K|_{\cD_K}}\subset S_K$; since $\Dom G_K=\cH_K$, graph
inclusion forces $S_K=G_K$. Thus a bounded extension constructed on the
smooth core suffices to identify the full natural-domain closure $S_K$.
\end{remark}

\subsubsection{Factorization of complementary charged operators}

Once a single unitary pair $(V_0,V_q)$ has been chosen for a sector $K$,
every complementary charged operator into $K$ factors through $(V_0,V_q)$
and an element of the complementary base algebra $\cA(I')$.

\begin{lemma}[One unitary and the complementary algebra suffice]
\label{charged-one-unitary}
With $V_0,V_q$ as in Lemma~\ref{charged-product-transport}, put
\[
 a_\eta=V_0^*R(\eta,\widetilde I')|_{\cH_0}
\]
for each $\eta\in\cH_K(I')$. Then $a_\eta\in\cA(I')$ and
\begin{equation}\label{charged-R-factorization}
 R(\eta)|_{\cH_0}=V_0a_\eta,\qquad
 R(\eta)|_{\cH_q}=V_q\pi_q^{\cA}(a_\eta).
\end{equation}
Consequently, whenever $Z_0:\cH_0\to\cH_q$ is a bounded operator
intertwining $\cA(I')$ and $Z_K=V_qZ_0V_0^*$, the full complementary
charged identity \eqref{cross} holds in sector $K$ for every
$\eta\in\cH_K(I')$.
\end{lemma}

\begin{proof}
Both $V_0$ and $R(\eta,\widetilde I')|_{\cH_0}$ intertwine $\cA(I)$
from $\cH_0$ to $\cH_K$, and $V_0$ is unitary; hence
$a_\eta\in\cA(I)'=\cA(I')$ by vacuum Haag duality, with
$a_\eta\Omega=V_0^*\eta$. The adjoint right-fusion identity
\cite[Proposition~2.2, equation~(2.14)]{GuiUnbounded} together with
\cite[equation~(2.16)]{GuiUnbounded} then gives
\[
 V_q^*R(\eta)|_{\cH_q}
 =R(a_\eta\Omega)|_{\cH_q}
 =\pi_q^{\cA}(a_\eta),
\]
and left multiplication by $V_q$ proves \eqref{charged-R-factorization}.
For $Z_K=V_qZ_0V_0^*$ with $Z_0$ intertwining $\cA(I')$, we therefore
obtain
\[
 \begin{split}
 Z_KR(\eta)|_{\cH_0}
 &=V_qZ_0a_\eta\\
 &=V_q\pi_q^{\cA}(a_\eta)Z_0
 =R(\eta)|_{\cH_q}Z_0,
 \end{split}
\]
using only bounded localization of $\eta$ and $\nu$ and requiring no
energy-smoothness of either vector.
\end{proof}

\subsubsection{Spectral regularization of the closed product}

For any closed densely defined operator $S:\cH\to\cH'$ between Hilbert
spaces, define its smooth polar transform and sharp spectral cutoff by
\[
 \beta_\epsilon(S)=S(1+\epsilon S^*S)^{-1/2}
       \quad(\epsilon>0),\qquad
 \chi_n(S)=S\,1_{[0,n]}(|S|)\quad(n\geq1).
\]
These are everywhere-defined bounded operators $\cH\to\cH'$ of norms at
most $\epsilon^{-1/2}$ and $n$, respectively (the alternative convention
$S(\lambda^2+S^*S)^{-1/2}$ coincides with $\beta_\epsilon(S)$ up to
positive rescaling and reparametrization).

\begin{theorem}[Charged bigon families with spectral regularization]
\label{charged-bigon-spectral}
Under the hypotheses of this subsection, set
\[
 Z_{\epsilon,K}=\beta_\epsilon(S_K),\qquad
 Z_{n,K}=\chi_n(S_K).
\]
Without any boundedness assumption on $S_0$, both families satisfy the
full complementary charged identity \eqref{cross} across all sectors
$K$, with operator norms independent of the nonzero sector $K$. In
particular, there exist bounded-localized vectors
\[
 \xi_\epsilon=Z_{\epsilon,0}\Omega\in\cH_q(I),
 \qquad \xi_n=Z_{n,0}\Omega\in\cH_q(I)
\]
such that
\begin{equation}\label{charged-spectral-recognition}
 Z_{\epsilon,K}=L(\xi_\epsilon,\widetilde I)|_{\cH_K},
 \qquad
 Z_{n,K}=L(\xi_n,\widetilde I)|_{\cH_K}.
\end{equation}

If $q$ is the underlying object of a finite $Q$-system
$Q=(q,\mu,\iota)$, then for every unitary left $Q$-module $(K,\mu_K)$,
\begin{equation}\label{charged-spectral-Q}
 \begin{aligned}
 z_\epsilon&=\mu Z_{\epsilon,q}\in\cB_Q(\widetilde I),&
 \pi^Q_{K,I}(z_\epsilon)&=\mu_KZ_{\epsilon,K},\\
 z_n&=\mu Z_{n,q}\in\cB_Q(\widetilde I),&
 \pi^Q_{K,I}(z_n)&=\mu_KZ_{n,K}.
 \end{aligned}
\end{equation}
Finally, for every $v\in\Dom S_K$, one has $Z_{\epsilon,K}v\to S_Kv$ as
$\epsilon\downarrow0$ and $Z_{n,K}v\to S_Kv$ as $n\to\infty$.
\end{theorem}

\begin{proof}
By \eqref{charged-closed-transport}, $S_K^*S_K=V_0S_0^*S_0V_0^*$, so
functional calculus yields, for either regularization $Z_K=Z_{\epsilon,K}$
or $Z_K=Z_{n,K}$,
\begin{equation}\label{charged-regularized-transport}
 Z_K=V_qZ_0V_0^*,
\end{equation}
which immediately implies $\|Z_K\|=\|Z_0\|$ for every nonzero $K$.
Because $S_0$ strongly intertwines every unitary in $\cA(I')$, the
self-adjoint operator $S_0^*S_0$ and all of its spectral projections
commute with the vacuum action of $\cA(I')$, whence $Z_0$ intertwines
$\cA(I')$. Lemma~\ref{charged-one-unitary} then establishes
\eqref{cross} for every sector $K$, and Lemma~\ref{recognize} together
with Corollary~\ref{transfer} gives \eqref{charged-spectral-recognition}
and \eqref{charged-spectral-Q}. Lastly, polar decomposition and
dominated convergence for the spectral measure of $|S_K|$ yield strong
convergence to $S_K$ on $\Dom S_K$ as $\epsilon\downarrow0$ and
$n\to\infty$.
\end{proof}

While Theorem~\ref{charged-bigon-spectral} produces recognized elements
of $\cB_Q(\widetilde I)$ without any prior bound on $S_0$, spectral
regularization is inherently nonlinear in the charge vector $u$, need
not vary holomorphically with geometric moduli or commute with sewing
composition, and depends on the order of operations in
\eqref{charged-spectral-Q}: one must apply the polar transform to the
universal charged operator $S_K$ \emph{before} compressing by $\mu_K$,
since $\mu_K$ does not commute with the functional calculus of $|S_K|$.
Removing the spectral cutoff altogether—so as to obtain linear,
norm-holomorphic, and sewable geometric insertions—reduces by the
following criterion to a single norm bound in the vacuum sector.

\begin{corollary}[Vacuum-only boundedness criterion]
\label{charged-vacuum-criterion}
The following four conditions are equivalent:
\begin{enumerate}
 \item $S_0$ is bounded;
 \item $\sup_n\|Z_{n,0}\|<\infty$;
 \item $S_K$ is bounded for some nonzero sector $K$;
 \item $S_K$ is bounded for every nonzero sector $K$.
\end{enumerate}
Whenever these conditions hold, $\|S_K\|=\|S_0\|$ for every nonzero $K$,
the unregularized family $S_K$ satisfies \eqref{cross}, and
\[
 S_K=L(S_0\Omega,\widetilde I)|_{\cH_K},\qquad
 \pi^Q_{K,I}(\mu S_q)=\mu_KS_K.
\]
In particular, for the smeared-field and localized-bigon prescription
\eqref{charged-full-product}, establishing an unregularized bounded
insertion across all sectors requires only a norm estimate in the vacuum
sector.
\end{corollary}

\begin{proof}
Equivalence of (1) and (2) is immediate from the spectral theorem, while
equivalence with (3) and (4) together with equality of norms follows
from the unitary transport formula \eqref{charged-closed-transport}.
Applying Lemma~\ref{charged-one-unitary}, Lemma~\ref{recognize}, and
Corollary~\ref{transfer} directly to $Z_K=S_K$ yields the remaining
assertions.
\end{proof}

\begin{corollary}[Uniform strong limits can be tested in the vacuum]
\label{charged-strong-limit}
Let $Z_K^{(m)}$ be a sequence of bounded recognized charged families
associated to the same interval $\widetilde I$ and charge $q$. If
$\sup_m\|Z_0^{(m)}\|<\infty$ and $Z_0^{(m)}\to Z_0$ strongly on $\cH_0$,
then $Z_K^{(m)}$ converges strongly on $\cH_K$ for every finite sector
$K$, and the limiting family is recognized and satisfies \eqref{cross}.
The analogous conclusion holds for strong-$*$ convergence between the
respective source and target spaces.
\end{corollary}

\begin{proof}
Fixing a single unitary pair $(V_0,V_q)$ for each nonzero sector $K$,
recognition and categorical locality give
$Z_K^{(m)}=V_qZ_0^{(m)}V_0^*$ for all $m$. Passing to the strong (or
strong-$*$) limit in this relation and in the $\cA(I')$-intertwining
identity for $Z_0^{(m)}$, and then applying
Lemma~\ref{charged-one-unitary} and Lemma~\ref{recognize}, proves all
claims.
\end{proof}

\subsubsection{A finite operator test for \texorpdfstring{$\mathrm{SU}(2)_{10}$}{SU(2)\_10}}

For the families constructed via \eqref{charged-full-product}, unitary
transport verifies \eqref{cross} automatically. For an arbitrary bounded
family $Z_K$ satisfying global $V$-module naturality, one can instead
reduce \eqref{cross} across the entire category $\Rep V$ to ten concrete
operator identities involving the spin-$1/2$ generating sector $x=V_1$.

Fix $\nu_x\in\cH_x(I')$ such that $R(\nu_x,\widetilde I')|_{\cH_0}$ is
unitary, and define for every finite sector $K$ the unitary right
shift
\[
 W_K=R(\nu_x,\widetilde I')|_{\cH_K}:
           \cH_K\longrightarrow\cH_{K\boxtimes x}.
\]
Here \emph{global naturality} of a family $Z_K:\cH_K\to\cH_{q\boxtimes K}$
means that $Z_{K'}F=(1_q\boxtimes F)Z_K$ for every bounded $V$-module
morphism $F:K\to K'$.

\begin{proposition}[Ten generator identities suffice]
\label{charged-ten-tests}
Let $Z_K:\cH_K\to\cH_{q\boxtimes K}$ be a bounded, globally natural
family indexed by all finite $\mathrm{SU}(2)_{10}$ sectors, and assume
that $Z_0$ intertwines $\cA(I')$. Then the full complementary charged
identity \eqref{cross} holds for all sectors $K$ and all
$\eta\in\cH_K(I')$ if and only if the ten bounded-operator identities
\begin{equation}\label{charged-ten-equations}
 Z_{V_j\boxtimes x}W_{V_j}
   =W_{q\boxtimes V_j}Z_{V_j},
 \qquad j=0,1,\ldots,9,
\end{equation}
hold on $\cH_{V_j}$.
\end{proposition}

\begin{proof}
The level-ten fusion rules $V_0\boxtimes x=V_1$ and
$V_j\boxtimes x=V_{j-1}\oplus V_{j+1}$ ($1\leq j\leq9$) imply both that
each simple sector $V_j$ ($0\leq j\leq10$) embeds as a direct summand of
$x^{\boxtimes j}$ and that every simple summand of $x^{\boxtimes n}$ has
spin label at most $n$. By global naturality of $Z$ and of the right
operators $W_\bullet$, the ten identities \eqref{charged-ten-equations}
extend to arbitrary finite direct sums of $V_0,\ldots,V_9$, and hence to
$K=x^{\boxtimes n}$ for all $0\leq n\leq9$.

An induction on $n$ therefore gives
\[
 Z_{x^{\boxtimes n}}V_{n,0}=V_{n,q}Z_0,
 \qquad 0\leq n\leq10,
\]
where $V_{n,0}$ and $V_{n,q}$ denote the $n$-fold compositions of the
successive unitaries $W_\bullet$ starting from $\cH_0$ and $\cH_q$. By
the right-fusion identity
\cite[Proposition~2.2, equation~(2.12)]{GuiUnbounded}, these products
coincide with $R(\nu_n,\widetilde I')|_{\cH_0}$ and
$R(\nu_n,\widetilde I')|_{\cH_q}$ for a single localized vector
$\nu_n\in\cH_{x^{\boxtimes n}}(I')$, and both are unitary.
Lemma~\ref{charged-one-unitary} then establishes the full complementary
identity \eqref{cross} in sector $x^{\boxtimes n}$ for $0\leq n\leq10$.
Choosing an isometric $V$-module embedding $e:V_j\hookrightarrow
x^{\boxtimes j}$, applying \eqref{cross} in sector $x^{\boxtimes j}$ to
$e\eta$ ($\eta\in\cH_{V_j}(I')$), and cancelling the isometry
$1_q\boxtimes e$ via global naturality of $Z$ and $R$ yields
\eqref{cross} for each simple sector $V_j$, and hence by direct sums for
every finite sector $K$. Conversely, if \eqref{cross} holds, then
Lemma~\ref{recognize} gives $Z_K=L(\xi,\widetilde I)|_{\cH_K}$, whose
categorical locality with $R(\nu_x,\widetilde I')$ immediately implies
\eqref{charged-ten-equations}.
\end{proof}

\subsubsection{Relation to annular transport fusion}

It is instructive to compare this setup with Tener's annular transport
formalism \cite{Tener} and Gui's smeared-intertwiner tensorator
\cite{GuiCompare}. Given module net representations and a local creation
intertwiner, \cite[Theorem~4.11]{Tener} constructs a unitary from Connes
fusion onto a transport module characterized by annular creation
operators; \cite[Theorem~4.16]{Tener} establishes net intertwining after
projection onto the maximal local submodule, and
\cite[Corollaries~4.17--4.18]{Tener} identify the full Connes fusion
representation whenever that maximal local part exhausts the transport
module. Gui \cite[Definition~4.39 and Theorems~4.40 and~4.42]{GuiCompare}
fixes the categorical tensorator through closures of smeared VOA
intertwiners independently of the generating family. Matching the two
constructions for a partially thin geometric insertion requires
identifying their operator prescriptions—with all normalizations,
central lifts, and coordinate germs retained—on a characterizing dense
subspace, something that neutral annular integration and complementary
localization alone do not supply.

Corollary~\ref{charged-vacuum-criterion} divides this task for
\eqref{charged-full-product} into a vacuum norm estimate and a
dense-core geometric identification. We carry out both steps first for
charges inside a local conformal extension in
Subsection~\ref{sec:charged-extension-bigons} and then for all eleven
simple $\mathrm{SU}(2)_{10}$ charges via Virasoro spectator compression
in Subsection~\ref{sec:all-charge-bigons}, providing the single-insertion
building blocks for finite retained-seam sewing in
Section~\ref{sec:bounded-sewing} and for general marked, positive-collar
genus-zero surfaces in Sections~\ref{sec:ambient-coset-trinions}
and~\ref{sec:genus-zero-sewing}.

\subsection{Charged insertions from the local conformal extension}
\label{sec:charged-extension-bigons}

Whenever a charge $q\in\Rep V$ embeds isometrically into a strongly
local conformal VOA extension $V\subset U$, the vacuum creation
intertwiner $\Gamma_0(u,z)$ is compressed directly from the local
vertex operator $Y_U(j_qu,z)$ of $U$. In that setting, Henriques--Tener
\cite[Proposition~8.4 and Remark~8.6]{HTVOA} proved that composing a
closed smeared vacuum field on the right with a partially thin left
factor $D$ of a round annulus produces a bounded local operator in
$\cA_U(I)$, provided the smearing support lies inside the thick portion
of the outgoing boundary of $D$. Compressing this ambient bound back to
$V$ verifies the vacuum criterion of
Corollary~\ref{charged-vacuum-criterion} without any spectral cutoff,
also provides the smeared comparison used to identify point insertions on reflected bigons
$\widehat D=D^\dagger D$, and—applied to the conformal inclusion
$L_{\mathfrak{sl}_2}(10,0)\subset U=L_{\mathfrak{so}_5}(1,0)$—separates
the two exceptional $V_6$ multiplicity channels in the $E_6$ linking
algebra. The pointwise Gram identity distinguishing the two channels uses the normalized linking vacuum.

\subsubsection{Localized left factors of round annuli}

Let $D$ be a centrally lifted annulus whose outgoing boundary is
parametrized by the standard unit circle and which admits a holomorphic
embedding into $\overline{\mathbb D}\setminus\{0\}$. Equivalently, the
underlying annulus of $D$ is a left factor of a round annulus in the
sense of \cite[Definition~7.8 and Proposition~8.4]{HTVOA}: there exist
$0<r<1$ and an annulus $B$ with compatible central lifts such that
\begin{equation}\label{charged-annular-factor}
 \Pi_H(D)\Pi_H(B)=r^{L_0^H}
\end{equation}
in every positive-energy representation $H$ under consideration, an
identity that fixes our lift convention. For local comparison we take
$D\in\Bigon_c(I)$ with the localized lift of Subsection~\ref{sec:bigons},
and choose an open subinterval $J\Subset I$ containing the closed
smearing support such that
\begin{equation}\label{charged-thick-support}
 \overline J\cap\partial_{\mathrm{in}}D=\varnothing.
\end{equation}

This geometric class is nonempty and completely explicit: fixing a
smooth radial profile $0<\rho\leq1$ on $S^1$ with $\rho\equiv1$ on $I'$
and $\rho<1$ on a neighborhood of $\overline J$, the region bounded by
$\gamma_{\mathrm{in}}(e^{it})=\rho(e^{it})e^{it}$ and
$\gamma_{\mathrm{out}}(e^{it})=e^{it}$ defines a localized bigon
$D\in\Bigon_c(I)$ satisfying \eqref{charged-thick-support}, while any
concentric circle of radius $0<r<\min\rho$ supplies the complementary
right factor $B$ in \eqref{charged-annular-factor}. Because
$\rho\equiv1$ along $I'$, $D$ retains the full complementary thin arc
$I'$ rather than imposing a globally thick heat collar, yet provides a
strictly thick collar throughout a neighborhood of $\overline J$.

\subsubsection{Charges contained in a local extension}

Assume that $V$ satisfies the analytic hypotheses of
Section~\ref{subsec:analytic-hypotheses}, and let $V\subset U$ be a
conformal unitary VOA extension with $U$ strongly local and energy
bounded, so that $V$ and $U$ share the same conformal vector and
Virasoro action on the embedded subspace. Suppose that a finite charge $q\in\Rep V$
admits an isometric $V$-module embedding
\[
 j_q:W_q\hookrightarrow U,
\]
and write $j_0:V\hookrightarrow U$ for the vacuum inclusion, with all
module embeddings and Hilbert normalizations fixed. For every
homogeneous $u\in W_q$, the VOA unit axiom furnishes the exact algebraic
creation identity
\begin{equation}\label{charged-vacuum-compression}
 j_q\Gamma_0(u,z)=Y_U(j_qu,z)j_0,
\end{equation}
which carries no adjustable scalar factor, as evaluating both sides on
$\Omega$ yields $j_qe^{zL_{-1}}u=e^{zL_{-1}}j_qu$.

\begin{theorem}[One-sided bigons bound the charged smeared fields]
\label{charged-extension-smear}
Under the hypotheses above, let $D\in\Bigon_c(I)$ satisfy
\eqref{charged-annular-factor}--\eqref{charged-thick-support}. Then for
every $f\in C_c^\infty(\widetilde J)$ and every finite base sector $K$,
the full natural-domain product
\begin{equation}\label{charged-one-sided-Z}
 Z_K(u,f;D)=T_K(u,f)\Pi_K(D)
\end{equation}
is everywhere defined and bounded on $\cH_K$, without any spectral
transform or truncation. Its operator norm is independent of the nonzero
sector $K$, and the family $Z_K(u,f;D)$ satisfies the full complementary
charged identity \eqref{cross}. The same conclusions (with the evident
submultiplicative norm bound) hold after left composition with any
localized bigon $C\in\Bigon_c(I)$:
\begin{equation}\label{charged-two-sided-Z}
 \Pi_{q\boxtimes K}(C)T_K(u,f)\Pi_K(D),
 \qquad C\in\Bigon_c(I).
\end{equation}
\end{theorem}

\begin{proof}
By \cite[Theorem~8.9(ii)]{HTVOA}, the VOA recovered from the local net
$\cA_U$ coincides with the strongly local VOA $U$. Applying
\cite[Proposition~8.4 and Remark~8.6]{HTVOA} to its closed smeared
vertex operator therefore yields a bounded local operator
\begin{equation}\label{charged-U-bounded}
 F_U=\overline{Y_U(j_qu,f)}\,\Pi_U(D)\in\cA_U(I),
\end{equation}
where we convert between the smearing measure $f(z)\,dz/(2\pi i)$ of
\eqref{universal} and the Henriques--Tener convention: for a homogeneous
vector $u$ of conformal weight $h$, Gui's measure corresponds to the
Henriques--Tener test function $z^{1-h}f(z)$, which has identical
compact support in $J$ (here $h\in\mathbb Z$ because $W_q\subset U$, and
the chosen argument branch on $\widetilde J$ effects the same conversion
for arbitrary real $h$).

Because $j_0$ and $j_q$ intertwine the common Virasoro action, they
intertwine the annular operators $\Pi_\bullet(D)$ as well. On the smooth
core $\cD_0$, Sobolev preservation $\Pi_0(D)\cD_0\subset\cD_0$ together
with \eqref{charged-vacuum-compression} gives
\[
 T_0(u,f)\Pi_0(D)=j_q^*F_Uj_0.
\]
Now $T_0(u,f)\Pi_0(D)$ on its full natural domain is a closed operator,
being the composition of a closed operator with a bounded operator on
the right. Since it agrees on the dense subspace $\cD_0$ with the
bounded everywhere-defined operator $j_q^*F_Uj_0$, its closed graph
contains—and hence coincides with—the entire graph of $j_q^*F_Uj_0$,
proving that $Z_0(u,f;D)=j_q^*F_Uj_0$ with full domain $\cH_0$.

Applying Lemma~\ref{charged-product-transport} with the left bigon equal
to the identity (so that $P_K$ is already closed) transports this
everywhere-defined bounded operator to $Z_K(u,f;D)$ across every finite
sector $K$, and Lemma~\ref{charged-one-unitary} establishes
\eqref{cross} and equality of norms across nonzero sectors. Left
multiplication by $\Pi_{q\boxtimes K}(C)$ in \eqref{charged-two-sided-Z}
preserves boundedness and \eqref{cross} by neutral locality
\eqref{bigon} (or directly by the two-sided transport formula
\eqref{charged-closed-transport}).
\end{proof}

\subsubsection{A point-insertion form between reflected bigons}

To pass from smeared fields to holomorphic point insertions, we work on
the reflected bigon obtained by gluing $D$ to its conjugate annulus
$D^\dagger$ (represented in the complex plane by $z\mapsto\bar z^{-1}$):
\[
 \widehat D=D^\dagger D,
\]
equipped with the conjugate central lift so that
$\Pi_H(D^\dagger)=\Pi_H(D)^*$. Fix a connected, simply connected open
neighborhood $\mathcal O\subset\mathring{\widehat D}$ of the arc $J$,
together with a continuous argument branch on $\mathcal O$. For each
positive-energy representation $H$ under consideration, define the
annular preimage subspace
\begin{equation}\label{charged-preimage-cores}
 \mathcal E_H=\Pi_H(D)^{-1}W_H
             =\Pi_H(B)W_H\subset\cD_H,
\end{equation}
where equality of the two expressions (absorbing any central-lift scalar
from \eqref{charged-annular-factor} into $B$) and density of
$\mathcal E_H$ follow from \cite[Lemma~7.9]{HTVOA}, while inclusion in
the smooth domain $\cD_H$ follows from \cite[Theorem~5.5]{HTAnn}.

For $z\in\mathcal O$, define a sesquilinear form on
$\mathcal E_{q\boxtimes K}\times\mathcal E_K$ by
\begin{equation}\label{charged-independent-point-form}
 \mathfrak z_{K,z}(y,x)
  =\left\langle\Pi_{q\boxtimes K}(D)y,
       \Gamma_K(u,z)\Pi_K(D)x\right\rangle,
 \quad
 x\in\mathcal E_K,\quad
 y\in\mathcal E_{q\boxtimes K}.
\end{equation}
Because both $\Pi_K(D)x\in W_K$ and
$\Pi_{q\boxtimes K}(D)y\in W_{q\boxtimes K}$ have finite energy, the
pairing in \eqref{charged-independent-point-form} reduces to a finite
sum of complex powers of $z$ along the chosen branch, and is therefore
unambiguously defined prior to constructing any Hilbert-space-valued
point operator.

\begin{theorem}[Bounded reflected-bigon point insertion]
\label{charged-reflected-point}
For every $z\in\mathcal O$, the sesquilinear form
\eqref{charged-independent-point-form} extends uniquely to a bounded
operator
\[
 G_K(u,z;D):\cH_K\longrightarrow\cH_{q\boxtimes K}.
\]
For fixed $u$ and $D$, the operator family $z\mapsto G_K(u,z;D)$ is
norm-holomorphic on $\mathcal O$, independent of any auxiliary localized
unitaries used in its construction, and satisfies \eqref{cross} at every
$z\in\mathcal O$, with $\|G_K(u,z;D)\|=\|G_0(u,z;D)\|$ for every nonzero
sector $K$. Moreover, for every $f\in C_c^\infty(\widetilde J)$,
\begin{equation}\label{charged-point-smear-exact}
 \int_J f(z)G_K(u,z;D)\frac{dz}{2\pi i}
  =\Pi_{q\boxtimes K}(D)^*T_K(u,f)\Pi_K(D),
\end{equation}
where the integral converges in operator norm. In the vacuum sector,
$G_0(u,z;D)$ coincides with the compressed block of the geometric
annular point insertion of \cite[Section~6]{HTVOA} in the local
extension $U$:
\begin{equation}\label{charged-point-geometric-vacuum}
 G_0(u,z;D)
   =j_q^*\Pi_U(\widehat D)\bigl[(j_qu)(z)\bigr]j_0.
\end{equation}
\end{theorem}

\begin{proof}
\emph{Step 1: Vacuum geometry.}
By \cite[Lemmas~6.8--6.9 and~6.13]{HTVOA}, the geometric annular
point-insertion operator on the right-hand side of
\eqref{charged-point-geometric-vacuum} is bounded, intertwines
$\cA_V(I')$, and depends norm-holomorphically on $z\in\mathcal O$.
Combining the finite-energy matrix-coefficient formula
\cite[Lemma~7.10, equation~(101)]{HTVOA} in $U$ with the algebraic
creation identity \eqref{charged-vacuum-compression} shows that the
matrix coefficients of this bounded operator coincide with
$\mathfrak z_{0,z}(y,x)$ for all $x\in\mathcal E_0$ and
$y\in\mathcal E_q$. Integrating that matrix-coefficient identity against
$f\in C_c^\infty(\widetilde J)$ gives \eqref{charged-point-smear-exact}
for $K=0$: both sides are bounded (by norm holomorphy on compact support
and by Theorem~\ref{charged-extension-smear}, respectively) and agree on
the dense subspaces $\mathcal E_0$ and $\mathcal E_q$, hence coincide as
bounded operators on $\cH_0$.

\emph{Step 2: Transport and uniqueness across all base sectors.}
For a fixed nonzero sector $K$, choose complementary localized unitaries
$V_0,V_q$ as in Lemma~\ref{charged-product-transport} and define a
candidate family
\[
 \widetilde G_K(z)=V_qG_0(z)V_0^*,\qquad z\in\mathcal O.
\]
Clearly $\widetilde G_K(z)$ is bounded and norm-holomorphic on
$\mathcal O$, and because $G_0(z)$ intertwines $\cA_V(I')$,
Lemma~\ref{charged-one-unitary} implies that $\widetilde G_K(z)$
satisfies \eqref{cross}. Integrating against
$f\in C_c^\infty(\widetilde J)$ and applying the smeared transport
identity \eqref{charged-closed-transport} to \eqref{charged-point-smear-exact}
at $K=0$ yields
\[
 \int_J f(z)\widetilde G_K(z)\frac{dz}{2\pi i}
 =\Pi_{q\boxtimes K}(D)^*T_K(u,f)\Pi_K(D).
\]
Now pair both sides with $x\in\mathcal E_K$ and
$y\in\mathcal E_{q\boxtimes K}$. Since $\Pi_K(D)x$ and
$\Pi_{q\boxtimes K}(D)y$ have finite energy, the definition of the
smeared VOA intertwiner $T_K(u,f)$ gives
\[
 \int_J f(z)\Bigl(
  \langle y,\widetilde G_K(z)x\rangle
  -\mathfrak z_{K,z}(y,x)\Bigr)\frac{dz}{2\pi i}=0
\]
for every $f\in C_c^\infty(\widetilde J)$. Because both
$z\mapsto\langle y,\widetilde G_K(z)x\rangle$ and
$z\mapsto\mathfrak z_{K,z}(y,x)$ are holomorphic on the connected open
set $\mathcal O$, vanishing of their difference as a distribution along
the arc $J\subset\mathcal O$ forces pointwise equality on $J$ and hence
throughout $\mathcal O$ by the identity theorem. Thus
$\widetilde G_K(z)$ extends the independently prescribed form
\eqref{charged-independent-point-form}; density of $\mathcal E_K$ and
$\mathcal E_{q\boxtimes K}$ renders this bounded extension unique—and in
particular independent of the auxiliary unitaries $V_0,V_q$—while
unitary conjugacy gives $\|G_K(u,z;D)\|=\|G_0(u,z;D)\|$.
\end{proof}

\subsubsection{The exceptional charge and nonlocal boundary compression}

Specializing to the conformal embedding
\[
 V=L_{\mathfrak{sl}_2}(10,0)
 \subset U=L_{\mathfrak{so}_5}(1,0),\qquad
 U\downarrow_V=V_0\oplus V_6,
\]
we see that Theorems~\ref{charged-extension-smear}
and~\ref{charged-reflected-point} apply directly to the integer-spin
exceptional charge $q=V_6$ ($h_6=1$) via its isometric inclusion into
$U$. The resulting operator bounds hold in \emph{every}
finite base sector $K\in\Rep V$, regardless of whether $K$ lifts to a
local $U$-module: the local extension $U$ is used solely to control the
vacuum operator on $\cH_0$, after which cross-sector transport proceeds
entirely inside the fixed base categorical extension of $\cA_V$.

Let $\mathsf Q=(Q,\mu,\iota)$ be the noncommutative linking $Q$-system,
and fix a $V$-module isometry $k:q\to Q$ selecting one of its $V_6$
charge summands with its prescribed block normalization. Writing $F_K$
for either the smeared family $Z_K(u,f;D)$ or the reflected point family
$G_K(u,z;D)$, Lemma~\ref{recognize} and Corollary~\ref{transfer} yield
\begin{equation}\label{charged-q6-boundary-transfer}
 \begin{split}
 b_{u,F}&=\mu(k\boxtimes1_Q)F_Q
              \in\cB_{\mathsf Q}(\widetilde I),\\
 \pi^{\mathsf Q}_{K,I}(b_{u,F})
       &=\mu_K(k\boxtimes1_K)F_K,
 \end{split}
\end{equation}
without requiring commutativity or dyslecticness of $\mathsf Q$. Thus
both smeared and pointwise insertions of $V_6$ compress cleanly to the
linking corners and intertwine fixed-cut Connes multiplication.

\begin{corollary}[The two exceptional multiplicity channels remain distinct]
\label{charged-two-v6-gram}
Let $e_a:V_6\to E_{11}$ ($a=1,2$) be two fixed orthogonal $V$-module
isometries—for instance, the $5$- and $7$-intermediate-channel basis of
Section~\ref{sec:e6}—and set $k_a=k_{11}e_a$. For any recognized family
$F_K$ from Theorem~\ref{charged-extension-smear} or
Theorem~\ref{charged-reflected-point}, put $\xi=F_0\Omega$ and
\[
 b_a=\mu(k_a\boxtimes1_Q)F_Q\in\cB_{\mathsf Q}(\widetilde I).
\]
Then $b_a=P_1b_aP_1$ and, in the normalized linking vacuum $\Omega_Q$,
\begin{equation}\label{charged-two-v6-linking-gram}
 b_a\Omega_Q=k_a\xi,\qquad
 \langle\Omega_Q,b_a^*b_b\Omega_Q\rangle
      =\delta_{ab}\|\xi\|^2.
\end{equation}
With $t_1=d/(1+d)$ and the normalized diagonal-corner vacuum
$\Omega_M=t_1^{-1/2}P_1\Omega_Q$, one consequently has
\begin{equation}\label{charged-two-v6-corner-gram}
 \langle\Omega_M,b_a^*b_b\Omega_M\rangle
      =\frac{\delta_{ab}}{t_1}\|\xi\|^2,
\end{equation}
while the fields $\widetilde b_a=\sqrt{t_1}\,b_a$ corresponding to the
independently normalized diagonal algebra embedding
$f_{11}=\sqrt{t_1}\,k_{11}$ satisfy
\[
 \langle\Omega_M,\widetilde b_a^*\widetilde b_b\Omega_M\rangle
      =\delta_{ab}\|\xi\|^2
\]
(and more generally $\delta_{ab}\langle\xi,\xi'\rangle$ when pairing two
recognized families with vacuum vectors $\xi$ and $\xi'$). In
particular, for the reflected point-insertion family $G_K(u,z;D)$ and
any nonzero homogeneous $u\in V_6$, the vector
$\xi=G_0(u,z;D)\Omega$ is nonzero at every $z\in\mathcal O$, so the two
compressed point-insertion operators $b_1(z)$ and $b_2(z)$ are linearly
independent.
\end{corollary}

\begin{proof}
By Lemma~\ref{recognize}, $F_K=L(\xi,\widetilde I)|_{\cH_K}$, so
$b_a=\mu L(k_a\xi,\widetilde I)|_{\cH_Q}$ and the unit and state--field
identities give $b_a\Omega_Q=k_a\xi$. Since $k_a\xi$ lies in the
$P_1R_1$ corner block, the fixed-cut corner projection formula of
Section~\ref{sec:fixed-cut} gives
\[
 P_1b_aP_1=T_Q(P_1R_1k_a\xi)=T_Q(k_a\xi)=b_a.
\]
Mutual orthogonality $k_a^*k_b=\delta_{ab}1_{V_6}$ then yields
\eqref{charged-two-v6-linking-gram}; corner support
$b_a\Omega_M=t_1^{-1/2}k_a\xi$ immediately gives
\eqref{charged-two-v6-corner-gram}; and \eqref{eq:iota} identifies the
normalized diagonal-corner fields as $\widetilde b_a=\sqrt{t_1}\,b_a$
(note that these diagonal Gram relations are invariant under unitary
basis changes and independent rephasings of $e_1,e_2$, leaving their
relative phase to be fixed by three-point structure constants).

Finally, for $F_K=G_K(u,z;D)$ with $u\in V_6\setminus\{0\}$ homogeneous,
\cite[Lemma~7.9]{HTVOA} furnishes $x\in\mathcal E_0$ and
$y\in\mathcal E_{V_6}$ satisfying $\Pi_0(D)x=\Omega$ and
$\Pi_{V_6}(D)y=u$. Evaluating \eqref{charged-independent-point-form} on
$(y,x)$ and using orthogonality of distinct $L_0$-eigenspaces gives
\[
 \langle y,G_0(u,z;D)x\rangle
 =\langle u,e^{zL_{-1}}u\rangle=\|u\|^2>0,
\]
so $G_0(u,z;D)\neq0$. Since $G_0(u,z;D)$ intertwines $\cA(I')$ and
$\Omega$ is separating for bounded $\cA(I')$-intertwiners by
Reeh--Schlieder cyclicity, $\xi=G_0(u,z;D)\Omega$ cannot vanish, making
the $2\times2$ Gram matrix in \eqref{charged-two-v6-linking-gram}
strictly positive definite at every $z\in\mathcal O$.
\end{proof}

While the conformal extension $U=L_{\mathfrak{so}_5}(1,0)$ captures only
the integer-weight subsectors $V_0$ and $V_6$, the same one-sided and
reflected localized-bigon geometries extend to every charge of
$\mathrm{SU}(2)_{10}$ once fractional spins are neutralized by an
auxiliary Virasoro spectator, as we establish next.

\subsection{A spectator construction for every \texorpdfstring{$\mathrm{SU}(2)$}{SU(2)} charge at level ten}
\label{sec:all-charge-bigons}

Nine of the eleven simple $\mathrm{SU}(2)_{10}$ sectors—including the
generating spin-$1/2$ charge $V_1$ of conformal weight $h_1=1/16$—have
non-integral conformal weights and therefore cannot embed into any
strongly local conformal extension of $V=L_{\mathfrak{sl}_2}(10,0)$. To
obtain unregularized vacuum norm bounds for all eleven simple charges on
an equal footing, we embed $V$ diagonally into the tenfold level-one
ambient VOA $\mathcal U=L_{\mathfrak{sl}_3}(1,0)^{\otimes10}$, whose
coset stress tensor $\omega_C=\omega_{\mathcal U}-\omega_V$ generates a
commuting unitary Virasoro VOA $C=L(35/2,0)$. Inside $\mathcal U$, each
simple charge $V_j$ ($0\leq j\leq10$) pairs isometrically with an
irreducible coset Virasoro spectator module $N_j=L(35/2,\Delta_j)$ of
complementary weight $\Delta_j=j-h_j$, so that their tensor highest
vector becomes a total Virasoro primary of integer weight
$h_j+\Delta_j=j\in\mathbb Z$. Slicing the local $\mathcal U$-field and
annular operators against fixed spectator states then isolates the pure
$V$-intertwiner on $\cH_0$ without adjustable constants or spectral
cutoffs, after which transport via the fixed tensorator of
Section~\ref{sec:fields} and noncommutative $Q$-compression extend
one-sided smeared bounds, reflected point insertions, and fixed-cut
Connes evaluations to every charge object in $\Rep V$.

\subsubsection{The diagonal embedding and its Virasoro coset}

Set
\[
 V=L_{\mathfrak{sl}_2}(10,0),\qquad
 \mathcal U=L_{\mathfrak{sl}_3}(1,0)^{\otimes10}.
\]
Inside each $\mathfrak{sl}_3$ tensor factor, select the root
$\mathfrak{sl}_2$-subalgebra spanned by
\[
 e=E_{12},\qquad f=E_{21},\qquad
 h=\operatorname{diag}(1,-1,0),
\]
and embed $V$ into $\mathcal U$ via the diagonal sum of currents. With
respect to the normalized invariant bilinear form
$\kappa(X,Y)=\Tr(XY)$ on $\mathfrak{sl}_3$, whose restriction satisfies
$\kappa(e,f)=1$ and $\kappa(h,h)=2$, each single-factor inclusion has
affine index~$1$ and the diagonal embedding has level~$10$. By
\cite[Example~8.7 and Corollary~8.2]{CKLW}, $\mathcal U$ is a simple,
strongly local unitary VOA of central charge $c_{\mathcal U}=20$.

Write $V_j=L_{\mathfrak{sl}_2}(10,j)$ ($0\leq j\leq10$) and normalize
its horizontal highest-weight vector $u_j$ to have unit norm. The affine
ground conformal weights and central charges are given by
\begin{equation}\label{spectator-central-weights}
 h_j=\frac{j(j+2)}{48},\qquad c_V=\frac52,\qquad
 c_C=c_{\mathcal U}-c_V=\frac{35}{2}.
\end{equation}
Either by direct Sugawara commutator calculation or by
\cite[Proposition~5.31]{CKLW}, the coset conformal vector
\[
 \omega_C=\omega_{\mathcal U}-\omega_V
\]
commutes with the diagonal $\widehat{\mathfrak{sl}}_2$-action and
generates a simple unitary Virasoro VOA $C=L(35/2,0)$ with nonnegative
energy spectrum; we use only this Virasoro subalgebra $C$ of the full
coset, requiring no rationality hypothesis on $C$ or on the full
commutant of $V$ in $\mathcal U$.

To exhibit explicit branch vectors in $\mathcal U$, let
$v=E_{13}(-1)\Omega$ in a single $L_{\mathfrak{sl}_3}(1,0)$ factor and
define
\[
 w_j=v^{\otimes j}\otimes\Omega^{\otimes(10-j)}\in\mathcal U,
 \qquad 0\leq j\leq10.
\]
Since $\kappa(E_{31},E_{13})=1$, we have $\|v\|=1$ and hence
$\|w_j\|=1$. Moreover, the root relations
\[
 [h,E_{13}]=E_{13},\qquad [e,E_{13}]=0,
 \qquad \kappa(a,E_{13})=0\quad(a\in\mathfrak{sl}_2)
\]
imply that for every $a\in\mathfrak{sl}_2$ and $n>0$,
\[
 a(n)E_{13}(-1)\Omega
 =[a,E_{13}](n-1)\Omega
   +n\delta_{n,1}\kappa(a,E_{13})\Omega=0,
\]
so $v$ is an affine $\widehat{\mathfrak{sl}}_2$-highest-weight vector of
spin label~$1$, and $w_j$ is consequently a unit-norm diagonal
$\widehat{\mathfrak{sl}}_2$-highest-weight vector of label~$j$. Because
every level-one $\widehat{\mathfrak{sl}}_3$ current is primary of
conformal weight~$1$ for the $\mathfrak{sl}_3$ Sugawara tensor, $w_j$ is
simultaneously a primary vector of integer conformal weight~$j$ for the
total Virasoro algebra of $\mathcal U$. Subtracting the commuting
diagonal $V$-Sugawara action shows that $w_j$ is also primary for the
coset Virasoro algebra $C$, with complementary conformal weight
\begin{equation}\label{spectator-delta}
 \Delta_j=j-h_j=\frac{j(46-j)}{48}.
\end{equation}

\begin{lemma}[Explicit unitary branch embeddings]
\label{spectator-embeddings}
Denote by $N_j=L(35/2,\Delta_j)$ the irreducible unitary Virasoro
highest-weight module of central charge $35/2$ and weight $\Delta_j$,
with unit-norm highest-weight vector $\xi_j$. For each $0\leq j\leq10$,
there exists a unique isometric embedding of unitary $(V\otimes C)$-modules
\begin{equation}\label{spectator-i}
 i_j:V_j\otimes N_j\longrightarrow\mathcal U,
 \qquad i_j(u_j\otimes\xi_j)=w_j,
 \quad 0\leq j\leq10.
\end{equation}
For $j=0$, $i_0:V\otimes C\hookrightarrow\mathcal U$ is a conformal VOA
embedding, and every $i_j$ intertwines the total Virasoro modes
$L_n^V\otimes1+1\otimes L_n^C$ with $L_n^{\mathcal U}$.
\end{lemma}

\begin{proof}
Because the diagonal affine modes and the coset Virasoro modes commute
with one another and with one another's adjoints, sending the highest
vector of the algebraic tensor product
$M_{\mathrm{aff}}\otimes M_{\mathrm{Vir}}$ of universal highest-weight
modules to $w_j$ defines a $(V\otimes C)$-module surjection onto the
cyclic submodule of $\mathcal U$ generated by $w_j$. Moving positive
modes to the right in any inner product determines the invariant
Hermitian form uniquely from $\|w_j\|=1$ as the tensor product of the
universal affine and Virasoro Shapovalov forms, whose radical is
\[
 (\operatorname{rad}M_{\mathrm{aff}})\otimes M_{\mathrm{Vir}}
 +M_{\mathrm{aff}}\otimes(\operatorname{rad}M_{\mathrm{Vir}}).
\]
Positivity of the Hilbert inner product on $\mathcal U$ forces the
kernel of the map $M_{\mathrm{aff}}\otimes M_{\mathrm{Vir}}\to\mathcal U$
to coincide with this radical. Passing to the quotient therefore
produces the isometric embedding \eqref{spectator-i} (and simultaneously
realizes the unitary Virasoro representation $N_j$ inside $\mathcal U$):
the affine quotient is $V_j$ by the classification of unitary integrable
$\widehat{\mathfrak{sl}}_2$-modules at level~$10$, while the Virasoro
quotient is the unique irreducible highest-weight module
$L(35/2,\Delta_j)$.

At $j=0$, the two commuting vacuum subalgebras yield the VOA inclusion
$i_0:V\otimes C\hookrightarrow\mathcal U$ with
$\omega_V+\omega_C=\omega_{\mathcal U}$ by construction, and the
resulting mode identity $L_n^{\mathcal U}=L_n^V+L_n^C$ holds on every
cyclic submodule $i_j(V_j\otimes N_j)$, mapping algebraic finite-energy
tensors in $V_j\otimes N_j$ into finite-energy vectors of $\mathcal U$.
\end{proof}

For reference across the eleven simple charges, the affine ground
weights $h_j$ and compensating spectator weights $\Delta_j$ (summing in
each column to the integer $h_j+\Delta_j=j$) are recorded below:
\begin{center}
\renewcommand{\arraystretch}{1.35}
\begin{tabular}{@{}lccccccccccc@{}}
\toprule
$j$ & $0$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$ & $9$ & $10$ \\
\midrule
$h_j$ & $0$ & $\frac{1}{16}$ & $\frac{1}{6}$ & $\frac{5}{16}$ & $\frac{1}{2}$ & $\frac{35}{48}$ & $1$ & $\frac{21}{16}$ & $\frac{5}{3}$ & $\frac{33}{16}$ & $\frac{5}{2}$ \\
\addlinespace[3pt]
$\Delta_j$ & $0$ & $\frac{15}{16}$ & $\frac{11}{6}$ & $\frac{43}{16}$ & $\frac{7}{2}$ & $\frac{205}{48}$ & $5$ & $\frac{91}{16}$ & $\frac{19}{3}$ & $\frac{111}{16}$ & $\frac{15}{2}$ \\
\bottomrule
\end{tabular}
\end{center}

\subsubsection{Exact factorization of the creation field and annulus}

For any VOA module $M$, denote its canonical vacuum creation intertwiner
by
\[
 \Gamma_M^+(u,z)a=e^{zL_{-1}}Y_M(a,-z)u,
\]
which coincides with the vacuum component of the universal intertwiner
under the standard unit normalization (compare
\cite[Definition~2.7]{Tener}). Because the $(V\otimes C)$-action factors
across $i_j$ and $L_{-1}^{\mathcal U}$ restricts to
$L_{-1}^V\otimes1+1\otimes L_{-1}^C$ on $i_j(V_j\otimes N_j)$, VOA skew
symmetry in $\mathcal U$ yields the exact formal factorization
\begin{equation}\label{spectator-creation}
 \begin{split}
 &Y_{\mathcal U}\bigl(i_j(u\otimes\xi_j),z\bigr)i_0(a\otimes c)\\
 &\hspace{8mm}=
 i_j\bigl(\Gamma_{V_j}^+(u,z)a
              \otimes\Gamma_{N_j}^+(\xi_j,z)c\bigr),
 \qquad a\in V,\ c\in C,
 \end{split}
\end{equation}
with unit proportionality constant (as verified immediately at
$a=\Omega_V$, $c=\Omega_C$). In particular, orthogonality of distinct
$L_0^C$-eigenspaces gives the exact finite-energy spectator matrix
coefficient
\begin{equation}\label{spectator-scalar}
 \langle\xi_j,\Gamma_{N_j}^+(\xi_j,z)\Omega_C\rangle
 =\langle\xi_j,e^{zL_{-1}^C}\xi_j\rangle=1.
\end{equation}

To factorize annular operators compatibly across $V$, $C$, and
$\mathcal U$, choose for each underlying annulus a common framing in the
time-ordered exponential construction of \cite[equation~(5.2)]{HTAnn},
and pick central scalar lifts $\lambda_V,\lambda_C,\lambda_{\mathcal U}$
at central charges $c_V,c_C,c_{\mathcal U}$ satisfying
$\lambda_{\mathcal U}=\lambda_V\lambda_C$. Because changing the framing
multiplies the central cocycle by a factor exponential in the central
charge, the relation $\lambda_{\mathcal U}=\lambda_V\lambda_C$ is
framing-independent by $c_{\mathcal U}=c_V+c_C$; we say that such lifts
are \emph{additively compatible} and denote all three lifts by the same
symbol $D$.

\begin{lemma}[Annular tensor factorization]
\label{spectator-annular-factor}
For any additively compatible central lifts $D$, one has
\begin{equation}\label{spectator-annuli}
 \Pi_{\mathcal U}(D)i_j
 =i_j\bigl(\Pi_{V_j}(D)\otimes\Pi_{N_j}(D)\bigr),
 \qquad 0\leq j\leq10,
\end{equation}
including at $j=0$ the vacuum factorization
$\Pi_{\mathcal U}(D)i_0=i_0\bigl(\Pi_V(D)\otimes\Pi_C(D)\bigr)$.
\end{lemma}

\begin{proof}
Let $X(t)$ be the time-dependent infinitesimal vector field associated
to the chosen framing of $D$. On the tensor product $V_j\otimes N_j$,
the infinitesimal generator is the sum
\[
 \pi_{V_j}(X(t))\otimes1+1\otimes\pi_{N_j}(X(t)).
\]
First apply the product rule on algebraic tensor products of energy-smooth vectors. Each factor evolution preserves every energy Sobolev space by \cite[Theorem~4.8]{HTAnn}. Put $A=L_0^{V_j}\otimes1$ and $B=1\otimes L_0^{N_j}$. Positivity and strong commutation give the graph-norm equivalence
\[
 \|(1+A+B)\xi\|\asymp\|\xi\|+\|A\xi\|+\|B\xi\|
 \qquad (\xi\in\Dom A\cap\Dom B).
\]
The product evolution is bounded for this norm because each factor is bounded on both its Hilbert space and its first Sobolev space. Finite-energy tensors are graph-norm dense, and the total generator acts continuously from this domain into the Hilbert space. The evolution identity therefore extends to the first total-energy Sobolev domain. Uniqueness in \cite[Theorem~3.3]{HTAnn} identifies the product evolution with the evolution of the displayed sum.

Finally, since $i_j$ is an isometry intertwining all Virasoro modes and
their adjoints, its range is a reducing subspace for $L_n^{\mathcal U}$;
applying the same uniqueness theorem on $\Ran i_j$ and multiplying the
additively compatible scalar lifts $\lambda_{\mathcal U}=\lambda_V\lambda_C$
establishes \eqref{spectator-annuli}.
\end{proof}

\subsubsection{One-sided smeared bounds for all eleven simple charges}

Retain the localized left-factor bigon geometry
\eqref{charged-annular-factor}--\eqref{charged-thick-support}:
$D\in\Bigon_c(I)$ is an inward localized bigon in $I$ admitting a
complementary annulus $B$ with additively compatible lifts such that
$DB=r^{\ell_0}$ at each central charge, and the smearing test function
satisfies $\supp f\Subset J\Subset I$ inside the thick outgoing boundary
of $D$. Applying Lemma~\ref{spectator-annular-factor} to both $D$ and
$B$, we define for each positive-energy Virasoro module $H$ under
consideration the preimage space
\begin{equation}\label{spectator-preimages}
 \mathcal E_H=\Pi_H(D)^{-1}W_H=\Pi_H(B)W_H,
\end{equation}
which is dense in the Hilbert completion of $H$ by
\cite[Lemma~7.9]{HTVOA} (the restriction of $r^{L_0^H}$ to finite-energy vectors
mapping $W_H$ bijectively onto itself) and consists of energy-smooth
vectors by \cite[Theorem~5.5]{HTAnn}.

In particular, the spectator vacuum $\Omega_C\in W_C$ and highest-weight
vectors $\xi_j\in W_{N_j}$ lie in the ranges of $\Pi_C(D)$ and
$\Pi_{N_j}(D)$, yielding the explicit Hilbert-space preimage vectors
\begin{equation}\label{spectator-a-b}
 a_D=\Pi_C(D)^{-1}\Omega_C=\Pi_C(B)\Omega_C,\qquad
 b_{j,D}=\Pi_{N_j}(D)^{-1}\xi_j=r^{-\Delta_j}\Pi_{N_j}(B)\xi_j.
\end{equation}
The vectors $a_D$ and $b_{j,D}$ are obtained
directly via the bounded complementary operators $\Pi_C(B)$ and
$\Pi_{N_j}(B)$, without an estimate for $\Pi_C(D)^{-1}$ or $\Pi_{N_j}(D)^{-1}$.

\begin{theorem}[One-sided bigon bound for every simple charge]
\label{all-charge-smear}
For every $0\leq j\leq10$, every homogeneous $u\in V_j$, every
$f\in C_c^\infty(\widetilde J)$, and every finite base sector $K$, the
natural-domain product
\begin{equation}\label{all-charge-Z}
 Z_{j,K}(u,f;D)=T_{j,K}(u,f)\Pi_K(D)
\end{equation}
is everywhere defined and bounded on $\cH_K$, satisfies the
complementary charged identity \eqref{cross}, and has operator norm
independent of the nonzero sector $K$. The same boundedness and charged
compatibility hold after left composition with any localized bigon
$C\in\Bigon_c(I)$.
\end{theorem}

\begin{proof}
Set $\widetilde u=i_j(u\otimes\xi_j)\in\mathcal U$. If $u\in V_j$ is
homogeneous of affine conformal weight $h_j+n$ ($n\in\mathbb Z_{\geq0}$),
then $\widetilde u$ has integer total conformal weight
$(h_j+n)+\Delta_j=j+n$. Applying
\cite[Theorem~8.9(ii), Proposition~8.4, and Remark~8.6]{HTVOA} to the
strongly local VOA $\mathcal U$ produces a bounded operator
\[
 F_{\mathcal U}(u,f;D)=\overline{Y_{\mathcal U}(\widetilde u,f)}\,\Pi_{\mathcal U}(D),
\]
where the smearing measure $f(z)\,dz/(2\pi i)$ translates into the
Henriques--Tener test function $z^{1-(j+n)}f(z)$ of identical compact
support in $J$.

Slice $F_{\mathcal U}(u,f;D)$ between the spectator vectors $a_D$ and
$\xi_j$ to obtain the bounded vacuum operator
\begin{equation}\label{spectator-smear-slice}
 S_{j,0}=(1\otimes\langle\xi_j|)\,
 i_j^*F_{\mathcal U}(u,f;D)i_0\,(1\otimes|a_D\rangle),
\end{equation}
which satisfies $\|S_{j,0}\|\leq\|F_{\mathcal U}(u,f;D)\|\,\|a_D\|$. For
any $x\in\mathcal E_V$, Lemma~\ref{spectator-annular-factor} and
\eqref{spectator-a-b} give
\[
 \Pi_{\mathcal U}(D)i_0(x\otimes a_D)
   =i_0\bigl(\Pi_V(D)x\otimes\Omega_C\bigr),
\]
which is an algebraic finite-energy vector in $\mathcal U$. Pairing
$F_{\mathcal U}(u,f;D)i_0(x\otimes a_D)$ against $i_j(y\otimes\xi_j)$
for arbitrary finite-energy $y\in V_j$ and invoking
\eqref{spectator-creation}--\eqref{spectator-scalar} yields
\[
 S_{j,0}x=T_{j,0}(u,f)\Pi_V(D)x,
 \qquad x\in\mathcal E_V,
\]
since $\Pi_V(D)x\in W_V$ lies in the algebraic domain of $T_{j,0}(u,f)$
and $V_j$ is dense in $\cH_{V_j}$. Because $T_{j,0}(u,f)\Pi_V(D)$ is
closed on its full natural domain (as a closed operator composed on the
right with a bounded operator) and agrees on the dense subspace
$\mathcal E_V$ with the everywhere-defined bounded operator $S_{j,0}$,
its closed graph coincides with that of $S_{j,0}$, showing that
$Z_{j,0}(u,f;D)=S_{j,0}$ on all of $\cH_0$.

Unitary transport via Lemma~\ref{charged-product-transport} (with left
bigon equal to the identity) now extends \eqref{all-charge-Z} as an
everywhere-defined bounded operator to every finite sector $K$, while
Lemma~\ref{charged-one-unitary} gives \eqref{cross} and equality of
norms across nonzero sectors. Left multiplication by any
$C\in\Bigon_c(I)$ preserves all conclusions by neutral locality and
sector naturality.
\end{proof}

\subsubsection{Point insertions in a reflected bigon}

Form again the reflected bigon $\widehat D=D^\dagger D$ with conjugate
lifts $\Pi_H(D^\dagger)=\Pi_H(D)^*$, and fix a connected, simply
connected open neighborhood $\mathcal O\subset\mathring{\widehat D}$ of
$J$ equipped with an argument branch. For each $0\leq j\leq10$ and each
finite base sector $K$, define on
$\mathcal E_{V_j\boxtimes K}\times\mathcal E_K$ the intrinsic
finite-energy sesquilinear form
\begin{equation}\label{all-charge-point-form}
 \mathfrak g_{j,K,z}(y,x)
 =\left\langle\Pi_{V_j\boxtimes K}(D)y,
       \Gamma_{j,K}(u,z)\Pi_K(D)x\right\rangle,
 \quad x\in\mathcal E_K,\ y\in\mathcal E_{V_j\boxtimes K},
\end{equation}
which is a finite sum of complex powers of $z$ because both
$\Pi_K(D)x$ and $\Pi_{V_j\boxtimes K}(D)y$ have finite energy.

\begin{theorem}[Reflected point bound for every simple charge]
\label{all-charge-point}
For each $0\leq j\leq10$ and $z\in\mathcal O$, the form
\eqref{all-charge-point-form} extends uniquely to a bounded operator
\[
 G_{j,K}(u,z;D):\cH_K\longrightarrow\cH_{V_j\boxtimes K}.
\]
The family $z\mapsto G_{j,K}(u,z;D)$ is norm-holomorphic on
$\mathcal O$, satisfies the complementary charged identity \eqref{cross}
at every $z\in\mathcal O$, has norm $\|G_{j,K}(u,z;D)\|=\|G_{j,0}(u,z;D)\|$
for every nonzero sector $K$, and integrates in norm against every
$f\in C_c^\infty(\widetilde J)$ to the smeared insertion:
\begin{equation}\label{all-charge-point-smear}
 \int_J f(z)G_{j,K}(u,z;D)\frac{dz}{2\pi i}
 =\Pi_{V_j\boxtimes K}(D)^*
     T_{j,K}(u,f)\Pi_K(D).
\end{equation}
By uniqueness of the bounded extension from
$\mathcal E_{V_j\boxtimes K}\times\mathcal E_K$, the operator
$G_{j,K}(u,z;D)$ depends only on the intrinsic $V$-module form
\eqref{all-charge-point-form} and the fixed base tensorator, and is
completely independent of the auxiliary branch embeddings $i_j$ and
spectator modules $N_j$.
\end{theorem}

\begin{proof}
In the strongly local ambient VOA $\mathcal U$, the geometric
point-insertion construction of \cite[Lemmas~6.8--6.9 and~6.13]{HTVOA}
furnishes a bounded, norm-holomorphic operator family
\[
 P_{\mathcal U}(u,z;D)=\Pi_{\mathcal U}(\widehat D)\bigl[\widetilde u(z)\bigr],
 \qquad z\in\mathcal O,
\]
where $\widetilde u=i_j(u\otimes\xi_j)$. Define its spectator-sliced
vacuum component by
\begin{equation}\label{spectator-point-slice}
 G_{j,0}(u,z;D)
 =(1\otimes\langle b_{j,D}|)\,
 i_j^*P_{\mathcal U}(u,z;D)i_0\,(1\otimes|a_D\rangle),
\end{equation}
which is bounded and norm-holomorphic on $\mathcal O$ with the explicit
norm bound
\[
 \|G_{j,0}(u,z;D)\|
 \leq\|b_{j,D}\|\,\|P_{\mathcal U}(u,z;D)\|\,\|a_D\|.
\]
For any $x\in\mathcal E_V$ and $y\in\mathcal E_{V_j}$,
Lemma~\ref{spectator-annular-factor} and \eqref{spectator-a-b} imply that
both
\[
 \Pi_{\mathcal U}(D)i_0(x\otimes a_D)
       =i_0\bigl(\Pi_V(D)x\otimes\Omega_C\bigr),\qquad
 \Pi_{\mathcal U}(D)i_j(y\otimes b_{j,D})
       =i_j\bigl(\Pi_{V_j}(D)y\otimes\xi_j\bigr)
\]
are algebraic finite-energy vectors of $\mathcal U$. Applying
\cite[Lemma~7.10, equation~(101)]{HTVOA} directly to this pair of test
vectors and using \eqref{spectator-creation}--\eqref{spectator-scalar}
yields
\[
 \langle y,G_{j,0}(u,z;D)x\rangle
 =\mathfrak g_{j,0,z}(y,x),
\]
so $G_{j,0}(u,z;D)$ extends the vacuum point form. Integrating over the
compact support of $f\in C_c^\infty(\widetilde J)$ and invoking
Theorem~\ref{all-charge-smear} gives \eqref{all-charge-point-smear} at
$K=0$, first as an identity of pairings on $\mathcal E_{V_j}\times\mathcal E_V$
and therefore as an equality of bounded operators.

Notably, we verify $\cA_V(I')$-intertwining of $G_{j,0}(u,z;D)$ without
needing any net-integration theorem for the spectator Virasoro modules
$N_j$: for every $a\in\cA_V(I')$, the smeared right-hand side of
\eqref{all-charge-point-smear} at $K=0$ intertwines $a$ with $\pi_j(a)$
by Theorem~\ref{all-charge-smear}, so the norm-holomorphic commutator
function
\[
 z\longmapsto G_{j,0}(u,z;D)a-\pi_j(a)G_{j,0}(u,z;D)
\]
integrates to zero against every $f\in C_c^\infty(\widetilde J)$. Its
matrix coefficients therefore vanish along $J$ and hence throughout
$\mathcal O$ by the identity theorem, proving that $G_{j,0}(u,z;D)$
intertwines $\cA_V(I')$ for every $z\in\mathcal O$.

Finally, for each nonzero sector $K$, choose complementary localized
unitaries $V_0,V_j$ as in Lemma~\ref{charged-product-transport} and set
temporarily $\widetilde G_{j,K}(z)=V_jG_{j,0}(z)V_0^*$. Smeared
transport and neutral annular naturality give
\[
 \int_J f(z)\widetilde G_{j,K}(z)\frac{dz}{2\pi i}
 =\Pi_{V_j\boxtimes K}(D)^*
       T_{j,K}(u,f)\Pi_K(D)
\]
for every $f\in C_c^\infty(\widetilde J)$. Pairing with
$x\in\mathcal E_K$ and $y\in\mathcal E_{V_j\boxtimes K}$ gives
\[
 \int_J f(z)\Bigl(
 \langle y,\widetilde G_{j,K}(z)x\rangle
       -\mathfrak g_{j,K,z}(y,x)\Bigr)\frac{dz}{2\pi i}=0,
\]
and holomorphy on $\mathcal O$ together with the identity theorem forces
$\langle y,\widetilde G_{j,K}(z)x\rangle=\mathfrak g_{j,K,z}(y,x)$ for
all $z\in\mathcal O$. Density of $\mathcal E_K$ and
$\mathcal E_{V_j\boxtimes K}$ proves uniqueness of the bounded extension
$G_{j,K}(u,z;D)=\widetilde G_{j,K}(z)$—establishing independence both of
$V_0,V_j$ and of all auxiliary spectator data—while
Lemma~\ref{charged-one-unitary} gives \eqref{cross} and unitary
conjugacy gives $\|G_{j,K}(u,z;D)\|=\|G_{j,0}(u,z;D)\|$.
\end{proof}

\subsubsection{Finite charges and boundary compression}

Because every finite object $q\in\Rep V$ decomposes as a finite
orthogonal direct sum of copies of the simple modules $V_0,\dots,V_{10}$,
summing Theorems~\ref{all-charge-smear} and~\ref{all-charge-point}
componentwise extends both unregularized bounds immediately to every
finite charge $q$ and every finite-energy vector $u\in W_q$. In
particular, this encompasses the spin-$1/2$ generator $V_1$ (with
spectator weight $\Delta_1=15/16$) as well as every charge summand of
the noncommutative $E_6$ linking $Q$-system, without any spectral cutoff
or polar truncation.

Moreover, both operator families are globally natural in the charge and
base-sector variables: for any bounded $V$-module morphisms $s:q\to q'$
and $t:K\to K'$,
\begin{equation}\label{all-charge-naturality}
 \begin{split}
 Z_{q',K'}(su,f;D)t&=(s\boxtimes t)Z_{q,K}(u,f;D),\\
 G_{q',K'}(su,z;D)t&=(s\boxtimes t)G_{q,K}(u,z;D).
 \end{split}
\end{equation}
Indeed, $V$-module morphisms and their adjoints preserve algebraic
finite-energy subspaces and intertwine the Virasoro annular actions, and
hence map each preimage core $\mathcal E_H$ into its counterpart; on
those dense cores \eqref{all-charge-naturality} holds directly from
naturality of the fixed universal VOA intertwiner, and then extends to
the Hilbert completions by continuity, confirming that the spectator
construction introduces no auxiliary categorical choices.

Consequently, for any finite $Q$-system $Q=(q,\mu,\iota)$ in $\Rep V$
and any unitary left $Q$-module $(K,\mu_K)$, Lemma~\ref{recognize} and
Corollary~\ref{transfer} compress the one-sided smeared family $Z_K$ and
the reflected point-insertion family $G_K(z)$ directly into local
elements of $\cB_Q(\widetilde I)$:
\[
 z_Q=\mu Z_q\in\cB_Q(\widetilde I),\qquad
 \pi^Q_{K,I}(z_Q)=\mu_KZ_K,
\]
and
\[
 g_Q(z)=\mu G_q(z)\in\cB_Q(\widetilde I),\qquad
 \pi^Q_{K,I}\bigl(g_Q(z)\bigr)=\mu_KG_K(z).
\]
At the fixed cut and for the localized-bigon geometry specified above,
these identities provide recognized, norm-controlled smeared and
pointwise boundary insertions across every finite module of $Q$, forming
the analytic input to the retained-seam sewing theory of
Section~\ref{sec:bounded-sewing}.

\section{Collared operator products and finite sewing}
\label{sec:collared-sewing}

On a regular linking corner a bounded local insertion is evaluated by the fixed-cut Connes map. A general $Q$-module uses its normal representation. Between evaluations the propagator acts on the resulting Hilbert state. For positive round collars, the affine heat trace bounds the absolute sum over intermediate energies.

Section~\ref{sec:bounded-sewing} proves compatibility with $Q$-compression and with all parenthesizations of compatible corner products. Section~\ref{sec:fourpoint-comparison} realizes the two four-point channels with the same external local coordinates, gives exponential descendant-tail bounds and identifies the ordered net-field limits. Trace-class vertices admit contractions around arbitrary finite directed graphs, including self-pairings and cycles (Section~\ref{sec:graph-sewing}). Section~\ref{sec:planar-tree-geometry} constructs a common positive-collar chart for every planar tree of a fixed arity and gives an explicit five-point pentagon.

\subsection{Finite charged sewing with retained ordered seams}
\label{sec:bounded-sewing}

Recall that Theorems~\ref{all-charge-smear} and~\ref{all-charge-point} construct bounded smeared and reflected point insertions from centrally lifted bigons together with the fixed universal VOA intertwiner $\Gamma$. In this subsection we show that finite ordered compositions of these elementary insertions admit two canonically equivalent evaluations: scalar Hilbert-space contraction across the matching circles and, after compression to compatible linking corners, iterated fixed-cut Connes fusion.

A \emph{retained-seam diagram} consists of finitely many such elementary pieces equipped with their ordered matching boundary circles, charge labels, local point coordinates, and central and argument lifts. Coarsening a retained seam contracts the two adjacent forms across its stated intermediate Hilbert space, whereas refinement either inserts the corresponding resolution of the identity or subdivides a neutral annulus via its semigroup law. Because a retained-seam diagram carries its seam decomposition as explicit data, geometric independence of that decomposition for marked positive-collar genus-zero surfaces is a separate result, established in Section~\ref{sec:genus-zero-sewing}.

\subsubsection{Composition of bounded charged families}

Fix a lifted interval $\widetilde I$, and suppose that a charge $a$ carries a bounded operator family
\[
 Z^a_K:\cH_K\longrightarrow\cH_{a\boxtimes K}
\]
satisfying the recognition hypotheses of Lemma~\ref{recognize}. Setting $\xi_a=Z^a_0\Omega$, Lemma~\ref{recognize} identifies $Z^a_K=L(\xi_a,\widetilde I)|_{\cH_K}$ on every background sector $K$. This description encompasses both the reflected point insertions and the bounded smeared fields constructed earlier for every finite charge; moreover, naturality under global module morphisms follows immediately because such morphisms commute with annular operators, preserve energy eigenspaces, and intertwine the universal intertwiner $\Gamma$.

\begin{proposition}[Finite charged words and multiplicative $Q$-compression]
\label{sew-word}
For two recognized bounded families $Z^a$ and $Z^b$, define their ordered composition, with coherent unitary tensor associators inserted, by
\begin{equation}\label{sew-star}
 (Z^b\star Z^a)_K=Z^b_{a\boxtimes K}Z^a_K.
\end{equation}
Then $Z^b\star Z^a$ is a recognized bounded family of charge $b\boxtimes a$ with vacuum vector $Z^b_a\xi_a$. Iteration produces a recognized bounded family for every finite ordered word, and all binary parenthesizations are canonically identified by the fixed unitary tensor associators.

Let $\ell_a:a\to Q$ and $\ell_b:b\to Q$ be specified bounded $V$-module morphisms and set
\[
 z_a=m_Q(\ell_a\boxtimes1_Q)Z^a_Q,\qquad
 z_b=m_Q(\ell_b\boxtimes1_Q)Z^b_Q.
\]
Then $z_a,z_b\in L_I$ and
\begin{equation}\label{sew-compression-product}
 z_bz_a
 =m_Q\bigl(m_Q(\ell_b\boxtimes\ell_a)\boxtimes1_Q\bigr)
     Z^b_{a\boxtimes Q}Z^a_Q.
\end{equation}
The analogous identity holds on every unitary left $Q$-module upon replacing the outer multiplication $m_Q$ by the module action, so compression is multiplicatively compatible with every finite composition.

Finally, if the elementary families depend norm-holomorphically on independently varying insertion points, their finite products are jointly norm-holomorphic on the corresponding product domain, with operator norm bounded by the product of the elementary norms.
\end{proposition}

\begin{proof}
Writing both families as recognized $L$-operators, we observe that the vacuum product $Z^b_a\xi_a$ is bounded and intertwines the complementary base algebra, hence defines a bounded localized vector. Because the left--right locality relation for the categorical extension holds on every background sector, moving any complementary operator $R(\eta)$ successively past $Z^a$ and $Z^b$ establishes the full intertwining identity \eqref{cross} for \eqref{sew-star}, and Lemma~\ref{recognize} recognizes $Z^b\star Z^a$ with vacuum vector $Z^b_a\xi_a$. Induction extends this recognition to arbitrary finite words, while associativity of bounded operator composition together with coherence of the unitary tensor associators identifies all parenthesizations directly, without invoking any OPE or collision limit.

To verify \eqref{sew-compression-product}, apply naturality of $Z^b$ with respect to the global module morphism $m_Q(\ell_a\boxtimes1_Q):a\boxtimes Q\to Q$ and then associativity of $m_Q$:
\begin{align*}
 z_bz_a
 &=m_Q(\ell_b\boxtimes1_Q)
   (1_b\boxtimes m_Q(\ell_a\boxtimes1_Q))
      Z^b_{a\boxtimes Q}Z^a_Q\\
 &=m_Q\bigl(m_Q(\ell_b\boxtimes\ell_a)\boxtimes1_Q\bigr)
      Z^b_{a\boxtimes Q}Z^a_Q.
\end{align*}
On a unitary left $Q$-module, the second step is the module associativity identity, while membership in $L_I$ and agreement with the represented $Q$-module action follow from Corollary~\ref{transfer} applied after the charge morphism. Joint norm-holomorphy and the submultiplicative norm bound follow by iterating continuity of bilinear operator multiplication.
\end{proof}

For reflected point insertions, the complex parameters in Proposition~\ref{sew-word} vary over the fixed local coordinate neighborhoods of the elementary pieces, and norm-holomorphy holds locally on those charts. On compact subsets of these neighborhoods, the uniform norm bounds justify Bochner integration in all point variables simultaneously; Fubini's theorem together with the single-insertion smearing identity then identifies the iterated integral with the product of the independently constructed bounded smeared operators.

\subsubsection{Refining a reflected collar}

Subdividing the collar of a reflected point insertion by factoring its localized annulus leaves the underlying VOA point form invariant once the additional annular factor is absorbed into the incoming and outgoing test vectors.

\begin{proposition}[Refining the collar of a reflected point]
\label{sew-reflected-refinement}
Let $D$, $E$, and $D'=DE$ be compatibly lifted localized annuli such that both $D$ and $D'$ satisfy the inward left-factor hypothesis of Theorem~\ref{all-charge-point}, and equip them with their common outgoing coordinate on a point neighborhood contained in both reflected thick interiors. Then the independently specified point operators satisfy
\begin{equation}\label{sew-reflection-refine}
 G_K(u,z;DE)=
 \Pi_{a\boxtimes K}(E)^*G_K(u,z;D)\Pi_K(E),
\end{equation}
and successive refinements of this form are independent of parenthesization.
\end{proposition}

\begin{proof}
For any incoming vector $x\in\mathcal E_K^{DE}=\Pi_K(DE)^{-1}W_K$, the vector $\Pi_K(D)\Pi_K(E)x$ has finite energy, so $\Pi_K(E)x\in\mathcal E_K^D$; the analogous inclusion holds for an outgoing vector $y\in\mathcal E_{a\boxtimes K}^{DE}$. Evaluated on these dense preimage cores, the right-hand side of \eqref{sew-reflection-refine} has matrix coefficient
\[
 \left\langle\Pi_{a\boxtimes K}(D)\Pi_{a\boxtimes K}(E)y,
  \Gamma_K(u,z)\Pi_K(D)\Pi_K(E)x\right\rangle.
\]
By the semigroup law of the annular representation, this coincides with the matrix coefficient defining $G_K(u,z;DE)$ directly. Since both sides of \eqref{sew-reflection-refine} are bounded operators, density yields equality on $\cH_K$, and iterating the semigroup law with all central scalars retained gives coherence of successive refinements.
\end{proof}

Provided a collar refinement preserves the specified inward point chart, attaching neutral annuli to a recognized family as in Section~\ref{sec:bigons} likewise preserves its complementary intertwining relation.

\subsubsection{Sewing bounded forms along ordered seams}

Across a single seam, the Cauchy--Schwarz inequality guarantees absolute convergence of the contraction over any orthonormal basis; across finitely many ordered seams, finite-rank intermediate truncations—or positive internal heat collars—converge strongly to the operator product.

\begin{lemma}[Finite bounded sewing and collar removal]
\label{sew-hilbert}
Let $\mathcal K_0,\ldots,\mathcal K_n$ be Hilbert spaces, and suppose that for each $r=1,\ldots,n$ an independently specified sesquilinear form on dense subspaces admits a bounded extension $B_r:\mathcal K_{r-1}\to\mathcal K_r$. For $n=2$, every orthonormal basis $(e_\lambda)$ of $\mathcal K_1$ yields an absolutely convergent, basis-independent contraction
\begin{equation}\label{sew-onesum}
 \sum_\lambda
 \langle y,B_2e_\lambda\rangle
 \langle e_\lambda,B_1x\rangle
 =\langle y,B_2B_1x\rangle,
\end{equation}
where matrix coefficients outside the original form cores denote their unique continuous extensions.

For arbitrary finite $n$, the finite-rank seam contractions converge strongly, jointly in the cutoffs, to $B_n\cdots B_1$. Every grouping, refinement, and coarsening of the retained ordered seams produces this same composite operator, whose norm satisfies $\|B_n\cdots B_1\|\leq\prod_{r=1}^n\|B_r\|$.

If $H_r\geq0$ is self-adjoint on each intermediate space $\mathcal K_r$, then the collared contraction
\begin{equation}\label{sew-Abel}
 B(\mathbf s)
 =B_ne^{-s_{n-1}H_{n-1}}B_{n-1}\cdots
      e^{-s_1H_1}B_1,\qquad s_r>0,
\end{equation}
obeys the same uniform norm bound, and both $B(\mathbf s)$ and $B(\mathbf s)^*$ converge strongly to $B_n\cdots B_1$ and $(B_n\cdots B_1)^*$ as all $s_r\downarrow0$ independently of their relative rates. Whenever each $e^{-sH_r}$ ($s>0$) is trace class, the complete multiseam energy-eigenbasis expansion of $\langle y,B(\mathbf s)x\rangle$ converges absolutely for all $s_r>0$.
\end{lemma}

\begin{proof}
For $n=2$, Cauchy--Schwarz bounds the sum of absolute values in \eqref{sew-onesum} by $\|B_2^*y\|\,\|B_1x\|$, and Parseval's identity yields the equality.

For general $n$, let $P^r_{N_r}$ ($1\leq r\leq n-1$) be finite-rank orthogonal projections on $\mathcal K_r$ increasing strongly to $1$. The truncated contraction
\[
 B_nP^{n-1}_{N_{n-1}}B_{n-1}\cdots P^1_{N_1}B_1
\]
is uniformly bounded in norm by $\prod_{r=1}^n\|B_r\|$. Telescoping the difference from $B_n\cdots B_1$ from right to left bounds its action on each fixed $x\in\mathcal K_0$ by a finite sum of constant multiples of
\[
 \|(P^r_{N_r}-1)B_r\cdots B_1x\|,
\]
each of which vanishes independently as $N_r\to\infty$, establishing the joint strong limit. Grouping adjacent factors reduces to the single-seam identity \eqref{sew-onesum}, while any two finite refinements agree via a common finer subdivision. Replacing $P^r_{N_r}$ by the contractions $e^{-s_rH_r}$ (and reversing the order for adjoints) proves strong convergence of \eqref{sew-Abel} as $s_r\downarrow0$ by the same telescoping estimate.

Finally, when $e^{-s_rH_r}$ is trace class, choosing homogeneous orthonormal eigenbases $(e^r_{\lambda_r})$ with eigenvalues $E^r_{\lambda_r}\geq0$ bounds each multiseam summand in modulus by
\[
 \|y\|\,\|x\|\prod_{r=1}^n\|B_r\|
       \prod_{r=1}^{n-1}e^{-s_rE^r_{\lambda_r}},
\]
whose sum over $(\lambda_1,\ldots,\lambda_{n-1})$ is majorized by
\begin{equation}\label{sew-absolute-bound}
 \|y\|\,\|x\|\prod_{r=1}^n\|B_r\|
       \prod_{r=1}^{n-1}\Tr(e^{-s_rH_r})<\infty.
\end{equation}
Absolute convergence justifies unrestricted rearrangement and grouping of the positive-collar series.
\end{proof}

Applied to the reflected point-insertion forms of Theorem~\ref{all-charge-point} or their linking-corner compressions—each of which possesses a unique bounded extension prior to sewing—Lemma~\ref{sew-hilbert} ensures that scalar contractions define basis-independent bounded sewn forms compatible with every coarsening and refinement of the retained ordered seams: attaching or subdividing neutral annuli uses the annular semigroup law, whereas refining a reflected collar uses Proposition~\ref{sew-reflected-refinement}.

When internal collars vanish ($s_r=0$), the full multi-index sum need not converge absolutely, and the general collar-removal estimate gives strong convergence as $s_r\downarrow0$. Norm or trace-norm convergence requires additional hypotheses. Zero-collar composition is therefore evaluated equivalently by successive single-seam contractions, joint finite-rank limits, or the strong Abel limit \eqref{sew-Abel}, in which the heat factors $e^{-s_rH_r}$ serve purely as Hilbert-space energy regulators rather than morphisms intertwining the local type-III seam actions.

\subsubsection{Exact comparison with every finite Connes product}

Let $i_0,\ldots,i_n\in\{0,1\}$, set $B_j=P_jL_IP_j$, and suppose that for each $r=1,\ldots,n$ the compressed elementary operator $b_r$ belongs to the linking corner $P_{i_r}L_IP_{i_{r-1}}$. On any fixed source sector $a$, $b_r$ maps
\[
 b_r:\cH_{a,i_{r-1}}\longrightarrow\cH_{a,i_r},
\]
matching the Hilbert-space assignment of Lemma~\ref{sew-hilbert}.

\begin{theorem}[Finite operator sewing equals corner fusion]
\label{sew-finite-connes}
For every binary parenthesization $\tau$, iteration of the fixed-cut corner fusion unitaries defines a unitary map
\begin{equation}\label{sew-finite-Phi}
 \Psi^I_\tau:
 \bigl(\cH_{i_{n-1},i_n}\boxtimes_{B_{i_{n-1}}}\cdots
       \boxtimes_{B_{i_0}}\cH_{a,i_0}\bigr)_\tau
 \longrightarrow\cH_{a,i_n}
\end{equation}
satisfying, on all nested bounded-intertwiner vectors,
\begin{equation}\label{sew-finite-product}
 \Psi^I_\tau
 \bigl(T_{b_n}\boxtimes\cdots\boxtimes T_{b_1}
                         \boxtimes\eta\bigr)
 =b_n\cdots b_1\eta,
\end{equation}
where the left-hand side denotes the nested bounded-map construction of Connes fusion equipped with the canonical associators for $\tau$ (treating each $T_{b_r}$ as a bounded right-$B_{i_{r-1}}$ intertwiner rather than an unnormalized Hilbert vector). All associativity pentagons and unit diagrams commute.

When $b_1,\ldots,b_n$ are compressed reflected point-insertion operators, the right-hand side of \eqref{sew-finite-product} furnishes the unique bounded extension of the scalar Hilbert-space sewing forms of Lemma~\ref{sew-hilbert}, depends jointly norm-holomorphically on the elementary insertion points, and obeys the multiplicative $Q$-module comparison \eqref{sew-compression-product}.
\end{theorem}

\begin{proof}
Because every internal corner projection $P_{i_r}$ has full central support in $L_I$, Lemma~\ref{lem:cornerfusion} applies at each seam, where fusion of two adjacent bounded-map labels reduces to ordinary operator multiplication; induction on $n$ therefore establishes \eqref{sew-finite-product} together with the norm identity
\[
 \|T_{b_n}\boxtimes\cdots\boxtimes T_{b_1}
                         \boxtimes\eta\|^2
 =\|b_n\cdots b_1\eta\|^2.
\]
Polarization extends isometry to finite linear combinations, which span a dense subspace because each full-corner fusion unitary is surjective. Since every path around an associativity pentagon or unit diagram evaluates to the same operator product on this dense span, the resulting unitaries coincide. Identification with scalar sewing follows from Lemma~\ref{sew-hilbert}, and joint norm-holomorphy together with the prescribed $Q$-multiplication follow from Proposition~\ref{sew-word}.
\end{proof}

\paragraph{Normalization of the boundary inputs.}
Recall that the linking inclusions matching enriched internal-Hom composition are $F_{ij}=\alpha_{ij}k_{ij}$ with
\[
 \alpha_{00}=\alpha_{01}=\alpha_{10}=\delta^{-1/2},\qquad
 \alpha_{11}=\sqrt{d/\delta},
\]
so that $m_Q(F_{jk}\boxtimes F_{ij})=F_{ik}c_{ijk}$. Along an $n$-step composable chain, all intermediate rescaling factors telescope:
\begin{equation}\label{sew-normalization-telescope}
 m_Q^{(n)}(k_{i_{n-1},i_n}\boxtimes\cdots
                         \boxtimes k_{i_0,i_1})
 =\frac{\alpha_{i_0,i_n}}
        {\prod_{r=1}^n\alpha_{i_{r-1},i_r}}
       k_{i_0,i_n}c^{(n)},
\end{equation}
where $c^{(n)}$ denotes the $n$-fold enriched composition formed with the fixed unitary associators. Consequently, the overall conversion factor depends only on the external boundary indices and is completely independent of the binary tree $\tau$. Evaluating a bounded-intertwiner label $T_b$ on the normalized diagonal vacuum $\Omega_j$ introduces the separate linking-trace weight
\[
 T_b\Omega_j=t_j^{-1/2}b\Omega_Q,
\]
which reflects the normalization of the boundary vacuum vector rather than Connes associativity.

\subsubsection{Conformal-block sewing and bounded limits}

Suppose now that a finite ordered diagram is realized in holomorphic plumbing charts whose elementary matrix coefficients coincide with those of specified VOA conformal blocks. On the positive-collar domain, the sewing-convergence and sewing-factorization theorems of Gui--Zhang \cite[Theorem 4.9]{GZII}, \cite[Theorem 3.15 and Section 3.4.2]{GZIII} identify analytic conformal-block sewing with the positive-collar matrix-coefficient contraction \eqref{sew-Abel} equipped with the corresponding plumbing radii and argument lifts. Refinements and coarsenings therefore agree directly as analytic VOA conformal blocks, strengthening formal algebraic associativity of the $Q$-system to analytic sewing equivalence.

Throughout these applications we adhere to the strict-interior convergence domains and component hypotheses recorded in the 25 July 2026 errata to \cite{GZIII}: all local coordinate radii are slightly enlarged prior to selecting a plumbing parameter so that endpoint convergence from Lemma~1.10 is never required, and every normalized component entering the factorization theorem carries an unsewn external marked point as required by the corrected Theorem~1.11. For ordered genus-zero chains this external point is already supplied by the plumbing data; whenever a subdivision creates an internal component lacking one, we insert and propagate a vacuum-labeled spectator point in the complement of the disjoint sewing discs and evaluate it on the vacuum vector. As in Section~\ref{sec:pants}, propagation of vacua leaves all conformal-block coefficients unchanged while keeping the spectator point unsewn throughout.

When internal collars degenerate to zero, strong operator convergence suffices to transfer positive-collar block identities to the limiting operators.

\begin{proposition}[Identification at a bounded sewing limit]
\label{sew-bounded-limit}
Suppose two positive-collar decompositions represent the same specified analytic conformal block with identical central and argument lifts, and suppose their operator realizations $S_\epsilon$ and $T_\epsilon$ converge strongly as $\epsilon\downarrow0$ to bounded operators $S$ and $T$ between the same incoming and outgoing Hilbert spaces. Then $S=T$.

More generally, if an independently prescribed limiting geometric sesquilinear form $\mathfrak s(y,x)$ on dense external test spaces arises as the scalar limit of a positive-collar sewing family having bounded strong limit $S$, then $\mathfrak s(y,x)=\langle y,Sx\rangle$, so $S$ is the unique bounded extension of $\mathfrak s$.
\end{proposition}

\begin{proof}
Analytic sewing factorization identifies $S_\epsilon$ and $T_\epsilon$ on the dense subspaces of finite-energy external vectors, so boundedness yields $S_\epsilon=T_\epsilon$ for every $\epsilon>0$; passing to strong operator limits gives $S=T$. Similarly, evaluating the scalar limit against any fixed pair of dense test vectors identifies $\mathfrak s(y,x)$ with $\langle y,Sx\rangle$, and density determines the bounded extension uniquely.
\end{proof}

For finite retained-seam diagrams, Lemma~\ref{sew-hilbert} automatically supplies the uniform norm bound and strong Abel limit required by Proposition~\ref{sew-bounded-limit}, ensuring that all positive-collar analytic realizations with the prescribed block coefficients—as well as any two refinements admitting a common elementary subdivision—share the same bounded retained-seam completion, while Proposition~\ref{sew-reflected-refinement} (\eqref{sew-reflection-refine}) provides exact invariance under reflected-collar refinement without taking a limit. Within this finite retained-seam calculus, holomorphic coordinate-disc plumbing \cite{GZIII}, the point--annulus composition law \cite[Definition 6.5 and equation (76)]{HTVOA}, and the vacuum multidisc construction \cite{HTPants} enter on their respective geometric classes; passing further to mixed-label trinions, smooth boundary reparametrizations, and full decomposition independence for marked, positive-collar, one-output genus-zero surfaces uses the compression and annular covariance machinery established in Sections~\ref{sec:ambient-coset-trinions}--\ref{sec:genus-zero-sewing}.

\subsection{Positive-collar four-point OPE and boundary comparison}
\label{sec:fourpoint-comparison}
\label{sec:fp-boundary-associativity}

The product ($s$) and iterate ($t$) channels of a four-point block must be compared in the same four external coordinates. We first prove the product--iterate identity for a noncommutative $Q$-system and its left modules on finite-energy vectors. We then choose a common plumbing neighborhood and estimate the descendant tails in Schatten norms. Finally, we construct the radial kernels from smeared net fields and recover both channels as ordered trace-norm limits of fixed-cut Connes evaluations.

\subsubsection{The boundary product--iterate identity}

Retain the unitary VOA tensor category, its universal intertwiners, and the VOA--net tensorator of Section~\ref{sec:fields}, writing the categorical associator in the direction
\[
 \alpha_{X,Y,Z}:(X\boxtimes Y)\boxtimes Z
                  \longrightarrow X\boxtimes(Y\boxtimes Z)
\]
(replacing the associator by its inverse if the opposite vertex-tensor convention is used). Let $Q=(q,\mu,\iota)$ be a specified finite, possibly noncommutative $Q$-system and $(K,\mu_K)$ a finite unitary left $Q$-module. Prior to Hilbert completion, their unsmeared boundary fields denote the finite-energy matrix-coefficient forms of the composed intertwiners
\[
 \psi_Q(u,z)v=\mu\Gamma_{q,q}(u,z)v,
 \qquad \psi_K(u,z)w=\mu_K\Gamma_{q,K}(u,z)w,
\]
rather than everywhere-defined Hilbert-space operators. Choose analytic argument lifts on a simply connected neighborhood of a real point $z\in(1/2,1)$ inside the overlap domain
\[
 \mathfrak U=\{z\in\mathbb C: |z|<1,\quad |1-z|<|z|\},
\]
continuing the positive real arguments of $z$ and $1-z$ while preserving the fixed boundary ordering of the two insertions.

\begin{theorem}[All-channel boundary product--iterate identity]
\label{fp-module-associativity}
For all finite-energy vectors $u,v\in W_q$ and $w\in W_K$ and every finite-energy linear functional $\lambda\in W_K'$, the product and iterate series converge absolutely on their standard VOA domains and coincide on the chosen overlap neighborhood in $\mathfrak U$:
\begin{equation}\label{fp-module-product-iterate}
 \left\langle\lambda,
       \psi_K(u,1)\psi_K(v,z)w\right\rangle
 =\left\langle\lambda,
       \psi_K\bigl(\psi_Q(u,1-z)v,z\bigr)w\right\rangle,
\end{equation}
where the inner insertion on the right is summed over its intermediate energy grading, encompassing all simple intermediate charges and their multiplicity spaces.
\end{theorem}

\begin{proof}
VOA intertwiner associativity—equivalently, the four-point case of the sewing-factorization theorem \cite[Theorem 3.15 and Section 3.4.2]{GZIII}—identifies the universal product and iterate as convergent finite-energy matrix coefficients in the completed fusion modules via
\begin{equation}\label{fp-universal-associator}
 \begin{split}
 &\Gamma_{q,q\boxtimes K}(u,1)
                         \Gamma_{q,K}(v,z)w\\
 &\qquad=\alpha_{q,q,K}
   \Gamma_{q\boxtimes q,K}
             \bigl(\Gamma_{q,q}(u,1-z)v,z\bigr)w,
 \end{split}
\end{equation}
using the universal intertwiners, parallel transports, and associator of the fixed vertex tensor structure. By naturality of $\Gamma$, applying $\mu_K(1_q\boxtimes\mu_K)$ to the left-hand side of \eqref{fp-universal-associator} produces the left-hand side of \eqref{fp-module-product-iterate}, whereas applying $\mu_K(\mu\boxtimes1_K)$ to the universal iterate produces the right-hand side of \eqref{fp-module-product-iterate}. With our direction of $\alpha$, the left-module associativity axiom reads
\[
 \mu_K(1_q\boxtimes\mu_K)\alpha_{q,q,K}
       =\mu_K(\mu\boxtimes1_K).
\]
Because all global module morphisms act on finite direct sums of ordinary modules and commute with $L_0$, they preserve finite-energy pairings and absolute intermediate-energy expansions; substituting the module axiom into \eqref{fp-universal-associator} therefore yields \eqref{fp-module-product-iterate} directly, without invoking braiding commutativity ($\mu\,c_{q,q}=\mu$) or boundary locality.
\end{proof}

\paragraph{Change of fusion channel.}
In the Racah gauge of Section~\ref{sec:e6}, the associator on simple $\mathrm{SU}(2)_{10}$ charges is expressed in terms of the fusion coisometries $t_{ab}^e$ by
\begin{equation}\label{fp-racah-tree-direction}
 t_{ec}^{d}(t_{ab}^{e}\boxtimes1_c)
 =\sum_f F^{abc}_d[e,f]\,
 t_{af}^{d}(1_a\boxtimes t_{bc}^{f})\alpha_{a,b,c},
\end{equation}
with fusing matrix
\[
 F^{abc}_d[e,f]=(-1)^{(a+b+c+d)/2}
 \sqrt{[e+1][f+1]}
 \left\{\begin{matrix}a/2&b/2&e/2\\
                         c/2&d/2&f/2\end{matrix}\right\}_q,
 \qquad q=e^{\pi i/12}.
\]
Accordingly, in fusion-normalized bases, an iterate conformal block $\mathscr F^t_e$ associated with the $((ab)c)$ tree expands in terms of the product blocks $\mathscr F^s_f$ for the $(a(bc))$ tree as
\[
 \mathscr F^t_e=\sum_fF^{abc}_d[e,f]\mathscr F^s_f,
\]
while the corresponding row vectors of multiplication coefficients satisfy $C_s=C_tF$, confirming that the assembled boundary four-point block agrees in both channels. On direct-sum objects the same transformation incorporates the multiplicity spaces and multiplication tensors of $Q$: individual basis blocks mix via the full $F$-matrix, and passing between orthonormal fusion bases and KZ bases normalized by leading asymptotics introduces only the prescribed diagonal basis rescalings.

\paragraph{Linking and enriched-composition normalizations.}
To express \eqref{fp-module-product-iterate} on linking columns, set $E_{ij}=[M_i,M_j]$ and retain the rescaled inclusions $F_{ij}=\alpha_{ij}k_{ij}$ and conversion scalars $\beta_{ijk}=\alpha_{ik}/(\alpha_{jk}\alpha_{ij})$ from Section~\ref{sec:bridge}. For any composable triple
\[
 w\in E_{ri},\qquad v\in E_{ij},\qquad u\in E_{jk},
 \qquad r,i,j,k\in\{0,1\},
\]
the product and iterate conversion factors agree by the cocycle identity
\begin{equation}\label{fp-beta-associativity}
 \beta_{rjk}\beta_{rij}
 =\frac{\alpha_{rk}}
        {\alpha_{jk}\alpha_{ij}\alpha_{ri}}
 =\beta_{rik}\beta_{ijk}.
\end{equation}
Hence \eqref{fp-module-product-iterate} remains valid when rewritten in terms of the separately normalized enriched compositions $c_{ijk}:E_{jk}\boxtimes E_{ij}\to E_{ik}$, provided these conversion factors are retained on both sides. Since all energy heat operators used below commute with $k_{ij}$ and the corner projections, positive collars introduce no further scalar factor, while evaluation on normalized diagonal boundary vacua retains the linking weights $t_i$ independently of $\alpha$.

\paragraph{Passage to Hilbert completion.}
While \eqref{fp-module-product-iterate} equates the two VOA channels at the level of finite-energy matrix coefficients, in the explicit plumbing charts constructed next both sides extend uniquely to trace-class operators on the completed three-input Hilbert tensor product and therefore coincide everywhere by density; Theorem~\ref{fp-net-connes} recovers their coefficients from smeared net fields, using Connes evaluation on compatible regular linking corners and Hilbert-space heat propagation between evaluations.

\subsubsection{Two explicit plumbing decompositions}
\label{sec:fp-geometry}

We now construct two explicit positive-collar plumbing decompositions of the four-point sphere that separate complementary pairs of external punctures while inducing identical local coordinates at all four external legs. Throughout this subsubsection sewing is performed as ordinary Hilbert-space contraction; the comparison with local-factor Connes evaluations follows in Theorem~\ref{fp-net-connes}.

\paragraph{Common external coordinates and two distinct separating circles.}
Let $w$ be the global coordinate on $\mathbb P^1$ and $z$ the cross-ratio modulus, with ordered marked points
\[
 (\infty,1,z,0).
\]
Given positive external collar scales $a,b,c,d>0$, fix the normalized local coordinates at $(\infty,1,z,0)$ to be
\begin{equation}\label{fp-external-coordinates}
 \frac1{dw},\qquad \frac{w-1}{a},\qquad
 \frac{w-z}{b},\qquad \frac wc,
\end{equation}
keeping their closed unit coordinate discs identical across both plumbing decompositions. When $z\in(1/2,1)$ is real, these discs and all local charts below are invariant under complex conjugation, so cutting along the real locus recovers the ordered boundary four-point geometry whose doubled chiral block lives on the sphere; complex values of $z$ represent the analytic continuation of this marked configuration.

Set $\delta=1-z$. In the product ($s$-)channel, the inner trinion carries coordinate $\zeta=w/z$ with punctures $\zeta=1,0,\infty$, whose first two punctures correspond to the external points $w=z,0$; the outer trinion carries coordinate $w$ with punctures $1,0,\infty$, sewn at its incoming node $w=0$. With inner outgoing scale $t_s$ and outer incoming scale $s_s$ at the sewn node, the normalized node coordinates
\begin{equation}\label{fp-s-nodes}
 \alpha_s=\frac1{t_s\zeta},\qquad
 \beta_s=\frac w{s_s}
\end{equation}
are plumbed via $\alpha_s\beta_s=q_s$ with parameter
\begin{equation}\label{fp-s-q}
 q_s=\frac{z}{t_ss_s},
\end{equation}
which is uniformized explicitly by $w=z\zeta$ across the overlap annulus
\begin{equation}\label{fp-s-annulus}
 \frac{|z|}{t_s}<|w|<s_s,
\end{equation}
separating $\{0,z\}$ from $\{1,\infty\}$.

In the iterate ($t$-)channel, the inner trinion carries coordinate $\zeta=(w-z)/\delta$ with punctures $1,0,\infty$, whose first two punctures correspond to $w=1,z$; the outer trinion carries coordinate $\lambda=w/z$ with incoming node at $\lambda=1$, external input $w=0$ at $\lambda=0$, and external output at $\lambda=\infty$. With inner outgoing scale $t_t$ and outer incoming node scale $r_t$, the normalized node coordinates
\begin{equation}\label{fp-t-nodes}
 \alpha_t=\frac1{t_t\zeta},\qquad
 \beta_t=\frac{\lambda-1}{r_t}
\end{equation}
are plumbed via $\alpha_t\beta_t=q_t$ with parameter
\begin{equation}\label{fp-t-q}
 q_t=\frac{1-z}{zt_tr_t},
\end{equation}
uniformized explicitly by $w=z+\delta\zeta=z\lambda$ across the overlap annulus
\begin{equation}\label{fp-t-annulus}
 \frac{|1-z|}{t_t}<|w-z|<|z|r_t,
\end{equation}
which separates $\{z,1\}$ from $\{0,\infty\}$ and thus realizes the genuinely distinct crossed channel.

The induced collar scales at the punctures $(1,0,\infty)$ in each trinion's intrinsic coordinate are summarized in the following table:
\begin{equation}\label{fp-pants-table}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{lccc}
\toprule
Trinion & $1$ & $0$ & $\infty$ \\
\midrule
$s$-inner & $b/z$ & $c/z$ & $t_s$ \\
$s$-outer & $a$ & $s_s$ & $d$ \\
$t$-inner & $a/(1-z)$ & $b/(1-z)$ & $t_t$ \\
$t$-outer & $r_t$ & $c/z$ & $dz$ \\
\bottomrule
\end{tabular}
\end{equation}
In particular, normalizing the first disc on the $t$-inner trinion and the output disc on the $t$-outer trinion yields
\[
 \frac{\zeta-1}{a/(1-z)}=\frac{w-1}{a},
 \qquad
 \frac{1/\lambda}{dz}=\frac1{dw},
\]
and the remaining external coordinates verify \eqref{fp-external-coordinates} identically. Both sewings therefore induce the exact same external local coordinates—including all descendant transformations—without any hidden change-of-coordinate operator on an external leg.

\paragraph{A fixed complex neighborhood with strictly positive collars.}
We next fix concrete numerical collar radii and a complex disc around $z=3/4$ on which all four trinions in \eqref{fp-pants-table} enjoy uniform strict admissibility margins simultaneously.

\begin{proposition}[Explicit simultaneous plumbing neighborhood]
\label{fp-charts}
Fix the scales
\begin{equation}\label{fp-fixed-scales}
 a=b=c=d=\frac1{64},\qquad
 t_s=s_s=\frac{15}{16},\qquad t_t=r_t=\frac34,
\end{equation}
and the cross-ratio disc
\begin{equation}\label{fp-neighborhood}
 \mathcal U=\left\{z:\left|z-\frac34\right|<\frac1{32}\right\}.
\end{equation}
For every $z\in\mathcal U$, all four rows of \eqref{fp-pants-table} satisfy the strict admissibility inequalities of Theorem~\ref{hs} (with moduli taken for complex scales), and both plumbing parameters lie strictly inside the open unit disc with uniform bounds
\begin{equation}\label{fp-q-bounds}
 |q_s|<\frac89,\qquad |q_t|<\frac{16}{23}
\end{equation}
(taking values $q_s=64/75$ and $q_t=16/27$ at $z=3/4$). Moreover, the four external coordinate discs are pairwise disjoint with uniform positive separation, and the explicit uniformizations above identify both sewings with the same marked four-point sphere \eqref{fp-external-coordinates}.
\end{proposition}

\begin{proof}
Throughout $\mathcal U$ we have
\[
 \frac{23}{32}<|z|<\frac{25}{32},\qquad
 \frac7{32}<|1-z|<\frac9{32}.
\]
Checking the two admissibility inequalities of Theorem~\ref{hs} row by row gives, for the $s$-inner trinion,
\[
 \frac{b+c}{|z|}<\frac1{23}<1,\qquad
 t_s\left(1+\frac b{|z|}\right)<\frac{705}{736}<1;
\]
for the $s$-outer trinion,
\[
 a+s_s=\frac{61}{64}<1,\qquad d(1+a)=\frac{65}{4096}<1;
\]
for the $t$-inner trinion,
\[
 \frac{a+b}{|1-z|}<\frac17<1,\qquad
 t_t\left(1+\frac a{|1-z|}\right)<\frac{45}{56}<1;
\]
and for the $t$-outer trinion,
\[
 r_t+\frac c{|z|}<\frac34+\frac1{46}<1,\qquad
 d|z|(1+r_t)<\frac{175}{8192}<1.
\]
Substituting \eqref{fp-fixed-scales} into \eqref{fp-s-q} and \eqref{fp-t-q} gives
\[
 q_s=\frac{256z}{225},\qquad
 q_t=\frac{16(1-z)}{9z},
\]
from which \eqref{fp-q-bounds} follows immediately on $\mathcal U$. Pairwise disjointness of the external discs follows both from their containment in the sewn trinions and directly from $a+b<|1-z|$, $b+c<|z|$, $a+c<1$, and the outer boundary circle $|w|=1/d$. Because every inequality holds with a uniform strict margin on $\mathcal U$, all coordinate discs admit a slight simultaneous enlargement when invoking analytic sewing convergence, and the explicit uniformizations confirm exact agreement of the external coordinates \eqref{fp-external-coordinates}.
\end{proof}

\paragraph{Argument and central lifts.}
On the simply connected disc $\mathcal U$, choose the holomorphic branches of $\log z$, $\log(1-z)$, $\log q_s$, and $\log q_t$ that are real at $z=3/4$, and define all complex powers via these branches; in particular,
\[
 \log t_s+\log q_s+\log s_s=\log z,
 \qquad
 \log t_t+\log q_t+\log r_t=\log(1-z)-\log z.
\]
We retain the standard round-annulus central lift acting by $r^{L_0}$ together with the coherent central lifts induced by the affine trinion charts and these chosen logarithm branches (carrying any alternative central scalar consistently throughout, since all identities take place on a single simply connected marked chart without quotienting out $2\pi$ deck transformations or central anomalies).

\paragraph{The two sewing operators.}
Let $Q$ be the finite noncommutative $Q$-system and $K$ a finite unitary left $Q$-module, with conformal Hamiltonians $H_Q$ and $H_K$, and write $\psi_K(u,z)v=\mu_K\Gamma_K(u,z)v$ for the unsmeared VOA form on finite-energy vectors. For admissible positive or complex scales $(r,s,t)$, set
\begin{equation}\label{fp-pants-K}
 \mathsf K^K_{r,s,t}(u\otimes v)
 =t^{H_K}\psi_K(r^{H_Q}u,1)s^{H_K}v,
\end{equation}
and define $\mathsf K^Q_{r,s,t}$ analogously using the multiplication of $Q$. By Theorem~\ref{hs} and its $Q$-module counterpart (extended to complex scales via Corollary~\ref{trace}), these trinion forms extend uniquely to Hilbert--Schmidt operators—and, whenever the output module has finite heat traces, to trace-class operators.

Composing the two trinion rows of \eqref{fp-pants-table} in each channel yields the Hilbert-space sewing operators
\begin{align}
 \mathsf F_s(z)
 &=\mathsf K^K_{a,s_s,d}
   \bigl(1\otimes q_s^{H_K}
                     \mathsf K^K_{b/z,c/z,t_s}\bigr),
 \label{fp-s-operator}\\
 \mathsf F_t(z)
 &=\mathsf K^K_{r_t,c/z,dz}
   \bigl(q_t^{H_Q}
           \mathsf K^Q_{a/(1-z),b/(1-z),t_t}\otimes1\bigr),
 \label{fp-t-operator}
\end{align}
both acting on the ordered external inputs $(u,v,w)$ as bounded maps
\[
 \cH_Q\widehat\otimes_2\cH_Q\widehat\otimes_2\cH_K
 \longrightarrow\cH_K.
\]
By construction, \eqref{fp-s-operator} and \eqref{fp-t-operator} implement the analytic sewing contractions along the node coordinates \eqref{fp-s-nodes} and \eqref{fp-t-nodes} via intermediate propagation by $q_s^{L_0}$ and $q_t^{L_0}$.

\begin{proposition}[Exact expansion in the common four-point chart]
\label{fp-chart-expansion}
For all finite-energy inputs $u,v\in W_q$, $w\in W_K$, and any finite-energy outgoing test vector, the matrix coefficients of $\mathsf F_s(z)$ and $\mathsf F_t(z)$ evaluate to the convergent product and iterate conformal blocks
\begin{align}
 \mathsf F_s(z)(u\otimes v\otimes w)
 &=d^{H_K}\psi_K(a^{H_Q}u,1)
        \psi_K(b^{H_Q}v,z)c^{H_K}w,
 \label{fp-s-expanded}\\
 \mathsf F_t(z)(u\otimes v\otimes w)
 &=d^{H_K}\psi_K\bigl(
       \psi_Q(a^{H_Q}u,1-z)b^{H_Q}v,z\bigr)c^{H_K}w.
 \label{fp-t-expanded}
\end{align}
On the overlap region $1>|z|>|1-z|>0$, these matrix coefficients coincide by the genus-zero module-associativity identity of Theorem~\ref{fp-module-associativity} (with the prescribed $Q$-multiplication and module action). Consequently, as bounded operators on $\cH_Q\widehat\otimes_2\cH_Q\widehat\otimes_2\cH_K$,
\begin{equation}\label{fp-geometric-channel-equality}
 \mathsf F_s(z)=\mathsf F_t(z),\qquad z\in\mathcal U,
\end{equation}
so sewing along either separating circle produces the same positive-collar four-point operator.
\end{proposition}

\begin{proof}
With our fixed argument lifts, dilation covariance of the intertwining operators reads
\[
 \lambda^{H_K}\psi_K(v,w)\lambda^{-H_K}
 =\psi_K(\lambda^{H_Q}v,\lambda w).
\]
In the $s$-channel \eqref{fp-s-operator}, the internal scales combine to $s_s^{H_K}q_s^{H_K}t_s^{H_K}=z^{H_K}$, and conjugating the inner insertion by $z^{H_K}$ gives
\[
 z^{H_K}\psi_K((b/z)^{H_Q}v,1)(c/z)^{H_K}w
 =\psi_K(b^{H_Q}v,z)c^{H_K}w,
\]
establishing \eqref{fp-s-expanded}. In the $t$-channel \eqref{fp-t-operator}, where $r_tq_tt_t=(1-z)/z$, dilating the inner trinion by $1-z$ yields
\[
 (1-z)^{H_Q}
 \psi_Q((a/(1-z))^{H_Q}u,1)(b/(1-z))^{H_Q}v
 =\psi_Q(a^{H_Q}u,1-z)b^{H_Q}v,
\]
and combining the outer output factor $(dz)^{H_K}$ with the third-leg factor $(c/z)^{H_K}$ via a second dilation by $z$ yields \eqref{fp-t-expanded}; performing these identities first with finite intermediate energy cutoffs and removing the cutoffs via absolute convergence in the strict plumbing domain justifies both expansions.

Since $|z|>|1-z|$ throughout $\mathcal U$ by Proposition~\ref{fp-charts}, Theorem~\ref{fp-module-associativity} equates all finite-energy matrix coefficients of \eqref{fp-s-expanded} and \eqref{fp-t-expanded} without commuting or reordering boundary insertions. Because $\mathsf F_s(z)$ and $\mathsf F_t(z)$ are independently bounded and finite-energy simple tensors and test vectors are dense, \eqref{fp-geometric-channel-equality} follows on the completed Hilbert spaces.
\end{proof}

\paragraph{Restriction to boundary corners.}
Restricting the three inputs and the output to composable linking corners realizes the four-point channel change directly on physical boundary sectors with identical external coordinates and fixed column Hilbert norms, using the linking $Q$-system multiplication and converting to separately normalized internal-Hom compositions via \eqref{sew-normalization-telescope} and the diagonal vacuum weights; full decomposition independence for marked, positive-collar, one-output genus-zero surfaces is proved in Section~\ref{sec:genus-zero-sewing}.

Structurally, the internal propagator $q^{L_0}$ in \eqref{fp-s-operator} and \eqref{fp-t-operator} is a compact operator implementing propagation across a thick collar, which therefore cannot intertwine a retained type-III seam factor. Accordingly, \eqref{fp-geometric-channel-equality} contracts internal seams on Hilbert spaces, and Theorem~\ref{fp-net-connes} reconciles this with local-algebra fusion by evaluating each smeared field factor through the fixed-cut Connes map while leaving energy propagation in $q^{L_0}$ on the resulting Hilbert states. Under the marked-cut transport $\mathsf W_{g,I}=c(g,I)U_Q(g)$ developed in Section~\ref{sec:canonical-cut} (Theorem~\ref{cut-standard-theorem}, retaining the physical commutant correction and central and argument lifts), the local Connes evaluation maps transform naturally while each intervening Hilbert propagator is conjugated by the transport unitaries; because $\mathsf W_{g,I}$ need not commute with $L_0$, such conjugation changes the energy frame of a round heat operator, and comparing transported propagators with independently reparametrized geometric collars uses the annular covariance theorem of Section~\ref{sec:genus-zero-sewing}.

\subsubsection{Absolute descendant expansions and uniform remainder bounds}
\label{sec:descendant-tail-ope}

Throughout this subsubsection all tensor products carrying the subscript~$2$ denote ordinary completed Hilbert tensor products without von Neumann balancing. We retain the fixed unitary VOA tensor structure and assume all modules are finite direct sums of ordinary unitary modules with nonnegative energy operators satisfying the hypotheses of Theorem~\ref{hs}; for trace-class ($S_1$) conclusions we assume in addition the finite output heat-trace hypothesis of Corollary~\ref{trace}, which holds for every module in the level-ten affine model.

\paragraph{An absolute Schatten sewing lemma.}
We first isolate the abstract Schatten-norm sewing and energy-tail estimates from the VOA geometry, writing $S_p(X,Y)$ ($p\in\{1,2\}$) for the Hilbert--Schmidt and trace-class ideals between Hilbert spaces $X$ and $Y$.

\begin{lemma}[Absolute state sewing and an energy tail]
\label{lem:absolute-sewing}
Let $X,Z,E,Y$ be Hilbert spaces, let $H\geq0$ be a self-adjoint operator on $E$ with finite-dimensional eigenspaces and a complete orthonormal eigenbasis $(e_\lambda)$ satisfying $He_\lambda=E_\lambda e_\lambda$, and let
\[
 A\in S_p(X\widehat\otimes_2 E,Y),\qquad
 B\in S_2(Z,E),\qquad p\in\{1,2\}.
\]
For $0<|q|<1$ equipped with a chosen logarithm, set $F(q)=A(1_X\otimes q^H B)$. Then $F(q)\in S_p(X\widehat\otimes_2 Z,Y)$ satisfies
\begin{equation}\label{eq:composition-bound}
 \|F(q)\|_p\leq\|A\|_p\,\|B\|.
\end{equation}
Defining $A_\lambda:X\to Y$ and $b_\lambda\in Z^*$ by
\[
 A_\lambda x=A(x\otimes e_\lambda),\qquad
 b_\lambda z=\langle e_\lambda,Bz\rangle,
\]
the intermediate-state expansion
\begin{equation}\label{eq:state-sum}
 F(q)=\sum_\lambda q^{E_\lambda}
            A_\lambda(1_X\otimes b_\lambda)
\end{equation}
converges absolutely in $S_p$, independently of the choice of homogeneous orthonormal eigenbasis, with
\begin{equation}\label{eq:absolute-bound}
 \sum_\lambda |q|^{E_\lambda}
 \|A_\lambda(1_X\otimes b_\lambda)\|_p
 \leq\|A\|_p\,\|B\|_2.
\end{equation}
Moreover, for the spectral cutoff $P_{\leq\Lambda}=1_{[0,\Lambda]}(H)$,
\begin{align}
 \|F(q)-A(1_X\otimes q^HP_{\leq\Lambda}B)\|_p
 &\leq |q|^\Lambda\|A\|_p\,\|B\|,\label{eq:operator-tail}\\
 \sum_{E_\lambda>\Lambda}|q|^{E_\lambda}
 \|A_\lambda(1_X\otimes b_\lambda)\|_p
 &\leq |q|^\Lambda\|A\|_p\,\|B\|_2.\label{eq:absolute-tail}
\end{align}
The identical conclusions hold when $A\in S_p(E\widehat\otimes_2X,Y)$ and $F(q)=A(q^HB\otimes1_X)$.
\end{lemma}

\begin{proof}
Since $\|q^H\|\leq1$, the operator $1_X\otimes q^HB$ has operator norm at most $\|B\|$, so the Schatten ideal inequality yields \eqref{eq:composition-bound} using only the boundedness of $1_X\otimes B$.

To bound the sum of termwise $S_p$ norms, note that for $p=2$ the Hilbert--Schmidt row identity gives
\[
 \sum_\lambda\|A_\lambda\|_2^2=\|A\|_2^2.
\]
For $p=1$, choose a singular-value decomposition $A=\sum_j s_j|y_j\rangle\langle\xi_j|$ with unit vectors $\xi_j\in X\widehat\otimes_2E$ and $y_j\in Y$ satisfying $\sum_j s_j=\|A\|_1$, and write $\xi_{j,\lambda}\in X$ for the $e_\lambda$-component of $\xi_j$. Then
\[
 \|A_\lambda\|_1\leq\sum_j s_j\|\xi_{j,\lambda}\|,
 \qquad
 \sum_\lambda\|\xi_{j,\lambda}\|^2=1,
\]
so Minkowski's inequality in $\ell^2$ gives
\begin{equation}\label{eq:trace-row}
 \left(\sum_\lambda\|A_\lambda\|_1^2\right)^{1/2}
 \leq\sum_j s_j=\|A\|_1.
\end{equation}
On the other hand, $\|b_\lambda\|=\|B^*e_\lambda\|$ satisfies $\sum_\lambda\|b_\lambda\|^2=\|B\|_2^2$, and identifying $A_\lambda(1_X\otimes b_\lambda)$ with the tensor product of $A_\lambda$ and the rank-one functional $b_\lambda$ gives
\[
 \|A_\lambda(1_X\otimes b_\lambda)\|_p
 =\|A_\lambda\|_p\,\|b_\lambda\|.
\]
Since $|q|^{E_\lambda}\leq1$, Cauchy--Schwarz combines \eqref{eq:trace-row} (or the $p=2$ row identity) with $\sum_\lambda\|b_\lambda\|^2=\|B\|_2^2$ to yield \eqref{eq:absolute-bound}.

Finite partial sums of \eqref{eq:state-sum} coincide with finite-rank intermediate contractions, which converge strongly on simple tensors to $A(1_X\otimes q^HB)$ by completeness of $(e_\lambda)$; hence the absolutely $S_p$-convergent series has limit $F(q)$ and is independent of the homogeneous orthonormal basis. Finally, functional calculus gives $\|q^H(1-P_{\leq\Lambda})\|\leq|q|^\Lambda$, which implies \eqref{eq:operator-tail} by the ideal inequality and \eqref{eq:absolute-tail} by factoring $|q|^\Lambda$ out of the tail of \eqref{eq:absolute-bound}. Placing the sewn factor $E$ in the first tensor slot follows identically with $A_\lambda x=A(e_\lambda\otimes x)$.
\end{proof}

\paragraph{A cutoff in descendant level.}
For a finite direct-sum module $E=\bigoplus_\rho \mathbb C^{m_\rho}\otimes\mathcal H_\rho$ whose conformal Hamiltonian satisfies $\operatorname{Spec}H_\rho\subset h_\rho+\mathbb Z_{\geq0}$, define the descendant-level projection
\begin{equation}\label{eq:level-cutoff}
 P_N^E=\bigoplus_\rho 1_{\mathbb C^{m_\rho}}\otimes
              1_{[0,N]}(H_\rho-h_\rho),\qquad N\in\mathbb Z_{\geq0},
\end{equation}
which retains levels $0,\ldots,N$ across every simple channel $\rho$ and multiplicity space $\mathbb C^{m_\rho}$ of $E$ (distinct from the polar functional-calculus cutoffs applied later to smeared net fields). When $h_{\min}=\min\{h_\rho:m_\rho\ne0\}\geq0$, every omitted eigenvalue satisfies $E_\lambda\geq N+1+h_{\min}$, improving the tail factor $|q|^\Lambda$ in \eqref{eq:operator-tail}--\eqref{eq:absolute-tail} to $|q|^{N+1+h_{\min}}\leq|q|^{N+1}$.

\paragraph{Uniform bounds for the product and iterate channels.}
Specializing to the explicit simultaneous plumbing geometry of Section~\ref{sec:fp-geometry}, recall the parameters
\[
 \varepsilon=\frac1{64},\quad
 \mathcal U=\left\{z:\left|z-\frac34\right|<\frac1{32}\right\},\quad
 q_s(z)=\frac{256z}{225},\quad
 q_t(z)=\frac{16(1-z)}{9z},
\]
and the operators $\mathsf F_s(z),\mathsf F_t(z):\mathcal H_Q\widehat\otimes_2\mathcal H_Q\widehat\otimes_2\mathcal H_K\to\mathcal H_K$ of \eqref{fp-s-operator}--\eqref{fp-geometric-channel-equality}. Inserting the descendant projections \eqref{eq:level-cutoff} on the intermediate spaces—truncating intermediate states of the module $K$ in the product channel and of the algebra object $Q$ in the iterate channel—defines the level-$N$ approximants
\begin{align}
 \mathsf F_{s,N}(z)
 &=\mathsf K^K_{\varepsilon,15/16,\varepsilon}
   \bigl(1\otimes q_s^{H_K}P_N^K
       \mathsf K^K_{\varepsilon/z,\varepsilon/z,15/16}\bigr),
       \label{eq:s-cutoff}\\
 \mathsf F_{t,N}(z)
 &=\mathsf K^K_{3/4,\varepsilon/z,\varepsilon z}
   \bigl(q_t^{H_Q}P_N^Q
       \mathsf K^Q_{\varepsilon/(1-z),\varepsilon/(1-z),3/4}
          \otimes1\bigr).
       \label{eq:t-cutoff}
\end{align}

\begin{theorem}[Hilbert-completed OPE with an absolute descendant tail]
\label{thm:completed-ope}
The common four-point operator $\mathsf F(z)=\mathsf F_s(z)=\mathsf F_t(z)$ is $S_2$-holomorphic on $\mathcal U$, and $S_1$-holomorphic whenever the output module $K$ has finite heat traces—in particular for every finite module in the $E_6$ model. For $p=2$, and for $p=1$ under that heat-trace hypothesis, define the finite geometry-dependent constants
\begin{align}
 C_s^{(p)}&=
 \left\|\mathsf K^K_{1/64,15/16,1/64}\right\|_p
 \left\|\mathsf K^K_{1/46,1/46,15/16}\right\|_2,
 \label{eq:Cs}\\
 C_t^{(p)}&=
 \left\|\mathsf K^K_{3/4,1/46,25/2048}\right\|_p
 \left\|\mathsf K^Q_{1/14,1/14,3/4}\right\|_2.
 \label{eq:Ct}
\end{align}
Then for every $N\in\mathbb Z_{\geq0}$,
\begin{align}
 \sup_{z\in\mathcal U}
 \|\mathsf F(z)-\mathsf F_{s,N}(z)\|_p
 &\leq C_s^{(p)}(8/9)^{N+1},\label{eq:s-tail}\\
 \sup_{z\in\mathcal U}
 \|\mathsf F(z)-\mathsf F_{t,N}(z)\|_p
 &\leq C_t^{(p)}(16/23)^{N+1},\label{eq:t-tail}
\end{align}
and the same bounds majorize the sum of the $S_p$ norms of all omitted individual intermediate-state terms. Both channel expansions therefore converge absolutely in $S_p$, uniformly on $\mathcal U$, across all simple intermediate channels and multiplicities, and satisfy the truncated crossing estimate
\begin{equation}\label{eq:truncated-crossing}
 \sup_{z\in\mathcal U}
 \|\mathsf F_{s,N}(z)-\mathsf F_{t,N}(z)\|_p
 \leq C_s^{(p)}(8/9)^{N+1}
       +C_t^{(p)}(16/23)^{N+1}.
\end{equation}
\end{theorem}

\begin{proof}
We apply Lemma~\ref{lem:absolute-sewing} in the $s$-channel with
\[
 A=\mathsf K^K_{\varepsilon,15/16,\varepsilon},\qquad
 B=\mathsf K^K_{\varepsilon/z,\varepsilon/z,15/16},\qquad
 E=\mathcal H_K,
\]
and in the $t$-channel with
\[
 A=\mathsf K^K_{3/4,\varepsilon/z,\varepsilon z},\qquad
 B=\mathsf K^Q_{\varepsilon/(1-z),\varepsilon/(1-z),3/4},\qquad
 E=\mathcal H_Q.
\]
By Theorem~\ref{hs}, both inner factors $B$ and both outer factors $A$ are Hilbert--Schmidt, while Corollary~\ref{trace} promotes both outer factors $A$ to trace class under the output heat-trace hypothesis. Because Lemma~\ref{lem:absolute-sewing} requires only the bounded operator norm $\|1\otimes B\|=\|B\|$ (or $\|B\otimes1\|=\|B\|$) in \eqref{eq:composition-bound}—even though $1\otimes B$ itself is not Hilbert--Schmidt on an infinite-dimensional spectator factor—composition with $A$ places $\mathsf F(z)$ in $S_2$, and in $S_1$ when $A\in S_1$.

Each trinion factor depends holomorphically on $z\in\mathcal U$ in the stated Schatten norm, and $q^H$ is operator-norm holomorphic on the chosen argument cover of $0<|q|<1$ (its $k$th derivative on any compact subset being bounded up to a constant by $\sup_{\lambda\geq0}(1+\lambda)^kr^\lambda<\infty$ for some $r<1$). Continuity of operator multiplication therefore implies $S_p$-holomorphy of $\mathsf F_s(z)$ and $\mathsf F_t(z)$, whose equality $\mathsf F_s=\mathsf F_t$ was proved in Proposition~\ref{fp-chart-expansion}.

To establish the uniform bounds \eqref{eq:s-tail}--\eqref{eq:t-tail}, note from Proposition~\ref{fp-charts} that on $\overline{\mathcal U}$,
\[
 |\varepsilon/z|\leq\frac1{46},\quad
 |\varepsilon/(1-z)|\leq\frac1{14},\quad
 |\varepsilon z|\leq\frac{25}{2048},\quad
 |q_s|\leq\frac89,\quad |q_t|\leq\frac{16}{23}.
\]
The positive real majorant triples appearing in \eqref{eq:Cs}--\eqref{eq:Ct} are themselves strictly admissible with room to spare:
\[
 \frac1{64}+\frac{15}{16}=\frac{61}{64}<1,
 \qquad
 \frac{15}{16}\left(1+\frac1{46}\right)=\frac{705}{736}<1,
\]
\[
 \frac34+\frac1{46}<1,
 \qquad
 \frac34\left(1+\frac1{14}\right)=\frac{45}{56}<1,
\]
with the remaining pairwise disc inequalities even stronger, so endpoint sewing domains are never approached. Because argument phases in $r^{H_Q},s^{H_K},t^{H_K}$ act unitarily and, for $0<r\leq R$, $0<s\leq S$, $0<t\leq T$, the factorization
\[
 \mathsf K^K_{r,s,t}
 =(t/T)^{H_K}\mathsf K^K_{R,S,T}
       ((r/R)^{H_Q}\otimes(s/S)^{H_K})
\]
(and its analogue for $\mathsf K^Q$) brackets the majorant trinion between contractions, every $S_p$ norm on $\overline{\mathcal U}$ is bounded by the corresponding real majorant norm in \eqref{eq:Cs}--\eqref{eq:Ct}. Applying the descendant-level form of Lemma~\ref{lem:absolute-sewing} yields \eqref{eq:s-tail} and \eqref{eq:t-tail}—including the termwise absolute tail sums—and the triangle inequality together with $\mathsf F_s=\mathsf F_t$ gives \eqref{eq:truncated-crossing}.
\end{proof}

\begin{corollary}[Derivatives and smearing of the completed OPE]
\label{cor:derivatives-smearing}
Let $K_0\Subset\mathcal U$ be compact and $0<\rho<\operatorname{dist}(K_0,\mathbb C\setminus\mathcal U)$. For every integer $m\geq0$, both channels $\chi\in\{s,t\}$ satisfy
\[
 \sup_{z\in K_0}
 \left\|\partial_z^m
       (\mathsf F(z)-\mathsf F_{\chi,N}(z))\right\|_p
 \leq m!\rho^{-m}C_\chi^{(p)}\theta_\chi^{N+1},
 \qquad \theta_s=8/9,\quad\theta_t=16/23.
\]
Furthermore, for any piecewise smooth compact contour $\gamma\subset\mathcal U$ and integrable function $f$ on $\gamma$, both channel expansions may be integrated term by term as $S_p$-valued Bochner integrals, with integrated remainder bounded by
\[
 \left(\int_\gamma |f(z)|\,|dz|\right)
       C_\chi^{(p)}\theta_\chi^{N+1}.
\]
In particular, this includes smooth smearing along an ordered real boundary subinterval of $\mathcal U$ with all four external collars retained.
\end{corollary}

\begin{proof}
Cauchy's integral formula on circles of radius $\rho$ centered in $K_0$, applied to the $S_p$-holomorphic remainder $\mathsf F(z)-\mathsf F_{\chi,N}(z)$ of Theorem~\ref{thm:completed-ope}, yields the derivative bound immediately; absolute $S_p$ convergence of the state sums and the uniform norm bound on $\gamma$ justify termwise Bochner integration and the integrated tail estimate.
\end{proof}

\paragraph{Boundary channels and topology of convergence.}
Taking $K=X_R$ to be a column of the regular module of the finite linking $Q$-system and projecting the two charge inputs together with the incoming and outgoing column vectors onto compatible boundary blocks cannot increase any Schatten norm or tail constant, since the block projections are orthogonal, commute with $L_0$, and preserve the descendant cutoffs \eqref{eq:level-cutoff}. On composable blocks, the $s$-channel composes $[M,N]$ with $[R,M]$ through intermediate states in $[R,N]$, while the $t$-channel composes $[N,P]$ with $[M,N]$ through intermediate states in $[M,P]$, so the underlying $Q$-algebra and $Q$-module identities yield enriched associativity in its prescribed normalization without permuting boundary fields. In the $E_6$ boundary model with boundary objects $\{A,M\}$, this covers all sixteen ordered quadruples $(R,M_1,N,P)\in\{A,M\}^4$—including every intermediate simple charge, multiplicity, and descendant tower, with non-composable patterns reducing to $0=0$—using the maximum of the two column constants and inserting the (generally non-unitary) scalar conversion factors whenever internal-Hom compositions are normalized separately.

Evaluated against arbitrary completed vectors $y,u,v,w$, the scalar truncation error in either channel is bounded by the displayed $S_p$ tail constant times $\|y\|\,\|u\|\,\|v\|\,\|w\|$. Because $C_s^{(p)}$ and $C_t^{(p)}$ depend on the positive external collar margins, these $S_p$ bounds govern the positive-collar Hilbert completion—distinct from the balanced Connes relative tensor product, whose local evaluation on compatible linking corners is given in Theorem~\ref{fp-net-connes}; removing external collars for fixed homogeneous charges instead uses the energy-Sobolev distributional topology of Sections~\ref{sec:energy-collar-bounds}--\ref{sec:ordered-spectral-rigidity}.

\subsubsection{The radial kernel defined by smeared net fields}

Before comparing with the four-point sewing operators, we construct the doubly heat-smoothed radial point kernels directly from the smeared fields of the conformal net on round charts. For a homogeneous charge $u$ of conformal weight $h$, expand a rectangular field block in energy-homogeneous modes as
\begin{equation}\label{fp-energy-shift-modes}
 \psi(u,w)=\sum_{\nu}A_\nu w^{\nu-h},\qquad
 H_oA_\nu-A_\nu H_i=\nu A_\nu,
\end{equation}
where $H_i,H_o\geq0$ denote the input and output Hamiltonians, the energy shifts $\nu$ range over a finite union of cosets of $\mathbb Z$, and the polynomial mode-energy estimate supplies constants $C,p,s\geq0$ such that
\begin{equation}\label{fp-mode-energy-bound}
 \|A_\nu\xi\|\leq C(1+|\nu|)^s
                       \|(1+H_i)^p\xi\|.
\end{equation}
These bounds hold for all $Q$-system and $Q$-module fields because their universal VOA intertwiners are energy-bounded and multiplication is a bounded global module morphism; general finite-energy charges decompose into finite sums of homogeneous components treated term by term.

The mode operators $A_\nu$ in \eqref{fp-energy-shift-modes} are also recoverable directly from the smeared net fields: restricting smeared matrix coefficients to finite-energy input and output eigenspaces (or separating the finitely many fractional grading cosets), rotational covariance isolates each angular power $w^{\nu-h}$ upon pairing against a test function supported in a fixed marked interval with nonvanishing Fourier moment, and Theorem~\ref{comparison} identifies these net modes with the VOA modes using only single-field comparison.

\begin{lemma}[Double heat smoothing in trace norm]
\label{fp-double-heat}
Assume \eqref{fp-energy-shift-modes}--\eqref{fp-mode-energy-bound} and suppose $\operatorname{Tr}(e^{-rH_o})<\infty$ for every $r>0$. Then for all $\sigma,\tau>0$, the mode series
\begin{equation}\label{fp-heat-point-series}
 D_{\sigma,\tau}(u,w)
   =\sum_\nu e^{-\sigma H_o}A_\nu e^{-\tau H_i}w^{\nu-h}
\end{equation}
converges locally absolutely in $S_1$ and defines an $S_1$-holomorphic operator family on the argument cover of the annulus
\[
 e^{-\tau}<|w|<e^\sigma.
\]
Specifically, for every $0<\epsilon<\sigma$, each summand obeys
\begin{equation}\label{fp-double-heat-trace-bound}
 \begin{split}
 \|e^{-\sigma H_o}A_\nu e^{-\tau H_i}\|_1
 &\leq Z_o(\epsilon)C_{\sigma-\epsilon+\tau}
 (1+|\nu|)^{s+p}\\
 &\qquad\cdot
 e^{-(\sigma-\epsilon)\nu_+-\tau(-\nu)_+},
 \end{split}
\end{equation}
where $Z_o(\epsilon)=\operatorname{Tr}(e^{-\epsilon H_o})$, $\nu_+=\max(\nu,0)$, and $C_b=C\sup_{t\geq0}(1+t)^pe^{-bt}<\infty$.

Furthermore, if $f_\varepsilon$ is a family of smooth functions supported in a fixed marked interval around $w=1$ whose complex measures $f_\varepsilon(w)\,dw/(2\pi i)$ have mass~$1$, uniformly bounded total variation, and supports shrinking to~$1$, then
\begin{equation}\label{fp-delta-smear}
 e^{-\sigma H_o}\overline{\psi(u,f_\varepsilon)}
           e^{-\tau H_i}
 \longrightarrow D_{\sigma,\tau}(u,1)
 \quad\text{in }S_1,
\end{equation}
where the left-hand side denotes the unique bounded extension of the closed smeared field sandwiched between the two heat operators; the identical trace-norm limit holds for the smeared net field sharing these modes.
\end{lemma}

\begin{proof}
Spectral nonnegativity of $H_o$ implies $A_\nu=A_\nu1_{[\max(0,-\nu),\infty)}(H_i)$, so combining the energy-shift relation in \eqref{fp-energy-shift-modes} with \eqref{fp-mode-energy-bound} gives
\[
 \|e^{-\sigma H_o}A_\nu e^{-\tau H_i}\|
 \leq C(1+|\nu|)^s
 \sup_{E\geq\max(0,-\nu)}
        (1+E)^p e^{-\sigma(E+\nu)-\tau E}.
\]
When $\nu\geq0$, the right-hand side is bounded by $C_{\sigma+\tau}(1+\nu)^se^{-\sigma\nu}$; when $\nu<0$, writing $E=-\nu+t$ ($t\geq0$) and using $1+E\leq(1+|\nu|)(1+t)$ bounds it by $C_{\sigma+\tau}(1+|\nu|)^{s+p}e^{-\tau|\nu|}$. Factoring out $e^{-\epsilon H_o}$ on the left, applying this operator-norm bound with $\sigma-\epsilon$ in place of $\sigma$, and using $\|e^{-\epsilon H_o}\|_1=Z_o(\epsilon)$ proves \eqref{fp-double-heat-trace-bound}.

On any compact subannulus of $e^{-\tau}<|w|<e^\sigma$, choosing $\epsilon>0$ so that the outer radius is strictly less than $e^{\sigma-\epsilon}$ ensures that the exponential decay in \eqref{fp-double-heat-trace-bound} dominates both $(1+|\nu|)^{s+p}$ and every $w$-derivative across the finitely many shift cosets, yielding local absolute $S_1$ convergence and $S_1$-holomorphy.

Finally, for any fixed smooth test function $f$, the closed-field energy bound makes $\overline{\psi(u,f)}e^{-\tau H_i}$ everywhere bounded on the input Hilbert space, and its doubly heat-smoothed matrix coefficients agree on dense finite-energy vectors with the termwise integral of \eqref{fp-heat-point-series}. Absolute trace-norm convergence therefore identifies the left-hand side of \eqref{fp-delta-smear} with the $S_1$-valued Bochner integral of $D_{\sigma,\tau}(u,w)$ against $f_\varepsilon(w)\,dw/(2\pi i)$, whose trace-norm distance from $D_{\sigma,\tau}(u,1)$ is bounded by the uniform total variation times the oscillation of $w\mapsto D_{\sigma,\tau}(u,w)$ on $\supp f_\varepsilon$, vanishing as $\varepsilon\downarrow0$. Equality of the extracted single-field modes immediately transfers \eqref{fp-delta-smear} to the smeared net field.
\end{proof}

Inserting commuting unitary factors $e^{-i\operatorname{Im}(\sigma)H_o}$ and $e^{-i\operatorname{Im}(\tau)H_i}$ extends Lemma~\ref{fp-double-heat} locally to complex heat parameters with strictly positive real parts. Concretely, along the unit circle one may take $f_\varepsilon(e^{i\theta})=e^{-i\theta}h_\varepsilon(\theta)$, where $h_\varepsilon(\theta)\,d\theta/(2\pi)$ is a standard smooth, nonnegative, mass-one approximate identity supported near $\theta=0$, matching the contour measure $dw/(2\pi i)$ without introducing an extra factor of $w$.

\subsubsection{Net-field and fixed-cut Connes evaluations in both channels}

Returning to the explicit scales and cross-ratio disc $\mathcal U$ of Proposition~\ref{fp-charts}, write $\mathsf F(z)=\mathsf F_s(z)=\mathsf F_t(z)$ for the common completed four-point operator of Theorem~\ref{thm:completed-ope}. Fixing finite-energy charge inputs $u,v\in W_q$ induces a trace-class operator on the third leg,
\[
 \mathsf F(z)[u,v]:w\longmapsto\mathsf F(z)(u\otimes v\otimes w),
\]
varying $S_1$-holomorphically with $z\in\mathcal U$. In what follows, each finite-energy charge is decomposed into its finitely many homogeneous (and compatible linking-corner) components: the heat-smoothed net kernel is extended across components by linearity, while bounded approximants are formed by taking polar functional-calculus cutoffs of each closed homogeneous component separately before summing, thereby avoiding any common-core hypothesis for sums of unbounded affiliated fields.

\begin{theorem}[Comparison of net-field and Connes evaluations]
\label{fp-net-connes}
For fixed finite-energy vectors $u,v\in W_q$, the two-channel four-point operator coincides with the independently constructed net radial kernel
\begin{equation}\label{fp-net-product-kernel}
 \mathsf F(z)[u,v]
 =d^{H_K}\psi_K^{\mathrm{net}}(a^{H_Q}u,1)\,
      z^{H_K}\psi_K^{\mathrm{net}}((b/z)^{H_Q}v,1)
      (c/z)^{H_K},
\end{equation}
where the right-hand side is defined as the composition of two trace-class double-heat kernels from Lemma~\ref{fp-double-heat} by splitting the intermediate propagator as $z^{H_K}=z^{H_K/2}\cdot z^{H_K/2}$.

More precisely, let $f_\varepsilon$ and $g_\delta$ be approximate-delta test families supported near~$1$ in the fixed marked interval, take bounded local polar truncations of each homogeneous corner component of the corresponding closed smeared net fields in the regular linking algebra, and denote their finite component sums (or their images under the normal representation $\pi^Q_{K,I}$ on a general finite module $K$) by $b_N$ and $c_M$. Then
\begin{equation}\label{fp-net-ordered-limits}
 \mathsf F(z)[u,v]
 =\lim_{\varepsilon,\delta\downarrow0}^{S_1}
   \lim_{N,M\to\infty}^{S_1}
       d^{H_K}b_N z^{H_K}c_M(c/z)^{H_K},
\end{equation}
where the inner polar-cutoff limit $N,M\to\infty$ is taken jointly at fixed $(\varepsilon,\delta)$, followed jointly by the outer smearing limit $\varepsilon,\delta\downarrow0$.

On the two columns of the regular linking module, each bounded rectangular evaluation in \eqref{fp-net-ordered-limits} is given by the fixed-cut Connes fusion map: for compatible indices $r,i,j,k\in\{0,1\}$,
\begin{equation}\label{fp-connes-with-hilbert-propagation}
 \begin{split}
 &d^{H_{rk}}\Phi^{\widetilde I}_{rjk}
 \Bigl(T_{b_N}\boxtimes
    \bigl[z^{H_{rj}}\Phi^{\widetilde I}_{rij}
       (T_{c_M}\boxtimes(c/z)^{H_{ri}}\eta)\bigr]\Bigr)\\
 &\hspace{20mm}=d^{H_{rk}}b_Nz^{H_{rj}}c_M(c/z)^{H_{ri}}\eta,
 \end{split}
\end{equation}
with each heat propagator acting on the Hilbert vector produced by the preceding Connes evaluation rather than passing through the balanced tensor product.

In the iterate channel, set $\delta_z=1-z$. Since $|\delta_z|<1$ and $|b/\delta_z|<1$ on $\mathcal U$, Lemma~\ref{fp-double-heat} defines the intermediate net Hilbert state
\begin{equation}\label{fp-inner-net-state}
 \eta(z)=\delta_z^{H_Q}
       \psi_Q^{\mathrm{net}}((a/\delta_z)^{H_Q}u,1)
                      (b/\delta_z)^{H_Q}v,
\end{equation}
whose finite-energy coefficients coincide with those of $\psi_Q(a^{H_Q}u,1-z)b^{H_Q}v$. Truncating by the descendant-level projection $P_N^Q$ of \eqref{eq:level-cutoff} produces finite-energy states $\eta_N(z)=P_N^Q\eta(z)$ satisfying
\begin{equation}\label{fp-net-iterate-cutoff}
 \mathsf F_{t,N}(z)[u,v]
 =(dz)^{H_K}\psi_K^{\mathrm{net}}
                 (z^{-H_Q}\eta_N(z),1)(c/z)^{H_K},
\end{equation}
where the outer insertion is again a double-heat limit of smeared net fields evaluated via $\Phi^{\widetilde I}$ on regular linking corners (and via $\pi^Q_{K,I}$ on general $K$), and $\mathsf F_{t,N}(z)[u,v]\to\mathsf F(z)[u,v]$ in $S_1$ as $N\to\infty$ at the exponential rate \eqref{eq:t-tail} of Theorem~\ref{thm:completed-ope}.
\end{theorem}

\begin{proof}
On finite-energy vectors, dilation covariance gives
\[
 \psi_K(b^{H_Q}v,z)c^{H_K}
 =z^{H_K}\psi_K((b/z)^{H_Q}v,1)(c/z)^{H_K},
\]
which combines with \eqref{fp-s-expanded} to match the finite-energy matrix coefficients of $\mathsf F(z)[u,v]$ with those of the right-hand side of \eqref{fp-net-product-kernel}. Since $d<1$, $|z|<1$, and $c/|z|<1$ throughout $\mathcal U$, splitting $z^{H_K}=z^{H_K/2}\cdot z^{H_K/2}$ leaves strictly positive heat damping on both sides of each insertion in \eqref{fp-net-product-kernel}, so Lemma~\ref{fp-double-heat} constructs both factors (summed over the finitely many homogeneous weights of $(b/z)^{H_Q}v$) as trace-class operators directly from the smeared net fields; agreement on dense finite-energy vectors identifies the two bounded operators uniquely.

To verify the ordered limit \eqref{fp-net-ordered-limits}, let $T$ be a closed single-component smeared net field in the regular linking space with rectangular corner support, set $b_N=T1_{[0,N]}(|T|)$, and fix $0<\rho<1$. The polynomial energy bound together with finite affine heat traces yields $T\rho^H\in S_2$, and expanding in an orthonormal energy eigenbasis $(e_\ell)$ gives
\[
 \|(b_N-T)\rho^H\|_2^2
 =\sum_\ell\rho^{2E_\ell}
        \|(b_N-T)e_\ell\|^2\longrightarrow0
 \quad(N\to\infty)
\]
by dominated convergence, since $(b_N-T)e_\ell\to0$ on $\operatorname{Dom}T$ by the spectral theorem while $\|(b_N-T)e_\ell\|\leq\|Te_\ell\|$; complex heat factors follow via their positive real parts and commuting energy unitaries. By affiliation, each $b_N$ lies in the corresponding local corner of $L_I$, and because Theorem~\ref{comparison} realizes the field on any module $K$ via the normal representation $\pi^Q_{K,I}$—which preserves polar decompositions and Borel functional calculus—the represented truncations furnish the desired local approximants (summed over the finitely many homogeneous corner components of $u$ and $v$).

With the smearing functions fixed, set
\[
 A_N=d^{H_K}b_Nz^{H_K/2},\qquad
 B_M=z^{H_K/2}c_M(c/z)^{H_K}.
\]
The preceding $S_2$ convergence gives $A_N\to A$ and $B_M\to B$ in $S_2$ with uniformly bounded $S_2$ norms, so the estimate
\[
 \|A_NB_M-AB\|_1
 \leq\|A_N-A\|_2\|B_M\|_2
          +\|A\|_2\|B_M-B\|_2
\]
establishes the joint inner $S_1$ limit in \eqref{fp-net-ordered-limits} at fixed smears. Sending $\varepsilon,\delta\downarrow0$ next, Lemma~\ref{fp-double-heat} yields $S_1$ (hence $S_2$) convergence of $A$ and $B$ to their double-heat radial point kernels, and the same product inequality gives the outer joint $S_1$ limit.

On compatible regular linking corners, the fixed-cut fusion unitary satisfies $\Phi(T_b\boxtimes\xi)=b\xi$ for every bounded corner operator $b$ and column vector $\xi$; applying this first to $c_M$ and then to $b_N$ with the Hilbert propagator $z^{H_{rj}}$ acting between the two evaluations—and noting that all corner projections commute with the Hamiltonians—immediately yields \eqref{fp-connes-with-hilbert-propagation}, where $T_{b_N}$ and $T_{c_M}$ enter as bounded right-module intertwiners whose conversion to normalized vacuum vectors and enriched compositions follows \eqref{fp-beta-associativity} and the linking weights $t_i$.

In the iterate channel, both heat factors in \eqref{fp-inner-net-state} have strictly positive real parts on $\mathcal U$, so Lemma~\ref{fp-double-heat} constructs $\eta(z)\in\cH_Q$ directly from the smeared net field, and dilation covariance identifies its finite-energy coefficients with $\psi_Q(a^{H_Q}u,1-z)b^{H_Q}v$. On compatible boundary blocks, $\eta(z)$ is approximated via fixed-cut Connes evaluations
\[
 \delta_z^{H_{ik}}\Phi^{\widetilde I}_{ijk}
   \bigl(T_{h_L}\boxtimes
                   (b/\delta_z)^{H_{ij}}v\bigr),
\]
where $h_L\in P_kL_IP_j$ is the level-$L$ polar truncation of the smeared inner net field of charge $(a/\delta_z)^{H_{jk}}u$, taking $L\to\infty$ at each fixed smear followed by the approximate-delta limit (componentwise across homogeneous pieces). Finally, because $r_tq_tt_t=(1-z)/z$ in the $t$-channel plumbing chart and $P_N^Q$ commutes with all energy powers, inserting $P_N^Q$ along the internal seam and applying dilation covariance produces \eqref{fp-net-iterate-cutoff}. For each fixed $N$, the truncated charge $z^{-H_Q}\eta_N(z)$ has finite energy, so Lemma~\ref{fp-double-heat} and single-field comparison apply directly, while convergence as $N\to\infty$ in $S_1$ is governed uniformly by the completed descendant-tail estimate of Theorem~\ref{thm:completed-ope}.
\end{proof}

\paragraph{Topology and scope of the comparison.}
In Theorem~\ref{fp-net-connes}, smeared net fields and fixed-cut Connes evaluations determine the four-point operator on dense finite-energy charge vectors, while the positive external collars and the completed trinion bounds of Theorem~\ref{thm:completed-ope} furnish its unique joint trace-class extension to $\cH_Q\widehat\otimes_2\cH_Q\widehat\otimes_2\cH_K$, with positive round collars propagating intermediate Hilbert states between local Connes evaluations. For fixed homogeneous charges, Sections~\ref{sec:energy-collar-bounds}--\ref{sec:ordered-spectral-rigidity} treat collar removal by energy Sobolev estimates. Section~\ref{sec:charged-multidiscs} allows boundary contact with arbitrary Hilbert inputs. Under strict collar hypotheses, Sections~\ref{sec:genus-zero-sewing} and~\ref{sec:finite-genus-sewing} establish independence of the marked pants decomposition for a given block.

\subsection{Trace-class sewing and local changes of channel}
\label{sec:graph-sewing}

Having established the local four-point channel identity on a common
positively collared chart in Section~\ref{sec:fourpoint-comparison},
we now show that this comparison persists inside arbitrary finite
oriented sewing diagrams equipped with prescribed local coordinates
and central lifts.  The analytic mechanism is purely
operator-theoretic: once each vertex carries a trace-class realization
and each internal seam carries a bounded propagator, contraction over
all internal circles---including self-pairings at a single vertex and
directed cycles---is governed by an absolutely convergent
Hilbert-space partial trace in $S_1$.

\subsubsection{A rectangular partial trace with an absolute diagonal sum}

\begin{lemma}[Trace-class diagonal contraction]
\label{ctx-partial-trace}
Let $X,Y,E$ be separable Hilbert spaces and let
$T\in S_1(X\widehat\otimes_2 E,Y\widehat\otimes_2 E)$.
For any orthonormal basis $(e_\lambda)$ of $E$, set
\[
 T_{\lambda\lambda}
 =(1_Y\otimes\langle e_\lambda|)T(1_X\otimes|e_\lambda\rangle).
\]
Then
\begin{equation}\label{ctx-absolute-diagonal}
 \sum_\lambda\|T_{\lambda\lambda}\|_1\leq\|T\|_1,
\end{equation}
so that the diagonal series
\begin{equation}\label{ctx-ptrace-definition}
 \operatorname{Tr}_E T=\sum_\lambda T_{\lambda\lambda}
       \in S_1(X,Y)
\end{equation}
converges absolutely in trace norm, is independent of the choice of
orthonormal basis $(e_\lambda)$, and defines a linear contraction
$S_1(X\widehat\otimes_2 E,Y\widehat\otimes_2 E)\to S_1(X,Y)$
uniquely characterized by trace duality:
\begin{equation}\label{ctx-ptrace-duality}
 \operatorname{Tr}_X\bigl(B\operatorname{Tr}_E T\bigr)
 =\operatorname{Tr}_{X\widehat\otimes_2 E}
                    \bigl((B\otimes 1_E)T\bigr),
 \qquad B\in\mathcal B(Y,X).
\end{equation}
Moreover, partial traces over finitely many internal factors may be
taken in any order, and for every $R\in\mathcal B(E)$ one has the
relative cyclicity identity
\begin{equation}\label{ctx-ptrace-cyclicity}
 \operatorname{Tr}_E\bigl((1_Y\otimes R)T\bigr)
 =\operatorname{Tr}_E\bigl(T(1_X\otimes R)\bigr).
\end{equation}
\end{lemma}

\begin{proof}
Choose a singular-value expansion
$T=\sum_j s_j|y_j\rangle\langle x_j|$ with unit vectors
$x_j\in X\widehat\otimes_2 E$ and $y_j\in Y\widehat\otimes_2 E$
satisfying $\sum_j s_j=\|T\|_1$, and write $x_{j,\lambda}\in X$ and
$y_{j,\lambda}\in Y$ for their $e_\lambda$-components.  Each diagonal
block is given by the $S_1$-convergent series
$T_{\lambda\lambda}=\sum_j s_j|y_{j,\lambda}\rangle\langle x_{j,\lambda}|$,
whence Cauchy--Schwarz and Parseval's identity yield
\[
 \sum_\lambda\|T_{\lambda\lambda}\|_1
 \leq\sum_j s_j\sum_\lambda
                  \|y_{j,\lambda}\|\,\|x_{j,\lambda}\|
 \leq\sum_j s_j=\|T\|_1.
\]
This establishes \eqref{ctx-absolute-diagonal} and the contraction
bound.  The duality formula \eqref{ctx-ptrace-duality} holds directly
when $T$ has rank one and extends to all $T\in S_1$ by trace-norm
continuity; since the right-hand side of \eqref{ctx-ptrace-duality} is
independent of $(e_\lambda)$ and $\mathcal B(Y,X)$ separates
$S_1(X,Y)$, uniqueness and basis independence follow.  For two
internal tensor factors, the same singular-value estimate shows that
the double diagonal series converges absolutely in $S_1$, so
Banach-space Fubini's theorem yields order independence, and induction
extends this to any finite number of factors.  Finally, ordinary
cyclicity of the trace on $X\widehat\otimes_2 E$ applied to the
right-hand side of \eqref{ctx-ptrace-duality} implies
\eqref{ctx-ptrace-cyclicity}.
\end{proof}

We shall also repeatedly use the standard ideal-continuity property of
$S_1$: for $T\in S_1(X\widehat\otimes_2 E,Y\widehat\otimes_2 E)$ and a
net $(R_\alpha)$ in $\mathcal B(E)$,
\begin{equation}\label{ctx-strong-times-nuclear}
 R_\alpha\longrightarrow R\ \text{strongly},\qquad
 \sup_\alpha\|R_\alpha\|<\infty
 \quad\Longrightarrow\quad
 (1\otimes R_\alpha)T\longrightarrow(1\otimes R)T
 \ \text{in }S_1.
\end{equation}
Indeed, for rank-one $T$ this reduces to strong convergence on its
output vector, and finite-rank approximation in trace norm yields the
general case.

\subsubsection{Oriented graph data and the sewn operator}

Consider a finite directed sewing diagram $G$ with finitely many
vertices $v$.  At each vertex $v$, ordered incoming and outgoing port
lists specify Hilbert spaces $\mathcal I_v$ and $\mathcal O_v$---each
a finite completed Hilbert tensor product, taken to be $\mathbb C$
when the port list is empty---together with an independently
prescribed trace-class vertex operator
\[
 K_v\in S_1(\mathcal I_v,\mathcal O_v).
\]
Each internal edge $e$ pairs a chosen outgoing port with a chosen
incoming port, with each port used at most once; self-pairings at a
single vertex, multiple edges between vertices, and directed cycles
are all allowed.  The remaining unpaired ports form the ordered
external Hilbert spaces $\mathcal H_{\mathrm{in}}$ and
$\mathcal H_{\mathrm{out}}$.

For each internal edge $e$, fix a common separable Hilbert space
$E_e$, unitary identifications of its source and target port spaces
with $E_e$ (encoding any prescribed coordinate or charge
identification), and a bounded propagation operator
$R_e\in\mathcal B(E_e)$.  Edges are directed from output to input, so
that $R_e$ acts on the outgoing state before it enters the target
port.  Writing
\[
 E=\widehat\bigotimes_{2,e}E_e,
 \qquad R=\bigotimes_e R_e\in\mathcal B(E),
\]
we form the tensor product of the vertex operators $K_v$, apply the
canonical unitary factor permutations grouping the total input space
as $\mathcal H_{\mathrm{in}}\widehat\otimes_2 E$ and the total output
space as $\mathcal H_{\mathrm{out}}\widehat\otimes_2 E$, and compose
with the specified edge identifications to obtain
\begin{equation}\label{ctx-global-T}
 T_G\in S_1(\mathcal H_{\mathrm{in}}\widehat\otimes_2 E,
                  \mathcal H_{\mathrm{out}}\widehat\otimes_2 E).
\end{equation}
These factor permutations act purely as port-routing unitaries within
the total input list and within the total output list; the cyclic or
planar ordering of boundary insertions at each vertex, as well as the
VOA associator and any braiding data, remains encoded in the vertex
operators $K_v$.

\paragraph{Orientation and contragredients.}
Recalling our convention that inner products are linear in the second
variable, an outgoing state of a VOA conformal block is tested against
its contragredient module.  The unitary Riesz map identifies that
contragredient Hilbert space complex-linearly with the conjugate
Hilbert space $\overline{E_e}$, under which sewing evaluation becomes
the complex-bilinear pairing
$\overline{x}\otimes y\mapsto\langle x,y\rangle$.  Once blocks are
converted via this fixed convention into operators from incoming to
outgoing spaces, each internal edge joins an output factor $E_e$
directly to an input factor $E_e$ without inserting a unilateral
anti-linear map, and Lemma~\ref{ctx-partial-trace} gives rigorous
trace-norm meaning to the formal dual-basis contraction without
requiring the canonical dual series to define a vector in
$E_e\widehat\otimes_2\overline{E_e}$.  Note that whereas taking the
full operator adjoint of a vertex preserves $S_1$ (as used for
reflected vertices below), bending an individual port to pair two
inputs or two outputs amounts to a partial reshuffling that need not
preserve trace class in the absence of a separate estimate.  In VOA
applications, internal edges pair only compatible
module--contragredient labels and matching boundary sectors; an
arbitrary unitary change of Hilbert frame transports these sector
labels and actions covariantly rather than coupling unrelated charge
sectors.

\begin{theorem}[Finite directed graph sewing]
\label{ctx-graph-sewing}
The sewn operator
\begin{equation}\label{ctx-sewn-operator}
 \mathcal S_G(\{K_v\};\{R_e\})
 =\operatorname{Tr}_E\bigl((1_{\mathcal H_{\mathrm{out}}}\otimes R)T_G\bigr)
 \in S_1(\mathcal H_{\mathrm{in}},\mathcal H_{\mathrm{out}})
\end{equation}
is well defined and satisfies
\begin{equation}\label{ctx-graph-bound}
 \|\mathcal S_G\|_1
 \leq\prod_v\|K_v\|_1\prod_e\|R_e\|.
\end{equation}
Its diagonal state sum converges absolutely in $S_1$, with the same
upper bound on the sum of termwise trace norms, and is independent of
the choice of internal orthonormal bases.  Reordering internal
contractions, contracting a subdiagram first, or replacing a
subdiagram by its already contracted trace-class operator yields the
same result with the external port order preserved.

Furthermore, if $P_{e,N_e}$ are finite-rank orthogonal projections on
$E_e$ converging strongly to $1$ and
$R_{e,N_e}=P_{e,N_e}R_eP_{e,N_e}$, then the cut-off graph operators
converge to $\mathcal S_G$ in $S_1$ jointly as every $N_e\to\infty$,
with no restriction on the relative growth rates of the cutoffs.
Finally, $\mathcal S_G$ depends continuously in $S_1$ on simultaneous
trace-norm convergence of its finitely many vertex operators and
uniformly bounded strong convergence of its finitely many edge
operators.
\end{theorem}

\begin{proof}
Because a finite tensor product of trace-class operators is trace
class with trace norm equal to the product of the factor trace norms,
and because the port permutations and edge identifications are
unitary, we have $\|T_G\|_1=\prod_v\|K_v\|_1$.  Applying
Lemma~\ref{ctx-partial-trace} to $(1_{\mathcal H_{\mathrm{out}}}\otimes R)T_G$
immediately yields existence, absolute $S_1$-convergence of the
diagonal sum, basis independence, and \eqref{ctx-graph-bound}, without
any acyclicity hypothesis on $G$.

Order independence of internal contractions follows from the
iterated-trace property in Lemma~\ref{ctx-partial-trace}.  More
generally, if one first imposes finite-rank cutoffs on the internal
edges of a subdiagram, contracting that subdiagram first is an
algebraic rearrangement of a finite sum in the ambient graph; since
the subdiagram contraction converges in $S_1$ and tensoring with the
remaining trace-class vertices, multiplying by the bounded edge
propagators, and applying $\operatorname{Tr}_E$ are all continuous in
trace norm, passing to the limit establishes subdiagram replacement
(which may equivalently be read off by grouping the absolutely
convergent full diagonal series).

For the joint cutoff assertion, each $R_{e,N_e}$ converges strongly to
$R_e$ with $\|R_{e,N_e}\|\leq\|R_e\|$.  A finite telescoping estimate
on simple tensors combined with uniform boundedness shows that
$\bigotimes_e R_{e,N_e}\to\bigotimes_e R_e$ strongly as all
$N_e\to\infty$ jointly, so \eqref{ctx-strong-times-nuclear} and
contractivity of $\operatorname{Tr}_E$ imply $S_1$-convergence.
Finally, trace-norm continuity of finite tensor products together with
a telescoping decomposition into vertex differences and edge
differences gives the joint stability statement.
\end{proof}

For a general propagator $R_e$, the absolutely convergent diagonal expansion is the one for $(1_{\mathcal H_{\mathrm{out}}}\otimes R)T_G$, after each $R_e$ has acted on its outgoing port. Expanding the entries of a bounded $R_e$ over two independent energy indices need not give an absolutely convergent series. Its compressions $P_{e,N_e}R_eP_{e,N_e}$ converge strongly to $R_e$, and the resulting graph contractions converge in $S_1$. If the propagators are diagonal in homogeneous bases, the contraction reduces to the weighted sum in \eqref{ctx-weighted-state-sum}.

To illustrate the scope of Theorem~\ref{ctx-graph-sewing}, observe
that if $K\in S_1(X\widehat\otimes_2 E,E)$, contracting its $E$-output
directly to its $E$-input already forms a one-vertex self-loop
producing a bounded covector in $S_1(X,\mathbb C)=X^*$.  Similarly,
sewing all three compatible ports of a trinion operator $K$ to those
of its fully reflected adjoint $K^*$ via identity propagators yields
the closed-graph scalar $\operatorname{Tr}(K^*K)=\|K\|_2^2$, which for
a geometric trinion represents its reflected double with all three
seams retained; empty external port lists are expressly covered.  By
contrast, every component must contain at least one trace-class
vertex: an isolated identity loop on an infinite-dimensional Hilbert
space or an unregularized infinite-dimensional external identity
strand lacks the required $S_1$ vertex factor, whereas a positively
collared annular strand $q^H$ ($0<|q|<1$) is trace class under the
heat-trace hypothesis and may be adjoined as a vertex, and identity
propagation $R_e=1$ on internal edges between trace-class vertices is
fully permitted.

\subsubsection{Simultaneous descendant cutoffs and quantitative tails}

Suppose now that each internal edge space $E_e$ is a finite direct sum
of ordinary unitary VOA modules with conformal Hamiltonian $H_e\geq 0$,
and equip $e$ with the heat propagator
\[
 R_e(q_e)=q_e^{H_e},\qquad 0<|q_e|<1,
\]
defined via specified argument lifts.  Let $P_{e,N_e}$ denote the
descendant-level projection of \eqref{eq:level-cutoff}, let
$h_{e,\min}\geq 0$ be the smallest conformal lowest weight among the
summands of $E_e$, and write $\mathcal S_{G,\mathbf N}$ for the sewn
graph operator obtained on replacing each $R_e$ by
$q_e^{H_e}P_{e,N_e}$.

\begin{corollary}[An absolute multiseam descendant tail]
\label{ctx-descendant-tail}
Setting $M_G=\prod_v\|K_v\|_1$, one has
\begin{equation}\label{ctx-tail-bound}
 \|\mathcal S_G-\mathcal S_{G,\mathbf N}\|_1
 \leq M_G\sum_e |q_e|^{N_e+1+h_{e,\min}}
 \leq M_G\sum_e |q_e|^{N_e+1}.
\end{equation}
The first upper bound in \eqref{ctx-tail-bound} also majorizes the sum
of the $S_1$ norms of all omitted terms in the homogeneous
internal-state expansion.  In particular, on any parameter region
where $|q_e|\leq\rho_e<1$ and $M_G$ is uniformly bounded, convergence
is uniform with error at most $M_G\sum_e\rho_e^{N_e+1}$.
\end{corollary}

\begin{proof}
Choose a homogeneous tensor-product orthonormal basis
$e_{\boldsymbol\lambda}=\bigotimes_e e_{e,\lambda_e}$ of $E$, with
$H_e e_{e,\lambda_e}=E_{e,\lambda_e}e_{e,\lambda_e}$.  In this basis,
$\mathcal S_G$ expands as the weighted diagonal series
\begin{equation}\label{ctx-weighted-state-sum}
 \sum_{\boldsymbol\lambda}
   \left(\prod_e q_e^{E_{e,\lambda_e}}\right)
     (T_G)_{\boldsymbol\lambda\boldsymbol\lambda},
\end{equation}
where
$\sum_{\boldsymbol\lambda}\|(T_G)_{\boldsymbol\lambda\boldsymbol\lambda}\|_1\leq M_G$
by Lemma~\ref{ctx-partial-trace}.  Every multi-index
$\boldsymbol\lambda$ omitted in $\mathcal S_{G,\mathbf N}$ has
descendant level strictly exceeding $N_e$ on at least one edge $e$; on
that index set, $|q_e^{E_{e,\lambda_e}}|\leq |q_e|^{N_e+1+h_{e,\min}}$
while all remaining edge factors have modulus at most $1$.  Covering
the omitted multi-indices by the union over $e$ and applying the
diagonal $S_1$ bound on each piece establishes the termwise absolute
tail estimate and hence \eqref{ctx-tail-bound}.  Uniformity on compact
subdiscs $|q_e|\leq\rho_e<1$ follows immediately.
\end{proof}

Scalar central weights arising from other prescribed annular lifts are
incorporated simply by setting $R_e=\chi_e(q_e)q_e^{H_e}$, which
multiplies the bounds above by the corresponding factors
$|\chi_e(q_e)|$ while preserving all central and argument lifts; note
that while the unweighted partial trace is basis-independent across
arbitrary orthonormal bases, the diagonal energy series
\eqref{ctx-weighted-state-sum} specifically employs homogeneous bases.
Furthermore, because the vertex operators $K_v$ are already trace
class, Theorem~\ref{ctx-graph-sewing} ensures that as real
$q_e\uparrow 1$, $\mathcal S_G(\mathbf q)$ converges in trace norm to
the sewn operator with $R_e=1$: this limit removes only the auxiliary
edge heat factors while leaving the positive collars built into each
vertex $K_v$ intact, though the exponential cutoff rate in
\eqref{ctx-tail-bound} degenerates as $|q_e|\uparrow 1$.

\subsubsection{Replacing a four-point subdiagram}

\begin{theorem}[Naturality of the local four-point comparison]
\label{ctx-fourpoint-naturality}
Let $G$ be a finite directed sewing diagram containing a distinguished
vertex $v_0$ whose ordered incoming and outgoing port spaces match
those of the four-point operators $\mathsf F_s(z)$ and $\mathsf F_t(z)$
on the parameter disc $\mathcal U$ of
Section~\ref{sec:fourpoint-comparison}, and fix all remaining vertex
and edge data of $G$ as above.  Then
\begin{equation}\label{ctx-Fmove}
 \mathcal S_G[\mathsf F_s(z)]
 =\mathcal S_G[\mathsf F_t(z)],\qquad z\in\mathcal U.
\end{equation}
This identity persists when arbitrary finite-rank cutoffs are imposed
on the remaining internal edges of $G$, and permits the outgoing port
of $v_0$ to feed back into one of its own inputs or into a directed
cycle.

More generally, for any two trace-class operators $A,B\in S_1$
assigned to $v_0$,
\begin{equation}\label{ctx-context-lipschitz}
 \|\mathcal S_G[A]-\mathcal S_G[B]\|_1
 \leq\left(\prod_{v\ne v_0}\|K_v\|_1\right)
       \left(\prod_e\|R_e\|\right)\|A-B\|_1.
\end{equation}
Consequently, the quantitative local OPE tail bounds of
Theorem~\ref{thm:completed-ope} propagate into every fixed ambient
graph context up to the displayed context factor, and the local
four-point descendant cutoff may tend to infinity independently of the
cutoffs on the remaining graph edges; when the latter carry heat
propagators $q_e^{H_e}$ with $0<|q_e|<1$, the local and ambient
exponential tails add as in \eqref{ctx-combined-error}.
\end{theorem}

\begin{proof}
With the remaining graph data fixed, the map
$A\mapsto\mathcal S_G[A]$ is linear in the operator placed at $v_0$,
and \eqref{ctx-graph-bound} immediately bounds its operator norm
between the local and external $S_1$ spaces by
\eqref{ctx-context-lipschitz}.  Applying \eqref{ctx-context-lipschitz}
to $\mathsf F_s(z)-\mathsf F_t(z)=0$ yields \eqref{ctx-Fmove} both at
full infinite level and in the presence of arbitrary finite cutoffs on
the ambient edges, while applying it to the local truncated OPE
remainders transfers Theorem~\ref{thm:completed-ope} to the ambient
graph.

Explicitly, set $B_G=\prod_{v\ne v_0}\|K_v\|_1$ and suppose the
remaining edges carry heat propagators $q_e^{H_e}$.  For either local
channel $\chi\in\{s,t\}$ truncated at descendant level $n$, the
triangle inequality together with Theorem~\ref{thm:completed-ope} and
Corollary~\ref{ctx-descendant-tail} gives
\begin{equation}\label{ctx-combined-error}
 \begin{split}
 &\|\mathcal S_G[\mathsf F]
          -\mathcal S_{G,\mathbf N}[\mathsf F_{\chi,n}]\|_1\\
 &\quad\leq B_G C_\chi^{(1)}\theta_\chi^{n+1}
       +B_G\|\mathsf F_{\chi,n}\|_1
                           \sum_e|q_e|^{N_e+1},
 \end{split}
\end{equation}
where $\theta_s=8/9$ and $\theta_t=16/23$.  Because the inserted level
projections act as contractions inside the pants factorizations,
$\|\mathsf F_{\chi,n}\|_1$ is uniformly bounded on $\mathcal U$
independently of $n$, so \eqref{ctx-combined-error} establishes the
unrestricted joint limit as $n\to\infty$ and $N_e\to\infty$.
Finitely many simultaneous four-point replacements follow by the same
telescoping estimate.
\end{proof}

Theorem~\ref{ctx-fourpoint-naturality} applies directly whenever a
subdiagram carries the specified four-point chart; identifying
arbitrary global decompositions of a Riemann surface requires, in
addition, a geometric sewing-factorization theorem.  For prescribed
plumbing data, this identification takes the following concrete form.

\begin{proposition}[Identification for prescribed plumbing data]
\label{ctx-plumbing-identification}
Suppose a finite directed graph $G$ is equipped with compatible
holomorphic plumbing charts, prescribed argument and central lifts,
matching module--contragredient sector labels, and vertex conformal
blocks realized by the trace-class operators above.  If the edge
parameters $q_e$ lie strictly inside their simultaneous plumbing
domain and the edge operators are the prescribed propagators
$q_e^{L_0}$ (including any central scalar factors), then the
finite-energy matrix coefficients of $\mathcal S_G$ coincide with the
analytic sewn VOA conformal block of the resulting plumbed surface.
In particular, \eqref{ctx-Fmove} holds as an identity of analytic sewn
conformal blocks under arbitrary external plumbing, including
self-sewing and handle-forming pairings.
\end{proposition}

\begin{proof}
Whenever a normalized component lacks an unsewn external point, adjoin
an unsewn vacuum spectator in the complement of the disjoint sewing
discs; by propagation of vacua, this leaves every block coefficient
unchanged.  In the strict interior of the simultaneous plumbing
domain, the VOA sewing theorem \cite[Theorem~4.9 and Remark~4.10]{GZII}
constructs the analytic sewn conformal block and identifies its
finite-energy expansion with the state sum
\eqref{ctx-weighted-state-sum} formed from the same dual bases, local
coordinates, and central lifts.  Absolute convergence in $S_1$
identifies the two sums, and evaluating any auxiliary spectators on
the vacuum vector preserves this equality.  Applying
Theorem~\ref{ctx-fourpoint-naturality} to the distinguished four-point
piece---whose external coordinates coincide in the $s$- and
$t$-channels---completes the proof for the prescribed plumbing
surface.
\end{proof}

\subsubsection{Holomorphic parameters, reflection, and unitary cut transport}

\begin{proposition}[Parameter and transport naturality]
\label{ctx-parameters-unitaries}
If each vertex operator $K_v$ varies holomorphically in $S_1$ and each
edge operator $R_e$ varies holomorphically in operator norm on
specified complex parameter domains, then $\mathcal S_G$ is jointly
$S_1$-holomorphic; in particular, this holds for the positively
collared pants and four-point families constructed above together with
$q_e^{H_e}$ on their argument covers, and all partial derivatives and
Bochner integrals over compact parameter subsets may be evaluated
termwise inside the absolutely convergent state sum.

Moreover, if $U_{\mathrm{in}},U_{\mathrm{out}}$ and $V:E\to E'$ are
unitaries transporting the global vertex and edge operators to
\[
 T_G'=(U_{\mathrm{out}}\otimes V)T_G
                  (U_{\mathrm{in}}^*\otimes V^*),\qquad
 R'=VRV^*,
\]
then
\begin{equation}\label{ctx-unitary-naturality}
 \mathcal S_G'=U_{\mathrm{out}}\mathcal S_G U_{\mathrm{in}}^*.
\end{equation}
This covariance covers independent unitary transports $V_e$ on each
internal edge and on each external port space (transforming the edge
identifications simultaneously at both endpoints), provided energy
generators and descendant projections are transported consistently via
$H_e'=V_eH_eV_e^*$ and $P_{e,N}'=V_eP_{e,N}V_e^*$.
\end{proposition}

\begin{proof}
Because finite tensor products are continuous multilinear maps in
trace norm, multiplication by bounded operators is continuous on
$S_1$, and $\operatorname{Tr}_E$ is a bounded linear contraction,
joint $S_1$-holomorphy follows immediately from that of the factors;
for $q^H$ on $\{|q|<1\}$, operator-norm holomorphy and local
derivative bounds follow from functional calculus and the exponential
damping of polynomials in $H$.  More concretely,
\eqref{ctx-absolute-diagonal} exhibits
$T\mapsto(T_{\lambda\lambda})_\lambda$ as a linear contraction from
$S_1$ into $\ell^1(S_1)$, turning the propagated family into an
$\ell^1(S_1)$-holomorphic map whose image on any compact parameter set
is compact and hence has uniformly small coordinate tails.  Bounded
linearity and uniform $\ell^1(S_1)$-summability therefore justify
interchanging differentiation and Bochner integration with the state
sum.

For \eqref{ctx-unitary-naturality}, computing $\operatorname{Tr}_{E'}$
in the transported orthonormal basis $(Ve_\lambda)$ via
Lemma~\ref{ctx-partial-trace} cancels the internal factors $V^*V$ term
by term, leaving $U_{\mathrm{out}}\mathcal S_G U_{\mathrm{in}}^*$.
The same basis transport together with spectral functional calculus
applies to the conjugated projections $P_{e,N}'$ and Hamiltonians
$H_e'$.
\end{proof}

In particular, for a change of marked cut
(Section~\ref{sec:canonical-cut}), one applies the standard unitary
implementations of Theorem~\ref{cut-standard-theorem} with their
induced port identifications, retaining in physical notation the
commutant corrections of Corollary~\ref{cut-corrected-physical}.
Observe that \eqref{ctx-unitary-naturality} conjugates each heat
generator to $V_eH_eV_e^*$---which in general alters the untwisted
energy frame---and varies continuously in $S_1$ along strongly
continuous families of unitary transports by finite-rank
approximation; identifying such algebraically transported data with an
independently prescribed geometric chart is a separate geometric
problem.

\paragraph{Reflected vertices.}
Whenever $K_v(\zeta)$ is $S_1$-holomorphic, its conjugate-parameter
adjoint
\begin{equation}\label{ctx-holomorphic-reflection}
 K_v^\sharp(\omega)=K_v(\overline\omega)^*
\end{equation}
is $S_1$-holomorphic in $\omega$ on the conjugate domain, with all
incoming and outgoing port lists reversed, as is immediate from its
local trace-norm power series.  Theorem~\ref{ctx-graph-sewing}
therefore accommodates ordinary and reflected vertices simultaneously
with independent holomorphic parameters; by contrast, $K_v(\zeta)^*$
viewed in the original variable $\zeta$ is anti-holomorphic, and a
reflected double restricted to the real-analytic diagonal
$\omega=\overline\zeta$ (such as $\|K_v(\zeta)\|_2^2$) is only real
analytic in $\zeta$.  At reflected ports one retains the Riesz/PCT
identifications and reflected central lifts specified for the original
blocks.  Globally reflecting the entire directed graph---reversing
every edge, exchanging external input and output lists, and replacing
all vertex and edge operators by their adjoints---produces
$\mathcal S_G^*$: indeed, the partial trace commutes with taking
adjoints and \eqref{ctx-ptrace-cyclicity} restores $R^*$ to the
outgoing side of $T_G^*$ (whereas bending only a proper subset of the
ports of a single vertex requires a separate trace-norm bound for the
reoriented operator). Theorem~\ref{thm:all-port-tensor} supplies this bound for the geometric vertices.

\subsubsection{Net fields and local Connes evaluations in a graph}

While Theorem~\ref{ctx-graph-sewing} is an abstract Hilbert-space
result, specializing its vertices to our boundary VOA operators yields
a direct termwise realization in terms of the smeared fields of the
conformal net and fixed-cut Connes fusion.

\begin{theorem}[Termwise net realization and the graph completion]
\label{ctx-net-realization}
Work first in the original VOA energy frames, requiring the two port
identifications at each internal edge $e$ with $E_e$ to be compatible
unitary module identifications intertwining the port Hamiltonians with
$H_e$ (and using the energy-preserving Riesz contragredient
identification at reflected ports), so that every transported cutoff
$U_e^*P_{e,N_e}U_e$ projects onto finite-energy states at both ends of
$e$.  Assume that each vertex of $G$ is a positively collared
$Q$-system or $Q$-module pants operator, a four-point operator from
Section~\ref{sec:fourpoint-comparison}, a compatible boundary corner
compression thereof, or a fully reflected adjoint, with fixed local
charts, argument and central lifts, Hilbert norms, and edge
identifications.  Then the matrix coefficients of $\mathcal S_G$ on
finite-energy external states are recovered from the smeared fields of
the net by the following ordered limits:
\begin{enumerate}
\item Truncate every internal edge $e$ at a finite descendant level
$N_e$, so that all intermediate summation labels are finite-energy
states.
\item Within each of the finitely many vertex matrix coefficients,
represent the insertion via closures of smeared net fields and their
bounded local polar truncations, taking first the polar-cutoff limits
at fixed smears and next the point-smearing limits with the positive
vertex heat collars retained (using the adjoint scalar matrix
coefficient with reversed orientation at reflected vertices).
\item On compatible regular linking corners, for
$b\in P_k L_I P_j$ and $B_j=P_j L_I P_j$, evaluate each bounded
rectangular field via the fixed-cut corner fusion map
$\Phi(T_b\boxtimes_{B_j}\xi)=b\xi$; on a general finite $Q$-module
$K$, apply the normal represented operator $\pi^Q_{K,I}(b)$, and let
each edge heat propagator act on the Hilbert vector produced by this
evaluation.
\item Send all internal descendant cutoffs $N_e\to\infty$ jointly;
Theorem~\ref{ctx-graph-sewing} furnishes the trace-norm limit, with
the explicit exponential error bound \eqref{ctx-tail-bound} in the
case of heat propagation.
\end{enumerate}

The densely defined net-field form obtained in step~4 admits
$\mathcal S_G$ as its unique bounded joint Hilbert extension.  In
particular, the local channel identity \eqref{ctx-Fmove} holds for the
net-field coefficients of every such graph (including graphs with
cycles), admits the local Connes fusion evaluation of step~3 on
compatible linking corners, and transports covariantly under arbitrary
unitary frame changes via Proposition~\ref{ctx-parameters-unitaries}
upon conjugating all Hamiltonians, spectral projections, fields, and
edge propagators simultaneously.
\end{theorem}

\begin{proof}
At a positively collared pants vertex and any fixed finite-energy
charge $u$, Lemma~\ref{fp-double-heat} constructs the trace-class
kernel
\[
 t^{H_o}\psi^{\mathrm{net}}(r^{H_q}u,1)s^{H_i}
\]
directly from smeared net fields, since $|s|,|t|<1$ on admissible pants charts, so the heat widths $-\log|s|$ and $-\log|t|$ are positive.  By
Theorem~\ref{comparison}, its finite-energy matrix coefficients agree
with those of the prescribed VOA vertex, and the joint VOA pants
bounds of Theorem~\ref{hs} and Corollary~\ref{trace} together with
finite-energy density then determine its unique trace-class extension
across completed charge and state inputs.  Four-point vertices follow
the same dictionary and ordered limits by Theorem~\ref{fp-net-connes},
compatible boundary projections preserve these identities, and taking
adjoint scalar matrix coefficients handles reflected vertices.

When all internal graph cutoffs are fixed at finite levels (replacing
$R_e$ by $P_{e,N_e}R_eP_{e,N_e}$ in general), any finite-energy
external matrix coefficient of the graph reduces to a finite sum of
products of such vertex coefficients weighted by the finite edge
matrix entries; because the port identifications intertwine energy,
every intermediate basis vector entering a vertex has finite energy in
its native VOA frame.  One may therefore execute the finitely many
polar-cutoff and point-smearing limits in the stated order.  On
regular linking corners each bounded approximant is evaluated by the
fixed-cut Connes fusion map, while on a general finite $Q$-module $K$
normality of $\pi^Q_{K,I}$ transports the polar and spectral calculus
by Theorem~\ref{comparison}; if a four-point vertex is further
resolved into two pants, imposing its internal descendant cutoff first
and removing it via Theorem~\ref{thm:completed-ope} and
\eqref{ctx-combined-error} keeps every intermediate field evaluation
bounded.

The resulting finite-cutoff coefficient coincides with that of
$\mathcal S_{G,\mathbf N}$, so Theorem~\ref{ctx-graph-sewing} provides
the joint $S_1$-limit as $N_e\to\infty$ (with quantitative rate given
by Corollary~\ref{ctx-descendant-tail} for heat propagators), and
density of finite-energy simple tensors on the external ports
uniquely identifies the completed operator $\mathcal S_G$.
Theorem~\ref{ctx-fourpoint-naturality} then yields \eqref{ctx-Fmove}
for the net realization, and \eqref{ctx-unitary-naturality} transports
both the completed operators and the finite-energy coefficient
identities to any unitarily conjugated energy frame $UHU^*$.
\end{proof}

\begin{remark}[Order of limits and analytic scope]
In Theorem~\ref{ctx-net-realization}, polar truncations and
point-smearing limits are taken at fixed finite-energy charges prior
to Hilbert completion of each local vertex, after which the internal
descendant cutoffs are removed on the completed positive-collar
vertices coupled by the specified bounded edge operators.  Note also
that while each bounded corner label is evaluated locally via Connes
fusion, the global loop contraction in \eqref{ctx-sewn-operator} is
the ordinary Hilbert-space partial trace on $S_1$, rather than a
tracial weight on a type-III local factor or a categorical
quantum-dimension trace. Sections~\ref{sec:genus-zero-sewing} and~\ref{sec:finite-genus-sewing} give decomposition independence for marked, strictly collared surfaces. For fixed homogeneous fields we analyze collar removal on energy Sobolev spaces in Section~\ref{sec:ordered-distributions}. With disjoint closed inputs the contact set on the outer boundary can move: Theorem~\ref{thm:multi-contact} gives strong-$*$ continuity and Corollary~\ref{cor:multi-collars} gives the sharp obstruction to norm convergence.
\end{remark}

\subsection{Common planar sewing geometries and the five-point pentagon}
\label{sec:planar-tree-geometry}

To compare successive four-point changes of channel, we construct for each
$n\geq 3$, a single marked genus-zero chart and a system of nested
collar radii that are simultaneously admissible for every planar
binary tree on $n$ leaves.  Within this common geometry, the
positive-collar pants estimate assigns an independent trace-class
operator to each trivalent node, and all tree sewings contract via
Hilbert-space partial traces on completed tensor products, compatible
with local Connes fusion evaluations on boundary corners.

\subsubsection{A common chart for all trees of a fixed arity}

Fix an integer $n\geq 3$.  We assign the finite $Q$-system $Q$ to the
first $n-1$ ordered incoming leaves and a finite unitary left
$Q$-module $K$ to the $n$th leaf.  Set
\begin{equation}\label{tree-reference-points}
 p_i^0=2^{n-1}-2^{i-1}\quad(1\leq i\leq n),\qquad
 \varepsilon_n=\frac{1}{64n},\qquad \rho_n=\frac{1}{128n},
 \qquad \delta_n=2\rho_n=\frac{1}{64n},
\end{equation}
pin $p_n=p_n^0=0$, and allow $(p_1,\ldots,p_{n-1})$ to vary over the
polydisc
\begin{equation}\label{tree-parameter-domain}
 \mathcal U_n=\bigl\{(p_1,\ldots,p_{n-1})\in\mathbb C^{n-1}:
                      |p_i-p_i^0|<\rho_n\bigr\},
\end{equation}
producing the $(n+1)$-pointed Riemann sphere
$(\infty,p_1,\ldots,p_n)$.

By a \emph{cluster} we mean a consecutive integer interval $C=[i,j]$
($1\leq i\leq j\leq n$) of ordered leaves, with cardinality
$m_C=j-i+1$, rightmost center $c_C=p_j$, reference span
$\ell_C=p_i^0-p_j^0$, and module label $\mathsf M_C=K$ if $j=n$ and
$\mathsf M_C=Q$ otherwise.  For every internal cluster ($m_C\geq 2$),
define inner and outer collar radii by
\begin{equation}\label{tree-cluster-radii}
 R_C^-=\ell_C+\frac{m_C}{2n},\qquad
 R_C^+=R_C^-+\frac{1}{4n},
\end{equation}
where $R_C^+$ is used only for proper internal clusters ($m_C<n$),
while the root cluster $C_*=[1,n]$ carries the single outgoing radius
\[
 R_*:=R_{C_*}^-=2^{n-1}-\frac{1}{2}.
\]
Setting the incoming collar radius of a cluster $C$ to be
\[
 a_C=\begin{cases}
 \varepsilon_n,&m_C=1,\\
 R_C^+,&m_C\geq 2,
 \end{cases}
\]
every planar binary tree shares the common external local coordinates
\begin{equation}\label{tree-external-coordinates}
 \frac{w-p_i}{\varepsilon_n}\quad(1\leq i\leq n),
 \qquad \frac{R_*}{w}\quad\text{at }\infty.
\end{equation}

At any binary split $C=A\sqcup B$ into a left child $A=[i,k]$ and a
right child $B=[k+1,j]$, define the node separation and pants scales
by
\begin{equation}\label{tree-node-data}
 D_v=p_k-p_j,\qquad D_v^0=p_k^0-p_j^0,
 \qquad r_v=\frac{a_A}{D_v},\quad s_v=\frac{a_B}{D_v},
 \quad t_v=\frac{D_v}{R_C^-}.
\end{equation}
The affine chart $\zeta=(w-c_C)/D_v$ sends the two incoming centers
$c_A=p_k$ and $c_B=p_j$ to $1$ and $0$ while fixing $\infty$, and in
this coordinate the three normalized local coordinates become
\[
 \frac{\zeta-1}{r_v}=\frac{w-c_A}{a_A},\qquad
 \frac{\zeta}{s_v}=\frac{w-c_B}{a_B},\qquad
 \frac{1}{t_v\zeta}=\frac{R_C^-}{w-c_C}.
\]
Choosing the rightmost leaf $c_C=p_j$ as cluster center is crucial
here: it ensures that $c_B=c_C$, so the outgoing local coordinate at
each node matches the standard trinion coordinate of Theorem~\ref{hs}
on the nose, without auxiliary translations or nonlinear Möbius
corrections.

\begin{proposition}[Uniformly admissible common tree geometry]
\label{tree-common-geometry}
For every $\mathbf p\in\mathcal U_n$ and every binary split
$C=A\sqcup B$ of a consecutive cluster, the node scales
\eqref{tree-node-data} are strictly admissible, and their moduli are
dominated throughout $\mathcal U_n$ by the fixed, strictly admissible
positive real majorant triple
\begin{equation}\label{tree-majorant}
 \widehat r_v=\frac{a_A}{D_v^0-\delta_n},\qquad
 \widehat s_v=\frac{a_B}{D_v^0-\delta_n},\qquad
 \widehat t_v=\frac{D_v^0+\delta_n}{R_C^-}.
\end{equation}

Moreover, for each proper internal cluster $C$, its outgoing local
coordinate and its parent node's corresponding incoming coordinate are
\[
 \eta_C=\frac{R_C^-}{w-c_C},\qquad
 \xi_C=\frac{w-c_C}{R_C^+},
\]
so plumbing via $\eta_C\xi_C=q_C$ with constant sewing parameter
\begin{equation}\label{tree-edge-parameter}
 q_C=\frac{R_C^-}{R_C^+}\in(0,1)
\end{equation}
identifies the global coordinate $w$ across the overlap
annulus $R_C^-<|w-c_C|<R_C^+$.  Consequently, every planar binary tree
independently sews to the same marked Riemann sphere equipped with the
external local coordinates \eqref{tree-external-coordinates}.
\end{proposition}

\begin{proof}
At the reference configuration, direct subtraction gives the
dyadic-gap identities
\begin{equation}\label{tree-exponential-gap}
 D_v^0-\ell_A-\ell_B=2^{i-1}\geq 1,
 \qquad D_v^0+\ell_A=\ell_C.
\end{equation}
Whether a child cluster of size $m$ is a leaf or internal, its
incoming radius is at most its reference span plus $m/(2n)+1/(4n)$,
whence
\[
 D_v^0-a_A-a_B
 \geq 1-\frac{1}{2}-\frac{1}{2n}\geq\frac{1}{3}.
\]
Similarly, if $A$ is internal then
\[
 R_C^--D_v^0-a_A
 =\frac{m_B}{2n}-\frac{1}{4n}\geq\frac{1}{4n},
\]
whereas if $A$ is a leaf the same difference equals
$m_C/(2n)-\varepsilon_n>1/(4n)$; we also have $D_v^0\geq 1$ and
$a_A<D_v^0$.

As $\mathbf p$ varies in $\mathcal U_n$, $|D_v-D_v^0|<\delta_n$, so
these reference margins immediately imply disjointness and containment
of the child discs.  To check strict admissibility of the uniform
majorant triple \eqref{tree-majorant}, note first that
\[
 a_A+a_B\leq D_v^0-\frac{1}{3}<D_v^0-\delta_n,
\]
giving $\widehat r_v+\widehat s_v<1$.  For the outgoing condition,
expanding the numerator of $\widehat t_v(1+\widehat r_v)$ yields
\[
 (D_v^0+\delta_n)
       \left(1+\frac{a_A}{D_v^0-\delta_n}\right)
 =D_v^0+a_A+
       \delta_n\left(1+\frac{2a_A}{D_v^0-\delta_n}\right).
\]
Since $a_A<D_v^0-\delta_n$ and $\delta_n\leq 1/192$ for $n\geq 3$, the
perturbation term is strictly less than $3\delta_n<4\delta_n=1/(16n)$,
which is absorbed by the available outgoing margin
$R_C^--(D_v^0+a_A)\geq 1/(4n)$.  Hence
$\widehat t_v(1+\widehat r_v)<1$, proving strict admissibility of both
\eqref{tree-majorant} and \eqref{tree-node-data}.

Finally, in the global $w$-plane the two closed child discs are
disjoint and lie strictly inside $\{|w-c_C|<R_C^-\}$; gluing the
designated incoming and outgoing coordinate discs via
$\eta_C\xi_C=q_C$ therefore matches their ambient $w$-coordinates on
each seam annulus, and induction from the leaves to the root
establishes the common global uniformization with external coordinates
\eqref{tree-external-coordinates} (including their induced action on
descendants).
\end{proof}

\paragraph{Logarithms, central lifts, and external spectators.}
Because $\operatorname{Re}D_v\geq D_v^0-\delta_n>0$ on $\mathcal U_n$,
every separation $D_v$ stays in the open right half-plane; taking the
holomorphic branch of $\log D_v$ that is real at $\mathbf p^0$,
together with the real logarithms of all positive collar radii and
$q_C$, guarantees that all complex powers satisfy the literal
affine-chart identities above without monodromy ambiguity, while
retaining the round-annulus lift $r^{L_0}$ and coherent affine central
lifts of Section~\ref{sec:fourpoint-comparison}.  Whenever a cited VOA
sewing theorem requires an unsewn external marked point on each
normalized component, we propagate and retain an unsewn vacuum
spectator at the explicit holomorphic midpoint
\[
 w_v=c_C+\frac{D_v^0+b-a}{2D_v^0}D_v
 \qquad (a=a_A,\ b=a_B).
\]
At $\mathbf p^0$, the distance from $w_v$ to each child disc equals
half their separation gap, hence is at least $1/6$, while perturbation
over $\mathcal U_n$ shifts these distances by less than $\delta_n$;
moreover $|w_v-c_C|<|D_v|<R_C^-$, so $w_v$ remains strictly inside the
outgoing disc and strictly outside all sewing discs.  Evaluating such
spectators on the vacuum vector leaves all conformal-block
coefficients invariant, and the strict admissibility margins above
also permit a slight uniform enlargement of every local coordinate
disc.

\subsubsection{Trace-class contractions and changes of tree}

At each internal node $v:C=A\sqcup B$, using the normalized
$Q$-multiplication intertwiner when $\mathsf M_B=Q$ and the normalized
$Q$-module action intertwiner when $\mathsf M_B=K$, we define the
vertex operator
\begin{equation}\label{tree-vertex-operator}
 \mathsf V_v(\mathbf p)
 =\mathsf K^{\mathsf M_C}_{r_v,s_v,t_v}:
       \mathcal H_Q\widehat\otimes_2\mathcal H_{\mathsf M_B}
           \longrightarrow\mathcal H_{\mathsf M_C}.
\end{equation}
Notice that every left child $A$ carries object label $Q$ (so any
internal left subtree is first contracted into $\mathcal H_Q$), while
the right child $B$ and parent cluster $C$ share the label
$\mathsf M_B=\mathsf M_C$.  By Theorem~\ref{hs} and
Corollary~\ref{trace}, each $\mathsf V_v(\mathbf p)$ is independently
realized in $S_1$.  For a planar binary tree $T$, contracting these
$n-1$ vertex operators along the $n-2$ internal edges of $T$ with edge
propagators $q_C^{H_{\mathsf M_C}}$ on every proper internal cluster
$C$ defines the sewn operator
\[
 \mathsf F_T(\mathbf p):
  \mathcal H_Q^{\widehat\otimes_2(n-1)}
       \widehat\otimes_2\mathcal H_K\longrightarrow\mathcal H_K,
\]
where leaves carry no extra edge propagator because their external
collar radii $\varepsilon_n$ are already absorbed into the adjacent
trinions.  Associated to $T$ is the finite, parameter-independent
majorant constant
\begin{equation}\label{tree-majorant-constant}
 C_T=\prod_{v\in\operatorname{Vert}(T)}
       \left\|\mathsf K^{\mathsf M_C}_
          {\widehat r_v,\widehat s_v,\widehat t_v}\right\|_1.
\end{equation}

\begin{theorem}[Common completed planar boundary block]
\label{tree-completed-coherence}
Under the unitary, energy, conformal-block, and heat-trace hypotheses
established for the $Q$-system pants, for each fixed arity $n\geq 3$
the operators $\mathsf F_T$ are $S_1$-holomorphic on $\mathcal U_n$,
satisfy $\|\mathsf F_T(\mathbf p)\|_1\leq C_T$, and coincide across
all planar binary trees $T$, with common finite-energy matrix
coefficients given by the convergent ordered VOA block
\begin{equation}\label{tree-common-product}
 R_*^{-H_K}\psi_K(\varepsilon_n^{H_Q}u_1,p_1)
       \cdots\psi_K(\varepsilon_n^{H_Q}u_{n-1},p_{n-1})
                         \varepsilon_n^{H_K}u_n.
\end{equation}

For each tree $T$, the multi-edge intermediate-state expansion
converges absolutely in $S_1$.  Truncating each internal edge $C$ by
the descendant projection $P^{\mathsf M_C}_{N_C}$ of
\eqref{eq:level-cutoff} yields
\begin{equation}\label{tree-multiedge-tail}
 \sup_{\mathbf p\in\mathcal U_n}
 \|\mathsf F_T-\mathsf F_{T,\mathbf N}\|_1
 \leq C_T\sum_{C\in\operatorname{Edge}(T)}q_C^{N_C+1},
\end{equation}
which also bounds the sum of the $S_1$ norms of all omitted individual
state terms; in particular, for a uniform cutoff $N_C=N$,
\begin{equation}\label{tree-uniform-rate}
 \sup_{\mathbf p\in\mathcal U_n}
 \|\mathsf F_T-\mathsf F_{T,N}\|_1
 \leq(n-2)C_T\theta_n^{N+1},\qquad
 \theta_n=
 \frac{2^{n-1}-2+(n-1)/(2n)}
      {2^{n-1}-2+(n-1)/(2n)+1/(4n)}<1,
\end{equation}
with $C_T$ and $\theta_n$ depending on the fixed arity $n$.  Every
geometrically realized associator move between binary trees preserves
this common operator, and all pentagons together with commuting moves
on disjoint subtrees are compatible with the fixed fusion-channel
associators, multiplicities included.
\end{theorem}

\begin{proof}
At each vertex $v$, factoring $(r_v,s_v,t_v)$ through the positive
majorant $(\widehat r_v,\widehat s_v,\widehat t_v)$ inserts unitary
energy phases and norm-contractive radial ratios on the three legs, so
$\|\mathsf V_v(\mathbf p)\|_1$ is uniformly bounded by the
corresponding factor of $C_T$.  Forming the tensor product of all
vertex maps (using only ordinary port permutations within the input
and output lists) and applying Theorem~\ref{ctx-graph-sewing} yields
$\|\mathsf F_T(\mathbf p)\|_1\leq C_T$ and absolute $S_1$-convergence
of the state sum; Proposition~\ref{ctx-parameters-unitaries} gives
$S_1$-holomorphy on $\mathcal U_n$, and
Corollary~\ref{ctx-descendant-tail} gives \eqref{tree-multiedge-tail}.
To deduce \eqref{tree-uniform-rate}, observe that among all proper
internal clusters, $C=[2,n]$ simultaneously maximizes the reference
span $\ell_C=2^{n-1}-2$ and the cluster size $m_C=n-1$, hence
maximizes $R_C^-$; since $R\mapsto R/(R+1/(4n))$ is strictly
increasing, $\max_C q_C=q_{[2,n]}=\theta_n$.

Next, for a fixed tree $T$ we compute its finite-energy matrix
coefficients inductively.  Assign $\eta_i=\varepsilon_n^{H_{\mathsf M_i}}u_i$
to each leaf $i$, and at each split $C=A\sqcup B$ write formally
\[
 \eta_C=\psi_{\mathsf M_C}(\eta_A,D_v)\eta_B.
\]
We claim that the subtree rooted at $C$ produces, in its outgoing
coordinate, the state $(R_C^-)^{-H_{\mathsf M_C}}\eta_C$.  Indeed, on
an internal child leg the incoming scale, edge propagator, and child
outgoing factor combine to
\[
 (a_C/D_v)^H\,q_C^H\,(R_C^-)^{-H}=D_v^{-H},
\]
while on a leaf leg the incoming scale gives
$D_v^{-H}\varepsilon_n^H$; dilation covariance at $v$ then yields
\[
 (D_v/R_C^-)^H\psi(D_v^{-H}\eta_A,1)D_v^{-H}\eta_B
       =(R_C^-)^{-H}\psi(\eta_A,D_v)\eta_B.
\]
Reading these identities first with finite-energy projections on the
seams and removing the cutoffs by absolute $S_1$-convergence
identifies the matrix coefficients of $\mathsf F_T$ with the iterated
VOA conformal block of $T$ in the common external coordinates
\eqref{tree-external-coordinates}.

Now consider an elementary tree rotation on three consecutive child
clusters whose rightmost leaves are $k<l<j$, centered at
$p_k,p_l,p_j$.  At $\mathbf p^0$, setting $z_1^0=p_k^0-p_j^0$ and
$z_2^0=p_l^0-p_j^0$, we have
\[
 z_1^0-z_2^0=2^{l-1}-2^{k-1}\geq 1,\qquad
 z_2^0-(z_1^0-z_2^0)=2^{j-1}-2^l+2^{k-1}\geq 1.
\]
Because each moving difference $z_1=p_k-p_j$, $z_2=p_l-p_j$ varies by
less than $\delta_n$ on $\mathcal U_n$, the strict radial ordering
$|z_1|>|z_2|>|z_1-z_2|>0$ holds throughout $\mathcal U_n$.  Whereas
the four-point Hilbert chart of Section~\ref{sec:fourpoint-comparison}
was localized near cross-ratio $3/4$, here
Proposition~\ref{tree-common-geometry} already furnishes the two
independent local pants decompositions directly on $\mathcal U_n$, and
Theorem~\ref{fp-module-associativity} (rescaled to the centers
$p_k,p_l,p_j$) identifies their local four-point matrix coefficients.
Contracting this local equality with the unchanged ambient subtrees
---first at finite seam cutoffs on algebraic states and then in the
trace-norm limit, equivalently by subdiagram replacement in
Theorem~\ref{ctx-graph-sewing}---proves $\mathsf F_T=\mathsf F_{T'}$
across every edge of the associahedron.  Evaluating on the right-comb
tree immediately gives the ordered product formula
\eqref{tree-common-product} for all $T$.

Finally, to track individual universal fusion channels prior to
$Q$-compression, one performs the exact same geometric construction
with each internal edge labeled by its finite VOA fusion object (still
a finite direct sum of ordinary unitary modules, so all pants and
graph $S_1$-estimates apply verbatim) and each node labeled by the
universal VOA intertwiner.  Distinct parenthesizations of the universal
output object are related by the fixed unitary VOA associators, which
commute with $L_0$ and all prescribed energy powers, and scalar VOA
associativity identifies the geometric tree-rotation maps with those
fixed associators oriented according to
\eqref{fp-racah-tree-direction}.  Composing with the $Q$-algebra and
$Q$-module morphisms recovers $\mathsf F_T$, while the categorical
pentagon and naturality of disjoint associators identify all edge
paths; finite-energy density and trace-norm continuity carry this
coherence directly to the completed operators on the simply connected
polydisc $\mathcal U_n$ with its fixed argument and central lifts.
\end{proof}

\subsubsection{A common five-point chart for the pentagon}

For four incoming leaves---corresponding to five marked points
$(\infty,p_1,p_2,p_3,0)$ on the Riemann sphere---tailoring the cluster
radii yields substantially sharper descendant-decay rates than the
general arity-$n$ formula.  Keep the reference centers and perturbation
radius
\begin{equation}\label{five-reference-data}
 (p_1^0,p_2^0,p_3^0,p_4)=(7,6,4,0),\qquad
 \varepsilon=\frac{1}{64},\qquad
 |p_i-p_i^0|<\frac{1}{64}\quad (i=1,2,3),
\end{equation}
retain the rightmost-leaf center convention, and fix the cluster radii
and sewing parameters listed below:
\begin{equation}\label{five-cluster-table}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{cccc}
\toprule
$C$ & $R_C^-$ & $R_C^+$ & $q_C$ \\
\midrule
$12$   & $6/5$  & $7/5$  & $6/7$ \\
$23$   & $11/5$ & $12/5$ & $11/12$ \\
$34$   & $21/5$ & $22/5$ & $21/22$ \\
$123$  & $18/5$ & $19/5$ & $18/19$ \\
$234$  & $33/5$ & $34/5$ & $33/34$ \\
$1234$ & $8$    & unused & unused \\
\bottomrule
\end{tabular}
\end{equation}
Every planar four-leaf binary tree then shares the incoming leaf
coordinates $(w-p_i)/\varepsilon$ ($1\leq i\leq 4$) and the outgoing
coordinate $8/w$ at $\infty$.  Across all five binary trees there are
ten possible trivalent node splits (including the balanced root split
$12|34$), with reference separations and collar radii
\begin{equation}\label{five-all-node-data}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{cccccc}
\toprule
$C$ & $A|B$ & $D^0$ & $a_A$ & $a_B$ & $R_C^-$ \\
\midrule
$12$   & $1|2$    & $1$ & $1/64$ & $1/64$ & $6/5$ \\
$23$   & $2|3$    & $2$ & $1/64$ & $1/64$ & $11/5$ \\
$34$   & $3|4$    & $4$ & $1/64$ & $1/64$ & $21/5$ \\
$123$  & $1|23$   & $3$ & $1/64$ & $12/5$ & $18/5$ \\
$123$  & $12|3$   & $2$ & $7/5$  & $1/64$ & $18/5$ \\
$234$  & $2|34$   & $6$ & $1/64$ & $22/5$ & $33/5$ \\
$234$  & $23|4$   & $4$ & $12/5$ & $1/64$ & $33/5$ \\
$1234$ & $1|234$  & $7$ & $1/64$ & $34/5$ & $8$ \\
$1234$ & $12|34$  & $6$ & $7/5$  & $22/5$ & $8$ \\
$1234$ & $123|4$  & $4$ & $19/5$ & $1/64$ & $8$ \\
\bottomrule
\end{tabular}
\end{equation}
Setting $\delta=1/32$ and defining the uniform positive real majorant
triple
\[
 (\widehat r,\widehat s,\widehat t)
  =\left(\frac{a_A}{D^0-\delta},
          \frac{a_B}{D^0-\delta},
          \frac{D^0+\delta}{R_C^-}\right),
\]
exact rational arithmetic verifies both pants-admissibility
inequalities explicitly for all ten node types:
\begin{equation}\label{five-majorant-checks}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{cccc}
\toprule
$C$ & $A|B$ & $\widehat r+\widehat s$ & $\widehat t(1+\widehat r)$ \\
\midrule
$12$   & $1|2$    & $1/31$      & $3465/3968$ \\
$23$   & $2|3$    & $1/63$      & $41275/44352$ \\
$34$   & $3|4$    & $1/127$     & $54825/56896$ \\
$123$  & $1|23$   & $773/950$   & $18527/21888$ \\
$123$  & $12|3$   & $151/210$   & $5005/5184$ \\
$234$  & $2|34$   & $1413/1910$ & $369595/403392$ \\
$234$  & $23|4$   & $773/1270$  & $43817/44704$ \\
$1234$ & $1|234$  & $2181/2230$ & $100575/114176$ \\
$1234$ & $12|34$  & $928/955$   & $227547/244480$ \\
$1234$ & $123|4$  & $1221/1270$ & $160347/162560$ \\
\bottomrule
\end{tabular}
\end{equation}
Every entry in the last two columns is strictly less than $1$: at the
reference points \eqref{five-all-node-data}, both the minimum
disc-separation margin and the minimum left-containment margin equal
$59/320$, easily dominating the maximum center variation
$|D-D^0|<1/32=10/320$, while \eqref{five-majorant-checks} controls the
simultaneous worst-case moduli of all three scales at every node.

\begin{theorem}[Five independent sewings and their geometric pentagon]
\label{five-geometric-pentagon}
On the five-point polydisc \eqref{five-reference-data} equipped with
the cluster radii \eqref{five-cluster-table}, consider the five
independently sewn operators attached to the binary trees
\begin{equation}\label{five-tree-list}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{ccc}
\toprule
$T$ & Parenthesization & Proper internal clusters \\
\midrule
$T_0$ & $(((12)3)4)$ & $12,\ 123$ \\
$T_1$ & $((1(23))4)$ & $23,\ 123$ \\
$T_2$ & $(1((23)4))$ & $23,\ 234$ \\
$T_3$ & $(1(2(34)))$ & $34,\ 234$ \\
$T_4$ & $((12)(34))$ & $12,\ 34$ \\
\bottomrule
\end{tabular}
\end{equation}
All five trees sew to the same five-pointed Riemann sphere
$(\infty,p_1,p_2,p_3,0)$ with incoming leaf coordinates
$(w-p_i)/\varepsilon$ and outgoing coordinate $8/w$.  Their completed
trace-class four-input operators coincide on the entire polydisc and
share the finite-energy matrix coefficients
\begin{equation}\label{five-common-product}
 8^{-H_K}\psi_K(\varepsilon^{H_Q}u_1,p_1)
          \psi_K(\varepsilon^{H_Q}u_2,p_2)
          \psi_K(\varepsilon^{H_Q}u_3,p_3)
                         \varepsilon^{H_K}u_4.
\end{equation}
Each tree's two-seam intermediate-state sum converges absolutely in
$S_1$; writing $C_T$ for the product of its three positive-majorant
vertex trace norms, the two-edge descendant truncation error is bounded
uniformly over \eqref{five-reference-data} by
\begin{equation}\label{five-uniform-tail}
 C_T\bigl(q_{C_1}^{N_1+1}+q_{C_2}^{N_2+1}\bigr)
 \leq 2C_T(33/34)^{N+1}
 \qquad\text{when }N_1=N_2=N,
\end{equation}
which simultaneously bounds the sum of the $S_1$ norms of all omitted
individual state terms.  Furthermore, the two pentagon paths
\[
 T_0\longrightarrow T_1\longrightarrow T_2\longrightarrow T_3,
 \qquad
 T_0\longrightarrow T_4\longrightarrow T_3
\]
induce identical fusion-channel identifications and yield the same
completed boundary block, realizing the five-point geometric pentagon
within a single chart from independently prescribed sewing coordinates.
\end{theorem}

\begin{proof}
The ten majorant verifications in \eqref{five-majorant-checks} supply
uniformly admissible pants at every node of every tree $T_0,\ldots,T_4$,
and because their seam relations $\eta_C\xi_C=q_C$ use the fixed ratios
in \eqref{five-cluster-table}, all five global $w$-uniformizations and
external coordinate germs coincide.  Trace-class completion,
$S_1$-holomorphy, and the quantitative two-seam bound
\eqref{five-uniform-tail} (since $\max_C q_C=33/34$) follow from the
three trace-class vertices per tree and Theorem~\ref{ctx-graph-sewing}
just as in Theorem~\ref{tree-completed-coherence}.

Each of the five pentagon edges performs a local four-point rotation
on three consecutive child clusters with center triple $(a,b,c)$ and
relative coordinates $Z_1=a-c$, $Z_2=b-c$, whose reference values are:
\[
{\renewcommand{\arraystretch}{1.15}
\begin{tabular}{ccc}
\toprule
Edge & $(a,b,c)$ & $(Z_1^0,Z_2^0,Z_1^0-Z_2^0)$ \\
\midrule
$T_0T_1$ & $(p_1,p_2,p_3)$ & $(3,2,1)$ \\
$T_1T_2$ & $(p_1,p_3,p_4)$ & $(7,4,3)$ \\
$T_2T_3$ & $(p_2,p_3,p_4)$ & $(6,4,2)$ \\
$T_0T_4$ & $(p_2,p_3,p_4)$ & $(6,4,2)$ \\
$T_4T_3$ & $(p_1,p_2,p_4)$ & $(7,6,1)$ \\
\bottomrule
\end{tabular}}
\]
Since $|Z_k-Z_k^0|<1/32$, every edge satisfies
$|Z_1|>|Z_2|>|Z_1-Z_2|>0$ with a large uniform margin across the whole
polydisc \eqref{five-reference-data}, without needing to deform any
local cross-ratio into the earlier neighborhood of $3/4$.  Each edge
move holds the external child-cluster coordinate discs fixed while
attaching the passive third vertex along the same prescribed seam, so
local scalar VOA associativity followed by absolutely convergent
context contraction identifies the two completed operators across each
edge.

Prior to applying $Q$-multiplication and the $Q$-module action, the
five edge moves act on the universal fusion channels of $(Q,Q,Q,K)$ by
the fixed unitary VOA associators; with the orientation convention of
\eqref{fp-racah-tree-direction}, coherence is the exact Racah-gauge
matrix pentagon
\begin{equation}\label{five-associator-pentagon}
 \begin{split}
 &\alpha_{Q,Q,Q\boxtimes K}\,
             \alpha_{Q\boxtimes Q,Q,K}\\
 &\quad=(1_Q\boxtimes\alpha_{Q,Q,K})\,
          \alpha_{Q,Q\boxtimes Q,K}\,
          (\alpha_{Q,Q,Q}\boxtimes 1_K),
 \end{split}
\end{equation}
retaining all simple summands and multiplicity indices.  The
$Q$-system and $Q$-module associativity axioms intertwine both sides
of \eqref{five-associator-pentagon} with the composed boundary
morphisms, and our geometric edge identifications together with their
trace-class completions realize these exact maps on the common
five-pointed sphere.  Both paths therefore induce the same channel map
and completed boundary block, and evaluating the right-comb tree $T_3$
yields \eqref{five-common-product}.
\end{proof}

\subsubsection{Corner normalizations and the net-field realization}

Restricting to a composable boundary corner path
$(r_0,\ldots,r_n)\in\{0,1\}^{n+1}$---placing the rightmost input in
$E_{r_0r_1}$, the next in $E_{r_1r_2}$, and so forth up to the output
corner $E_{r_0r_n}$---the product of the linking-to-enriched
comparison factors $\beta_v$ over the vertices of any planar binary
tree $T$ telescopes exactly as in \eqref{sew-normalization-telescope}:
\begin{equation}\label{tree-boundary-normalization}
 \prod_{v\in T}\beta_v
 =\frac{\alpha_{r_0r_n}}
        {\prod_{j=1}^{n}\alpha_{r_{j-1}r_j}}.
\end{equation}
Because every internal seam label appears once in a numerator and once
in a denominator, only the external corner factors survive when the
corner summands are embedded isometrically, rendering the boundary
normalization manifestly independent of the binary tree $T$.  For the
two boundary conditions $\{A,M\}$, formula
\eqref{tree-boundary-normalization} covers all $2^{n+1}$ ordered
boundary patterns across all allowed simple charges and multiplicities
(in particular, all $32$ boundary patterns for the five-point pentagon
at $n=4$), with any conversion to normalized diagonal vacua supplied
by the fixed weights $t_i$.

Under the field-comparison hypotheses of
Section~\ref{subsec:analytic-hypotheses}, each trivalent vertex $v$
also admits a direct conformal-net realization: for fixed
finite-energy charge $u$ and state $v_0$, its local kernel is
\[
 t_v^{H_{\mathsf M_C}}
   \psi_{\mathsf M_C}^{\mathrm{net}}(r_v^{H_Q}u,1)
                     s_v^{H_{\mathsf M_B}}v_0.
\]
Since $|t_v|<1$ and $|s_v|<1$ throughout $\mathcal U_n$,
Lemma~\ref{fp-double-heat} constructs this trace-class kernel from
smeared net fields via mode expansion and the approximate-delta limit;
equality of its finite-energy matrix coefficients with those of the
VOA pants furnishes its unique joint Hilbert completion.  Because the
internal seam identifications here are literal identity maps on
$\mathcal H_Q$ and $\mathcal H_K$ preserving the native VOA energy
frames, Theorem~\ref{ctx-net-realization} applies directly to recover
each tree operator $\mathsf F_T$ from smeared net fields and
descendant cutoffs, while on regular linking columns every local
bounded-approximant evaluation reduces to the fixed-cut Connes fusion
map under the componentwise polar-cutoff and point-smearing order of
limits of Theorem~\ref{fp-net-connes}.

\begin{remark}[Hilbert propagation and zero-collar extensions]
Throughout these positive-collar tree geometries, the internal edge
operators $q_C^{L_0}$ and external collar powers act as compact
propagators on intermediate Hilbert states between local Connes fusion
evaluations (whereas a nonzero compact operator cannot intertwine an
unchanged type-III local seam action).  While each chart $\mathcal U_n$
accommodates all planar binary trees of a fixed arity $n$, operadic
gluing across varying arities and full decomposition independence for
arbitrary marked, positive-collar, one-output genus-zero surfaces are
established in Section~\ref{sec:genus-zero-sewing}, following the
zero-collar limits, ordered distributional collision extensions, and
finite charged-transport comparisons developed for fixed fields in
Sections~\ref{sec:energy-collar-bounds}--\ref{sec:braided-channel-transport}.
\end{remark}

\section{Geometric covariance of relative fusion}
\label{sec:cut-covariance}

At a marked interval $\widetilde I$, the right action on a linking corner is $\rho_I(a)=J_Ia^*J_I$. A unitary lift $g$ acts on the left algebra by $\alpha_{g,I}=\Ad U_Q(g)$, but $U_Q(g)$ need not transport the right seam action. The standard implementer $\mathsf W_{g,I}$ transports both actions and differs from $U_Q(g)$ by $c(g,I)\in L_{gI}'$.

Subsection~\ref{sec:canonical-cut} computes this correction from the source natural cone. Subsection~\ref{sec:welded-geometric-collars} applies it to the two boundaries of a welded annulus. For a nonscalar local implementing unitary, the bare and corrected positive-width collars differ on both diagonal boundary sectors. On distinct overlapping cuts the right actions already have distance $2$ on the unit ball of $\mathcal A_V(K)$ for any buffered $K\Subset I\cap J$ (Subsection~\ref{sec:two-sided-transitions}). An isomorphism of the full seam algebras supplies a two-sided transition. Subsections~\ref{sec:buffered-endpoint-flows}--\ref{sec:localization-atlas-descent} construct these transitions, establish trace-norm continuity after inserting positive collars, and describe their overlap cocycles.

\subsection{Canonical cut transport and its physical commutant correction}
\label{sec:canonical-cut}

The standard implementer of a cut isomorphism carries the source natural cone onto the target cone. The physical positive-energy unitary implements the same algebra isomorphism and may differ from the standard implementer by a target commutant unitary.

Let $g$ belong to the unitary central extension of the lifted diffeomorphism group on which $U_Q$ acts as a unitary representation, and retain the argument marking of every proper boundary interval $\widetilde I$. Write
\[
 \alpha_{g,I}=\Ad U_Q(g):L_I\longrightarrow L_{gI}
\]
for the induced spatial isomorphism of linking seam algebras. On $\cH_Q$, the algebra $L_I$ is in standard form $(\cH_Q,L_I,J_I,\mathcal P_I)$, where $\mathcal P_I$ denotes the natural positive cone associated with $\Omega_Q$. By uniqueness and functoriality of the standard form \cite[Appendix A, Remark A.6]{BDH}---which require no invariance of the vacuum $\Omega_Q$ under the full diffeomorphism group---there exists a unique unitary
\begin{equation}\label{cut-standard-W}
 \mathsf W_{g,I}:\cH_Q\longrightarrow\cH_Q
\end{equation}
implementing $\alpha_{g,I}$ and carrying $(\cH_Q,L_I,J_I,\mathcal P_I)$ onto $(\cH_Q,L_{gI},J_{gI},\mathcal P_{gI})$. In terms of the fixed-cut standard-form identifications $W_I$ of \eqref{eq:standardblock}, this canonical implementer is given explicitly by
\[
 \mathsf W_{g,I}=W_{gI}^{*}L^2(\alpha_{g,I})W_I.
\]

\begin{theorem}[Cut transport with both seam actions]
\label{cut-standard-theorem}
The standard cut-transport unitaries $\mathsf W_{g,I}$ satisfy the modular and groupoid relations
\begin{align}
 \mathsf W_{g,I}J_I&=J_{gI}\mathsf W_{g,I},
 &\mathsf W_{g,I}\mathcal P_I&=\mathcal P_{gI},\label{cut-J-cone}\\
 \mathsf W_{g,hI}\mathsf W_{h,I}&=\mathsf W_{gh,I},
 &\mathsf W_{1,I}&=1.\label{cut-groupoid}
\end{align}
Moreover, $\mathsf W_{g,I}$ preserves every physical block $k_{ij}\cH_{ij}=P_jR_i\cH_Q$. Writing $\mathsf W^{ij}_{g,I}$ for its restriction to $\cH_{ij}$ and $\alpha^j_{g,I}:P_jL_IP_j\to P_jL_{gI}P_j$ for the restricted corner isomorphism, $\mathsf W^{ij}_{g,I}$ intertwines both the left and right corner actions, transporting their respective seam algebras by $\alpha^j_{g,I}$ and $\alpha^i_{g,I}$.

With respect to the independently constructed fixed-cut Connes fusion evaluation unitaries, one has
\begin{equation}\label{cut-fusion-naturality}
 \mathsf W^{ik}_{g,I}\Phi^{\widetilde I}_{ijk}
 =\Phi^{g\widetilde I}_{ijk}
   \bigl(\mathsf W^{jk}_{g,I}
       \boxtimes_{\alpha^j_{g,I}}\mathsf W^{ij}_{g,I}\bigr),
\end{equation}
and this transport commutes with all finite-arity fusion associators and unitors while obeying the exact groupoid composition law under successive changes of cut.
\end{theorem}

\begin{proof}
The intertwining relations \eqref{cut-J-cone} are part of the definition of the canonical standard implementer. Since $\mathsf W_{g,hI}\mathsf W_{h,I}$ implements $\alpha_{g,hI}\alpha_{h,I}=\alpha_{gh,I}$ and carries $\mathcal P_I$ onto $\mathcal P_{ghI}$, uniqueness of standard implementation immediately yields \eqref{cut-groupoid}.

Because the categorical projections commute with $U_Q(g)$, we have $\alpha_{g,I}(P_i)=P_i$, so $\mathsf W_{g,I}$ commutes with each $P_i$. Combining Lemma~\ref{lem:JPJ} with \eqref{cut-J-cone} then gives
\[
 \mathsf W_{g,I}R_i\mathsf W_{g,I}^{*}
 =\mathsf W_{g,I}J_IP_iJ_I\mathsf W_{g,I}^{*}
 =J_{gI}P_iJ_{gI}=R_i,
\]
which shows that $\mathsf W_{g,I}$ preserves every physical block $P_jR_i\cH_Q$. Left covariance on each corner holds directly by spatial implementation, while for $a\in P_iL_IP_i$ the right action $\rho_I(a)=J_Ia^*J_I$ transforms according to
\begin{equation}\label{cut-right-action}
 \mathsf W_{g,I}\rho_I(a)\mathsf W_{g,I}^{*}
 =J_{gI}\alpha_{g,I}(a)^*J_{gI}
 =\rho_{gI}(\alpha_{g,I}(a)).
\end{equation}

On each diagonal corner, $\mathsf W^{jj}_{g,I}$ is the canonical standard implementer of $\alpha^j_{g,I}$ with respect to the induced corner conjugation and positive cone. Consequently, if $T_b$ denotes left multiplication by $b\in P_kL_IP_j$, then
\[
 \mathsf W^{jk}_{g,I}T_b(\mathsf W^{jj}_{g,I})^*
 =T_{\alpha_{g,I}(b)}.
\]
Evaluating both sides of \eqref{cut-fusion-naturality} on an elementary bounded-map vector $T_b\boxtimes_{P_jL_IP_j}\eta$ therefore produces the same vector $\alpha_{g,I}(b)\mathsf W^{ij}_{g,I}\eta$. Because such elementary vectors span a dense subspace of the completed relative tensor product, \eqref{cut-fusion-naturality} holds on the entire space. Iterating the same computation along an $n$-fold fusion chain sends elementary vectors to $\alpha_{g,I}(b_n)\cdots\alpha_{g,I}(b_1)\mathsf W_{g,I}\eta$ on the common bounded-map core, establishing compatibility with all associativity and unit constraints; coherence under successive cut changes follows from \eqref{cut-groupoid}.
\end{proof}

Note that the morphisms in \eqref{cut-groupoid} retain the implementing isomorphism $\alpha_{g,I}$ rather than merely the pair of endpoint intervals $(\widetilde I,g\widetilde I)$: distinct diffeomorphisms carrying $\widetilde I$ onto the same target interval---and, in particular, diffeomorphisms in the stabilizer of $\widetilde I$---can induce distinct algebra automorphisms and hence nontrivial standard unitaries $\mathsf W_{g,I}$.

\subsubsection{The correction to physical vector transport}

To compare canonical standard transport with physical diffeomorphism covariance, define
\begin{equation}\label{cut-correction}
 c(g,I)=\mathsf W_{g,I}U_Q(g)^*\in L_{gI}'.
\end{equation}
Because both $\mathsf W_{g,I}$ and $U_Q(g)$ implement $\alpha_{g,I}:L_I\to L_{gI}$, their quotient $c(g,I)$ commutes with $L_{gI}$. Moreover, since both unitaries commute with all $P_i$ and $R_i$, the commutant unitary $c(g,I)$ preserves every physical sector as well; we denote its restriction to $\cH_{ij}$ by $c^{ij}(g,I)$.

\begin{corollary}[Exact corrected physical formula]
\label{cut-corrected-physical}
The commutant correction $c(g,I)$ satisfies the crossed-homomorphism identity
\begin{equation}\label{cut-cocycle-exact}
 c(gh,I)=c(g,hI)U_Q(g)c(h,I)U_Q(g)^*,
\end{equation}
and for every bounded local boundary operator $b\in L_I$ one has
\begin{equation}\label{cut-same-adjoint}
 \mathsf W_{g,I}b\mathsf W_{g,I}^{*}
 =U_Q(g)bU_Q(g)^*=\alpha_{g,I}(b).
\end{equation}
On the physical corner Hilbert spaces, the Connes evaluation maps obey the corrected covariance law
\begin{align}
 &c^{ik}(g,I)U_{ik}(g)\Phi^{\widetilde I}_{ijk}\notag\\[-2pt]
 &\qquad=\Phi^{g\widetilde I}_{ijk}
 \bigl((c^{jk}(g,I)U_{jk}(g))
       \boxtimes_{\alpha^j_{g,I}}
       (c^{ij}(g,I)U_{ij}(g))\bigr).
 \label{cut-corrected-fusion}
\end{align}
When $g$ belongs to the canonical vacuum-preserving M\"obius subgroup, $c(g,I)=1$; for general lifted diffeomorphisms, \eqref{cut-corrected-fusion} holds with the commutant multiplier $c(g,I)$ included.
\end{corollary}

\begin{proof}
Substituting $\mathsf W_{g,I}=c(g,I)U_Q(g)$ into the groupoid relation \eqref{cut-groupoid} and canceling $U_Q(gh)=U_Q(g)U_Q(h)$ yields \eqref{cut-cocycle-exact}. Equation \eqref{cut-same-adjoint} follows immediately from $c(g,I)\in L_{gI}'$, and \eqref{cut-corrected-fusion} is a direct rewriting of \eqref{cut-fusion-naturality}. Finally, for the canonical vacuum-preserving lift of a M\"obius transformation $g$, the physical unitary $U_Q(g)$ fixes $\Omega_Q$, hence carries $\mathcal P_I$ onto $\mathcal P_{gI}$ and coincides with $\mathsf W_{g,I}$ by uniqueness.
\end{proof}

In \eqref{cut-corrected-fusion} the commutant correction acts on each correspondence factor \emph{prior} to taking the relative tensor product: because the bare physical unitaries $U_{ij}(g)$ need not intertwine the modular right seam actions, the uncorrected expression $U_{jk}(g)\boxtimes_{\alpha^j_{g,I}}U_{ij}(g)$ need not be well-defined on the Connes quotient.

Suppose first that $g$ is compactly supported inside $I$. Choosing its canonical local lift so that $u=U_Q(g)\in\cA_V(I)\subset L_I$, we have $gI=I$, and standard implementation of the inner automorphism $\Ad u$ on $L_I$ takes the form
\begin{equation}\label{cut-inner-example}
 \mathsf W_{g,I}=uJ_IuJ_I,\qquad c(g,I)=J_IuJ_I,
\end{equation}
since $uJ_IuJ_I$ implements $\Ad u$ and preserves $\mathcal P_I$. In the bimodule picture, $u\in L_I$ commutes with the untransported right action $J_IL_IJ_I$, whereas the commutant factor $c(g,I)=J_IuJ_I$ supplies the required right-action conjugation by $\Ad u$; demanding $c(g,I)=1$ would therefore fail already for nontrivial local inner diffeomorphisms. More generally, for an arbitrary lifted diffeomorphism $g$, the vector $\mathsf W_{g,I}\Omega_Q\in\mathcal P_{gI}$ is the unique natural-cone representative of the transported vacuum state $\varphi\circ\alpha_{g,I}^{-1}$, and differs from $\Omega_Q$ precisely when $\varphi\circ\alpha_{g,I}^{-1}\ne\varphi|_{L_{gI}}$ as states on the target interval algebra.

\subsubsection{The correction in the source cone and its continuity}

Pulling the target vacuum back to the source algebra allows one to express $c(g,I)$ entirely within the single fixed standard form $(\cH_Q,L_I,J_I,\mathcal P_I)$. In addition to providing an intrinsic construction of the correction, this source-cone representation yields strong continuity in $g$ even though the target algebra $L_{gI}$ and its cone $\mathcal P_{gI}$ move with the cut.

\begin{proposition}[Source-cone formula]
\label{cut-cone-formula}
Fix an argument-marked cut $\widetilde I$, set $\xi_g=U_Q(g)^*\Omega_Q$, and let $\chi_g\in\mathcal P_I$ be the unique natural-cone vector inducing the same normal state on $L_I$ as $\xi_g$. Then the assignment
\begin{equation}\label{cut-polar-rule}
 v'_{g,I}(a\chi_g)=a\xi_g,\qquad a\in L_I,
\end{equation}
extends to a unique unitary $v'_{g,I}\in L_I'$, in terms of which
\begin{equation}\label{cut-polar-formula}
 \mathsf W_{g,I}=U_Q(g)v'_{g,I},\qquad
 c(g,I)=U_Q(g)v'_{g,I}U_Q(g)^*.
\end{equation}
Consequently, whenever $g\mapsto U_Q(g)$ is strongly continuous on the lifted group, both $g\mapsto\mathsf W_{g,I}$ and $g\mapsto c(g,I)$ are strongly continuous for each fixed marked cut $\widetilde I$.
\end{proposition}

\begin{proof}
Because $\Omega_Q$ is cyclic and separating for $L_{gI}$, its pullback $\xi_g=U_Q(g)^*\Omega_Q$ is cyclic and separating for $L_I$. By \cite[Lemma 2.10]{HaagerupSF}, there is a unique vector $\chi_g\in\mathcal P_I$ inducing the same faithful normal state $\omega_{\xi_g}$ on $L_I$; faithfulness implies that $\chi_g$ is separating for $L_I$, and membership in the natural cone $\mathcal P_I$ then implies that it is cyclic as well. Equality of the vector states $\omega_{\chi_g}=\omega_{\xi_g}$ on $L_I$ ensures that \eqref{cut-polar-rule} defines an isometry from the dense subspace $L_I\chi_g$ onto the dense subspace $L_I\xi_g$, whose closure is a unitary $v'_{g,I}\in L_I'$.

By construction, $U_Q(g)v'_{g,I}$ implements $\alpha_{g,I}$ and maps $\chi_g$ to $\Omega_Q$. Since $\chi_g\in\mathcal P_I$ is cyclic and separating, \cite[Lemma 2.9]{HaagerupSF} implies that the Tomita operator of $(L_I,\chi_g)$ yields the same modular conjugation $J_I$ and natural cone $\mathcal P_I$ as $(L_I,\Omega_Q)$. Transporting this Tomita operator by $U_Q(g)v'_{g,I}$ therefore carries $(\cH_Q,L_I,J_I,\mathcal P_I)$ onto $(\cH_Q,L_{gI},J_{gI},\mathcal P_{gI})$, and uniqueness of standard implementation gives \eqref{cut-polar-formula}.

To verify strong continuity, suppose $g\to h$ in the lifted group, so that $\xi_g\to\xi_h$ in norm. The associated normal functionals on $L_I$ satisfy
\[
 \|\omega_{\xi_g}-\omega_{\xi_h}\|
 \leq(\|\xi_g\|+\|\xi_h\|)\|\xi_g-\xi_h\|,
\]
and Haagerup's natural-cone H\"older inequality \cite[Lemma 2.10]{HaagerupSF} gives
\[
 \|\chi_g-\chi_h\|^2
 \leq\|\omega_{\xi_g}-\omega_{\xi_h}\|.
\]
For any fixed $a\in L_I$, unitarity of $v'_{g,I}$ together with \eqref{cut-polar-rule} yields
\[
 \|(v'_{g,I}-v'_{h,I})a\chi_h\|
 \leq\|a\|\bigl(\|\chi_g-\chi_h\|
                       +\|\xi_g-\xi_h\|\bigr).
\]
Since $L_I\chi_h$ is dense in $\cH_Q$ and the family $v'_{g,I}$ is uniformly bounded, $v'_{g,I}\to v'_{h,I}$ strongly as $g\to h$. Because multiplication of unitaries is jointly strongly continuous, \eqref{cut-polar-formula} implies strong continuity of $\mathsf W_{g,I}$ and $c(g,I)$ (and hence of their unitary adjoints).
\end{proof}

\subsubsection{Boundary parametrizations and the central lift}

Equation \eqref{cut-same-adjoint} transports any localized bounded operator insertion algebraically along the circle. Note that a general smooth circle diffeomorphism reparametrizes the boundary of an annulus without needing to extend holomorphically to an interior insertion point; relating boundary transport to a change of local holomorphic coordinate around an interior point requires a holomorphic germ at that point together with the VOA coordinate-change formula (compare \cite[Lemmas 6.10 and 6.12]{HTVOA} in the local vacuum sector).

If the central lift of $g$ is modified by a central element acting as a scalar $\lambda\in\mathrm{U}(1)$ on $\cH_Q$, then $\alpha_{g,I}$ and $\mathsf W_{g,I}$ remain unchanged while the physical unitary and commutant correction transform inversely:
\begin{equation}\label{cut-central-scalar}
 U_Q(g)\longmapsto\lambda U_Q(g),\qquad
 c(g,I)\longmapsto\overline\lambda c(g,I).
\end{equation}
This phase cancellation pertains strictly to standard-form cut transport; central anomaly weights attached to lifted annular worldsheets remain present in their geometric operators and multiply along the prescribed anomaly lines under sewing. Likewise, a $2\pi$ deck rotation shifts the argument marking of $\widetilde I$ and acts with distinct conformal-weight phases on the irreducible summands of a nonlocal sector. More generally, because $\mathsf W_{g,I}$ depends solely on the algebra homomorphism $\alpha_{g,I}$, any lifted arrow acting trivially on $L_I$ satisfies $\mathsf W_{g,I}=1$, while $c(g,I)=U_Q(g)^*$ retains its full physical commutant action.

While $c(g,I)$ reconciles physical diffeomorphism covariance with standard-form cut transport on a single Hilbert boundary, sewing smoothly parametrized surfaces requires coupling these boundary identifications to geometric collars. We next analyze how welding thin reparametrization annuli onto an arbitrary parametrized annulus interacts with the standard-form corrections at its incoming and outgoing boundaries.

\subsection{Geometric collars with standard-form boundary identifications}
\label{sec:welded-geometric-collars}

A geometric change of boundary parametrization acts on the physical Hilbert space through the Virasoro annular representation, whereas on the seam algebra and its correspondences it acts through canonical standard-form transport. In this subsection we express the dressed annular operator in fixed standard-form coordinates, verify its compatibility with annular composition and finite external sewing, and prove a quantitative spectral-gap obstruction showing that the commutant correction cannot be omitted on the $E_6$ boundary sectors at any positive collar width.

\subsubsection{Annular action on boundary parametrizations}

Let $D=(D,\varphi_{\mathrm{in}},\varphi_{\mathrm{out}})$ be a centrally lifted parametrized annulus, and let $R_K(D)=\Pi_K(D)$ denote its bounded operator on the positive-energy Virasoro representation underlying a boundary space $K$. The integration theorem of \cite[Theorems 5.5, 6.4, and 7.4]{HTAnn} constructs $R_K(D)$ independently of any linking standard form as a semigroup representation of annular sewing. Because the categorical projections commute with the Virasoro action, this representation restricts naturally to every boundary column and physical corner.

Following the convention of \cite[equation (2.4)]{HTAnn}, we view each circle diffeomorphism $g$ as the degenerate thin annulus $A_g=(S^1,\varphi_{\mathrm{in}}=g,\varphi_{\mathrm{out}}=\id)$, equipped with a unitary central lift compatible with $U_K(g)$. Given lifted incoming and outgoing boundary reparametrizations $\mathbf g=(g_{\mathrm{out}},g_{\mathrm{in}})$, the welded annulus
\begin{equation}\label{eq:physical-annulus}
 D^{\mathbf g}=A_{g_{\mathrm{out}}}D A_{g_{\mathrm{in}}}^{-1}
\end{equation}
is defined purely geometrically prior to any choice of standard form, and replaces the incoming and outgoing boundary parametrizations of $D$ by
\[
 \varphi_{\mathrm{in}}\circ g_{\mathrm{in}}^{-1},\qquad
 \varphi_{\mathrm{out}}\circ g_{\mathrm{out}}^{-1}.
\]
Because this operation consists simply of welding thin boundary annuli, it requires no holomorphic extension of $g_{\mathrm{in}}$ or $g_{\mathrm{out}}$ into the interior of $D$. Since the integrated annular representation restricts on thin annuli to the prescribed lifted diffeomorphism representation $U_K$, multiplicativity yields the physical covariance law
\begin{equation}\label{eq:physical-covariance}
 R_K(D^{\mathbf g})
 =U_K(g_{\mathrm{out}})R_K(D)U_K(g_{\mathrm{in}})^*.
\end{equation}

\subsubsection{Standard-form identifications at the two boundaries}

At each boundary $a\in\{\mathrm{in},\mathrm{out}\}$, fix a reference argument-marked cut $\widetilde I_a$, its standard seam algebra $L_{I_a}$, and a lifted diffeomorphism arrow $g_a:\widetilde I_a\to g_a\widetilde I_a$. On the linking Hilbert space---and, by block preservation, on each column or physical corner---set
\[
 U_a=U(g_a),\qquad W_a=\mathsf W_{g_a,I_a},\qquad
 c_a=c(g_a,I_a)=W_aU_a^*.
\]
Here $W_a$ is the canonical standard implementer of $\alpha_{g_a,I_a}$ from Theorem~\ref{cut-standard-theorem}, determined solely by the boundary seam algebras and their natural cones without reference to the annulus $D$ or its propagator, while $c_a\in L_{g_aI_a}'$ is the commutant correction given intrinsically by Proposition~\ref{cut-cone-formula}.

In the target standard-form coordinates at the two ends of $D^{\mathbf g}$, the sesquilinear matrix-coefficient form of the welded annulus is
\begin{equation}\label{eq:independent-dressed-form}
 \mathfrak r_D^{\mathrm{st},\mathbf g}(y,x)
 :=\left\langle c_{\mathrm{out}}^*y,
             R(D^{\mathbf g})c_{\mathrm{in}}^*x\right\rangle,
\end{equation}
which combines three independently defined ingredients---the welded geometric annulus \eqref{eq:physical-annulus}, its integrated Virasoro operator $R(D^{\mathbf g})$, and the two standard-form commutant corrections---into a bounded sesquilinear form on the full physical Hilbert space.

\begin{theorem}[Endpoint corrections for a geometric collar]
\label{thm:collar-comparison}
The bounded operator representing the dressed annular form \eqref{eq:independent-dressed-form} satisfies
\begin{equation}\label{eq:dressing-identity}
 \widehat R(D;\mathbf g)
 =c_{\mathrm{out}}R(D^{\mathbf g})c_{\mathrm{in}}^*
 =W_{\mathrm{out}}R(D)W_{\mathrm{in}}^*.
\end{equation}
For any pair of composable annuli $D_2,D_1$ equipped with matching lifted boundary data along their shared seam, the dressed operators respect geometric sewing,
\begin{equation}\label{eq:dressed-composition}
 \widehat R(D_2;g_2,g_1)\widehat R(D_1;g_1,g_0)
 =\widehat R(D_2D_1;g_2,g_0),
\end{equation}
as well as taking adjoints with incoming and outgoing boundary data interchanged. Successive changes of the boundary identifications compose coherently via the standard-form groupoid law \eqref{cut-groupoid} and the commutant cocycle \eqref{cut-cocycle-exact}.

Furthermore, the operator norm and every Schatten $p$-norm are invariant under these boundary identifications:
\begin{equation}\label{eq:dressed-norm}
 \|\widehat R(D;\mathbf g)\|_p=\|R(D)\|_p,
 \qquad p\in[1,\infty],
\end{equation}
whenever the right-hand side is finite (with $p=\infty$ denoting the operator norm).
\end{theorem}

\begin{proof}
Boundedness of \eqref{eq:independent-dressed-form} identifies its representing operator as $c_{\mathrm{out}}R(D^{\mathbf g})c_{\mathrm{in}}^*$, and substituting physical covariance \eqref{eq:physical-covariance} together with $c_aU_a=W_a$ immediately yields \eqref{eq:dressing-identity}.

When $D_2$ and $D_1$ are sewn using the same lifted diffeomorphism $g_1$ on both sides of the intermediate seam, the middle thin annuli cancel geometrically,
\[
 (A_{g_2}D_2A_{g_1}^{-1})
 (A_{g_1}D_1A_{g_0}^{-1})
 =A_{g_2}(D_2D_1)A_{g_0}^{-1},
\]
while on the operator side the adjacent unitary factors $c_1^*c_1=1$ cancel, so the annular semigroup law gives \eqref{eq:dressed-composition}. Taking adjoints in \eqref{eq:dressing-identity} establishes $*$-compatibility. Under a further lifted boundary arrow $h_a$, the standard implementers compose via $W_{h_a,g_aI_a}W_{g_a,I_a}=W_{h_ag_a,I_a}$, whose physical-frame expression is precisely the cocycle identity
\[
 c(h_ag_a,I_a)
 =c(h_a,g_aI_a)U(h_a)c(g_a,I_a)U(h_a)^*;
\]
applying this relation at both endpoints shows that consecutive boundary dressings coincide with dressing by the composite arrow. Finally, unitarity of $W_{\mathrm{out}}$ and $W_{\mathrm{in}}$ in \eqref{eq:dressing-identity} gives \eqref{eq:dressed-norm}.
\end{proof}

\begin{corollary}[Exact bare covariance for localized bigons]
\label{cor:local-bigon-covariance}
Let $C\in\Bigon_c(I)$ be a neutral bigon localized in $I$, and apply the same marked arrow $g:\widetilde I\to g\widetilde I$ at both boundaries. Then $C^g=A_gCA_g^{-1}$ is a neutral bigon localized in $gI$, and on the linking Hilbert space, its columns, and its physical corners one has
\begin{equation}\label{eq:local-bigon-equality}
 \mathsf W_{g,I}R(C)\mathsf W_{g,I}^*
 =U(g)R(C)U(g)^*=R(C^g).
\end{equation}
Moreover, the Connes evaluation identities \eqref{bigon-fusion} for localized bigon operators are natural under this transport.
\end{corollary}

\begin{proof}
Because the incoming and outgoing boundary parametrizations of $C$ agree outside $I$, precomposing both with $g^{-1}$ yields boundary maps agreeing outside $gI$, so $C^g\in\Bigon_c(gI)$. Proposition~\ref{neutral-bigons} places $R(C)$ in $L_I$ and $R(C^g)$ in $L_{gI}$. Physical covariance \eqref{eq:physical-covariance} gives $U(g)R(C)U(g)^*=R(C^g)$, and since $c(g,I)\in L_{gI}'$, the commutant dressing in \eqref{eq:dressing-identity} cancels: $c(g,I)R(C^g)c(g,I)^*=R(C^g)$. Restricting to columns and physical corners preserves \eqref{eq:local-bigon-equality}, and applying \eqref{cut-fusion-naturality} to the bounded local labels in \eqref{bigon-fusion} establishes Connes naturality.
\end{proof}

\paragraph{Continuity and marked data.}
For fixed source cuts $\widetilde I_a$, Proposition~\ref{cut-cone-formula} gives strong continuity of $g_a\mapsto W_a$ and $g_a\mapsto c_a$. Combined with the strong continuity and local boundedness of the annular representation \cite[Theorem 6.4]{HTAnn}, this implies strong continuity of $\widehat R(D;\mathbf g)$ in $(D,\mathbf g)$. Furthermore, whenever $R(D)$ lies in a Schatten class $S_p$ with $p<\infty$, finite-rank approximation in $S_p$ together with strong continuity of $W_a$ and $W_a^*$ shows that $\mathbf g\mapsto\widehat R(D;\mathbf g)$ is $S_p$-norm continuous (for noncompact thin collars without interior damping, the general conclusion is strong continuity).

Throughout, the lifted boundary arrows, reference marked cuts, and standard forms remain essential data: distinct arrows sharing an endpoint interval can induce distinct identifications. Modifying a boundary lift by a scalar phase rescales $U_a$ and $c_a$ inversely while leaving $W_a=c_aU_a$ fixed; by contrast, central anomaly weights of the lifted annulus $D$ itself reside in $R(D)$ and persist unaltered in $\widehat R(D;\mathbf g)$, as do non-scalar deck twists across nonlocal sectors.

\subsubsection{Positive collars and finite external sewing}

For the standard centrally lifted round annulus $D_t$ of modulus $t\geq 0$, write $R(D_t)=e^{-tH}$. When the same reference cut and boundary arrow $g$ are applied at both ends, the physical and standard-form transports of this heat semigroup are
\begin{align}
 R_t^{\mathrm{geom}}&=Ue^{-tH}U^*=e^{-tUHU^*},\label{eq:physical-heat}\\
 \widehat R_t&=ce^{-tUHU^*}c^*=We^{-tH}W^*
                    =e^{-tWHW^*}.\label{eq:standard-heat}
\end{align}
Both families are strongly continuous positive contraction semigroups reducing to the identity at $t=0$, with self-adjoint generators $UHU^*$ (on $U\Dom H$) and $WHW^*=c(UHU^*)c^*$ (on $W\Dom H$), which need not coincide. When distinct boundary identifications are chosen at the two ends, the $t=0$ limit of $\widehat R(D_t;\mathbf g)$ is the frame-change unitary $W_{\mathrm{out}}W_{\mathrm{in}}^*$ rather than the identity on a single boundary frame.

These endpoint dressings extend directly from a single annulus to any finite retained sewing diagram with prescribed component operators and convergent Hilbert-space contractions: geometrically adjoining a thin annulus $A_{g_a}$ (or $A_{g_a}^{-1}$) to an external boundary leg contributes the physical unitary $U_a$ (or $U_a^*$) by \eqref{eq:physical-covariance}.

\begin{proposition}[Coherence with finite retained sewing]
\label{prop:external-sewing}
Let $S$ be the bounded multi-input, multi-output operator of an admissible finite retained diagram, and denote by $\mathrm{in}$ and $\mathrm{out}$ its incoming and outgoing external leg sets. Choosing independent boundary data $(U_a,W_a,c_a)$ on each external leg $a$, the physically reparametrized diagram has operator
\[
 S^{\mathrm{geom}}
 =\Bigl(\widehat\bigotimes_{a\in\mathrm{out}}U_a\Bigr)
   S\Bigl(\widehat\bigotimes_{a\in\mathrm{in}}U_a^*\Bigr),
\]
and its standard-form dressed operator satisfies
\begin{equation}\label{eq:external-dressing}
 \widehat S
 =\Bigl(\widehat\bigotimes_{a\in\mathrm{out}}c_a\Bigr)
   S^{\mathrm{geom}}
   \Bigl(\widehat\bigotimes_{a\in\mathrm{in}}c_a^*\Bigr)
 =\Bigl(\widehat\bigotimes_{a\in\mathrm{out}}W_a\Bigr)
   S\Bigl(\widehat\bigotimes_{a\in\mathrm{in}}W_a^*\Bigr).
\end{equation}
Whenever the same boundary identification is used on both sides of each internal Hilbert seam, the internal dressing unitaries cancel upon contraction, including across closed loops whose partial traces converge in trace norm. Consequently, annular subdivision, finite composition, and all established operator identities between retained diagrams are preserved.

In particular, the product and iterate four-point channels of Section~\ref{sec:fp-geometry} remain equal after attaching common external boundary identifications, and their Schatten descendant-remainder bounds remain unchanged when each internal propagator and energy projection is transported along with its Hilbert frame:
\begin{equation}\label{eq:transported-cutoffs}
 q^{H_a}\longmapsto W_aq^{H_a}W_a^*
                   =q^{W_aH_aW_a^*},\qquad
 P_N^a\longmapsto W_aP_N^aW_a^*.
\end{equation}
\end{proposition}

\begin{proof}
Welding thin annuli onto the external boundaries gives the formula for $S^{\mathrm{geom}}$, and substituting $W_a=c_aU_a$ yields \eqref{eq:external-dressing}. Across any internal seam equipped with a common boundary identification, the outgoing factor $W_a$ and incoming factor $W_a^*$ meet and cancel; equivalently, expanding a contraction in an orthonormal basis $(e_\lambda)$ is replaced by expanding in the transformed orthonormal basis $(W_ae_\lambda)$. Finite-rank contractions are therefore unchanged, and passing to the limit under any of the established bounded strong, Schatten, or trace-norm convergence regimes---using unitary invariance of the trace-class partial trace on closed loops---preserves the identity on the completed diagram.

Applying this invariance to the four-point sewing identity of Section~\ref{sec:fp-geometry} gives equality of the dressed product and iterate channels. Finally, \eqref{eq:transported-cutoffs} holds by unitary functional calculus, and unitary invariance of Schatten norms preserves every finite-cutoff remainder bound.
\end{proof}

At any local Connes seam inside a composite diagram, naturality \eqref{cut-fusion-naturality} plays the corresponding role for the bounded local evaluation maps with both seam actions transported, while positive-width Hilbert propagators act between those evaluations. Note that \eqref{eq:transported-cutoffs} transports the energy grading together with the boundary frame ($H_a\mapsto W_aH_aW_a^*$) rather than requiring $W_a$ to preserve the untransported $H_a$-eigenspaces, and compact heat propagators act as Hilbert-space contractions between Connes evaluations rather than as intertwiners of the type-$\mathrm{III}$ seam factors.

\subsubsection{A strict obstruction to omitting the commutant correction}

One might ask whether inserting a positive-width smoothing collar $e^{-tH}$ allows one to dispense with the commutant correction $c_a$, or at least causes the discrepancy between $\widehat R_t$ and $R_t^{\mathrm{geom}}$ to decay as $t\to\infty$. The next two results show that the exact opposite occurs: for every non-scalar local unitary $u\in L$, the physical and standard-form positive collars differ at every width $t>0$, and when $H$ has a spectral gap above a unique vacuum their difference converges as $t\to\infty$ to a strictly positive rank-two defect.

\begin{theorem}[The physical and standard collars differ for a local unitary]
\label{thm:no-bare-collar}
Let $L\subset\mathcal B(\mathcal H)$ be a von Neumann algebra admitting a cyclic and separating unit vector $\Omega$ with modular conjugation $J$, and let $H\geq 0$ be a self-adjoint operator satisfying
\[
 \ker H=\mathbb C\Omega.
\]
For a unitary $u\in L$, set $v=JuJ\in L'$ and let $W=uv$ be the canonical standard implementer of $\Ad u$. If there exists even a single $t>0$ such that
\begin{equation}\label{eq:no-bare-hypothesis}
 We^{-tH}W^*=ue^{-tH}u^*,
\end{equation}
then $u$ is a scalar multiple of the identity. In particular, no non-scalar local diffeomorphism implementer can have coinciding bare physical and standard-form positive collars at any width $t>0$.
\end{theorem}

\begin{proof}
Because $u\in L$ and $v\in L'$ commute, canceling $u$ and $u^*$ from \eqref{eq:no-bare-hypothesis} yields $ve^{-tH}v^*=e^{-tH}$. Taking $n$th powers and letting $n\to\infty$, strong convergence $e^{-ntH}\to P_\Omega=|\Omega\rangle\langle\Omega|$ implies $vP_\Omega v^*=P_\Omega$, so $v\Omega=\lambda\Omega$ for some scalar $|\lambda|=1$. Since $\Omega$ is cyclic for $L$, it is separating for $L'$; hence $v=\lambda 1$, and therefore $u=JvJ=\overline\lambda 1$. Notice that this argument uses only $e^{-ntH}\to P_\Omega$ and separatingness of $\Omega$ for $L'$, requiring no invariance of $\Omega$ under $W$.
\end{proof}

\begin{proposition}[A quantitative obstruction at large collar width]
\label{prop:collar-obstruction}
Under the hypotheses of Theorem~\ref{thm:no-bare-collar}, assume in addition that $H$ has a spectral gap $\Delta>0$ above $0$,
\[
 \Spec H\subset\{0\}\cup[\Delta,\infty),
\]
and set
\[
 \mathcal D_t=We^{-tH}W^*-ue^{-tH}u^*,\qquad
 s_u=\sqrt{1-|\langle\Omega,u\Omega\rangle|^2}.
\]
Then for every $t>0$,
\begin{equation}\label{eq:obstruction-operator-bound}
 \big|\|\mathcal D_t\|-s_u\big|\leq 2e^{-t\Delta}.
\end{equation}
If moreover $e^{-tH}$ is trace class for every $t>0$, then
\begin{equation}\label{eq:obstruction-trace-bound}
 \big|\|\mathcal D_t\|_1-2s_u\big|
 \leq 2\bigl(\Tr(e^{-tH})-1\bigr).
\end{equation}
Consequently, as $t\to\infty$ one has $\|\mathcal D_t\|\to s_u$ and $\|\mathcal D_t\|_1\to 2s_u$, both of which are strictly positive whenever $u\notin\mathbb C 1$; thickening the collar therefore never removes the commutant correction.
\end{proposition}

\begin{proof}
Write $P=P_\Omega$ and $Q_t=e^{-tH}-P$. The spectral-gap hypothesis implies $Q_t\geq 0$ and $\|Q_t\|\leq e^{-t\Delta}$. Using $[u,v]=0$, we factor $\mathcal D_t=u(ve^{-tH}v^*-e^{-tH})u^*$ and decompose
\begin{equation}\label{eq:projection-obstruction}
 \mathcal D_t-u(vPv^*-P)u^*
 =u(vQ_tv^*-Q_t)u^*.
\end{equation}
The right-hand side has operator norm at most $2\|Q_t\|\leq 2e^{-t\Delta}$ and, when $e^{-tH}$ is trace class, trace norm at most $2\Tr Q_t=2(\Tr(e^{-tH})-1)$.

On the other hand, for any two unit vectors $\xi,\eta\in\mathcal H$, the difference $|\eta\rangle\langle\eta|-|\xi\rangle\langle\xi|$ vanishes on $\{\xi,\eta\}^\perp$ and acts on $\operatorname{span}\{\xi,\eta\}$ with trace $0$ and determinant $-(1-|\langle\xi,\eta\rangle|^2)$, so its nonzero eigenvalues are $\pm\sqrt{1-|\langle\xi,\eta\rangle|^2}$; its operator norm and trace norm are therefore $\sqrt{1-|\langle\xi,\eta\rangle|^2}$ and $2\sqrt{1-|\langle\xi,\eta\rangle|^2}$, respectively. Taking $\xi=\Omega$ and $\eta=v\Omega$, and noting that $J\Omega=\Omega$ gives
\[
 |\langle\Omega,v\Omega\rangle|
 =|\langle\Omega,Ju\Omega\rangle|
 =|\langle Ju\Omega,J\Omega\rangle|
 =|\langle\Omega,u\Omega\rangle|,
\]
we deduce $\|u(vPv^*-P)u^*\|=s_u$ and $\|u(vPv^*-P)u^*\|_1=2s_u$. Combining these exact norms with \eqref{eq:projection-obstruction} via the reverse triangle inequality proves \eqref{eq:obstruction-operator-bound} and \eqref{eq:obstruction-trace-bound}. Dominated convergence from any fixed width $t_0>0$ implies $\Tr Q_t\to 0$ as $t\to\infty$, and $s_u=0$ would force $u\Omega=\lambda\Omega$ and hence $u=\lambda 1$ because $\Omega$ is separating for $L$.
\end{proof}

\subsubsection{Application to the two \texorpdfstring{$E_6$}{E6} diagonal boundary sectors}

Because the full linking Hilbert space $\cH_Q$ has a two-dimensional zero-energy subspace, we first apply the unique-vacuum results above to each diagonal standard corner
\[
 (B_i,\mathcal H_{ii},\Omega_i,J_i),\qquad B_i=P_iL_IP_i,\quad i=0,1,
\]
whose cyclic separating normalized vacua and standard forms were identified in Theorem~\ref{thm:fixedcut}. From the $\mathrm{SU}(2)_{10}$ branching decompositions
\[
 E_{00}=V_0\oplus V_6,\qquad
 E_{11}=V_0\oplus V_2\oplus V_4\oplus 2V_6\oplus V_8,
\]
each diagonal corner contains $V_0$ with multiplicity one and only strictly positive-energy summands besides, so $\ker H_{ii}=\mathbb C\Omega_i$. Evaluating the lowest conformal weights $h_j=j(j+2)/48$ at $j=6$ and $j=2$ yields the exact diagonal spectral gaps
\begin{equation}\label{eq:diagonal-gaps}
 \Delta_0=1,\qquad\Delta_1=\frac16.
\end{equation}

When $g$ is supported inside $I$, its canonical local lift $u=U_Q(g)\in\mathcal A_V(I)\subset L_I$ restricts on $\mathcal H_{ii}$ to a unitary $u_i\in B_i$ with standard transport and commutant correction
\[
 W_i=u_iJ_iu_iJ_i,\qquad c_i=J_iu_iJ_i.
\]
Since both diagonal vacuum inclusions $\mathcal H_0\hookrightarrow\mathcal H_{ii}$ intertwine the base Virasoro action, the vacuum expectation values match that of the base net:
\[
 \langle\Omega_i,u_i\Omega_i\rangle
 =\langle\Omega_V,U_V(g)\Omega_V\rangle.
\]
Moreover, faithfulness of the local corner representations ensures that $u_i$ is non-scalar whenever $U_V(g)$ is non-scalar. Theorem~\ref{thm:no-bare-collar} and Proposition~\ref{prop:collar-obstruction} therefore apply directly to both diagonal sectors with the explicit gaps \eqref{eq:diagonal-gaps}.

To pass to the full linking space $\cH_Q$, set
\[
 s_g=\sqrt{1-|\langle\Omega_V,U_V(g)\Omega_V\rangle|^2},
 \qquad
 \mathcal D^Q_t=\mathsf W_{g,I}e^{-tH_Q}\mathsf W_{g,I}^*
                   -U_Q(g)e^{-tH_Q}U_Q(g)^*.
\]
The two-dimensional ground-state subspace $\ker H_Q$ is spanned by the orthogonal normalized diagonal vacua $\Omega_0$ and $\Omega_1$. Because both $u$ and $J_IuJ_I$ preserve the block decomposition, the $t\to\infty$ ground-state projection defect is the orthogonal direct sum of the two diagonal rank-two defects, each having angle parameter $s_g$; its operator norm is therefore $s_g$ and its trace norm is $4s_g$. Since the off-diagonal sectors $E_{01},E_{10}$ contain $V_1$ with lowest conformal weight $h_1=1/16$, the positive spectral gap of $H_Q$ above $\ker H_Q$ is $1/16$, and repeating the decomposition \eqref{eq:projection-obstruction} on $\cH_Q$ gives
\begin{align}
 \big|\|\mathcal D^Q_t\|-s_g\big|
 &\leq 2e^{-t/16},\label{eq:linking-obstruction-op}\\
 \big|\|\mathcal D^Q_t\|_1-4s_g\big|
 &\leq 2\bigl(\Tr(e^{-tH_Q})-2\bigr).
 \label{eq:linking-obstruction-trace}
\end{align}
Thus the commutant correction persists with explicit multiplicity on the full linking system as well.

\paragraph{A local diffeomorphism with nonzero correction.}
To verify that $s_g>0$ already for smooth local reparametrizations arbitrarily close to the identity, choose any nonzero real smooth vector field $f(\theta)\partial_\theta$ compactly supported in $I$, and let $T(f)$ denote its self-adjoint smeared stress-energy generator in the base $\mathrm{SU}(2)_{10}$ vacuum representation ($c=5/2$), generating the local one-parameter flow $U_V(g_\tau)=e^{i\tau T(f)}$. Expanding in Fourier modes $f_n$, the Virasoro commutation relations together with $L_n\Omega_V=0$ ($n\geq -1$) and pairwise orthogonality of $\{L_{-n}\Omega_V\}_{n\geq 2}$ give
\[
 \operatorname{Var}_{\Omega_V}(T(f))
 =\frac{c}{12}\sum_{n\geq 2}(n^3-n)|f_n|^2>0,
 \qquad c=\frac52.
\]
Indeed, vanishing of this series would force $f$ to be a real trigonometric polynomial of degree at most $1$, which cannot vanish on the nonempty open complement $I'$ without vanishing identically. Smoothness of $f$ ensures rapid convergence of the mode sum and places $\Omega_V$ inside $\Dom(T(f)^2)$, yielding the second-order expansion
\[
 s_{g_\tau}^{\,2}
 =\tau^2\operatorname{Var}_{\Omega_V}(T(f))+o(\tau^2)
 \qquad(\tau\to 0),
\]
so the asymptotic collar defects \eqref{eq:linking-obstruction-op}--\eqref{eq:linking-obstruction-trace} are strictly positive for every sufficiently small $\tau\neq 0$.

\paragraph{Changing the interval of a localized factorization.}
Corollary~\ref{cor:local-bigon-covariance} applies to a bigon localized in a single cut $\widetilde I$ with the same standard form at both ends. Factoring a general annulus into localized bigons supported in distinct intervals $\widetilde I$ and $\widetilde J$, however, requires comparing canonical transports based at different source cuts. For a common lifted diffeomorphism $g$, the transport quotient
\[
 Z_{IJ}(g)=\mathsf W_{g,I}\mathsf W_{g,J}^*
          =c(g,I)c(g,J)^*
\]
fixes the shared target algebra $L_{gI}\cap L_{gJ}$ pointwise under conjugation---since both $\mathsf W_{g,I}$ and $\mathsf W_{g,J}$ implement $\Ad U_Q(g)$ on $L_I\cap L_J$---and obeys the algebraic cocycle law $Z_{IJ}(g)Z_{JK}(g)=Z_{IK}(g)$. Yet these elementary relations do not imply that $Z_{IJ}(g)$ intertwines the modular right seam actions attached to the distinct target standard forms, nor do they supply a geometric transition between the source correspondences. Once such two-sided transitions are incorporated across an atlas of localization charts (Subsection~\ref{sec:localization-atlas-descent}, which also records the local $00$-sector genus-zero construction of \cite{HTPants}) and combined with the charged pants analysis of Sections~\ref{sec:ambient-coset-trinions}--\ref{sec:genus-zero-sewing}, endpoint-corrected annular sewing yields full decomposition independence for positive-collar genus-zero surfaces (Theorem~\ref{thm:all-decompositions}). Before constructing those geometric overlap maps in Subsections~\ref{sec:buffered-endpoint-flows}--\ref{sec:thermal-trace-continuity}, we next quantify the exact right-action obstruction carried by $Z_{IJ}(g)$ and classify two-sided transitions for a prescribed seam isomorphism.

\subsection{Two-sided transitions and their fusion normalization}
\label{sec:two-sided-transitions}

Changing a boundary cut alters not only the left seam algebra $L_I$ on $\cH_Q$ but also the modular conjugation $J_I$ and hence the right seam action $\rho_I(a)=J_Ia^*J_I$. Comparing relative Connes fusion at two transported cuts $gI$ and $gJ$ therefore requires an explicit two-sided transition between the source correspondences at $I$ and $J$. Below we first isolate the exact defect preventing the transport quotient $Z_{IJ}(g)$ from intertwining the target right actions, prove that $\rho_I$ and $\rho_J$ lie at maximal operator-norm distance $2$ on every shared local subalgebra, and show that proper subalgebra restriction cannot preserve both standard actions. We then prove that any prescribed seam isomorphism $\beta_{IJ}:L_J\to L_I$ induces a canonical standard transition compatible with cut transport and Connes fusion, unique on physical corners up to boundary-object phases. Throughout, we follow the standard-form and Connes-fusion conventions of \cite[Appendix A]{BDH}.

\subsubsection{The quotient criterion}

Let $I$ and $J$ be two argument-marked cuts, set $N=L_I\cap L_J$, and apply the same lifted diffeomorphism $g$ at both cuts. For $a\in N$, write
\[
 \rho_I(a)=J_Ia^*J_I,\qquad
 \rho_J(a)=J_Ja^*J_J,
\]
and abbreviate $W_I=\mathsf W_{g,I}$, $W_J=\mathsf W_{g,J}$, and $\alpha_g(a)=U_Q(g)aU_Q(g)^*$. Here the subscript on $\rho_I$ records which cut's modular conjugation defines the right action on the common underlying Hilbert space $\cH_Q$.

\begin{proposition}[Criterion for the quotient to intertwine both actions]
\label{prop:quotient-criterion}
The unitary quotient $Z_{IJ}(g)=W_IW_J^*$ commutes with the shared target left algebra $\alpha_g(N)$, and for every $a\in N$ satisfies the exact right-action defect identity
\begin{align}
 &Z_{IJ}(g)\rho_{gJ}(\alpha_g(a))Z_{IJ}(g)^*
       -\rho_{gI}(\alpha_g(a))\notag\\
 &\qquad=W_I\bigl(\rho_J(a)-\rho_I(a)\bigr)W_I^*.
 \label{eq:right-defect}
\end{align}
In particular, $Z_{IJ}(g)$ intertwines the two target right actions of $\alpha_g(N)^{\mathrm{op}}$ if and only if the source right actions already agree on $N$:
\begin{equation}\label{eq:right-equality-criterion}
 \rho_I|_N=\rho_J|_N.
\end{equation}
Moreover, the operator norm of the target right-action defect is independent of $g$:
\[
 \left\|Z_{IJ}(g)\rho_{gJ}(\alpha_g(a))Z_{IJ}(g)^*
       -\rho_{gI}(\alpha_g(a))\right\|
 =\|\rho_J(a)-\rho_I(a)\|.
\]
The same identities hold on every physical corner $\mathcal H_{ij}$, upon replacing $N$ by the corresponding diagonal corner $P_iNP_i$.
\end{proposition}

\begin{proof}
Since both $W_I$ and $W_J$ conjugate $a\in N$ to $\alpha_g(a)$, their quotient $W_IW_J^*$ commutes with $\alpha_g(N)$. Right covariance \eqref{cut-right-action} gives
\[
 \rho_{gJ}(\alpha_g(a))=W_J\rho_J(a)W_J^*,\qquad
 \rho_{gI}(\alpha_g(a))=W_I\rho_I(a)W_I^*,
\]
and conjugating the first identity by $Z_{IJ}(g)=W_IW_J^*$ before subtracting the second immediately yields \eqref{eq:right-defect}. Unitary invariance of the operator norm then gives the norm equality and the equivalence with \eqref{eq:right-equality-criterion}, while block preservation of $W_I$ and $W_J$ yields the corner statements by restriction.
\end{proof}

Observe that at $g=1$ one has $Z_{IJ}(1)=1$ identically, even when $\rho_I|_N\neq\rho_J|_N$; comparing two distinct cuts as two-sided correspondences therefore requires a nontrivial source identification beyond the single-cut transport groupoid.

\subsubsection{Norm distance between right actions at distinct cuts}
\label{sec:maximal-discrepancy}

Already on the local diagonal vacuum sector, the modular right seam action depends strongly on the cut. Denote by $\mathcal B_0$ the local conformal net on $\mathcal H_{00}$ corresponding to $E_{00}=V_0\oplus V_6$, namely the $\mathrm{SO}(5)_1$ conformal extension of $\mathrm{SU}(2)_{10}$. By Theorem~\ref{thm:fixedcut}, the restriction of $J_I$ to $\mathcal H_{00}$ is the vacuum modular conjugation $J_I^{(0)}$ of $(\mathcal B_0(I),\Omega_0)$. The Bisognano--Wichmann theorem for local conformal nets on $S^1$ identifies $J_I^{(0)}$ geometrically with the antiunitary implementer of the orientation-reversing M\"obius reflection $r_I$ that fixes $\partial I$ and exchanges $I$ with $I'$ \cite[Section 1, equations (3)--(4)]{GLW}, so for every proper interval $K\subset S^1$ one has
\begin{equation}\label{eq:geometric-right-localization}
 J_I^{(0)}\mathcal B_0(K)J_I^{(0)}
 =\mathcal B_0(r_I K).
\end{equation}
Furthermore, because $\mathcal B_0$ is a diffeomorphism-covariant local net with trace-class heat semigroup, it satisfies the split property on pairs of intervals with disjoint closures \cite[Theorem 5.4]{MTW}.

\begin{proposition}[Maximal discrepancy on a common local subalgebra]
\label{prop:right-action-distance}
Let $I\neq J$ be proper intervals on $S^1$ with $I\cap J\neq\varnothing$, and let $K$ be any nonempty open interval satisfying $\overline K\subset I\cap J$. Then there exists a self-adjoint unitary
\[
 a\in\mathcal A_V(K)\subset L_I\cap L_J
\]
such that
\begin{equation}\label{eq:norm-two-source}
 \|\rho_I(a)-\rho_J(a)\|=2,
\end{equation}
and the same norm equality holds already after restriction to $\mathcal H_{00}$. Consequently, the restriction of $\rho_I-\rho_J$ to the unit ball of $\mathcal A_V(K)$ has norm $2$, and for every common lifted diffeomorphism $g$, with $\alpha_g(a)=U_Q(g)aU_Q(g)^*$ and $Z_{IJ}(g)=\mathsf W_{g,I}\mathsf W_{g,J}^*$, the same element $a$ satisfies
\begin{equation}\label{eq:norm-two-target}
 \left\|Z_{IJ}(g)\rho_{gJ}(\alpha_g(a))Z_{IJ}(g)^*
               -\rho_{gI}(\alpha_g(a))\right\|=2.
\end{equation}
\end{proposition}

\begin{proof}
The M\"obius reflections $r_I$ and $r_J$ are distinct: their fixed-point sets are $\partial I$ and $\partial J$, so $r_I=r_J$ would force either $I=J$ or $I=J'$, and the latter is ruled out by $I\cap J\neq\varnothing$. Because two distinct fractional-linear transformations of $S^1$ cannot coincide on a nonempty open arc, there exists $x\in K$ with $r_I(x)\neq r_J(x)$, and hence a subinterval $K_0\Subset K$ around $x$ for which $\overline{r_I K_0}\cap\overline{r_J K_0}=\varnothing$.

Pick a nontrivial projection $0<p<1$ in the type-$\mathrm{III}$ base factor $\mathcal A_V(K_0)$. Because the normal unital representation of $\mathcal A_V(K_0)$ on $\mathcal H_{00}$ has a central ideal as kernel, simplicity of the factor makes it faithful, so the reflected projections
\[
 p_I=J_I^{(0)}pJ_I^{(0)},\qquad
 p_J=J_J^{(0)}pJ_J^{(0)}
\]
both satisfy $0<p_I,p_J<1$ on $\mathcal H_{00}$. By \eqref{eq:geometric-right-localization}, $p_I\in\mathcal B_0(r_IK_0)$ and $p_J\in\mathcal B_0(r_JK_0)$ lie in local algebras attached to intervals with disjoint closures. Under the split isomorphism $\mathcal B_0(r_IK_0)\vee\mathcal B_0(r_JK_0)\cong\mathcal B_0(r_IK_0)\overline\otimes\mathcal B_0(r_JK_0)$, these projections correspond to $p_I\otimes 1$ and $1\otimes p_J$, whence
\[
 p_I(1-p_J)\neq 0,
 \qquad \|(p_I-p_J)p_I(1-p_J)\|=\|p_I(1-p_J)\|=1.
\]
Since any two commuting projections satisfy $\|p_I-p_J\|\leq 1$, it follows that $\|p_I-p_J\|=1$ on $\mathcal H_{00}$. Setting $a=2p-1\in\mathcal A_V(K_0)\subset\mathcal A_V(K)$ gives a self-adjoint unitary with $\|\rho_I(a)-\rho_J(a)\|_{\mathcal B(\mathcal H_{00})}=2\|p_I-p_J\|=2$. On the full linking space $\cH_Q$, the norm is bounded below by its $\mathcal H_{00}$-corner restriction and bounded above by $2\|a\|=2$, proving \eqref{eq:norm-two-source} and the unit-ball distance assertion. Finally, \eqref{eq:norm-two-target} follows directly from \eqref{eq:right-defect} and unitary invariance of the operator norm.
\end{proof}

Concretely, in the stereographic real-line chart of $S^1$, one may take
\begin{equation}\label{eq:explicit-overlap-intervals}
 I=(-1,1),\qquad J=(0,2),\qquad K_0=(1/4,1/3).
\end{equation}
Since the M\"obius reflection across a bounded interval $(a,b)\subset\mathbb R$ is
\[
 r_{(a,b)}(x)=\frac{(a+b)x-2ab}{2x-a-b},
\]
we obtain explicitly
\[
 r_I(x)=\frac1x,\qquad r_J(x)=\frac{x}{x-1},\qquad
 r_IK_0=(3,4),\qquad r_JK_0=(-1/2,-1/3),
\]
whose closures are disjoint. For every nontrivial projection $p\in\mathcal A_V(K_0)$, the symmetry $a=2p-1$ attains the norm discrepancy $2$ of Proposition~\ref{prop:right-action-distance}---already at $g=1$ where $Z_{IJ}(1)=1$. Thus $Z_{IJ}(g)$ measures only the relative difference of two single-cut transports and must be composed with a genuine source correspondence transition to enter a bimodule naturality square.

\paragraph{Cut obstructions for finite boundary families.}
Let $S=\bigoplus_i M_i^{\oplus n_i}\ne0$ and use the standard
linking algebra of Theorem~\ref{thm:finite-boundary-link}. Write
$H_S=L_0|_{\cH_{Q_S}}$ and $\pi_S$ for the representation of the
base net on $\cH_{Q_S}$. The multiplicity of $V_j$ in $Q_S$ is
$n^tN_jn$. In particular the ground multiplicity and the spectral gap
above it are
\begin{equation}\label{eq:finite-boundary-gaps}
 h_S=\sum_i n_i^2,\qquad
 \Delta_S=\min\!\left(\{1\}\cup
   \left\{\frac{j(j+2)}{48}:1\le j\le10,\ n^tN_jn>0\right\}\right).
\end{equation}
Here the first positive energy in the affine vacuum module is $1$.
The gap is $1/16$ for the family of all six simple boundaries. For the
individual diagonal algebras, the six gaps in vertex order are
$(1,1/6,1/6,1/6,1,1/2)$, by the diagonal entries of $N_j$.

\begin{proposition}[Vacuum multiplicity and the cut correction]
\label{prop:finite-boundary-cut}
Let $g$ be a locally lifted diffeomorphism supported in $I$. Put
$u=U_{Q_S}(g)\in\pi_S(\mathcal A_V(I))$,
$W=uJ_IuJ_I$ and
$s_g=(1-|\langle\Omega_V,U_V(g)\Omega_V\rangle|^2)^{1/2}$.
For every $t>0$ the defect
$\mathcal D_t^S=We^{-tH_S}W^*-ue^{-tH_S}u^*$ satisfies
\begin{align}
 \bigl|\|\mathcal D_t^S\|-s_g\bigr|
   &\leq 2e^{-t\Delta_S},\notag\\
 \bigl|\|\mathcal D_t^S\|_1-2h_Ss_g\bigr|
   &\leq 2\bigl(\Tr(e^{-tH_S})-h_S\bigr).
 \label{eq:finite-boundary-cut-defect}
\end{align}
If $U_V(g)$ is nonscalar, then $\mathcal D_t^S\ne0$ for every $t>0$.

For proper intervals $I\ne J$ and a nonempty interval
$K\Subset I\cap J$, there is a self-adjoint unitary $a\in\mathcal A_V(K)$
for which
\begin{equation}\label{eq:finite-boundary-norm-two}
 \bigl\|J_I\pi_S(a)J_I-J_J\pi_S(a)J_J\bigr\|=2.
\end{equation}
The same $a$ works for every nonzero family $S$.
\end{proposition}

\begin{proof}
Let $P$ project onto $\ker H_S$. The vacuum multiplicity space
$P\cH_{Q_S}$ is invariant under $J_I$. Indeed, the weight-zero
morphisms $\mathbf1\to Q_S$ are the endomorphisms of $S$ in
$\mathcal C_A$. Their left multiplication operators belong to $L^S_I$
and commute with the M\"obius representation, so geometric modular
covariance puts them in the vacuum centralizer. Their cyclic vectors
$b\Omega_S$ span $P\cH_{Q_S}$ by the unit axiom. The Tomita relation
therefore gives $J_Ib\Omega_S=b^*\Omega_S$ in this subspace.

Set $\lambda=\langle\Omega_V,U_V(g)\Omega_V\rangle$. On the
$h_S$ copies of the vacuum module, the physical lift is $U_V(g)$ on
each copy. Thus $PuP=\lambda P$ and
$P(J_IuJ_I)P=\overline\lambda P$. Write $v=J_IuJ_I$. For an
orthonormal basis $(e_l)$ of $P\cH_{Q_S}$ the spaces
$\operatorname{span}\{e_l,ve_l\}$ are mutually orthogonal, and the
absolute overlap in each pair is $|\lambda|$. The rank-one projection
calculation in Proposition~\ref{prop:collar-obstruction} now gives
\[
 \|vPv^*-P\|=s_g,\qquad \|vPv^*-P\|_1=2h_Ss_g.
\]
The remainder $e^{-tH_S}-P$ is positive, of operator norm
$e^{-t\Delta_S}$ and trace norm $\Tr(e^{-tH_S})-h_S$.
Conjugation by $u$ preserves both norms, which proves
\eqref{eq:finite-boundary-cut-defect}. If the defect vanished at one
positive width, $v$ would commute with $e^{-tH_S}$ and hence with its
spectral projection $P$. This would imply $s_g=0$. The base vacuum is
separating for $\mathcal A_V(I)$, so this can hold only for scalar
$U_V(g)$.

For \eqref{eq:finite-boundary-norm-two}, let
$\eta_S:\cH_V\to\cH_{Q_S}$ be the isometric vacuum inclusion.
Its range is $\overline{\pi_S(\mathcal A_V(I))\Omega_S}$ for every
$I$. Geometric modular dilation for the standard $Q_S$ and for the
base vacuum gives
$\Delta_{S,I}^{it}\eta_S=\eta_S\Delta_{V,I}^{it}$.
The Tomita operators agree through $\eta_S$ on the base core
$\mathcal A_V(I)\Omega_V$. Taking closures and using the modular
intertwining at exponent $1/2$ in their polar decompositions yields
$J_I\eta_S=\eta_S J_{V,I}$. Hence on $\eta_S\cH_V$ the two right
actions in \eqref{eq:finite-boundary-norm-two} restrict to the base
vacuum right actions. Choose $K_0\Subset K$ with
$\overline{r_I K_0}\cap\overline{r_J K_0}=\varnothing$ as in the proof
of Proposition~\ref{prop:right-action-distance}. For any nontrivial
projection $p\in\mathcal A_V(K_0)$ the two reflected projections lie
in disjoint split base factors and their difference has norm $1$.
The unitary $a=2p-1$ thus attains norm $2$ already on
$\eta_S\cH_V$. The norm on $\cH_{Q_S}$ is bounded above by $2$, which
proves the claim.
\end{proof}

\begin{corollary}[Operator-norm separation of cut comparisons]
\label{cor:no-norm-small-cut-comparison}
Under the hypotheses of Proposition~\ref{prop:right-action-distance}, any unitary $T$ on $\cH_Q$ or on $\mathcal H_{00}$ intertwining the right actions on $\mathcal A_V(K)$,
\[
 T\rho_J(a)T^*=\rho_I(a),\qquad a\in\mathcal A_V(K),
\]
necessarily satisfies
\begin{equation}\label{eq:norm-small-cut-bound}
 \|T-\lambda 1\|\geq\sqrt2\qquad(\lambda\in\mathbb C,\ |\lambda|=1).
\end{equation}
In particular, a family intertwining the right actions of each unchanged $a\in\mathcal A_V(K)$ cannot be norm continuous at the identity comparison, although strong continuity---and trace-norm continuity after inserting a fixed positive-width collar, as established in Subsection~\ref{sec:thermal-trace-continuity}---remain completely compatible with \eqref{eq:norm-small-cut-bound}.
\end{corollary}

\begin{proof}
Let $p\in\mathcal A_V(K_0)$ be the projection from the proof of Proposition~\ref{prop:right-action-distance}, and choose a unit vector $\xi\in\Ran(p_I(1-p_J))\subset\mathcal H_{00}$. Then $\rho_I(p)\xi=\xi$ and $\rho_J(p)\xi=0$ (both on $\mathcal H_{00}$ and on $\cH_Q$). Because $T\rho_J(p)T^*=\rho_I(p)$, we have $\rho_J(p)T^*\xi=T^*\rho_I(p)\xi=T^*\xi$, so $T^*\xi\in\Ran\rho_J(p)$ is orthogonal to $\xi$. Consequently, for every scalar $|\lambda|=1$,
\[
 \|(T^*-\overline\lambda 1)\xi\|^2
 =\|T^*\xi\|^2+\|\overline\lambda\xi\|^2=2,
\]
which gives \eqref{eq:norm-small-cut-bound}. Choosing cuts $I\neq J$ arbitrarily close to $J$ while still containing $\overline K$ yields the operator-norm discontinuity statement.
\end{proof}

\subsubsection{Restriction along a proper inclusion}
\label{sec:isotony-obstruction}

A closely related modular obstruction rules out comparing two overlapping cuts simply by restricting both standard correspondences to their common subalgebra $L_I\cap L_J$ via the identity on the left.

\begin{proposition}[A proper inclusion cannot preserve both standard actions]
\label{prop:strict-inclusion-no-unitary}
Let $N\subsetneq M\subset\mathcal B(\mathcal H)$ be a proper inclusion of von Neumann algebras admitting a common cyclic and separating vector, with modular conjugations $J_N,J_M$ and standard right actions
\[
 \rho_N(a)=J_Na^*J_N,\qquad
 \rho_M(a)=J_Ma^*J_M\qquad(a\in N).
\]
Then there exists no unitary $T\in\mathcal B(\mathcal H)$ satisfying simultaneously
\begin{equation}\label{eq:isotony-impossible-identification}
 TaT^*=a
 \qquad\text{and}\qquad
 T\rho_M(a)T^*=\rho_N(a)
 \qquad(a\in N).
\end{equation}
Equivalently, the two-sided restriction of the standard $M$--$M$ correspondence to $N$ is never unitarily isomorphic to the standard $N$--$N$ correspondence via the identity on the left action.
\end{proposition}

\begin{proof}
The first condition in \eqref{eq:isotony-impossible-identification} places $T$ in $N'$, so conjugation by $T$ maps $N'$ onto $N'$ while preserving proper subalgebras. By Tomita's theorem and the double-commutant theorem for $N\subsetneq M$, however,
\[
 \rho_N(N)=J_NNJ_N=N',\qquad
 \rho_M(N)\subset J_MMJ_M=M'\subsetneq N'.
\]
Hence $T\rho_M(N)T^*\subset TM'T^*\subsetneq N'=\rho_N(N)$, contradicting the second condition in \eqref{eq:isotony-impossible-identification}.
\end{proof}

On the local diagonal sector $\mathcal H_{00}$, Proposition~\ref{prop:strict-inclusion-no-unitary} applies to every buffered interval inclusion $\overline K\subset I$ upon setting $N=\mathcal B_0(K)$ and $M=\mathcal B_0(I)$: the vacuum $\Omega_0$ is cyclic and separating for both algebras, and the inclusion is strict because any nonempty open subinterval $O\Subset I\setminus\overline K$ satisfies $\mathcal B_0(O)\subset M\cap N'$ by locality, whereas $N=M$ would force the noncommutative factor $\mathcal B_0(O)$ into $Z(N)=\mathbb C 1$.

We therefore compare the full seam algebras by a normal $*$-isomorphism $L_J\to L_I$. Subsection~\ref{sec:buffered-endpoint-flows} constructs such an isomorphism from a smooth circle diffeomorphism sending $J$ to $I$ while fixing $L_K$ pointwise on a smaller interval $K$.

\subsubsection{Standard transitions for specified seam isomorphisms}

Suppose accordingly that we are given a normal unital $*$-isomorphism of full linking seam algebras preserving the categorical projections:
\begin{equation}\label{eq:beta-data}
 \beta_{IJ}:L_J\longrightarrow L_I,
 \qquad \beta_{IJ}(P_i)=P_i\quad(i=0,1).
\end{equation}
Notice that $\beta_{IJ}$ is part of the prescribed transition datum; neither an inclusion nor the identity map on $L_I\cap L_J$ constitutes an isomorphism between $L_J$ and $L_I$. By functoriality of the standard form \cite[Appendix A, Remark A.6]{BDH}, there exists a unique unitary $T_{IJ}:\cH_Q\to\cH_Q$ satisfying
\begin{equation}\label{eq:standard-transition}
 T_{IJ}aT_{IJ}^*=\beta_{IJ}(a),\qquad
 T_{IJ}J_J=J_IT_{IJ},\qquad
 T_{IJ}\mathcal P_J=\mathcal P_I
 \qquad(a\in L_J).
\end{equation}
Combining \eqref{eq:standard-transition} with $R_i=J_IP_iJ_I$ shows that $T_{IJ}$ preserves every physical block $P_jR_i\cH_Q$; we write $T_{IJ}^{ij}$ for its restriction to $\mathcal H_{ij}$ and $\beta^i_{IJ}:P_iL_JP_i\to P_iL_IP_i$ for the restricted diagonal corner isomorphism.

Given a common lifted diffeomorphism $g$, define the transported target seam isomorphism by closing the commutative algebra square
\begin{equation}\label{eq:beta-target}
 \beta^g_{IJ}
 =\alpha_{g,I}\beta_{IJ}\alpha_{g,J}^{-1}:
 L_{gJ}\longrightarrow L_{gI},
\end{equation}
and denote by $T^g_{IJ}$ its canonical standard implementer (in concrete geometric applications, \eqref{eq:beta-target} is verified directly for the independently specified target transition).

\begin{theorem}[The corrected transition square]
\label{thm:standard-square}
The canonical source and target transition unitaries fit into the commutative square
\begin{equation}\label{eq:square}
 T^g_{IJ}=\mathsf W_{g,I}T_{IJ}\mathsf W_{g,J}^*.
\end{equation}
Each block restriction $T_{IJ}^{ij}$ intertwines both corner seam actions, transporting the left and right algebras by $\beta^j_{IJ}$ and $\beta^i_{IJ}$, respectively, and intertwines the fixed-cut Connes evaluation unitaries:
\begin{equation}\label{eq:fusion-transition}
 T_{IJ}^{ik}\Phi^J_{ijk}
 =\Phi^I_{ijk}
   \bigl(T_{IJ}^{jk}\boxtimes_{\beta^j_{IJ}}T_{IJ}^{ij}\bigr).
\end{equation}
These transition identities commute with all finite-arity fusion associators and unitors, and transporting \eqref{eq:fusion-transition} by $g$ via Theorem~\ref{cut-standard-theorem} commutes with the target transition identity for $(gI,gJ,\beta^g_{IJ})$.

Finally, whenever a collection of seam isomorphisms obeys the cocycle relations
\begin{equation}\label{eq:beta-cocycle}
 \beta_{IJ}\beta_{JK}=\beta_{IK},\qquad \beta_{II}=\id,
\end{equation}
their standard implementers obey the exact unitary cocycle relations $T_{IJ}T_{JK}=T_{IK}$ and $T_{II}=1$.
\end{theorem}

\begin{proof}
The composite unitary $\mathsf W_{g,I}T_{IJ}\mathsf W_{g,J}^*$ implements $\alpha_{g,I}\beta_{IJ}\alpha_{g,J}^{-1}=\beta^g_{IJ}$, maps $\mathcal P_{gJ}$ onto $\mathcal P_{gI}$, and intertwines $J_{gJ}$ with $J_{gI}$, so uniqueness of standard implementation proves \eqref{eq:square}; the exact cocycle statement under \eqref{eq:beta-cocycle} follows from the same uniqueness principle.

For $a\in P_iL_JP_i$, the relations \eqref{eq:standard-transition} give
\[
 T_{IJ}J_Ja^*J_JT_{IJ}^*
   =J_I\beta_{IJ}(a)^*J_I,
\]
establishing right-action covariance alongside left-action implementation, so that the relative tensor product $T_{IJ}^{jk}\boxtimes_{\beta^j_{IJ}}T_{IJ}^{ij}$ in \eqref{eq:fusion-transition} is well-defined over $\beta^j_{IJ}$. On each diagonal corner, $T_{IJ}^{jj}$ is the standard implementer of $\beta^j_{IJ}$, so for any $b\in P_kL_JP_j$ one has
\[
 T_{IJ}^{jk}T_b(T_{IJ}^{jj})^*=T_{\beta_{IJ}(b)}.
\]
Both sides of \eqref{eq:fusion-transition} therefore carry an elementary bounded-map vector $T_b\boxtimes_{P_jL_JP_j}\eta$ to $\beta_{IJ}(b)T_{IJ}^{ij}\eta$, and density of such vectors establishes \eqref{eq:fusion-transition} on the completed Connes product. Iterating along an $m$-fold chain yields $\beta_{IJ}(b_m)\cdots\beta_{IJ}(b_1)T_{IJ}\eta$ on the common bounded-map core, proving compatibility with all associators and unitors, while \eqref{eq:beta-target} and \eqref{eq:square} ensure compatibility of the source and target fusion squares under transport by $g$.
\end{proof}

Rewriting \eqref{eq:square} in terms of the transport quotient $Z_{IJ}(g)=\mathsf W_{g,I}\mathsf W_{g,J}^*$ of Proposition~\ref{prop:quotient-criterion} yields the exact factorization
\begin{equation}\label{eq:quotient-versus-transition}
 T^g_{IJ}
 =Z_{IJ}(g)\,
   \mathsf W_{g,J}T_{IJ}\mathsf W_{g,J}^*,
\end{equation}
making explicit how the conjugated source transition $\mathsf W_{g,J}T_{IJ}\mathsf W_{g,J}^*$ supplies precisely the missing right-action alignment that $Z_{IJ}(g)$ alone lacks.

\subsubsection{Uniqueness and the boundary-object phase freedom}

Once the seam isomorphism $\beta_{IJ}$ is fixed, both left and right corner actions are completely specified, and because each $L_I$ is a factor in which $P_0,P_1$ have full central support, any alternative family of two-sided corner intertwiners can differ from $T_{IJ}^{ij}$ only by scalar phases.

\begin{lemma}[Irreducibility of a full-corner correspondence]
\label{lem:corner-irreducibility}
If $L$ is a factor in standard form and $p,q\in L$ are nonzero projections, then
\[
 \End_{qLq\text{-}pLp}
             \bigl(qL^2(L)p\bigr)=\mathbb C 1.
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:cornerfusion}, the full-corner correspondence $qL^2(L)p$ is invertible with two-sided Connes inverse $pL^2(L)q$, since their relative products in the two orders are canonically $L^2(qLq)$ and $L^2(pLp)$. Relative tensoring on the left by $pL^2(L)q$ therefore defines an equivalence of correspondence categories identifying $\End_{qLq\text{-}pLp}(qL^2(L)p)$ with $\End_{pLp\text{-}pLp}(L^2(pLp))$. Any bimodule endomorphism of the standard correspondence $L^2(pLp)$ commutes with both the left and standard right actions of the factor $pLp$, hence lies in $pLp\cap(pLp)'=Z(pLp)=\mathbb C 1$.
\end{proof}

\begin{proposition}[Fusion-compatible normalization of transitions]
\label{prop:phase-classification}
Fix a seam isomorphism $\beta_{IJ}$ as in \eqref{eq:beta-data}, and suppose $S_{IJ}^{ij}:\mathcal H_{ij}\to\mathcal H_{ij}$ is a family of unitary bimodule intertwiners for the same corner isomorphisms $(\beta^j_{IJ},\beta^i_{IJ})$ as $T_{IJ}^{ij}$. Then there exist unique phases $\lambda_{ij}\in\mathrm{U}(1)$ such that
\begin{equation}\label{eq:phase-decomposition}
 S_{IJ}^{ij}=\lambda_{ij}T_{IJ}^{ij}.
\end{equation}
The family $\{S_{IJ}^{ij}\}$ satisfies all binary Connes-fusion naturality identities \eqref{eq:fusion-transition} if and only if
\begin{equation}\label{eq:phase-multiplication}
 \lambda_{jk}\lambda_{ij}=\lambda_{ik}
 \qquad\text{for all }i,j,k\in\{0,1\},
\end{equation}
or equivalently, if and only if there exist object phases $z_0,z_1\in\mathrm{U}(1)$ such that
\begin{equation}\label{eq:object-phases}
 \lambda_{ij}=z_j\overline{z_i}.
\end{equation}
The same classification holds for any finite set of full boundary corners, and under these equivalent conditions all unit and finite-arity associativity diagrams commute with $\{S_{IJ}^{ij}\}$ as well.

In particular, for the two $E_6$ boundary objects $\{0,1\}$, fusion compatibility fixes both diagonal transitions ($\lambda_{00}=\lambda_{11}=1$) and leaves at most a single relative phase $\lambda_{01}\in\mathrm{U}(1)$ on $\mathcal H_{01}$ (with $\lambda_{10}=\overline{\lambda_{01}}$ on $\mathcal H_{10}$), which is uniquely pinned down by matching any one nonzero matrix element on $\mathcal H_{01}$.
\end{proposition}

\begin{proof}
For each pair $(i,j)$, the unitary $(T_{IJ}^{ij})^*S_{IJ}^{ij}$ is a bimodule automorphism of the source corner correspondence $\mathcal H_{ij}$, so Lemma~\ref{lem:corner-irreducibility} yields \eqref{eq:phase-decomposition}. Because scalar multipliers factor multiplicatively out of relative tensor products of linear intertwiners, substituting \eqref{eq:phase-decomposition} into \eqref{eq:fusion-transition} and using unitarity of $\Phi^I_{ijk}$ onto its nonzero target corner shows that binary fusion naturality holds if and only if \eqref{eq:phase-multiplication} holds.

Fixing $0$ as a reference object, \eqref{eq:phase-multiplication} implies $\lambda_{ii}=1$ and $\lambda_{i0}=\lambda_{0i}^{-1}=\overline{\lambda_{0i}}$, so setting $z_0=1$ and $z_i=\lambda_{0i}$ gives $\lambda_{ij}=\lambda_{0j}\lambda_{i0}=z_j\overline{z_i}$. Conversely, any coboundary $\lambda_{ij}=z_j\overline{z_i}$ telescopes along arbitrary composable chains, ensuring binary naturality together with unit and multi-fold associativity compatibility; matching one nonzero matrix element of $S_{IJ}^{01}$ with $T_{IJ}^{01}$ then forces $\lambda_{01}=1$.
\end{proof}

Whereas choosing corner intertwiners block by block leaves this one-parameter object-phase gauge freedom, the natural positive cone $\mathcal P_I$ of the full linking algebra canonically selects the global normalization $T_{IJ}$ across all four corners simultaneously (independently of the Virasoro central lift and annular anomaly weights entering the geometric surface operators).

\subsubsection{Finite diagrams and the scope of descent}

\begin{corollary}[Naturality of the completed finite diagrams]
\label{cor:finite-diagram-naturality}
Consider a finite diagram $G$ whose local corner Connes subdiagrams are realized as bounded evaluation maps on completed relative tensor products, and assume that after performing these local evaluations, the remaining Hilbert-space contraction graph satisfies the trace-class vertex hypotheses of Section~\ref{sec:graph-sewing} (including all external components) with trace-class external amplitude controlled by positive-collar estimates, so that any cyclic contractions occur within this trace-class Hilbert-space graph rather than as partial traces across bare infinite-dimensional Connes unitaries.

Suppose that at every changed seam we prescribe an isomorphism $\beta_{IJ}$ as in \eqref{eq:beta-data} together with its standard implementer $T_{IJ}$, using the same seam isomorphism on both sides of each internal seam and transporting every Hilbert-space vertex and propagator edge by its endpoint transitions. Then the completed diagram amplitude is independent of the order in which standard-coordinate changes and contractions are performed, and transforms on external legs according to
\begin{equation}\label{eq:graph-covariance}
 \mathcal S'_G=T_{\mathrm{out}}\mathcal S_G T_{\mathrm{in}}^*,
\end{equation}
where $T_{\mathrm{out}}$ and $T_{\mathrm{in}}$ denote the completed Hilbert tensor products of the external leg transitions (with any external leg that is itself a completed relative tensor product carrying its induced Connes-product transition). Every Schatten bound and descendant-tail estimate is preserved when internal Hamiltonians and spectral cutoffs are transported alongside their Hilbert frames, and if the seam isomorphisms obey the cocycle \eqref{eq:beta-cocycle}, then the diagram identifications satisfy the corresponding exact transition cocycle.
\end{corollary}

\begin{proof}
At each local Connes seam, Theorem~\ref{thm:standard-square} supplies the evaluation naturality \eqref{eq:fusion-transition} directly on the completed relative tensor product, and composing trace-class vertex operators with bounded evaluation maps preserves their trace-class character. On the resulting trace-class Hilbert-space graph, each internal propagator edge $e$ from an output leg to an input leg transforms as $R'_e=T_{e,\mathrm{in}}R_eT_{e,\mathrm{out}}^*$, while each vertex transforms by tensoring output transitions on the left and adjoint input transitions on the right. At every finite energy cutoff, adjacent internal unitaries $T^*T=1$ cancel, and on closed cycles unitary invariance of the partial trace (switching from an orthonormal basis to its transported image) yields \eqref{eq:graph-covariance}. Passing to the limit via the absolute trace-norm convergence established in Section~\ref{sec:graph-sewing} extends \eqref{eq:graph-covariance} to the completed graph, including loops. Finally, unitary invariance preserves all Schatten norms and spectral-tail bounds once $H_e$ and $P_{e,N}$ are conjugated by their edge transitions, and the cocycle property under \eqref{eq:beta-cocycle} follows immediately from Theorem~\ref{thm:standard-square}.
\end{proof}

Corollary~\ref{cor:finite-diagram-naturality} reduces geometric cut covariance of completed sewing diagrams to supplying coherent seam isomorphisms $\beta_{IJ}:L_J\to L_I$ satisfying \eqref{eq:beta-data} and \eqref{eq:beta-cocycle}---a datum that neither the identity map on $L_I\cap L_J$ nor the bare transport quotient $Z_{IJ}(g)$ can furnish on its own. In Subsection~\ref{sec:buffered-endpoint-flows}, we construct such seam isomorphisms geometrically from smooth circle diffeomorphisms that carry $J$ onto $I$ while fixing a common buffered localization interval pointwise.

\subsection{Geometric changes of cut fixing a common localization interval}
\label{sec:buffered-endpoint-flows}

Although Proposition~\ref{prop:strict-inclusion-no-unitary} precludes restricting a full-cut correspondence to a smaller localization subalgebra $L_K$ via a unitary that fixes $L_K$ on both sides, two \emph{full} seam algebras $L_J$ and $L_I$ whose cuts both strictly contain $\overline K$ can be identified geometrically without disturbing operators localized in $K$. Strict containment leaves an open buffer outside $\overline K$ in which smooth circle diffeomorphisms can transport the cut endpoints while acting as the identity across a neighborhood of $\overline K$.

\subsubsection{A global family of endpoint identifications}

Fix proper intervals $K$ and $K_+$ on $S^1$ with $\overline K\subset K_+$, and let $\mathscr U$ denote the family of all proper intervals $I\subset S^1$ satisfying
\begin{equation}\label{eq:cut-family}
 \overline{K_+}\subset I.
\end{equation}
Fix an argument value at one anchor point of $K_+$ and extend it continuously along each $I\in\mathscr U$; this equips the family $\mathscr U$ with compatible argument markings. Identifying the open complementary arc $K_+'$ in its positive orientation with a bounded real interval $(a,b)$, every $I\in\mathscr U$ is uniquely parametrized by the endpoints of its complementary closed arc,
\[
 S^1\setminus I=[x_1(I),x_2(I)],\qquad
 a<x_1(I)<x_2(I)<b.
\]
Thus $\mathscr U$ identifies with the ordered configuration space of two points in $(a,b)$. Because the sole constraint on $I\in\mathscr U$ is that $S^1\setminus I$ lie inside $(a,b)$, no common proper outer interval containing all cuts in $\mathscr U$ is required; in particular, pairs $I,J\in\mathscr U$ covering the entire circle ($I\cup J=S^1$) are permitted. Fix a reference cut $I_*\in\mathscr U$ with complementary endpoints $a<x_1^*<x_2^*<b$.

To construct a smooth transitive family of endpoint identifications supported outside $K_+$, choose a real smooth vector field $f$ on $S^1$ that is strictly positive on $(a,b)$, vanishes identically outside $(a,b)$, and is flat at both endpoints; concretely, in the coordinate on $(a,b)$ one may set
\[
 f(x)=\exp\!\left(-\frac{1}{(x-a)(b-x)}\right)\partial_x
 \qquad(a<x<b),
\]
extended by zero to $S^1$. Because the travel-time integral of the reciprocal coefficient diverges at both $a$ and $b$, the complete flow $\phi^s$ of $f$ acts transitively on $(a,b)$. For each $I\in\mathscr U$ there is consequently a unique real parameter $s(I)$ such that
\[
 \phi^{s(I)}(x_1^*)=x_1(I).
\]
Set $c=x_1(I)$ and $z(I)=\phi^{s(I)}(x_2^*)>c$. For each $c\in(a,b)$, define a second smooth vector field on $S^1$ by
\[
 f_c(x)=
 \begin{cases}
 \exp\!\left(-\dfrac{1}{(x-c)(b-x)}\right)\partial_x,
       &c<x<b,\\[6pt]
 0,&\text{elsewhere}.
 \end{cases}
\]
By flatness at the endpoints, $(c,x)\mapsto f_c(x)$ is jointly smooth across $x=c$ and $x=b$, and its complete flow $\psi_c^t$ fixes $c$ while acting transitively on $(c,b)$. There is therefore a unique real parameter $t(I)$ satisfying $\psi_c^{t(I)}(z(I))=x_2(I)$. Writing $f_c^0$ for the positive scalar coefficient of $f_c$ on $(c,b)$, one has explicitly
\[
 t(I)=\int_{z(I)}^{x_2(I)}\frac{dx}{f_{x_1(I)}^0(x)},
\]
so both $s(I)$ and $t(I)$ depend smoothly on the endpoint pair $(x_1(I),x_2(I))$ over the configuration domain $a<x_1(I)<z(I),x_2(I)<b$.

The resulting circle diffeomorphisms
\begin{equation}\label{eq:endpoint-flow}
 h_I=\psi_{x_1(I)}^{t(I)}\phi^{s(I)},\qquad
 h_{I\leftarrow J}=h_Ih_J^{-1},
\end{equation}
restrict to the identity on $K_+$, satisfy $h_{I_*}=1$, carry $I_*$ onto $I$ and $J$ onto $I$ respectively, and obey the exact groupoid cocycle relation
\begin{equation}\label{eq:h-cocycle}
 h_{I\leftarrow J}h_{J\leftarrow H}=h_{I\leftarrow H}
 \qquad(I,J,H\in\mathscr U).
\end{equation}
Since both flows fix the chosen anchor in $K_+$, these diffeomorphisms preserve the argument markings throughout $\mathscr U$.

To lift \eqref{eq:endpoint-flow} to the Virasoro central extension without requiring $f$ and $f_{x_1(I)}$ to commute, we take the ordered product of the canonical exponential central lifts of the two one-parameter flows in $h_I$, and define the pair lift of $h_{I\leftarrow J}$ as the lift of $h_I$ multiplied by the inverse lift of $h_J$. By construction, these lifts compose according to the exact cocycle \eqref{eq:h-cocycle} inside the central extension, and smoothness of the underlying vector-field families guarantees smooth dependence on the cut endpoints. On the linking Hilbert space $\mathcal H_Q$, the associated represented thin-annulus unitaries are
\begin{equation}\label{eq:physical-transition}
 V_I=e^{it(I)T_Q(f_{x_1(I)})}e^{is(I)T_Q(f)},\qquad
 V_{I\leftarrow J}=V_IV_J^*=R_Q(A_{h_{I\leftarrow J}}),
\end{equation}
which preserve every physical boundary corner and satisfy the lifted composition law prior to introducing any standard form or relative Connes product.

\begin{lemma}[Geometric interval identifications fixing the localized data]
\label{lem:independent-transition}
For every $I,J\in\mathscr U$, the thin annulus $A_{h_{I\leftarrow J}}$ induces a normal $*$-isomorphism
\[
 \beta_{I\leftarrow J}=\Ad V_{I\leftarrow J}:
 L_J\longrightarrow L_I
\]
that acts as the identity on $L_K$. Moreover, for any lifted neutral bigon $C\in\Bigon_c(K)$, the annular commutation identity
\begin{equation}\label{eq:bigon-geometric-fix}
 A_{h_{I\leftarrow J}}C
 =CA_{h_{I\leftarrow J}}
\end{equation}
holds directly in the centrally extended annular semigroup; in particular, conjugating $C$ by $A_{h_{I\leftarrow J}}$ leaves the parametrized lifted bigon and its interior coordinates unchanged.
\end{lemma}

\begin{proof}
Diffeomorphism covariance of the reconstructed extension shows that $\beta_{I\leftarrow J}$ maps $L_J$ isomorphically onto $L_I$. Because all flows in \eqref{eq:endpoint-flow} are supported in $\overline{K_+'}\subset K'$ and fix an open neighborhood of $\overline K$, their physical implementers belong to the represented base algebra $\mathcal A_V(K')$. Relative locality gives $\mathcal A_V(K')\subset L_K'$---equivalently, each bounded charge operator generating $L_K$ intertwines the complementary base algebra $\mathcal A_V(K')$, and its $Q$-compression preserves this intertwining relation---so $\beta_{I\leftarrow J}$ fixes $L_K$ pointwise.

For the geometric bigon assertion, the proof of \cite[Lemma~7.1]{HTAnn} establishes elementwise commutation between $\Bigon_c(K)$ and $\Diff_c(K')$ inside the centrally extended annular semigroup equipped with their local lifts. Applying this semigroup commutation to the endpoint flows supported in $K'$ yields \eqref{eq:bigon-geometric-fix} at the geometric level before passing to represented operators.
\end{proof}

\subsubsection{Simultaneous transport of the two seam actions}

Passing from the physical thin-annulus unitaries \eqref{eq:physical-transition} to the canonical standard implementations of the seam isomorphisms $\beta_{I\leftarrow J}$, we set
\begin{equation}\label{eq:buffered-standard-transition}
 T_{I\leftarrow J}
 =\mathsf W_{h_{I\leftarrow J},J},\qquad
 \kappa_{I\leftarrow J}=T_{I\leftarrow J}V_{I\leftarrow J}^*\in L_I',
\end{equation}
so that $T_{I\leftarrow J}=\kappa_{I\leftarrow J}V_{I\leftarrow J}$ incorporates the commutant correction $\kappa_{I\leftarrow J}$ aligning the physical thin annulus with the target standard cone.

\begin{theorem}[Transport of both seam actions fixing a local region]
\label{thm:both-actions}
The standard transition unitaries \eqref{eq:buffered-standard-transition} preserve every physical boundary corner and satisfy
\begin{align}
 T_{I\leftarrow J}T_{J\leftarrow H}&=T_{I\leftarrow H},
 &T_{I\leftarrow I}&=1,\label{eq:T-cocycle}\\
 T_{I\leftarrow J}J_J&=J_IT_{I\leftarrow J},
 &T_{I\leftarrow J}\mathcal P_J&=\mathcal P_I.
 \label{eq:T-cone}
\end{align}
They implement $\beta_{I\leftarrow J}$ on the full left seam algebra $L_J$ together with its transported right seam action. On the common localized subalgebra $L_K$, they satisfy the sharper simultaneous relations
\begin{equation}\label{eq:common-both-actions}
 [T_{I\leftarrow J},a]=0,
 \qquad
 T_{I\leftarrow J}\rho_J(a)T_{I\leftarrow J}^*
 =\rho_I(a),\qquad a\in L_K,
\end{equation}
where $\rho_I(a)=J_Ia^*J_I$. Furthermore, for every $K$-localized neutral bigon $C\in\Bigon_c(K)$, both the physical and the standard cut transitions commute with its represented operator:
\begin{equation}\label{eq:bigon-both-fix}
 V_{I\leftarrow J}R_Q(C)=R_Q(C)V_{I\leftarrow J},\qquad
 T_{I\leftarrow J}R_Q(C)=R_Q(C)T_{I\leftarrow J},
\end{equation}
the second relation expressing the standard-form counterpart of the annular commutation identity \eqref{eq:bigon-geometric-fix}.
\end{theorem}

\begin{proof}
Applying standard-form uniqueness and Theorem~\ref{cut-standard-theorem} to the geometric cocycle \eqref{eq:h-cocycle} yields \eqref{eq:T-cocycle}, \eqref{eq:T-cone}, preservation of the physical corners, and full left and right seam covariance. Since $\beta_{I\leftarrow J}(a)=a$ for every $a\in L_K$ by Lemma~\ref{lem:independent-transition}, left covariance immediately gives $[T_{I\leftarrow J},a]=0$, while right covariance gives
\[
 T_{I\leftarrow J}J_Ja^*J_JT_{I\leftarrow J}^*
 =J_I\beta_{I\leftarrow J}(a)^*J_I=J_Ia^*J_I,
\]
establishing \eqref{eq:common-both-actions}. Finally, the first equality in \eqref{eq:bigon-both-fix} is the physical representation of \eqref{eq:bigon-geometric-fix}, and the second follows either from $R_Q(C)\in L_K$ via \eqref{eq:common-both-actions} or independently from the localized-bigon covariance of Corollary~\ref{cor:local-bigon-covariance}.
\end{proof}

\subsubsection{One common dense core for all full-cut Connes products}

For each $I\in\mathscr U$, write $B_j(I)=P_jL_IP_j$ and denote by
\[
 \mathcal F^I_{ijk}=\mathcal H_{jk}\boxtimes_{B_j(I)}\mathcal H_{ij}
\]
the completed Connes fusion product balanced over the full diagonal seam corner $B_j(I)$, equipped with its full-cut outer actions. For $b\in P_kL_KP_j$, let $T_b^I:L^2(B_j(I))\to\mathcal H_{jk}$ denote the bounded right-$B_j(I)$-module map defined by left multiplication by $b$ in the standard coordinates of cut $I$. Although the balancing algebra $B_j(I)$ varies with the full cut $I$, factoriality of the localized subalgebra $L_K$ implies that bounded-map vectors with labels drawn from $P_kL_KP_j$ already span a common dense core across the entire family $\mathscr U$.

\begin{lemma}[Density of common localized labels]
\label{lem:common-core}
For every $I\in\mathscr U$, the elementary vectors
\begin{equation}\label{eq:core-vectors}
 T_b^I\boxtimes\eta,
 \qquad b\in P_kL_KP_j,\quad\eta\in\mathcal H_{ij},
\end{equation}
span a dense linear subspace of $\mathcal F^I_{ijk}$.
\end{lemma}

\begin{proof}
Because the local linking algebra $L_K$ is a factor and the projection $P_j\in L_K$ is nonzero, $P_j$ has central support $1$ in $L_K$. Choose a family of partial isometries $v_\alpha\in P_kL_KP_j$ with pairwise orthogonal range projections such that $\sum_\alpha v_\alpha v_\alpha^*=P_k$ in the strong operator topology. For any $\xi\in\mathcal H_{ik}=P_kR_i\mathcal H_Q$, the relation $R_i\in L_K'$ ensures that $v_\alpha^*\xi\in P_jR_i\mathcal H_Q=\mathcal H_{ij}$, and therefore
\[
 \xi=\lim_F\sum_{\alpha\in F}v_\alpha(v_\alpha^*\xi),
\]
where $F$ runs over finite subsets of the index set. Under the full-cut fusion unitary $\Phi^I_{ijk}:\mathcal F^I_{ijk}\to\mathcal H_{ik}$, each vector \eqref{eq:core-vectors} maps to $b\eta$. The image of the linear span of \eqref{eq:core-vectors} under $\Phi^I_{ijk}$ is thus dense in $\mathcal H_{ik}$, whence \eqref{eq:core-vectors} has dense span in $\mathcal F^I_{ijk}$.
\end{proof}

Notice that Lemma~\ref{lem:common-core} retains the full cut corner $B_j(I)$ as the balancing algebra in $\mathcal F^I_{ijk}$; factoriality of $L_K$ simply guarantees that localized intertwiners $T_b^I$ with $b\in P_kL_KP_j$ suffice to generate the completed full-cut relative product.

\begin{theorem}[Geometric overlap naturality of local Connes evaluation]
\label{thm:common-core-naturality}
Let $T_{I\leftarrow J}^{ij}$ denote the corner restrictions of \eqref{eq:buffered-standard-transition}, and let $\beta^j_{I\leftarrow J}:B_j(J)\to B_j(I)$ be the induced isomorphism of full balancing corners. Then the relative tensor product of corner transitions is well defined and intertwines the fixed-cut Connes evaluations:
\begin{equation}\label{eq:full-fusion-naturality}
 T_{I\leftarrow J}^{ik}\Phi^J_{ijk}
 =\Phi^I_{ijk}
 \bigl(T_{I\leftarrow J}^{jk}
       \boxtimes_{\beta^j_{I\leftarrow J}}
       T_{I\leftarrow J}^{ij}\bigr).
\end{equation}
On the common localized core of Lemma~\ref{lem:common-core}, this relative transition takes the explicit form
\begin{equation}\label{eq:fixed-label-evaluation}
 \bigl(T_{I\leftarrow J}^{jk}
       \boxtimes_{\beta^j_{I\leftarrow J}}
       T_{I\leftarrow J}^{ij}\bigr)
 (T_b^J\boxtimes\eta)
 =T_b^I\boxtimes T_{I\leftarrow J}^{ij}\eta,
 \qquad b\in P_kL_KP_j,
\end{equation}
leaving the localized operator label $b$ unchanged. Moreover, these transitions commute with all finite Connes associators and unitors and satisfy the strict cocycle identities \eqref{eq:T-cocycle} on every finite fusion chain.
\end{theorem}

\begin{proof}
Theorem~\ref{thm:both-actions} furnishes the simultaneous left- and right-action intertwiners needed to form the relative tensor product $T_{I\leftarrow J}^{jk}\boxtimes_{\beta^j_{I\leftarrow J}}T_{I\leftarrow J}^{ij}$. In the bounded-map realization of Connes fusion, transporting the first factor sends $T_b^J$ to
\[
 T_{I\leftarrow J}^{jk}T_b^J
 (T_{I\leftarrow J}^{jj})^*=T_{\beta_{I\leftarrow J}(b)}^I=T_b^I
\]
whenever $b\in P_kL_KP_j$, which establishes \eqref{eq:fixed-label-evaluation}. Applying $\Phi^I_{ijk}$ and $\Phi^J_{ijk}$ to \eqref{eq:fixed-label-evaluation}, both sides of \eqref{eq:full-fusion-naturality} evaluate on the vector $T_b^J\boxtimes\eta$ to
\[
 b\,T_{I\leftarrow J}^{ij}\eta
 =T_{I\leftarrow J}^{ik}(b\eta),
\]
using $[T_{I\leftarrow J},b]=0$ from \eqref{eq:common-both-actions}. Since these core vectors span a dense subspace of $\mathcal F^J_{ijk}$ by Lemma~\ref{lem:common-core}, boundedness yields \eqref{eq:full-fusion-naturality} on the entire completed space. On any finite fusion chain labeled by localized operators $b_m,\dots,b_1$ in $L_K$, evaluation reduces to the ordered operator product $b_m\cdots b_1 T_{I\leftarrow J}\eta$; bounded associativity together with \eqref{eq:T-cocycle} then implies all stated finite coherence relations.
\end{proof}

The localized labels $b\in P_kL_KP_j$ in \eqref{eq:fixed-label-evaluation} encompass represented neutral bigons, bounded localized charged words, and the regularized point-like and smeared fields shown previously to affiliate with $L_K$. For neutral bigons the underlying annular geometry is fixed by Lemma~\ref{lem:independent-transition}, while for charged local labels the bounded-core formula \eqref{eq:fixed-label-evaluation} preserves all algebraic relations established inside $L_K$; the geometric recognition of multi-boundary charged surface operators will be carried out separately in Sections~\ref{sec:ambient-coset-trinions}--\ref{sec:genus-zero-sewing}.

\subsubsection{Comparing the completed Hilbert spaces of cut fusion}
\label{sec:fusion-presentations}

When two argument-marked cuts $I$ and $J$ admit a common buffered localization interval $K\Subset I\cap J$, the common localized core of Lemma~\ref{lem:common-core} also induces a direct Hilbert-space unitary between the completed relative tensor products without choosing any endpoint diffeomorphism. Fix boundary labels $i,j,k\in\{0,1\}$, and for an argument-marked cut $\widetilde I$ with underlying interval $I$ write
\[
 \mathcal F_I^{ijk}
 =\mathcal H_{jk}\boxtimes_{\mathcal B_j(\widetilde I)}
                    \mathcal H_{ij},
\]
where $\mathcal B_j(\widetilde I)$ is the diagonal seam corner $B_j(I)=P_jL_IP_j$ realized on $\mathcal H_{jj}$. For $b\in P_kL_KP_j$, let $T_b^I$ and $T_b^J$ denote the corresponding bounded-map labels in the two cuts. Although the intermediate module structures on $\mathcal H_{jk}$ and $\mathcal H_{ij}$ depend on the full cuts $I$ and $J$, the Connes Gram inner product of two localized core vectors depends only on the physical product $b^*c\in P_jL_KP_j$, which acts identically in both cuts. We first construct the resulting Gram comparison unitary $\Gamma_{I\leftarrow J}^{ijk}$ and then determine its exact relationship to the geometric seam transition of Theorem~\ref{thm:common-core-naturality}.

\begin{proposition}[Comparison from the common Gram form]
\label{prop:hilbert-comparison}
Suppose $I$ and $J$ are compatible argument-marked cuts admitting a nonempty buffered interval $K\Subset I\cap J$. The assignment
\begin{equation}\label{eq:common-label-Gamma}
 \Gamma_{I\leftarrow J}^{ijk}
       (T_b^J\boxtimes\eta)
   =T_b^I\boxtimes\eta,
 \qquad b\in P_kL_KP_j,\quad\eta\in\mathcal H_{ij},
\end{equation}
extends by linearity and continuity to a unitary $\Gamma_{I\leftarrow J}^{ijk}:\mathcal F_J^{ijk}\to\mathcal F_I^{ijk}$ that is independent of the choice of $K$; in fact, \eqref{eq:common-label-Gamma} holds for every $b\in P_k(L_I\cap L_J)P_j$, and the fixed-cut evaluation unitaries satisfy
\begin{equation}\label{eq:Phi-Gamma}
 \Phi^I_{ijk}\Gamma_{I\leftarrow J}^{ijk}=\Phi^J_{ijk}.
\end{equation}
Moreover, $\Gamma_{I\leftarrow J}^{ijk}$ intertwines the outer actions of the common \emph{physical} observable algebras
\begin{equation}\label{eq:physical-outer-algebras}
 P_k(L_I\cap L_J)P_k,
 \qquad R_i(L_I'\cap L_J')R_i,
\end{equation}
acting on the first and second fusion factors respectively. Along any chain of pairwise overlapping, compatibly argument-marked cuts on these fixed physical corner spaces, the composite of the unitaries $\Gamma$ depends only on the two endpoint cuts; in particular, whenever all three pairwise comparisons are defined,
\begin{equation}\label{eq:Gamma-cocycle}
 \Gamma_{I\leftarrow J}^{ijk}\Gamma_{J\leftarrow D}^{ijk}
   =\Gamma_{I\leftarrow D}^{ijk}.
\end{equation}
\end{proposition}

\begin{proof}
For finite linear combinations of common localized labels $b_\mu,c_\nu\in P_kL_KP_j$, the Connes Gram inner product in cut $I$ evaluates to
\[
 \left\langle\sum_\mu T_{b_\mu}^I\boxtimes\eta_\mu,
                \sum_\nu T_{c_\nu}^I\boxtimes\zeta_\nu\right\rangle
 =\sum_{\mu,\nu}
     \langle\eta_\mu,b_\mu^*c_\nu\zeta_\nu\rangle,
\]
and the identical expression holds in cut $J$. The correspondence \eqref{eq:common-label-Gamma} therefore preserves null subspaces and inner products prior to completion.

To verify surjectivity onto the full-cut completions, recall from the proof of Lemma~\ref{lem:common-core} that full central support of $P_j$ in the factor $L_K$ provides partial isometries $v_\alpha\in P_kL_KP_j$ with pairwise orthogonal ranges satisfying $\sum_\alpha v_\alpha v_\alpha^*=P_k$ strongly. Given an arbitrary full-cut element $b\in P_kL_IP_j$, set
\[
 b_F=\sum_{\alpha\in F}v_\alpha(v_\alpha^*b)
\]
for finite index sets $F$. Then $b_F\to b$ strongly with uniform norm bound, and balancing over $\mathcal B_j(\widetilde I)$ gives
\begin{equation}\label{eq:local-label-expansion}
 T_{b_F}^I\boxtimes\eta
   =\sum_{\alpha\in F}T_{v_\alpha}^I
                      \boxtimes(v_\alpha^*b)\eta.
\end{equation}
By the Gram formula, $\|T_{b_F}^I\boxtimes\eta - T_b^I\boxtimes\eta\|^2 = \|(b_F-b)\eta\|^2\to 0$. Since every bounded right-module map for the full corner has the form $T_b^I$ by Lemma~\ref{lem:cornerfusion}, the localized core is dense in $\mathcal F_I^{ijk}$ and, by the same argument, in $\mathcal F_J^{ijk}$. Thus \eqref{eq:common-label-Gamma} extends to a unitary $\Gamma_{I\leftarrow J}^{ijk}$.

Now let $b\in P_k(L_I\cap L_J)P_j$. Then each coefficient $v_\alpha^*b$ in \eqref{eq:local-label-expansion} lies in $P_j(L_I\cap L_J)P_j$ and acts on $\eta\in\mathcal H_{ij}$ by the same physical operator in both balancing structures. Applying \eqref{eq:common-label-Gamma} termwise to the right-hand side of \eqref{eq:local-label-expansion} and passing to the limit in $F$ extends \eqref{eq:common-label-Gamma} to all $b\in P_k(L_I\cap L_J)P_j$. In particular, any second buffered subinterval $\widetilde K\Subset I\cap J$ has $L_{\widetilde K}\subset L_I\cap L_J$, so its dense localized core satisfies the same formula, proving independence of $K$ directly from the Gram form.

On common-core vectors, both sides of \eqref{eq:Phi-Gamma} evaluate to $b\eta$, whence density gives \eqref{eq:Phi-Gamma}. For a common left observable $a\in P_k(L_I\cap L_J)P_k$, left action maps $T_b$ to $T_{ab}$ in both cuts, which $\Gamma_{I\leftarrow J}^{ijk}$ intertwines by the extended formula \eqref{eq:common-label-Gamma}. Likewise, any common physical right observable $d\in R_i(L_I'\cap L_J')R_i$ commutes with both left balancing algebras and acts on the second factor via $\eta\mapsto d\eta$, which \eqref{eq:common-label-Gamma} evidently intertwines. Finally, \eqref{eq:Phi-Gamma} yields
\[
 \Gamma_{I\leftarrow J}^{ijk}
       =(\Phi^I_{ijk})^*\Phi^J_{ijk},
\]
so intermediate evaluation factors cancel along any overlap chain, establishing \eqref{eq:Gamma-cocycle} as well as path independence between endpoints that share no single common localization interval.
\end{proof}

Observe the precise scope of the right-hand observable algebra in \eqref{eq:physical-outer-algebras}: $R_i(L_I'\cap L_J')R_i$ consists of physical operators belonging simultaneously to both commutants, rather than identifying the two cut-dependent modular reflections $\rho_I(a)$ and $\rho_J(a)$ of a given abstract element $a\in L_I\cap L_J$. Consequently, Proposition~\ref{prop:hilbert-comparison} is in complete harmony with the maximal operator-norm separation $\|\rho_I(a)-\rho_J(a)\|=2$ established in Proposition~\ref{prop:right-action-distance}.

\begin{proposition}[Comparison with a geometric change of cut]
\label{prop:geometric-compensation}
Let $T=T_{I\leftarrow J}$ be a buffered standard transition constructed as in Section~\ref{sec:buffered-endpoint-flows} so as to fix $L_K$ pointwise, and let
\[
 \mathcal T_{I\leftarrow J}^{ijk}
   =T^{jk}\boxtimes_{\beta^j_{I\leftarrow J}}T^{ij}:
      \mathcal F_J^{ijk}\longrightarrow\mathcal F_I^{ijk}
\]
be its induced relative-product unitary. Then the localized-core assignment
\begin{equation}\label{eq:compensator-core}
 C_I^{ijk}(T^*)\bigl(T_b^I\boxtimes\eta\bigr)
    =T_b^I\boxtimes(T^{ij})^*\eta,
 \qquad b\in P_kL_KP_j,\quad\eta\in\mathcal H_{ij},
\end{equation}
extends to a unitary operator $C_I^{ijk}(T^*)$ on $\mathcal F_I^{ijk}$ satisfying
\begin{align}
 C_I^{ijk}(T^*)
   &=(\Phi^I_{ijk})^*(T^{ik})^*\Phi^I_{ijk},
       \label{eq:compensator-evaluation}\\
 \Gamma_{I\leftarrow J}^{ijk}
   &=C_I^{ijk}(T^*)\,\mathcal T_{I\leftarrow J}^{ijk}.
       \label{eq:Gamma-geometric-factorization}
\end{align}
\end{proposition}

\begin{proof}
By Theorem~\ref{thm:both-actions}, $T$ commutes elementwise with $L_K$ and preserves every physical block. For any localized labels $b,c\in P_kL_KP_j$, the product $b^*c\in P_jL_KP_j$ therefore commutes with $T^{ij}$, so replacing $\eta$ and $\zeta$ by $(T^{ij})^*\eta$ and $(T^{ij})^*\zeta$ leaves the Gram inner product $\langle\eta,b^*c\zeta\rangle$ invariant. Hence \eqref{eq:compensator-core} defines a surjective isometry of the dense localized core onto itself and extends to a unitary on $\mathcal F_I^{ijk}$. Moreover, $[T,b]=0$ gives
\[
 b(T^{ij})^*\eta=(T^{ik})^*b\eta,
\]
which yields \eqref{eq:compensator-evaluation} upon applying $\Phi^I_{ijk}$. Finally, since $\beta_{I\leftarrow J}(b)=b$ for $b\in P_kL_KP_j$, the explicit formula \eqref{eq:fixed-label-evaluation} gives
\[
 \mathcal T_{I\leftarrow J}^{ijk}
       (T_b^J\boxtimes\eta)
       =T_b^I\boxtimes T^{ij}\eta,
\]
so applying $C_I^{ijk}(T^*)$ cancels $T^{ij}$ on the second factor and recovers the defining rule \eqref{eq:common-label-Gamma} on the dense core, proving \eqref{eq:Gamma-geometric-factorization}.
\end{proof}

Notice why the compensator $C_I^{ijk}(T^*)$ is extended from the localized core via the Gram form rather than written directly as a relative product $1\boxtimes_{\mathcal B_j(\widetilde I)}(T^{ij})^*$ over the full seam corner: $(T^{ij})^*$ commutes with the localized subalgebra $P_jL_KP_j$, whereas forming $1\boxtimes_{\mathcal B_j(\widetilde I)}(T^{ij})^*$ over $\mathcal B_j(\widetilde I)$ would require $(T^{ij})^*$ to fix rather than transport the full left balancing action of $\mathcal B_j(\widetilde I)$. Equation~\eqref{eq:Gamma-geometric-factorization} thus expresses a sharp structural division of labor between the two completed-space unitaries. On the one hand, $\Gamma_{I\leftarrow J}^{ijk}$ canonically identifies matrix coefficients of common physical observables across the two full-corner fusion presentations without reference to any diffeomorphism flow. On the other hand, $\mathcal T_{I\leftarrow J}^{ijk}$ simultaneously transports both full seam actions and implements the chosen geometric transition, retaining the Virasoro central lift and marked-stabilizer data required to compare multi-boundary surface operators at their seams. Throughout both constructions, all cuts stay within the unpunctured boundary (never sweeping across charged insertions) and retain their full argument markings: a closed overlap loop returning to the identical argument-marked cut composes to the identity, whereas a $2\pi$ shift of argument marking produces a distinct marked cut in the universal cover.

\subsubsection{Dependence on the chosen endpoint identifications}

Suppose $\widetilde h_I:I_*\to I$ is a second smooth family of lifted diffeomorphisms on $\mathscr U$, likewise equal to the identity on a neighborhood of $\overline K$, with associated standard transitions $\widetilde T_{I\leftarrow J}$. Their discrepancy at each cut $I\in\mathscr U$ is measured by the lifted interval stabilizer and its canonical standard implementation,
\[
 d_I=\widetilde h_Ih_I^{-1}:I\longrightarrow I,\qquad
 S_I=\mathsf W_{d_I,I},
\]
so that $S_I$ is the standard-form counterpart of the thin-annulus stabilizer $A_{d_I}$. Standard-form functoriality immediately yields the exact conjugation law
\begin{equation}\label{eq:choice-comparison}
 \widetilde T_{I\leftarrow J}
 =S_IT_{I\leftarrow J}S_J^*,
\end{equation}
and because $d_I$ fixes $K$ pointwise, Theorem~\ref{thm:both-actions} gives
\begin{equation}\label{eq:choice-bimodule}
 [S_I,a]=[S_I,\rho_I(a)]=0,
 \qquad a\in L_K.
\end{equation}
The same stabilizer conjugation passes to completed Connes fusion diagrams, transporting the full seam algebras by the stabilizer automorphisms while fixing $L_K$ on both sides, and any third choice of endpoint family composes by the groupoid law. The buffered transitions over $\mathscr U$ thus form a coherent local system canonical up to the explicit geometric action of marked-interval stabilizers (which act nontrivially on the full seam algebra $L_I$ even though they commute with $L_K$ and $\rho_I(L_K)$).

This local system is equally compatible with transport under an ambient lifted circle diffeomorphism $g$. Taking the target reference cut $gI_*$ and the conjugated lifted endpoint maps $gh_Ig^{-1}$ produces target transitions $gh_{I\leftarrow J}g^{-1}$ whose seam isomorphisms are $\alpha_{g,I}\beta_{I\leftarrow J}\alpha_{g,J}^{-1}$. By Theorem~\ref{thm:standard-square}, the source and target standard unitaries therefore fit directly into the corrected naturality square \eqref{eq:square}---explicitly retaining the source transition $T_{I\leftarrow J}$ rather than collapsing to the bare frame quotient $\mathsf W_{g,I}\mathsf W_{g,J}^*$, which compares transports from two distinct source standard forms---while choosing an independent endpoint family on the target chart simply conjugates the target leg of \eqref{eq:square} by \eqref{eq:choice-comparison}.

Because $I\mapsto h_I$ is smooth and the reference cut $I_*$ is fixed, Proposition~\ref{cut-cone-formula} implies strong continuity of $T_I=\mathsf W_{h_I,I_*}$ and hence of $T_{I\leftarrow J}=T_IT_J^*$. Conjugating any independently established Schatten-$S_p$ sewing diagram ($1\leq p<\infty$) at its external boundaries by these unitaries therefore preserves its $S_p$ norm and remainder bounds while depending continuously on the cut endpoints in $S_p$; geometrically, this attaches thin endpoint annuli carrying the standard-form corrections of Proposition~\ref{prop:external-sewing} and transports internal energy projections together with their Hilbert frames.

Finally, observe that any finite collection of argument-marked cuts $I_1,\dots,I_m$ satisfying $\overline K\subset\bigcap_{r=1}^m I_r$ admits an intermediate buffer interval $K_+$ with $\overline K\subset K_+\Subset\bigcap_{r=1}^m I_r$, so a single chart $\mathscr U$ governs all pairwise transitions among $I_1,\dots,I_m$. After establishing quantitative trace-norm continuity in the presence of positive thermal collars in Section~\ref{sec:thermal-trace-continuity}, we glue these buffered local systems across arbitrary localization atlases in Section~\ref{sec:localization-atlas-descent}---retaining the marked-stabilizer actions that enter the global surface-decomposition comparison of Theorem~\ref{thm:all-decompositions}.

\subsection{Continuity of cut comparisons with positive collars}
\label{sec:thermal-trace-continuity}

By Proposition~\ref{prop:right-action-distance} and Corollary~\ref{cor:no-norm-small-cut-comparison}, the right seam actions $\rho_I$ and $\rho_J$ of any two distinct cuts $I\neq J$ are separated by operator-norm distance $2$ on the unit ball of a buffered local subalgebra $\mathcal A_V(K)$, ruling out norm convergence to the identity for comparisons that intertwine the right actions of each unchanged $a\in\mathcal A_V(K)$. In geometric sewing, however, adjacent building blocks are joined across positive-width annular collars whose Hamiltonian damping factors $E_t=e^{-tH/2}$ ($t>0$) belong to the Hilbert--Schmidt class. Sandwiching $\rho_I(a)-\rho_J(a)$ between such thermal collars compresses the comparison onto finite-energy subspaces up to an exponentially damped tail, converting strong continuity of the modular conjugations $J_I$ into a trace-norm bound uniform over the entire unit ball of $L_I\cap L_J$ and yielding $S_1$-continuity of sewn amplitudes under deformations of the cuts.

\subsubsection{A uniform estimate for the collared right actions}

All modular conjugations $J_I$ act on the common linking Hilbert space $\mathcal H_Q$, so for any pair of cuts $I,J$ their product
\begin{equation}\label{eq:thermal-relative-J}
 \mathcal V_{IJ}=J_IJ_J
\end{equation}
is a linear unitary on $\mathcal H_Q$ that intertwines the two right actions on every common operator $a\in L_I\cap L_J$:
\begin{equation}\label{eq:thermal-right-conjugation}
 \rho_I(a)=\mathcal V_{IJ}\rho_J(a)\mathcal V_{IJ}^*.
\end{equation}
Unlike the buffered standard transition $T_{I\leftarrow J}$ of Section~\ref{sec:buffered-endpoint-flows}, which simultaneously transports both seam actions, $\mathcal V_{IJ}$ need not commute with the common left algebra $L_I\cap L_J$; its role here is purely analytical, isolating the cut dependence of $\rho_I$ inside a strongly continuous family of linear unitaries.

Let $H\geq 0$ denote the unshifted rotation Hamiltonian, and assume that its thermal partition function satisfies
\[
 \mathcal Z(t)=\Tr(e^{-tH})<\infty\qquad(t>0),
\]
a condition verified on the full linking space $\mathcal H_Q$ and on every physical corner $\mathcal H_{ij}$ in our finite affine extension. Set $E_t=e^{-tH/2}$ and write $P_N=\mathbf 1_{[0,N]}(H)$ for the finite-rank total-energy spectral projection (an absolute cutoff on $H$, distinct from the sectorwise conformal-descendant cutoffs used in VOA sewing series).

\begin{theorem}[Uniform thermal comparison of the right actions]
\label{thm:uniform-thermal-overlap}
Let $N_0\subset L_I\cap L_J$ be a common von Neumann subalgebra, and define
\[
 d_t(I,J;N_0)=
 \sup_{a\in N_0,\,\|a\|\leq 1}
 \|E_t(\rho_I(a)-\rho_J(a))E_t\|_1.
\]
For every $t>0$,
\begin{equation}\label{eq:uniform-thermal-bound}
 d_t(I,J;N_0)
 \leq 2\sqrt{\mathcal Z(t)}\,
       \|(\mathcal V_{IJ}^*-1)E_t\|_2.
\end{equation}
More explicitly, setting $\delta_N(I,J)=\|(\mathcal V_{IJ}^*-1)P_N\|$, one has for every $N>0$ the finite-energy tail estimate
\begin{equation}\label{eq:thermal-energy-tail}
 d_t(I,J;N_0)
 \leq 2\mathcal Z(t)\delta_N(I,J)
 +4e^{-tN/4}\sqrt{\mathcal Z(t)\mathcal Z(t/2)}.
\end{equation}
Consequently, as $I$ and $J$ vary within any compact subfamily of cuts sharing a common localization interval, $d_t(I,J;N_0)\to 0$ uniformly as $I$ and $J$ approach one another, uniformly over all collar widths $t\geq t_0>0$.
\end{theorem}

\begin{proof}
Abbreviate $V=\mathcal V_{IJ}$, $E=E_t$, and $b=\rho_J(a)$, so that $\|b\|\leq\|a\|\leq 1$. By \eqref{eq:thermal-right-conjugation},
\[
 E(VbV^*-b)E=E(V-1)bV^*E+Eb(V^*-1)E.
\]
Applying the H\"older--Schatten inequality $\|AB\|_1\leq\|A\|_2\|B\|_2$ together with $\|E\|_2=\sqrt{\mathcal Z(t)}$ and unitary invariance $\|E(V-1)\|_2=\|(V^*-1)E\|_2$ gives
\[
 \|E(VbV^*-b)E\|_1
 \leq 2\|E\|_2\|(V^*-1)E\|_2,
\]
whose right-hand side is independent of $a$, proving \eqref{eq:uniform-thermal-bound}. Splitting $E_t=P_NE_t+(1-P_N)E_t$ then yields
\begin{align*}
 \|(V^*-1)E_t\|_2
 &\leq\delta_N(I,J)\|P_NE_t\|_2
       +2\|(1-P_N)E_t\|_2\\
 &\leq\delta_N(I,J)\sqrt{\mathcal Z(t)}
       +2e^{-tN/4}\sqrt{\mathcal Z(t/2)},
\end{align*}
where the tail bound uses $e^{-t\lambda}\leq e^{-tN/2}e^{-t\lambda/2}$ for spectral values $\lambda>N$. Substituting this estimate into \eqref{eq:uniform-thermal-bound} proves \eqref{eq:thermal-energy-tail}.

To verify strong continuity of $I\mapsto J_I$---including on the nonlocal linking algebra $L_I$, without invoking geometric modular reflection for the full extension---it suffices to use vacuum-preserving M\"obius covariance. Locally in the endpoint coordinates of $I$, choose a continuous family of lifted M\"obius transformations $m_I$ carrying a fixed reference interval to $I$. Because $U_Q(m_I)\Omega_Q=\Omega_Q$, Tomita--Takesaki covariance gives
\[
 J_I=U_Q(m_I)J_*U_Q(m_I)^*,
\]
where $J_*$ is the modular conjugation of the reference cut. Thus $I\mapsto J_I$ is strongly continuous as an antiunitary family, and $(I,J)\mapsto\mathcal V_{IJ}=J_IJ_J$ is strongly continuous as a family of linear unitaries. On the finite-dimensional range of $P_N$, strong continuity implies operator-norm convergence $\delta_N(I,J)\to 0$ near the diagonal $I=J$, uniformly on any compact subfamily of endpoints. Choosing $N$ large enough to make the second term of \eqref{eq:thermal-energy-tail} small at $t=t_0$, and then taking $I$ and $J$ sufficiently close to control the first term, monotonicity of $t\mapsto\mathcal Z(t)$ yields uniform convergence for all $t\geq t_0$.
\end{proof}

More generally, replacing $E_t$ on the two sides by any fixed Hilbert--Schmidt operators $A$ and $B$, the same algebraic decomposition yields
\begin{equation}\label{eq:asymmetric-collar-bound}
 \sup_{a\in N_0,\,\|a\|\leq 1}
 \|A(\rho_I(a)-\rho_J(a))B\|_1
 \leq\|A(V-1)\|_2\|B\|_2
       +\|A\|_2\|(V^*-1)B\|_2,
\end{equation}
with $V=\mathcal V_{IJ}$. This covers unequal positive collars flanking the right-action difference (for fixed $A$ and $B$, without arbitrary uncollared left operators inserted between $A$ and $\rho_I(a)-\rho_J(a)$). Conversely, our next corollary shows that the positive lower bound $t\geq t_0>0$ on the collar width in Theorem~\ref{thm:uniform-thermal-overlap} is sharp.

\begin{corollary}[The positive-width hypothesis is essential]
\label{cor:no-uniform-zero-width}
In the boundary model, fix any two distinct cuts $I\neq J$ and a nonempty buffered subinterval $K\Subset I\cap J$. Then
\begin{equation}\label{eq:thermal-small-width-obstruction}
 \liminf_{t\downarrow 0}d_t(I,J;\mathcal A_V(K))\geq 2.
\end{equation}
In particular, the convergence $d_t(I,J;\mathcal A_V(K))\to 0$ as $I\to J$ in Theorem~\ref{thm:uniform-thermal-overlap} cannot be uniform over $t\in(0,t_1]$ for any $t_1>0$.
\end{corollary}

\begin{proof}
Select the self-adjoint unitary $a\in\mathcal A_V(K)$ constructed in Proposition~\ref{prop:right-action-distance} and set $D=\rho_I(a)-\rho_J(a)$, so that $\|D\|=2$. Since $E_t\to 1$ strongly as $t\downarrow 0$, one has $E_tDE_t\to D$ strongly. Strong lower semicontinuity of the operator norm combined with $\|E_tDE_t\|\leq\|E_tDE_t\|_1\leq d_t(I,J;\mathcal A_V(K))$ yields \eqref{eq:thermal-small-width-obstruction}. Every distinct pair $I\neq J$ therefore satisfies $\sup_{0<t\leq t_1}d_t(I,J;\mathcal A_V(K))\geq 2$, whereas $d_t(I,I;\mathcal A_V(K))=0$.
\end{proof}

\subsubsection{Trace-norm continuity under geometric changes of cut}

An analogous finite-energy splitting quantifies the trace-norm continuity of heat operators conjugated by the buffered geometric transitions of Section~\ref{sec:buffered-endpoint-flows}. Setting $T_I=T_{I\leftarrow I_*}$ for $I\in\mathscr U$ and $\varepsilon_N(I,J)=\|(T_I-T_J)P_N\|$, strong continuity of $I\mapsto T_I$ together with finite rank of $P_N$ implies $\varepsilon_N(I,J)\to 0$ as $I$ and $J$ approach one another. For every $t>0$ and $N>0$, one has the effective trace-norm bound
\begin{equation}\label{eq:atlas-heat-continuity}
 \begin{split}
 &\|T_Ie^{-tH}T_I^*-T_Je^{-tH}T_J^*\|_1\\
 &\qquad\leq
 2\mathcal Z(t)\varepsilon_N(I,J)
 +4e^{-tN/2}\mathcal Z(t/2).
 \end{split}
\end{equation}
Indeed, telescoping $T_Ie^{-tH}T_I^*-T_Je^{-tH}T_J^*=(T_I-T_J)e^{-tH}T_I^*+T_Je^{-tH}(T_I^*-T_J^*)$ bounds the left-hand side by $2\|(T_I-T_J)e^{-tH}\|_1$, and splitting at $P_N$ bounds this quantity by
\[
 2\varepsilon_N(I,J)\mathcal Z(t)
 +4\Tr\bigl((1-P_N)e^{-tH}\bigr),
\]
from which \eqref{eq:atlas-heat-continuity} follows via $e^{-t\lambda}\leq e^{-tN/2}e^{-t\lambda/2}$ for $\lambda>N$. As in Theorem~\ref{thm:uniform-thermal-overlap}, convergence is uniform over collar widths $t\geq t_0>0$. Here $T_Ie^{-tH}T_I^*$ and $T_IP_NT_I^*$ represent the semigroup and spectral cutoffs of the energy grading transported to cut $I$, since the buffered diffeomorphism unitary $T_I$ need not commute with the untransported Hamiltonian $H$.

\subsubsection{Joint channel, cut, and descendant limits}

\begin{theorem}[Completed finite comparison over a localization family]
\label{thm:completed-local-comparison}
Fix a finite retained sewing diagram in which every changed cut varies within a buffered localization family as in Section~\ref{sec:buffered-endpoint-flows}. Suppose its local Connes subdiagrams are realized as bounded maps on completed relative tensor products over the full seam algebras, while after these local evaluations the remaining ordinary Hilbert-space contractions satisfy the trace-class vertex hypotheses of Section~\ref{sec:graph-sewing} (including all external components) and produce a trace-class external amplitude via positive-collar estimates. Attaching the independent thin annuli at the changed boundary cuts and equipping them with their standard-form endpoint identifications, the following hold:
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every completed local Connes evaluation is natural under the cut change, leaving common localized bounded operator labels unchanged, and the transitions satisfy the exact groupoid cocycle together with all finite fusion unit and associativity relations.
\item The completed diagram amplitude transforms as
\[
 \mathcal S_G(\mathbf I)
 =T_{\mathrm{out}}(\mathbf I)\mathcal S_G(\mathbf I_*)
  T_{\mathrm{in}}(\mathbf I)^*,
\]
with all internal seam transitions canceling---including across justified partial traces around closed cycles. In particular, closed scalar diagrams are invariant, and open amplitudes are invariant once external states are transported by the corresponding boundary identifications.
\item Established four-point channel dualities and finite-arity planar sewing comparisons commute with these geometric cut changes, and their trace-norm descendant remainder bounds hold uniformly in the cut parameters $\mathbf I$ whenever the spectral cutoffs are transported along with their legs.
\item The completed amplitudes $\mathcal S_G(\mathbf I)$ depend continuously on $\mathbf I$ in the trace class $S_1$; moreover, transported descendant cutoffs $\mathbf N_m\to\infty$ may be taken jointly with a convergent sequence of cuts $\mathbf I_m\to\mathbf I$ without imposing any relative rate.
\end{enumerate}
\end{theorem}

\begin{proof}
Assertion~(i) is Theorem~\ref{thm:common-core-naturality}. Applying Corollary~\ref{cor:finite-diagram-naturality} to the seam isomorphisms $\beta_{I\leftarrow J}$ together with the annular endpoint interpretation of Proposition~\ref{prop:external-sewing} establishes~(ii); choosing alternative buffered endpoint flows conjugates the transitions by the stabilizer unitaries \eqref{eq:choice-comparison}, which cancel identically across internal seams.

For~(iii), conjugating equal channel operators by the same external unitaries preserves equality, while transporting the finite-cutoff truncations along with their boundary frames preserves the exact Schatten norms of all remainders. For example, in the optimized five-point sewing chart one retains the uniform tail estimate
\[
 \sup_{\mathbf I}
 \|F_{T,N}(\mathbf I)-F_T(\mathbf I)\|_1
 \leq 2C_T(33/34)^{N+1},
\]
where the underlying multi-boundary channel amplitude is constructed independently as before and varies with $\mathbf I$ solely through the thin endpoint annuli attached at its seams.

Finally, to prove~(iv), observe that if $K\in S_1$ is fixed and $\mathbf I\mapsto U(\mathbf I),V(\mathbf I)$ are strongly continuous families of unitaries, then $\mathbf I\mapsto U(\mathbf I)KV(\mathbf I)^*$ is continuous in trace norm: approximating $K$ in $S_1$ by a finite-rank operator reduces convergence to norm continuity on finitely many vectors, while the two approximation remainders remain uniformly small by unitary invariance of $\|\cdot\|_1$. Combining trace-norm continuity of $\mathcal S_G(\mathbf I)$ with the $\mathbf I$-uniform descendant tail bound via
\[
 \begin{split}
 &\|\mathcal S_{G,\mathbf N_m}(\mathbf I_m)
        -\mathcal S_G(\mathbf I)\|_1\\
 &\quad\leq
 \|\mathcal S_{G,\mathbf N_m}(\mathbf I_m)
        -\mathcal S_G(\mathbf I_m)\|_1
 +\|\mathcal S_G(\mathbf I_m)-\mathcal S_G(\mathbf I)\|_1
 \end{split}
\]
proves joint $S_1$-convergence as $\mathbf I_m\to\mathbf I$ and $\mathbf N_m\to\infty$. The same triangle-inequality estimate applies jointly with any convergent geometric modulus varying in a compact subset of an established holomorphic sewing chart.
\end{proof}

Within a single buffered localization family, Theorem~\ref{thm:completed-local-comparison} places the bounded boundary OPE, localized neutral bigons, full-cut Connes evaluation, and positive-collar trace-class sewing under one $S_1$-continuous geometric comparison. Two complementary extensions complete the picture. First, Section~\ref{sec:localization-atlas-descent} removes the restriction to a single common localization interval by gluing buffered charts across an arbitrary localization atlas via their overlap stabilizers. Second, when positive collars are shrunk to zero ($t\downarrow 0$) to analyze fixed-field boundary distributions in Sections~\ref{sec:energy-collar-bounds}--\ref{sec:ordered-spectral-rigidity}, the sharp obstruction of Corollary~\ref{cor:no-uniform-zero-width} explains why uniform unit-ball estimates give way to energy-Sobolev bounds.

\subsection{Geometric descent across localization charts}
\label{sec:localization-atlas-descent}

The buffered transitions of Section~\ref{sec:buffered-endpoint-flows} compare cuts inside a single localization chart $\mathscr U$, where every cut contains a fixed interval $\overline{K_+}$. To transport relative fusion and sewn amplitudes across cuts positioned arbitrarily around the circle, we cover the space of argument-marked cuts by an atlas of buffered charts $\{\mathscr U_\alpha\}$ and trivialize each chart relative to a global reference cut $I_\circ$. On any chart overlap $\mathscr U_\alpha\cap\mathscr U_\beta$, the two resulting frame identifications of a marked cut $I$ differ by a lifted thin-annulus diffeomorphism $d_{\beta\alpha}(I)$ stabilizing $I$. Passing to canonical standard implementations yields an exact groupoid cocycle of unitary bimodule intertwiners that transports both full seam actions and descends completed sewing diagrams across the entire atlas.

\subsubsection{Transition maps on chart overlaps}

Let $\mathscr C$ denote the space of proper argument-marked cuts on a fixed parametrized circle $S^1$. A buffered localization chart $\mathscr U_\alpha\subset\mathscr C$ consists of all cuts containing $\overline{K_{\alpha,+}}$ for a chosen pair of proper intervals $\overline{K_\alpha}\subset K_{\alpha,+}$, equipped with compatible argument markings as in Section~\ref{sec:buffered-endpoint-flows}. Such charts form an open cover of $\mathscr C$, and the core localization intervals $K_\alpha$ of distinct charts need not intersect. Within each chart $\mathscr U_\alpha$, choose a reference cut $I_\alpha\in\mathscr U_\alpha$ together with the smooth lifted endpoint flows $h_\alpha(I):I_\alpha\to I$ constructed in Section~\ref{sec:buffered-endpoint-flows}, each fixing a neighborhood of $\overline{K_\alpha}$.

Fix once and for all a global argument-marked base cut $I_\circ\in\mathscr C$, and for each chart $\mathscr U_\alpha$ choose a lifted diffeomorphism $r_\alpha:I_\circ\to I_\alpha$ (for instance, the unique M\"obius transformation sending the endpoints and a chosen interior point of $I_\circ$ to those of $I_\alpha$, equipped with the central lift matching their argument markings). Define the chart frame arrows and overlap stabilizers in the lifted diffeomorphism groupoid by
\begin{equation}\label{eq:frame-arrows}
 f_\alpha(I)=h_\alpha(I)r_\alpha,
 \qquad
 d_{\beta\alpha}(I)=f_\beta(I)f_\alpha(I)^{-1}
 \qquad(I\in\mathscr U_\alpha\cap\mathscr U_\beta),
\end{equation}
where all products are formed in the central extension. By construction, $d_{\beta\alpha}(I)$ is a lifted thin-annulus stabilizer of the \emph{argument-marked} cut $I$, specified geometrically before choosing any Hilbert-space representation.

On the linking space $\mathcal H_Q$, set
\[
 V_\alpha(I)=U_Q(f_\alpha(I)),\qquad
 A_\alpha(I)=\mathsf W_{f_\alpha(I),I_\circ},\qquad
 c_\alpha(I)=A_\alpha(I)V_\alpha(I)^*\in L_I',
\]
denoting their corner restrictions by the same letters with corner superscripts, and define on each chart overlap $\mathscr U_\alpha\cap\mathscr U_\beta$ the physical and standard overlap unitaries
\begin{equation}\label{eq:overlap-operators}
 u_{\beta\alpha}(I)=V_\beta(I)V_\alpha(I)^*,\qquad
 S_{\beta\alpha}(I)=A_\beta(I)A_\alpha(I)^*.
\end{equation}

\begin{theorem}[Geometric overlap cocycle with both seam actions]
\label{thm:atlas-cocycle}
The lifted overlap stabilizers in \eqref{eq:frame-arrows} satisfy the exact cocycle identities
\[
 d_{\gamma\beta}(I)d_{\beta\alpha}(I)=d_{\gamma\alpha}(I),
 \qquad d_{\alpha\alpha}(I)=1,
\]
on triple overlaps, and both $u_{\beta\alpha}(I)$ and $S_{\beta\alpha}(I)$ satisfy the same exact operator cocycles. For each $I\in\mathscr U_\alpha\cap\mathscr U_\beta$, the unitary $S_{\beta\alpha}(I)$ is the canonical standard implementer of the full seam automorphism
\[
 \sigma_{\beta\alpha,I}=\Ad u_{\beta\alpha}(I):L_I\longrightarrow L_I;
\]
it intertwines both full seam actions and is related to the physical overlap unitary by the commutant correction formula
\begin{equation}\label{eq:overlap-correction}
 S_{\beta\alpha}(I)
 =c_\beta(I)u_{\beta\alpha}(I)c_\alpha(I)^*.
\end{equation}
Furthermore, the intrachart transitions of Section~\ref{sec:buffered-endpoint-flows} are recovered as
\[
 T^\alpha_{I\leftarrow J}=A_\alpha(I)A_\alpha(J)^*
 \qquad(I,J\in\mathscr U_\alpha),
\]
and on any pair of cuts $I,J\in\mathscr U_\alpha\cap\mathscr U_\beta$ they transform across charts according to
\begin{equation}\label{eq:atlas-local-comparison}
 T^\beta_{I\leftarrow J}
 =S_{\beta\alpha}(I)
   T^\alpha_{I\leftarrow J}S_{\beta\alpha}(J)^*.
\end{equation}
All of these identities lift to the completed corner Connes fusion products and commute with their evaluation, unit, and associativity maps.
\end{theorem}

\begin{proof}
Canceling intermediate factors $f_\beta(I)$ in \eqref{eq:frame-arrows} gives the geometric cocycle for $d_{\beta\alpha}(I)$, and multiplicativity of the physical representation $U_Q$ transfers this cocycle to $u_{\beta\alpha}(I)$. By standard-form functoriality,
\[
 S_{\beta\alpha}(I)=\mathsf W_{d_{\beta\alpha}(I),I},
\]
which immediately establishes its cocycle law, natural-cone preservation, and covariance for both seam actions: for every $a\in L_I$,
\[
 S_{\beta\alpha}(I)aS_{\beta\alpha}(I)^*
    =\sigma_{\beta\alpha,I}(a),\qquad
 S_{\beta\alpha}(I)\rho_I(a)S_{\beta\alpha}(I)^*
    =\rho_I\bigl(\sigma_{\beta\alpha,I}(a)\bigr).
\]
Substituting $A_\alpha(I)=c_\alpha(I)V_\alpha(I)$ into \eqref{eq:overlap-operators} yields \eqref{eq:overlap-correction}.

Within a single chart $\mathscr U_\alpha$, the connector $r_\alpha$ cancels in $f_\alpha(I)f_\alpha(J)^{-1}=h_\alpha(I)h_\alpha(J)^{-1}$, recovering $T^\alpha_{I\leftarrow J}=A_\alpha(I)A_\alpha(J)^*$, and canceling the outer factors in \eqref{eq:overlap-operators} proves \eqref{eq:atlas-local-comparison}. Finally, applying Theorem~\ref{cut-standard-theorem} to the lifted stabilizer $d_{\beta\alpha}(I):I\to I$ yields the completed Connes-product statements: on bounded-map vectors, the induced relative unitary carries $T_b\boxtimes\eta$ to $T_{\sigma_{\beta\alpha,I}(b)}\boxtimes S_{\beta\alpha}^{ij}(I)\eta$, so both paths in the fusion naturality diagram evaluate to $\sigma_{\beta\alpha,I}(b)S_{\beta\alpha}^{ij}(I)\eta$, and density extends the identity to the completed relative product.
\end{proof}

In contrast to an intrachart transition $T^\alpha_{I\leftarrow J}$---which fixes $L_{K_\alpha}$ pointwise---the overlap stabilizer $d_{\beta\alpha}(I)$ compares two distinct buffer geometries and therefore need not fix either $K_\alpha$ or $K_\beta$; on bounded-map labels it acts through the full seam automorphism $\sigma_{\beta\alpha,I}$. Because this comparison operates on the entire seam algebra $L_I$ and retains the lifted geometric arrow $d_{\beta\alpha}(I)$, chart overlaps $\mathscr U_\alpha\cap\mathscr U_\beta$ remain completely well defined even when their localization cores are disjoint ($K_\alpha\cap K_\beta=\varnothing$).

\subsubsection{Subdivision and stabilizer actions}

Using the chart frames \eqref{eq:frame-arrows}, every lifted boundary arrow $g:I\to J$ from $I\in\mathscr U_\alpha$ to $J\in\mathscr U_\beta$ can be expressed in local coordinates as a lifted stabilizer of the global base cut $I_\circ$:
\begin{equation}\label{eq:reference-stabilizer}
 a_{\beta\alpha}(g;J,I)
   =f_\beta(J)^{-1}gf_\alpha(I):I_\circ\longrightarrow I_\circ.
\end{equation}

\begin{proposition}[Exact stabilizer coordinates for geometric transport]
\label{prop:stabilizer-coordinates}
For any pair of composable lifted arrows $g:I\to J$ and $h:J\to D$ with $I\in\mathscr U_\alpha$, $J\in\mathscr U_\beta$, and $D\in\mathscr U_\gamma$, the base-cut stabilizer coordinates compose multiplicatively:
\[
 a_{\gamma\beta}(h;D,J)a_{\beta\alpha}(g;J,I)
       =a_{\gamma\alpha}(hg;D,I).
\]
Their physical and standard implementations satisfy
\begin{align}
 V_\beta(J)^*U_Q(g)V_\alpha(I)
       &=U_Q\bigl(a_{\beta\alpha}(g;J,I)\bigr),
       \label{eq:physical-stabilizer}\\
 A_\beta(J)^*\mathsf W_{g,I}A_\alpha(I)
       &=\mathsf W_{a_{\beta\alpha}(g;J,I),I_\circ}.
       \label{eq:standard-stabilizer}
\end{align}
Consequently, subdividing a lifted boundary arrow, inserting intermediate localization charts, or refining the localization atlas leaves both the physical and the standard transport unchanged. In particular, a closed chain of composable lifted arrows whose composite is a self-map $g:I\to I$ carries physical holonomy $U_Q(g)$ and standard holonomy $\mathsf W_{g,I}$.
\end{proposition}

\begin{proof}
Canceling $f_\beta(J)$ inside the lifted diffeomorphism group gives the multiplicative composition law for $a_{\beta\alpha}$, and applying the representation $U_Q$ and standard-form functoriality yields \eqref{eq:physical-stabilizer} and \eqref{eq:standard-stabilizer} respectively. Along any composable chain $g_\nu:I_{\nu-1}\to I_\nu$ ($\nu=1,\dots,m$), all intermediate frame operators $V_{\alpha_\nu}(I_\nu)$ and $A_{\alpha_\nu}(I_\nu)$ telescope out, recovering the single transport of $g_m\cdots g_1$. Factoring an arrow into a product representing the same lifted morphism therefore leaves the transport invariant, while re-expressing an intermediate cut in a second chart simply inserts an overlap unitary and its adjoint. By Theorem~\ref{thm:atlas-cocycle}, the identical cancellation holds on every completed relative-product leg.
\end{proof}

Proposition~\ref{prop:stabilizer-coordinates} expresses descent for \emph{specified lifted arrows} rather than for bare paths of unparametrized intervals: because two lifted diffeomorphisms sharing the same endpoint cuts can differ by a nontrivial stabilizer, closed loops in $\mathscr C$ genuinely retain their holonomies $U_Q(g)$ and $\mathsf W_{g,I}$. Similarly, altering a central lift by a pure phase drops out of the standard implementation $\mathsf W_{g,I}$ while remaining present in both the physical annulus $U_Q(g)$ and the commutant correction $c_{g,I}$ as in \eqref{cut-central-scalar}, whereas a $2\pi$ deck shift changes the argument-marked endpoint in $\mathscr C$ itself and is tracked throughout.

\subsubsection{Completed diagrams and transported Sobolev spaces}

\begin{theorem}[Descent of sewing diagrams across localization charts]
\label{thm:finite-atlas-descent}
Let $G$ be a finite sewing diagram built from specified geometric components, lifted annuli, localized neutral bigons, and charged building blocks satisfying the analytic sewing hypotheses, whose local Connes evaluations and remaining ordinary Hilbert-space contractions fulfill the conditions of Corollary~\ref{cor:finite-diagram-naturality}. At each seam of $G$, select an arbitrary localization chart containing that cut and identify its boundary via the lifted frame annulus \eqref{eq:frame-arrows}.

Then the resulting standard-form amplitude is completely independent of all choices of internal localization charts and of any subdivision of the specified lifted arrows. Under a change of external localization charts from $\boldsymbol\alpha$ to $\boldsymbol\beta$, the amplitude transforms according to
\begin{equation}\label{eq:atlas-amplitude}
 \mathcal S_G^{\boldsymbol\beta}
 =S_{\mathrm{out}}^{\boldsymbol\beta\boldsymbol\alpha}
   \mathcal S_G^{\boldsymbol\alpha}
   (S_{\mathrm{in}}^{\boldsymbol\beta\boldsymbol\alpha})^*,
\end{equation}
where $S_{\mathrm{out}}^{\boldsymbol\beta\boldsymbol\alpha}$ and $S_{\mathrm{in}}^{\boldsymbol\beta\boldsymbol\alpha}$ denote the ordinary tensor products of the external overlap unitaries (acting via the induced completed Connes transitions on any external leg that is itself a relative tensor product). Moreover, every established finite Schatten norm and every descendant remainder bound is preserved once spectral cutoffs are transported along with their chart frames.
\end{theorem}

\begin{proof}
Attaching the lifted frame annuli \eqref{eq:frame-arrows} reparametrizes each boundary geometrically prior to passing to standard forms: the annular sewing law governs the physical boundary operators $V_\alpha(I)$, while the commutant corrections $c_\alpha(I)$ convert them into the standard frame operators $A_\alpha(I)$, related across chart overlaps by \eqref{eq:overlap-correction}. Passing from chart~$\alpha$ to chart~$\beta$ at a vertex therefore multiplies its outgoing legs by $S_{\beta\alpha}$ and its incoming legs by $S_{\beta\alpha}^*$. Because the two sides of every internal seam share the same marked cut and lifted frame arrow, adjacent overlap unitaries cancel---on completed Connes legs by Theorem~\ref{thm:atlas-cocycle}, and across trace-class Hilbert contractions and closed cycles by Corollary~\ref{cor:finite-diagram-naturality}---leaving precisely the external transformation \eqref{eq:atlas-amplitude}. Consistency under atlas refinement and successive chart changes follows from the triple cocycle of Theorem~\ref{thm:atlas-cocycle}, subdivision invariance follows from Proposition~\ref{prop:stabilizer-coordinates}, and preservation of Schatten norms and transported-cutoff remainders follows from unitary invariance.
\end{proof}

When working with unbounded smeared or point-like fields, strong continuity of the frame unitaries $A_\alpha(I)$ does not by itself leave the domains of fixed rotation-energy powers $(1+L_0)^s$ invariant, so the energy-Sobolev scales must be transported together with the boundary frames. Fixing a reference energy operator $H_\circ\geq 0$ at the base cut $I_\circ$, define in each chart $\mathscr U_\alpha$ the transported generator and Sobolev domain
\[
 H_{\alpha,I}=A_\alpha(I)H_\circ A_\alpha(I)^*,\qquad
 \mathcal D_{\alpha,I}^s
      =A_\alpha(I)\Dom(1+H_\circ)^s.
\]
By spectral functional calculus and \eqref{eq:overlap-operators}, the overlap stabilizers intertwine these scales isometrically:
\begin{equation}\label{eq:Sobolev-intertwining}
 S_{\beta\alpha}(I)(1+H_{\alpha,I})^s
 =(1+H_{\beta,I})^sS_{\beta\alpha}(I)
\end{equation}
on $\mathcal D_{\alpha,I}^s$ for every $s\geq 0$. Consequently, every energy-weighted bound established in the reference frame transports across the entire localization atlas with identical constants in the scales $\{\mathcal D_{\alpha,I}^s\}$ (where $H_{\alpha,I}$ denotes the frame-transported energy generator rather than the untransported physical Hamiltonian $L_0$). Theorem~\ref{thm:finite-atlas-descent} and \eqref{eq:Sobolev-intertwining} thus eliminate all dependence on the auxiliary localization atlas while retaining the exact external frame identifications and stabilizer actions.

\subsubsection{Genus-zero geometric descent in the local diagonal theory}

On the local diagonal ($00$) boundary sector, conformal multidisc sewing also admits a direct coordinate-free construction from the vacuum conformal net. Let $A=V_0\oplus V_6$ with its normalized vacuum vector, and let $\mathcal H_A$ denote the vacuum Hilbert space of the local diagonal net $\mathcal B_0=\mathcal A_{\mathrm{SO}(5)_1}$. The isometry $k_{00}$ identifies $\mathcal H_A$ unitarily with the normalized $00$-corner $\mathcal H_{00}$, while passing to linking-vacuum matrix coefficients retains the statistical weight $t_0=(1+d)^{-1}$ of \eqref{eq:cornerstate}. Because the affine vertex operator algebra $A=L_{\mathfrak{so}_5}(1,0)$ is strongly local by \cite[Example~8.7]{CKLW}, applying \eqref{reconstruct} to $Q=A$ identifies $\mathcal B_0=\mathcal A_A$; consequently, \cite[Theorem~8.9(ii)]{HTVOA} canonically identifies the vertex operator algebra extracted via Henriques--Tener point insertions with the original $A$, matching both its state-field correspondence and its conformal vector.

For any conformal multidisc embedding $\mathfrak d:D_1\sqcup\cdots\sqcup D_n\to D$, let
\[
 Y^A_{\mathfrak d}:\mathcal H_A(D_1)\widehat\otimes\cdots\widehat\otimes\mathcal H_A(D_n)\longrightarrow\mathcal H_A(D)
\]
denote the vacuum-net sewing operator of \cite[Theorem~3.6]{HTPants}. Characterized uniquely by the transport of local-algebra insertions, $Y^A_{\mathfrak d}$ is bounded on the completed Hilbert tensor product, satisfies exact operadic composition, and belongs to the trace class whenever the incoming closed discs map into the interior of $D$ \cite[Corollary~4.2]{HTPants}.

\begin{proposition}[A presentation-independent operator line for the local boundary]
\label{prop:vacuum-operator-line}
For every parametrized genus-zero cobordism $\mathcal R$ with one outgoing boundary and $n$ incoming boundaries in the class of \cite[Definition~3.10]{HTPants}, the nonzero one-dimensional operator line
\[
 \mathscr L_A(\mathcal R)
   =\mathbb C Y^A_{\mathcal R}
   \subset\mathcal B(\mathcal H_A^{\widehat\otimes n},\mathcal H_A)
\]
is independent of the presentation of $\mathcal R$ by conformal discs. Sewing compatible cobordisms along an $i$-th incoming boundary induces an associative, unital isomorphism of lines
\begin{equation}\label{eq:vacuum-line-sewing}
 \mathscr L_A(\mathcal R_1)\otimes
 \mathscr L_A(\mathcal R_2)
 \longrightarrow
 \mathscr L_A(\mathcal R_1\circ_i\mathcal R_2),\qquad
 X\otimes Y\longmapsto X\circ_iY;
\end{equation}
for compatible disc presentations the canonical multidisc representatives compose on the nose, whereas changing disc presentations rescales the representative within $\mathscr L_A(\mathcal R)$ by the conformal-anomaly scalar retained by the operator line.

In particular, on an affine two-disc chart $\mathfrak d=(f,g)$ with $f(w)=z+rw$, $g(w)=sw$, and $s+r<|z|<1-r$, the canonical representative agrees on finite-energy vectors $v,u\in\mathcal H_A^{\mathrm{fin}}$ with the vertex operator of $A$:
\begin{equation}\label{eq:vacuum-VOA-comparison}
 Y^A_{\mathfrak d}(v\otimes u)
      =Y_A(r^{L_0}v,z)s^{L_0}u
 \qquad(v,u\text{ finite energy}),
\end{equation}
an equality extending by continuity to the trace-class operators on $\mathcal H_A\widehat\otimes\mathcal H_A$. More generally, equipping each input disc with a conformal coordinate and realizing every finite-energy input vector as a point insertion at its coordinate center, the restriction of $Y^A_{\mathfrak d}$ to finite-energy tensors coincides for every multidisc embedding with the coordinate-covariant VOA amplitude obtained by pushing forward those point insertions and their local coordinates into $D$, making $Y^A_{\mathfrak d}$ the unique bounded Hilbert-space extension of that VOA form. Every finite sewing composition consequently yields identical VOA and conformal-net operators, with changes of disc presentation governed by the exact scalar of $\mathscr L_A(\mathcal R)$.
\end{proposition}

\begin{proof}
Theorem~3.6 of \cite{HTPants} constructs the operators $Y^A_{\mathfrak d}$ and establishes their composition under the conformal multidisc operad. Vacuum normalization gives $Y^A_{\mathfrak d}(\Omega_{D_1}\otimes\cdots\otimes\Omega_{D_n})=\Omega_D\neq 0$, and implementing boundary reparametrizations by unitaries preserves nonvanishing. By Proposition~3.11 and Corollary~3.13 of \cite{HTPants}, any two conformal-disc presentations of the same parametrized cobordism $\mathcal R$ yield operators proportional up to a nonzero scalar, so their one-dimensional spans define the same line $\mathscr L_A(\mathcal R)$. Corollary~3.15 of \cite{HTPants} shows that composition maps $\mathscr L_A(\mathcal R_1)\otimes\mathscr L_A(\mathcal R_2)$ into $\mathscr L_A(\mathcal R_1\circ_i\mathcal R_2)$, and because compatible disc presentations compose directly to the canonical representative of the sewn configuration, this linear map between one-dimensional spaces is nonzero and hence an isomorphism; associativity and unitality follow immediately from composition of bounded operators.

The two-disc formula \eqref{eq:vacuum-VOA-comparison} is \cite[Corollary~A.2]{HTPants} applied to the canonically identified local VOA $A$. For an arbitrary multidisc embedding $\mathfrak d$, \cite[Corollary~A.1]{HTPants} identifies $Y^A_{\mathfrak d}$ on point-insertion vectors with the pushed-forward point-insertion state carrying the induced local coordinates. By the vacuum and creation axioms, any finite-energy vector placed at the center of the standard unit disc is its own one-point insertion vector, and because the coordinate-free point-insertion VOA coincides canonically with $A$, $Y^A_{\mathfrak d}$ agrees with the coordinate-covariant VOA form on the dense subspace of finite-energy algebraic tensors; boundedness then implies uniqueness of the continuous extension to $\mathcal H_A^{\widehat\otimes n}$. Composing these vertex identifications across a finite sewing graph via operadic functoriality shows that the net and VOA compositions coincide in every presentation, with changes of presentation governed by the same anomaly scalar in $\mathscr L_A$, while on positive-collar domains absolute state-sum convergence identifies this operator composition with the convergent VOA sewing series.
\end{proof}

Because $Y^A_{\mathfrak d}$ is characterized coordinate-freely by transporting local observables from individual input discs, Proposition~\ref{prop:vacuum-operator-line} covers multidisc configurations whose local insertions admit no single common localization interval on the outgoing circle. Notice the distinct roles played by the two tensor products in this setting: $Y^A_{\mathfrak d}$ acts on the ordinary completed Hilbert tensor product $\mathcal H_A(D_1)\widehat\otimes\cdots\widehat\otimes\mathcal H_A(D_n)$ associated with disjoint boundary circles of $\mathcal R$, whereas the cut-atlas descent of Theorem~\ref{thm:finite-atlas-descent} governs boundary reparametrizations and the relative Connes evaluations $\boxtimes_{\mathcal B_j(\widetilde I)}$ along shared interval seams.

Extending presentation-independent genus-zero sewing from the local $00$-sector of Proposition~\ref{prop:vacuum-operator-line} to arbitrary mixed boundary labels $i,j,k\in\{0,1\}$ requires one genuinely new geometric ingredient beyond Morita equivalence of full-corner correspondences. While relative Connes fusion $\mathcal H_{jk}\boxtimes_{\mathcal B_j(\widetilde I)}\mathcal H_{ij}\simeq\mathcal H_{ik}$ composes boundary sectors across a common interval seam, a pair-of-pants surface operator with separated incoming boundary circles acts on an ordinary completed Hilbert tensor product $\mathcal H_{jk}\widehat\otimes\mathcal H_{ij}\to\mathcal H_{ik}$ and therefore depends on explicit charged intertwining operators together with their multiplicity and braiding data. Combining the atlas-independent seam covariance established in this section with the charged trinion construction to establish mixed-boundary genus-zero sewing and decomposition independence is the task of Sections~\ref{sec:ambient-coset-trinions}--\ref{sec:genus-zero-sewing}.

\section{Ordered boundary distributions and channel transport}
\label{sec:ordered-distributions}

For a fixed word of homogeneous fields, the mode energy bounds control removal of round heat collars and spectral cutoffs on joint smooth tests (Sections~\ref{sec:energy-collar-bounds} and~\ref{sec:sobolev-distributions}). On compatible linking corners the local Connes evaluation agrees for tests supported in a common argument chart. Between finite-energy external states these distributions are boundary values of radially ordered VOA products. For homogeneous external states the rotation character and ordered intermediate-energy support determine the collision extension from any nonempty collision-free open set. The current example in Section~\ref{sec:ordered-spectral-rigidity} shows how changing the ordering can change a contact term. Section~\ref{sec:braided-channel-transport} computes the induced transport of boundary coefficients and detects the failure of exchange invariance for the fixed linking multiplication.

\subsection{Fixed boundary fields and removal of round collars}
\label{sec:energy-collar-bounds}

When the homogeneous charge vector of a boundary field is held fixed and regularity on the source and target sectors is measured in the Sobolev scale of the conformal Hamiltonian in a chosen energy frame, round heat collars can be removed in operator norm at the cost of a finite number of input energy derivatives, and strongly without extra derivatives. Throughout these estimates, the bounding constants and Sobolev orders are allowed to depend on the fixed charge vector and angular chart.

\subsubsection{Energy bounds for the affine boundary fields}

For the base VOA $V=L_{\mathfrak{sl}_2}(10,0)$, mode control is supplied by the affine polynomial energy bounds. By \cite[Theorem 3.41]{GuiUnbounded}, every irreducible unitary intertwining operator of a unitary affine VOA of type $ADE$ is polynomially energy bounded and satisfies strong braiding; equivalently for present purposes, $V$ satisfies Condition~I of \cite[Definition 4.15, Example 0.2 and Example 6.19(b)]{GuiCompare} (the compression mechanism underlying these affine bounds is also developed in \cite[Theorem 4.4 and Introduction]{GuiCompression}). Consequently, polynomial energy bounds apply to every fixed homogeneous charge vector in each irreducible $V$-module $V_a$ ($0\leq a\leq 10$), and in particular to the generating charges in $V_1$ and $V_6$.

Concretely, let $\mathcal Y$ be one of the finitely many intertwiners entering a specified boundary field, let $u$ be a fixed homogeneous charge vector of conformal weight $\Delta$, and write the mode expansion as
\[
 \mathcal Y(u,z)=\sum_{n}\mathcal Y(u)_n z^{-n-1},
\]
where the active mode indices $n$ lie in a single coset of $\mathbb Z$ for an irreducible channel and in a finite union of cosets for a finite direct sum. On the algebraic source module there exist constants $C,r,b\geq 0$ such that
\begin{equation}\label{eq:mode-bound}
 \|\mathcal Y(u)_n\xi\|
 \leq C(1+|n|)^b\|(1+H_{\mathrm{in}})^r\xi\|.
\end{equation}
Increasing $r$ and $b$ if necessary, we take both exponents to be nonnegative integers.

Every physical boundary field $A(f)$ is a finite linear combination of such smeared intertwiners pre- and post-composed with fixed bounded module morphisms that commute with $L_0$. Taking the maximum of the exponents and summing the finitely many constants extends \eqref{eq:mode-bound} immediately to the physical boundary field, including the two separately normalized $V_6$ multiplicity fields in the nonlocal corner. While the exponents and constants depend on the charge vector, uniform control over the unit ball of any fixed finite-dimensional charge subspace follows by choosing a homogeneous basis of an ambient finite-dimensional graded subspace, taking the largest exponents across that basis, and applying the Cauchy--Schwarz inequality to the expansion coefficients; this covers in particular the complete lowest-energy $V_1$ and $V_6$ multiplets together with their finite multiplicity spaces.

The same polynomial energy bounds hold simultaneously for the formal adjoint on the smooth domain. Indeed, the unitary adjoint intertwiner carries the conjugate unitary charge module, and because $L_1$ lowers conformal energy, smearing the adjoint at a homogeneous charge $u$ involves only finitely many vectors generated from the conjugate of $u$ by powers of $L_1$. The accompanying test functions differ from $f$ only by complex conjugation, an orientation reversal of the circle coordinate where dictated by convention, and multiplication by smooth phase powers on the fixed argument branch—all of which act continuously in every Sobolev norm on that branch—while the bounded module morphisms and their adjoints preserve the smooth domains. Enlarging the finite exponents $(r,b)$ once more, we obtain \eqref{eq:mode-bound} for both the boundary field and its formal adjoint. Note that these mode-level energy bounds are completely independent of positive-bigon boundedness; localizability enters only in the precise domain-qualified form of \cite{GuiUnboundedErrata} within the local net comparisons.

\subsubsection{Sobolev estimates for a fixed field}

On each physical source or target sector with conformal Hamiltonian $H$, define the energy scale and smooth domain by
\[
 \Lambda=1+H,\qquad
 \mathcal H^s=\operatorname{Dom}\Lambda^s,
 \qquad\|\xi\|_s=\|\Lambda^s\xi\|,
 \qquad\mathcal D=\bigcap_{s\geq 0}\mathcal H^s.
\]
Throughout each estimate the charge vector, channel, and argument lift are fixed, and Sobolev norms of compactly supported test functions on $\widetilde I$ are computed in the lifted angular coordinate after extension by zero (so constants may depend on the chosen angular chart). While invariance of the smooth domain $\mathcal D$ under polynomially energy-bounded fields is standard (see \cite[Section 3.1]{GuiUnbounded}), the following lemma records the quantitative trade-off between test-function derivatives and input energy order required to remove annular collars.

\begin{lemma}[A fixed field acts continuously on the energy scale]
\label{lem:sobolev-lift}
Suppose \eqref{eq:mode-bound} holds with integers $r,b\geq 0$. For every integer $s\geq 0$ there exists a constant $C_s>0$ such that
\begin{equation}\label{eq:sobolev-bound}
 \|A(f)\xi\|_s
 \leq C_s\|f\|_{H^{b+s+1}}\|\xi\|_{s+r},
 \qquad f\in C_c^\infty(\widetilde I),\quad\xi\in\mathcal D_{\mathrm{in}}.
\end{equation}
In particular, $A(f)$ extends uniquely to a continuous linear operator $\mathcal H_{\mathrm{in}}^{s+r}\to\mathcal H_{\mathrm{out}}^s$ for each integer $s\geq 0$, and acts continuously $\mathcal D_{\mathrm{in}}\to\mathcal D_{\mathrm{out}}$ for the smooth-domain Fr\'echet topologies.
\end{lemma}

\begin{proof}
By linearity it suffices to estimate a single homogeneous channel of conformal weight $\Delta$. On the algebraic source space, rotation covariance reads
\[
 H_{\mathrm{out}}A_n-A_nH_{\mathrm{in}}
 =(\Delta-1-n)A_n.
\]
For any integer $s\geq 0$, commuting $\Lambda_{\mathrm{out}}^s$ past $A_n$ gives $\Lambda_{\mathrm{out}}^s A_n = A_n(\Lambda_{\mathrm{in}}+\Delta-1-n)^s$; expanding the binomial and applying \eqref{eq:mode-bound} termwise yields
\[
 \|A_n\xi\|_s
 \leq C'_s(1+|n|)^{b+s}\|\xi\|_{s+r}.
\]
Under the smearing measure $e^{i\theta}\,d\theta/(2\pi)$ of Section~\ref{sec:fields}, the mode $A_n$ is weighted by
\[
 \widehat f(n)=\frac1{2\pi}\int
       f(e^{i\theta})e^{-in\theta}\,d\theta.
\]
When $n$ ranges over a coset $\lambda+\mathbb Z$, the numbers $\widehat f(n)$ are the ordinary integer Fourier coefficients of $e^{-i\lambda\theta}f(e^{i\theta})$ on the fixed argument branch. Since multiplication by $e^{-i\lambda\theta}$ is continuous on every compactly supported Sobolev space and $\sum_{k\in\mathbb Z}(1+|k|)^{-2}<\infty$, the Cauchy--Schwarz inequality gives
\[
 \sum_{n\in\lambda+\mathbb Z}
 (1+|n|)^{b+s}|\widehat f(n)|
 \leq C''_s\|f\|_{H^{b+s+1}}.
\]
Consequently, the mode series $\sum_n \widehat f(n)A_n\xi$ converges absolutely in $\mathcal H_{\mathrm{out}}^s$ and satisfies \eqref{eq:sobolev-bound} on algebraic vectors. Because spectral truncations of $H_{\mathrm{in}}$ approximate every vector in $\mathcal H_{\mathrm{in}}^{s+r}$ in the $\|\cdot\|_{s+r}$-norm, $A(f)$ extends uniquely by continuity to $\mathcal H_{\mathrm{in}}^{s+r}\to\mathcal H_{\mathrm{out}}^s$. Summing over the finitely many channels of the physical boundary field completes the proof.
\end{proof}

Notice that the continuous extension $\mathcal H_{\mathrm{in}}^{s+r}\to\mathcal H_{\mathrm{out}}^s$ produced by Lemma~\ref{lem:sobolev-lift} is simply the restriction of the closed smeared operator $\overline{A(f)}$ already constructed in Theorem~\ref{comparison}: for any $\xi\in\mathcal H_{\mathrm{in}}^{s+r}$, its finite-energy spectral truncations converge to $\xi$ in Hilbert norm while their images converge in $\mathcal H_{\mathrm{out}}$ by \eqref{eq:sobolev-bound} at $s=0$, so graph closure identifies the two values.

\begin{corollary}[A finite ordered product]
\label{cor:finite-product-bound}
Let $A_j(f_j):\mathcal D_{j-1}\to\mathcal D_j$ ($1\leq j\leq m$) be a composable fixed list of boundary fields satisfying \eqref{eq:mode-bound} with integer exponents $r_j,b_j\geq 0$, and put
\[
 R=\sum_{j=1}^m r_j,
 \qquad s_j=s+\sum_{\ell=j+1}^m r_\ell.
\]
Then for every integer $s\geq 0$ and every $\xi\in\mathcal D_0$,
\begin{equation}\label{eq:product-Sobolev}
 \|A_m(f_m)\cdots A_1(f_1)\xi\|_s
 \leq
 \left(\prod_{j=1}^m C_{j,s_j}
           \|f_j\|_{H^{b_j+s_j+1}}\right)
 \|\xi\|_{s+R}.
\end{equation}
In particular, every finite ordered product extends to a continuous linear map $\mathcal H_0^{s+R}\to\mathcal H_m^s$ for each integer $s\geq 0$, and acts continuously $\mathcal D_0\to\mathcal D_m$ between the smooth domains.
\end{corollary}

\begin{proof}
Apply Lemma~\ref{lem:sobolev-lift} inductively from left to right, starting at $A_m(f_m)$ with output Sobolev order $s$. Since the $j$th step increases the required Sobolev order by $r_j$, successive composition yields the indices $s_j$ and the product estimate \eqref{eq:product-Sobolev}.
\end{proof}

\subsubsection{The zero-collar limit for one field}

For collar widths $t,u\geq 0$, let $E_{\mathrm{in}}(u)=e^{-uH_{\mathrm{in}}}$ and $E_{\mathrm{out}}(t)=e^{-tH_{\mathrm{out}}}$ denote the round heat semigroups on the source and target sectors. Both semigroups act as contractions on every energy Sobolev space. Whenever $u>0$, $E_{\mathrm{in}}(u)$ maps the full Hilbert space $\mathcal H_{\mathrm{in}}$ into $\mathcal D_{\mathrm{in}}$, so the product $\overline{A(f)}E_{\mathrm{in}}(u)$ is everywhere defined and bounded by Lemma~\ref{lem:sobolev-lift}; at $u=0$ we view $A(f)$ on its Sobolev domain $\mathcal H_{\mathrm{in}}^{s+r}$.

\begin{theorem}[Round collars can be removed from a fixed boundary field]
\label{thm:single-collar-removal}
For every integer $s\geq 0$ and all $t,u\geq 0$,
\begin{equation}\label{eq:uniform-collar-bound}
 \|E_{\mathrm{out}}(t)A(f)E_{\mathrm{in}}(u)\|
 _{\mathcal B(\mathcal H_{\mathrm{in}}^{s+r},
                    \mathcal H_{\mathrm{out}}^s)}
 \leq C_s\|f\|_{H^{b+s+1}}.
\end{equation}
Allowing one additional input energy derivative yields the quantitative norm rate
\begin{equation}\label{eq:single-rate}
 \begin{split}
 &\|E_{\mathrm{out}}(t)A(f)E_{\mathrm{in}}(u)-A(f)\|
 _{\mathcal B(\mathcal H_{\mathrm{in}}^{s+r+1},
                    \mathcal H_{\mathrm{out}}^s)}\\
 &\hspace{2cm}\leq C_s^\sharp(t+u)
                    \|f\|_{H^{b+s+2}}.
 \end{split}
\end{equation}
Without the extra input derivative, $E_{\mathrm{out}}(t)A(f)E_{\mathrm{in}}(u)\to A(f)$ strongly as operators $\mathcal H_{\mathrm{in}}^{s+r}\to\mathcal H_{\mathrm{out}}^s$ as $(t,u)\to(0,0)$ in $[0,\infty)^2$, and therefore in every smooth-domain seminorm on $\mathcal D_{\mathrm{in}}$. The same bounds and limits hold for the formal adjoint.
\end{theorem}

\begin{proof}
Contractivity of $E_{\mathrm{in}}(u)$ and $E_{\mathrm{out}}(t)$ on the Sobolev scale combines with Lemma~\ref{lem:sobolev-lift} to give \eqref{eq:uniform-collar-bound}. By the elementary inequality $|1-e^{-tx}|\leq tx$ ($x\geq 0$) and the spectral theorem,
\[
 \|(E(t)-1)\eta\|_s\leq t\|\eta\|_{s+1}
\]
for both $E=E_{\mathrm{in}}$ and $E=E_{\mathrm{out}}$. Decomposing the difference as
\[
 E_{\mathrm{out}}(t)A(f)E_{\mathrm{in}}(u)-A(f)
 =(E_{\mathrm{out}}(t)-1)A(f)E_{\mathrm{in}}(u)
   +A(f)(E_{\mathrm{in}}(u)-1),
\]
we estimate the first term via the spectral bound at order $s$ followed by \eqref{eq:sobolev-bound} at order $s+1$, and the second term via \eqref{eq:sobolev-bound} at order $s$ followed by the spectral bound at order $s+r$. Summing the two contributions proves \eqref{eq:single-rate}. Since finite-energy vectors are dense in $\mathcal H_{\mathrm{in}}^{s+r}$ and \eqref{eq:uniform-collar-bound} is uniform in $(t,u)\in[0,\infty)^2$, an $\varepsilon/3$ approximation argument yields strong convergence on $\mathcal H_{\mathrm{in}}^{s+r}$, and ranging over all $s\geq 0$ gives Fr\'echet convergence on $\mathcal D_{\mathrm{in}}$. The formal-adjoint assertion follows identically from the adjoint energy bounds established above.
\end{proof}

For strictly positive source width $u>0$, composing the fixed-charge closed-operator comparison \eqref{comparison-eq} with the round heat propagators identifies $E_{\mathrm{out}}(t)\overline{A(f)}E_{\mathrm{in}}(u)$ with the smeared conformal-net field flanked by the corresponding round annulus operators. Theorem~\ref{thm:single-collar-removal} thus provides a common zero-collar limit for the VOA and conformal-net realizations of the smeared field $A(f)$ on the Sobolev domains $\mathcal H_{\mathrm{in}}^{s+r}$. Furthermore, because the conformal Hamiltonians have finite heat trace at positive temperature, factoring
\[
 A(f)e^{-uH_{\mathrm{in}}}
 =\bigl(A(f)e^{-uH_{\mathrm{in}}/2}\bigr)
      e^{-uH_{\mathrm{in}}/2}
\]
and bounding the first factor in operator norm via spectral calculus on $(1+H_{\mathrm{in}})^r e^{-uH_{\mathrm{in}}/2}$ yields, for $0<u\leq 1$, the trace-class estimate
\begin{equation}\label{eq:positive-trace-bound}
 \|E_{\mathrm{out}}(t)A(f)E_{\mathrm{in}}(u)\|_1
 \leq C_r u^{-r}\,
       \operatorname{Tr}(e^{-uH_{\mathrm{in}}/2})
       \|f\|_{H^{b+1}}.
\end{equation}
Inequality \eqref{eq:positive-trace-bound} bridges the positive-collar trace-class regime and the zero-collar Sobolev regime, where convergence is governed by \eqref{eq:single-rate} without any trace-class assumption on negative powers of $1+H_{\mathrm{in}}$.

\subsubsection{Transported energy frames}

The Sobolev and collar-removal bounds interact cleanly with standard-form unitary transitions provided the energy frames are transported alongside the Hilbert spaces. Specifically, given unitaries $U_{\mathrm{in}}$ and $U_{\mathrm{out}}$, set
\[
 H_{\mathrm{in}}'=U_{\mathrm{in}}H_{\mathrm{in}}U_{\mathrm{in}}^*,
 \qquad
 H_{\mathrm{out}}'=U_{\mathrm{out}}H_{\mathrm{out}}U_{\mathrm{out}}^*,
 \qquad
 A'(f)=U_{\mathrm{out}}A(f)U_{\mathrm{in}}^*.
\]
By unitary functional calculus,
\[
 e^{-tH_{\mathrm{out}}'}A'(f)e^{-uH_{\mathrm{in}}'}
 =U_{\mathrm{out}}
      e^{-tH_{\mathrm{out}}}A(f)e^{-uH_{\mathrm{in}}}
   U_{\mathrm{in}}^*,
\]
so every estimate of Lemma~\ref{lem:sobolev-lift} and Theorem~\ref{thm:single-collar-removal} transfers with identical constants to the transported Sobolev scale $\mathcal H_{\mathrm{in}}^{\prime s}=U_{\mathrm{in}}\mathcal H_{\mathrm{in}}^s$ and $\mathcal H_{\mathrm{out}}^{\prime s}=U_{\mathrm{out}}\mathcal H_{\mathrm{out}}^s$, without requiring the standard-form transition unitaries to preserve an untransported $L_0$-smooth domain.

In particular, on each completed Connes-fusion space we pull back the physical output Hamiltonian via the evaluation unitary $\Phi^I_{ijk}$ by setting
\[
 H_{\mathcal F,I}=(\Phi^I_{ijk})^*H_{ik}\Phi^I_{ijk},
\]
so that the conformal energy on the completed relative tensor product is canonically determined by its evaluated output action. By Proposition~\ref{prop:hilbert-comparison}, the change-of-cut comparison unitary $\Gamma_{I\leftarrow J}^{ijk}$ satisfies
\[
 \Gamma_{I\leftarrow J}^{ijk}H_{\mathcal F,J}
   =H_{\mathcal F,I}\Gamma_{I\leftarrow J}^{ijk}
\]
as an equality of self-adjoint operators with transported domains, and therefore acts isometrically across all fusion Sobolev spaces while intertwining every associated heat semigroup and spectral projection.

\subsection{Joint boundary distributions and ordered zero-collar sewing}
\label{sec:sobolev-distributions}

We now extend the fixed-field Sobolev estimates from factorized products of one-variable test functions to arbitrary smooth joint test functions on the multi-point configuration space, including test functions whose support meets collision diagonals. In doing so, the radial ordering of the insertions selects a canonical operator-valued boundary distribution and permits all intermediate heat collars and spectral cutoffs to be removed simultaneously at arbitrary relative rates.

\subsubsection{Cylinder modes and a joint distribution estimate}

Fix a composable sequence of homogeneous boundary fields (incorporating their bounded multiplicity morphisms) acting across physical sectors $\mathcal H_0,\ldots,\mathcal H_m$. For the $j$th fixed homogeneous charge vector $u_j$ of conformal weight $\Delta_j=\operatorname{wt}(u_j)$, pass to the cylindrical normalization
\[
 \mathsf A_j(\theta)
   =e^{i\Delta_j\theta}\mathcal Y_j(u_j,e^{i\theta})
   =\sum_{\nu}\mathsf A_j[\nu]e^{-i\nu\theta},
\]
from which the planar smearing convention is recovered by absorbing the fixed smooth phase and density factor into the test function. Reindexing by the energy-transfer frequency $\nu=n+1-\Delta_j$ casts rotation covariance into the form
\begin{equation}\label{eq:energy-transfer}
 H_j\mathsf A_j[\nu]-\mathsf A_j[\nu]H_{j-1}
   =-\nu\mathsf A_j[\nu],
\end{equation}
preserving polynomial energy boundedness and all smooth-domain estimates. Writing $r_j$ and $b_j$ for the integer exponents of the $j$th field in \eqref{eq:mode-bound} and adjusting constants to absorb the shift $1-\Delta_j$, the pre-summation step in the proof of Lemma~\ref{lem:sobolev-lift} gives
\begin{equation}\label{eq:mode-scale}
 \|\mathsf A_j[\nu]\xi\|_v
 \leq C_{j,v}(1+|\nu|)^{b_j+v}\|\xi\|_{v+r_j},
 \qquad v\in\mathbb N_0.
\end{equation}

Along any single irreducible charge path, the active frequencies $\nu$ lie in fixed cosets of $\mathbb Z$, while finite direct sums superpose finitely many such paths. Since every conformal weight in the $\mathrm{SU}(2)_{10}$ model belongs to $\frac1{48}\mathbb Z$, all active frequencies become integers on the $48$-fold angular cover of each circle. We may therefore perform uniform multi-variable Fourier estimates on the $48$-fold cover while retaining the geometric argument markings on the physical charts as part of the boundary data (equivalently, one may expand in twisted Fourier series directly on each original argument chart).

Put
\[
 R=\sum_{j=1}^m r_j,\qquad
 \kappa_j(s)=b_j+s+\sum_{\ell=j+1}^m r_\ell,
\]
and write $\boldsymbol\kappa(s)=(\kappa_1(s),\ldots,\kappa_m(s))$. For a smooth joint test function $F$ on the product of $m$ copies of the $48$-fold angular cover, define the weighted $\ell^1$-Fourier seminorm
\begin{equation}\label{eq:test-seminorm}
 p_{\boldsymbol\kappa(s)}(F)
 =\sum_{\boldsymbol\nu}
    |\widehat F(\boldsymbol\nu)|
       \prod_{j=1}^m(1+|\nu_j|)^{\kappa_j(s)},
\end{equation}
where $\widehat F(\boldsymbol\nu)$ is computed by integrating $F(\boldsymbol\theta)e^{-i\sum_j\nu_j\theta_j}$ against normalized Haar measure $\prod_{j=1}^m d\theta_j/(2\pi\cdot 48)$ on the cover, and where the sum runs over the full frequency lattice (with inactive charge-path frequencies acting by zero). In particular, a physical joint test function $f$ smeared on its argument chart under the planar convention $\prod_{j=1}^m \mathcal Y_j(u_j,e^{i\theta_j})f_j(e^{i\theta_j})e^{i\theta_j}\,d\theta_j/(2\pi)$ corresponds on the cover to $F(\boldsymbol\theta)=48^m e^{i\sum_j(1-\Delta_j)\theta_j}f(\boldsymbol\theta)$, the factor $48^m$ compensating for the normalized cover measure, with compactly supported chart functions extended smoothly by zero. By the Cauchy--Schwarz inequality, every seminorm \eqref{eq:test-seminorm} is continuous on the smooth test space:
\[
 p_{\boldsymbol\kappa(s)}(F)\leq C\|F\|_{H^M}
 \quad\text{whenever}\quad
 M>\sum_{j=1}^m\kappa_j(s)+\frac m2.
\]

\begin{theorem}[A joint operator-valued boundary distribution]
\label{thm:joint-distribution}
For every integer $s\geq 0$, the multi-mode series
\begin{equation}\label{eq:distribution-series}
 \mathsf B(F)\xi
 =\sum_{\boldsymbol\nu}
     \widehat F(\boldsymbol\nu)
     \mathsf A_m[\nu_m]\cdots\mathsf A_1[\nu_1]\xi
\end{equation}
converges absolutely in $\mathcal H_m^s$ for every $\xi\in\mathcal H_0^{s+R}$ and satisfies
\begin{equation}\label{eq:joint-bound}
 \|\mathsf B(F)\|_{\mathcal B(\mathcal H_0^{s+R},\mathcal H_m^s)}
 \leq C_s p_{\boldsymbol\kappa(s)}(F).
\end{equation}
Thus $F\mapsto\mathsf B(F)$ defines a continuous operator-valued distribution on the full smooth configuration test space, including test functions whose support meets collision diagonals. For every factorized test $F(\boldsymbol\theta)=\prod_{j=1}^m f_j(\theta_j)$,
\[
 \mathsf B(F)\xi
   =\mathsf A_m(f_m)\cdots\mathsf A_1(f_1)\xi,
\]
and restricting the closed smeared fields of the conformal net to the same energy Sobolev domains produces the identical joint distribution.
\end{theorem}

\begin{proof}
Iterating the single-mode bound \eqref{eq:mode-scale} from $\mathsf A_m[\nu_m]$ rightward to $\mathsf A_1[\nu_1]$ yields
\[
 \|\mathsf A_m[\nu_m]\cdots\mathsf A_1[\nu_1]\xi\|_s
 \leq C_s
   \prod_{j=1}^m(1+|\nu_j|)^{\kappa_j(s)}\|\xi\|_{s+R}.
\]
Summing against $|\widehat F(\boldsymbol\nu)|$ establishes absolute convergence in the Banach space $\mathcal B(\mathcal H_0^{s+R},\mathcal H_m^s)$ together with \eqref{eq:joint-bound} for arbitrary smooth joint tests $F$. When $F(\boldsymbol\theta)=\prod_{j=1}^m f_j(\theta_j)$ is decomposable, absolute convergence justifies Fubini rearrangements of the $m$-fold sum, identifying $\mathsf B(F)\xi$ with the ordered product $\mathsf A_m(f_m)\cdots\mathsf A_1(f_1)\xi$.

By Theorem~\ref{comparison} and Lemma~\ref{lem:sobolev-lift}, each individual VOA field $\mathsf A_j(f_j)$ agrees on its Sobolev domain with the restriction of the corresponding closed conformal-net field, so the two realizations coincide on all decomposable tests and hence by linearity on finite sums thereof. Given a general joint test $F$ compactly supported in a product of argument charts, select one-variable smooth cutoffs equal to $1$ on a neighborhood of each coordinate projection of $\operatorname{supp} F$, and multiply the Fourier partial sums of $F$ by the tensor product of these cutoffs. The resulting sequence of finite sums of localized decomposable tests converges to $F$ in every $C^\infty$ seminorm, so the continuous estimate \eqref{eq:joint-bound} extends the VOA--net equality to $F$. A finite partition of unity covers arbitrary unions of product charts, and summing over finitely many irreducible charge paths and multiplicity labels preserves all assertions.
\end{proof}

Observe that pairing $\mathsf B(F)$ against a test function $F$ supported across a collision diagonal integrates over all $m$ independent angular coordinates; pulling $\mathsf B$ back to a lower-dimensional collision submanifold is a distinct analytical operation that would require additional microlocal estimates.

\subsubsection{Independent heat parameters and intermediate energy cutoffs}

At each external or intermediate sector $\mathcal H_j$ ($0\leq j\leq m$), introduce the round heat contraction and spectral projection
\[
 E_j(\tau_j)=e^{-\tau_jH_j},\qquad
 P_j(N_j)=\mathbf1_{[0,N_j]}(H_j),
 \qquad \tau_j\geq 0,
\]
with the convention $P_j(\infty)=1$. Inserting $E_j(\tau_j)P_j(N_j)$ on every sector $\mathcal H_j$ ($0\leq j\leq m$) inside each mode word of \eqref{eq:distribution-series} defines the regularized joint-test operator $\mathsf B_{\boldsymbol\tau,\mathbf N}(F)$.

\begin{theorem}[Joint zero-collar and spectral-cutoff limits]
\label{thm:joint-Abel}
The regularized operators $\mathsf B_{\boldsymbol\tau,\mathbf N}(F)$ satisfy \eqref{eq:joint-bound} uniformly for all $\tau_j\geq 0$ and $N_j\in[0,\infty]$. Moreover, for every integer $q\geq 1$,
\begin{equation}\label{eq:joint-rate}
 \begin{split}
 &\|\mathsf B_{\boldsymbol\tau,\mathbf N}(F)-\mathsf B(F)\|
 _{\mathcal B(\mathcal H_0^{s+R+q},\mathcal H_m^s)}
 \\
 &\quad\leq C_{s,q}\,p_{\boldsymbol\kappa(s)+q}(F)
 \left(\sum_{j=0}^m\tau_j
        +\sum_{j=0}^m(1+N_j)^{-q}\right),
 \end{split}
\end{equation}
where $\boldsymbol\kappa(s)+q$ denotes componentwise addition of $q$ and $(1+\infty)^{-q}=0$. In particular, all collar widths $\tau_j\to 0$ and energy cutoffs $N_j\to\infty$ may be removed jointly at arbitrary relative rates, in operator norm on $\mathcal H_0^{s+R+q}$ and strongly on $\mathcal H_0^{s+R}$.
\end{theorem}

\begin{proof}
Because $E_j(\tau_j)$ and $P_j(N_j)$ are contractions on every Sobolev space $\mathcal H_j^v$, inserting them leaves the single-word constant and exponents in the proof of Theorem~\ref{thm:joint-distribution} unchanged, yielding the uniform bound \eqref{eq:joint-bound}.

For any $v\geq 0$ and integer $q\geq 1$, spectral calculus on $H_j\geq 0$ gives
\[
 \|(E_j(\tau)-1)\zeta\|_v
       \leq\tau\|\zeta\|_{v+1},\qquad
 \|(P_j(N)-1)\zeta\|_v
       \leq(1+N)^{-q}\|\zeta\|_{v+q},
\]
and therefore, since $\|\zeta\|_{v+1}\leq\|\zeta\|_{v+q}$,
\[
 \|(E_j(\tau)P_j(N)-1)\zeta\|_v
 \leq\bigl(\tau+(1+N)^{-q}\bigr)\|\zeta\|_{v+q}.
\]
Telescoping the difference between the regularized mode word and the unregularized mode word one sector at a time, we estimate the factors to the left of the $j$th difference at their original Sobolev orders and the factors to the right with $q$ additional derivatives. Every resulting mode weight is bounded componentwise by $\boldsymbol\kappa(s)+q$, while the input vector is measured at order at most $s+R+q$; summing the absolutely convergent Fourier series establishes \eqref{eq:joint-rate}. Finally, approximating an arbitrary $\xi\in\mathcal H_0^{s+R}$ by finite-energy vectors and combining the uniform bound with \eqref{eq:joint-rate} proves strong convergence on $\mathcal H_0^{s+R}$ (and hence convergence in every Fr\'echet seminorm on $\mathcal D_0$) without restriction on the relative rates of $(\boldsymbol\tau,\mathbf N)$.
\end{proof}

\subsubsection{Joint boundary values in the completed Connes fusion}

To lift the joint boundary distribution to completed Connes fusion, we invoke the local support hypotheses of our bounded bimodule construction. Fix a boundary path $i_0\to i_1\to\cdots\to i_m$, an initial smooth state $\xi\in\mathcal H_{a,i_0}^{\infty}$, and any parenthesized completed iterated corner fusion $\mathcal F_I(\mathrm{path})$ over a marked cut $\widetilde I$, equipped with its independently constructed unitary evaluation map
\[
 \Phi_I:\mathcal F_I(\mathrm{path})
                 \longrightarrow\mathcal H_{a,i_m}.
\]
In the following corollary, joint test functions have compact support in a compatible common-cut argument chart, ensuring that all one-variable local smearings used to build bounded Connes labels are localized inside $I$.

\begin{corollary}[Joint boundary distributions commute with fusion]
\label{cor:Connes-distribution}
For a decomposable local test function, form the bounded iterated Connes-fusion vectors from the local polar and modular approximants of Proposition~\ref{core-fusion} and pass to their prescribed ordered limits. This assignment extends uniquely by continuity to all smooth joint tests $F$ compactly supported in the common-cut chart, defining a continuous $\mathcal F_I(\mathrm{path})$-valued distribution $\mathsf D_I(F;\xi)$ that satisfies
\begin{equation}\label{eq:fusion-distribution-evaluation}
 \Phi_I\mathsf D_I(F;\xi)=\mathsf B(F)\xi,\qquad
 \mathsf D_I(F;\xi)=\Phi_I^*\mathsf B(F)\xi.
\end{equation}
Along any compatible marked overlap chain, the iterated common-Gram comparison $\Gamma^{\mathrm{path}}_{I\leftarrow J}$ intertwines these assignments:
\begin{equation}\label{eq:fusion-distribution-Gamma}
 \Gamma^{\mathrm{path}}_{I\leftarrow J}\mathsf D_J(F;\xi)
   =\mathsf D_I(F;\xi).
\end{equation}
Moreover, every parenthesization of the iterated Connes product evaluates to the same distribution $\mathsf B(F)\xi$, and the local assignments patch consistently under partitions of unity subordinate to any finite cover by compatible common-cut charts. Finally, pulling back the joint heat and spectral-cutoff limits of Theorem~\ref{thm:joint-Abel} via $\Phi_I^*$ yields the identical convergence rates in the fusion Sobolev scale generated by $\widehat H_I=\Phi_I^*H_{a,i_m}\Phi_I$.
\end{corollary}

\begin{proof}
When $F$ is a localized decomposable test, the bounded iterated Connes vectors are constructed intrinsically in $\mathcal F_I(\mathrm{path})$ prior to invoking $\Phi_I^*$, and $\Phi_I$ maps them to the corresponding bounded approximating operator products on $\mathcal H_{a,i_m}$. By Proposition~\ref{core-fusion} together with the fixed-field energy bounds of Section~\ref{sec:energy-collar-bounds}, taking the prescribed ordered limits of those approximants produces $\mathsf B(F)\xi$; unitarity of $\Phi_I$ therefore implies convergence of the fusion vectors themselves to a limit $\mathsf D_I(F;\xi)$ satisfying $\Phi_I\mathsf D_I(F;\xi)=\mathsf B(F)\xi$.

Extending linearly to finite sums of localized decomposable tests, we see from unitarity of $\Phi_I$ and the joint estimate \eqref{eq:joint-bound} that the resulting vector depends only on the sum $F$ and varies continuously in the smooth joint-test topology. Since localized finite sums of product tests are dense in the space of smooth tests compactly supported in the common-cut chart (as shown in the proof of Theorem~\ref{thm:joint-distribution}), completeness of $\mathcal F_I(\mathrm{path})$ furnishes the unique continuous extension $\mathsf D_I(F;\xi)$ satisfying \eqref{eq:fusion-distribution-evaluation}.

Iterating Proposition~\ref{prop:hilbert-comparison} together with the fixed associators gives $\Phi_I\Gamma^{\mathrm{path}}_{I\leftarrow J}=\Phi_J$, which combines with \eqref{eq:fusion-distribution-evaluation} to yield \eqref{eq:fusion-distribution-Gamma} as well as independence of parenthesization after evaluation. Compatibility on chart overlaps then follows immediately, and passing to a common refinement of finite partitions of unity establishes the gluing statement. Lastly, because $\Phi_I^*$ is unitary from the output Sobolev scale of $H_{a,i_m}$ onto the fusion Sobolev scale of $\widehat H_I=\Phi_I^*H_{a,i_m}\Phi_I$, applying $\Phi_I^*$ transports the norm and strong limits of Theorem~\ref{thm:joint-Abel} verbatim to $\mathcal F_I(\mathrm{path})$.
\end{proof}

\begin{remark}[Role of local approximants versus global energy regularizers]
In Corollary~\ref{cor:Connes-distribution}, the local polar-cutoff and modular approximants used to build bounded Connes vectors retain the sequential limit order of Proposition~\ref{core-fusion}, because unbounded smeared fields act on the Sobolev scale rather than as bounded bimodule operators on the relative tensor product. By contrast, the joint collar and spectral regularizers of Theorem~\ref{thm:joint-Abel} are formed from round heat semigroups and $L_0$-spectral projections—which are global energy operators pulled back via $\widehat H_I=\Phi_I^*H_{a,i_m}\Phi_I$ rather than local relative-module morphisms—and transform under geometric cut changes together with the transported energy frames and external states.
\end{remark}

\subsubsection{The radially ordered VOA boundary value}

We next verify that the operator-valued distribution $\mathsf B$ of Theorem~\ref{thm:joint-distribution} is precisely the distributional boundary value of the holomorphic VOA correlation functions from the radially ordered tube. Suppose first that $\xi\in\mathcal H_0$ and $\eta\in\mathcal H_m$ are homogeneous eigenvectors of conformal energies $E_0$ and $E_m$ (general finite-energy external states follow by finite linear combination). By the energy-transfer relation \eqref{eq:energy-transfer}, any mode word $\mathsf A_m[\nu_m]\cdots\mathsf A_1[\nu_1]\xi$ contributing nontrivially to $\langle\eta,\mathsf B(F)\xi\rangle$ passes through intermediate conformal energies satisfying
\begin{equation}\label{eq:intermediate-energy}
 E_j=E_0-\sum_{\ell=1}^j\nu_\ell\geq 0,\qquad
 \sum_{\ell=1}^m\nu_\ell=E_0-E_m.
\end{equation}
Because \eqref{eq:intermediate-energy} follows directly from $H_j\geq 0$ and \eqref{eq:energy-transfer}, it holds intrinsically as a spectral support condition on the mode expansion without selecting an auxiliary orthonormal basis of intermediate states.

\begin{proposition}[Ordered radial boundary prescription]
\label{prop:radial-boundary}
On the radially ordered tube
\[
 y_1>y_2>\cdots>y_m>0,\qquad
 z_j=e^{i\theta_j-y_j},
\]
the scalar matrix coefficient of the cylindrical VOA product
\begin{equation}\label{eq:radial-product}
 W_{\mathbf y}(\boldsymbol\theta)
 =
 \left\langle\eta,
  \mathsf A_m(\theta_m+iy_m)\cdots
  \mathsf A_1(\theta_1+iy_1)\xi\right\rangle
\end{equation}
admits an absolutely convergent multiple mode series defining a holomorphic function of $(\theta_1+iy_1,\ldots,\theta_m+iy_m)$, whose distributional boundary value is
\[
 \lim_{\mathbf y\to 0}
 \int F(\boldsymbol\theta)
      W_{\mathbf y}(\boldsymbol\theta)\,d\mu_{48}^{\otimes m}(\boldsymbol\theta)
 =\langle\eta,\mathsf B(F)\xi\rangle
\]
for every smooth joint test function $F$ on the chosen argument charts, as the positive radial gaps $y_1-y_2,\ldots,y_{m-1}-y_m,y_m$ tend independently to zero.
\end{proposition}

\begin{proof}
Summing by parts with \eqref{eq:intermediate-energy} rewrites the radial damping factor of each active mode word as
\begin{equation}\label{eq:radial-multiplier}
 e^{\sum_j\nu_jy_j}
 =
 e^{E_0y_1-E_my_m}
 \prod_{j=1}^{m-1}e^{-E_j(y_j-y_{j+1})}.
\end{equation}
Since $1+|\nu_j|=1+|E_{j-1}-E_j|\leq(1+E_{j-1})(1+E_j)$, the mode-word norm bound in the proof of Theorem~\ref{thm:joint-distribution} grows at most polynomially in the intermediate energies $E_1,\ldots,E_{m-1}$. Along each of the finitely many irreducible charge paths, $E_j$ ranges over a shifted lattice $h_j+\mathbb N_0$, so every strictly positive radial gap $y_j-y_{j+1}>0$ supplies exponential damping in $E_j$. Consequently, the multiple mode series—together with all of its termwise complex derivatives—converges absolutely and locally uniformly on the tube $\{y_1>\cdots>y_m>0\}$, proving holomorphy of $W_{\mathbf y}$ and identifying it with the VOA correlation function on its radially ordered convergence domain. In particular, setting $D_j=\kappa_j(0)+\kappa_{j+1}(0)$ and using the elementary bound $\sum_{n\geq 0}(1+n)^D e^{-\sigma n}\leq C_D\sigma^{-D-1}$ ($0<\sigma\leq1$), we obtain on any fixed finite external-energy band the moderate-growth estimate
\[
 |W_{\mathbf y}(\boldsymbol\theta)|
 \leq C_{\xi,\eta}
       \prod_{j=1}^{m-1}(y_j-y_{j+1})^{-D_j-1}
\]
for $0<y_j-y_{j+1}\leq 1$ and bounded $y_1$.

Furthermore, \eqref{eq:energy-transfer} expresses the radially damped product on finite-energy matrix coefficients in terms of round heat semigroups:
\[
 \begin{split}
 &\mathsf A_m(\theta_m+iy_m)\cdots
   \mathsf A_1(\theta_1+iy_1)\xi\\
 &\quad=e^{-y_mH_m}\mathsf A_m(\theta_m)
    e^{-(y_{m-1}-y_m)H_{m-1}}\cdots
    e^{-(y_1-y_2)H_1}\mathsf A_1(\theta_1)e^{y_1H_0}\xi,
 \end{split}
\]
understood either through its absolutely convergent scalar mode expansion or after pairing against a smooth joint test function $F$. Because $\xi$ has finite energy, $e^{y_1H_0}\xi\to\xi$ in every Sobolev norm as $y_1\to 0$; applying Theorem~\ref{thm:joint-Abel} with $\tau_0=0$, $\tau_j=y_j-y_{j+1}$ ($1\leq j<m$), and $\tau_m=y_m$ (with $N_j=\infty$) then yields $\int F(\boldsymbol\theta)W_{\mathbf y}(\boldsymbol\theta)\,d\mu_{48}^{\otimes m}(\boldsymbol\theta)\to\langle\eta,\mathsf B(F)\xi\rangle$ as the positive gaps vanish independently.
\end{proof}

Proposition~\ref{prop:radial-boundary} thus constructs a canonical distributional extension of the ordered correlation function across all collision diagonals. In Section~\ref{sec:ordered-spectral-rigidity} below (Lemma~\ref{lem:spectral-uniqueness} and Theorem~\ref{thm:spectral-contact-rigidity}), the nonnegativity of the intermediate energies \eqref{eq:intermediate-energy} will endow this extension with a spectral uniqueness property ruling out any extraneous diagonal contact terms within the same ordered spectral cone.

\subsubsection{OPE and channel identities with a common boundary prescription}

Fix finite-energy external states, homogeneous inserted charge vectors, their argument lifts, and a terminal radial ordering. On nonempty complex sewing overlaps, independently convergent VOA product and iterate (or finite fusion-tree) expressions are related by the fixed associator and multiplication tensors of Theorem~\ref{fp-module-associativity}. Analytically continuing such an identity along a configuration-space path $\gamma$ while tracking the chosen argument branches transforms the universal intertwiner block frame by a finite-dimensional unitary matrix $B_\gamma$, so a channel-coefficient row $\mathbf t$ must be transported contragrediently by $\mathbf t'=\mathbf t B_\gamma^{-1}$ in order to preserve the paired amplitude—the dual convention introduced in Section~\ref{subsec:geometric-conventions} and developed systematically for general parenthesized framed braids in Section~\ref{sec:braided-channel-transport} below (see \eqref{eq:coefficient-transport} and Proposition~\ref{prop:charged-comparison}).

\begin{theorem}[Distributional compatibility of a prescribed channel change]
\label{thm:OPE-boundary}
Suppose two independently specified channel expressions coincide on a nonempty complex sewing overlap by one of the established VOA product--iterate or finite-tree identities, and continue both holomorphically along a common configuration-space path $\gamma$ (retaining argument branches) into a specified terminal radial tube. Transport the full channel-coefficient row according to the contragredient rule of Section~\ref{subsec:geometric-conventions} and \eqref{eq:coefficient-transport},
\[
 \mathbf t'=\mathbf t B_\gamma^{-1},
\]
and write the resulting finite linear combination of terminal ordered-product distributions as
\[
 \mathsf B_{\mathbf t'}(F)
   =\sum_\alpha t'_\alpha\mathsf B_\alpha(F),
\]
where each summand $\mathsf B_\alpha$ is the joint operator-valued distribution constructed in Theorem~\ref{thm:joint-distribution} for its composable sequence of intertwiners.

Then both continued channel expressions admit the identical ordered distributional boundary value $\mathsf B_{\mathbf t'}(F)$ across the full configuration test space, including on test functions meeting collision diagonals. Whenever the terminal combination is realized by legal boundary words (or a specified finite linear combination thereof), $\mathsf B_{\mathbf t'}(F)$ coincides with the joint distribution of the corresponding closed conformal-net boundary fields, and, for tests supported in a compatible common-cut chart, Corollary~\ref{cor:Connes-distribution} furnishes its completed Connes-fusion realization; more generally, a channel transport whose terminal row leaves a single boundary path remains well defined in the full channel space without factoring through the original boundary path. In particular, for a pure parenthesization change, $B_\gamma$ is the associator matrix of \eqref{fp-racah-tree-direction} (retaining all linking coefficients and multiplicity labels); whenever $B_\gamma=1$ the boundary distribution is $\mathsf B_{\mathbf t}(F)$, whereas in general the transported row $\mathbf t'$ is indispensable.
\end{theorem}

\begin{proof}
By hypothesis, the two finite-energy holomorphic matrix coefficients coincide on a nonempty open sewing overlap, so analytic continuation preserves their equality along $\gamma$ into the terminal radial tube. Because continuation transforms the terminal basis of universal intertwiner blocks by $B_\gamma$, pairing with $\mathbf t$ rewrites the terminal holomorphic amplitude as the finite linear combination weighted by $\mathbf t'=\mathbf t B_\gamma^{-1}$ (the elementary contragredient pairing identity of Section~\ref{subsec:geometric-conventions}, verified in full braided generality in \eqref{eq:coefficient-transport} and Proposition~\ref{prop:charged-comparison} below).

Since every fixed intertwiner in each terminal summand satisfies the affine polynomial energy bounds, Proposition~\ref{prop:radial-boundary} applies to each ordered product individually—before or after contracting finite channel indices—and shows that the finite sum converges as the terminal radial gaps vanish to the joint distribution $\mathsf B_{\mathbf t'}(F)$. Because the two continued holomorphic functions are equal throughout the terminal tube, they share the same distributional boundary value $\mathsf B_{\mathbf t'}(F)$ on every smooth joint test function $F$.

Finally, when the terminal combination consists of legal boundary words, Theorem~\ref{thm:joint-distribution} identifies each summand $\mathsf B_\alpha(F)$ with its conformal-net boundary distribution and Corollary~\ref{cor:Connes-distribution} supplies its completed Connes-fusion vector for tests supported in a compatible common-cut chart; because the associator, linking tensors, and channel transports act by finite-dimensional matrices on the channel and multiplicity spaces, linearity commutes directly with joint smearing and the zero-collar limit.
\end{proof}

\begin{remark}[Scope of channel continuation, coordinate invariance, and cyclic traces]
The continuation in Theorem~\ref{thm:OPE-boundary} uses the following conventions.
\begin{enumerate}[label=(\roman*)]
\item \emph{Spectral characterization.} For homogeneous external states, equality on any nonempty noncolliding open set determines the terminal distribution among candidates with the same rotation character and ordered intermediate-energy support (Theorem~\ref{thm:spectral-contact-rigidity}). Finite-energy states are treated componentwise.
\item \emph{Order of summation and boundary passage.} In Theorem~\ref{thm:OPE-boundary}, an infinite iterate or OPE series is first summed on its complex convergence domain, continued holomorphically along $\gamma$, and smeared against a joint test function $F$ on all $m$ configuration variables before taking $\mathbf y\to 0$. Interchanging the zero-collar limit with an infinite descendant sum directly at a collision, or restricting the resulting distribution to a lower-dimensional collision locus, lies beyond fixed-order Sobolev bounds and requires a separate renormalized-product analysis. Likewise, distinct terminal radial orderings impose distinct positive-energy cones and can differ by explicit diagonal contact terms (Proposition~\ref{prop:current-contact}).
\item \emph{Coordinate changes.} A diffeomorphism of the full configuration chart transports the tested distribution by pullback, with the corresponding density Jacobian. A prescribed change of VOA sewing coordinates also transports the inserted states before the boundary limit is taken.
\item \emph{Cyclic traces.} A cyclic trace requires a trace-class estimate for the operator being traced. The graph theorem allows identity edge propagation when its vertices remain trace class. A positive heat factor can supply a separate trace-class estimate as in \eqref{eq:positive-trace-bound}. Removing the last source of trace-class control requires a further estimate.
\end{enumerate}
\end{remark}

\subsection{Spectral uniqueness at the collision diagonals}
\label{sec:ordered-spectral-rigidity}

For a fixed radial ordering, every intermediate conformal energy is nonnegative. For homogeneous external states, factoring out their overall rotation character confines the Fourier support of the boundary distribution to a translated nonnegative orthant in the angular gap coordinates. By an elementary multidimensional boundary-uniqueness principle for one-sided Fourier series, any such distribution is determined on the entire configuration torus—including across all collision diagonals—by its restriction to an arbitrary nonempty open set.

\subsubsection{Uniqueness for one-sided Fourier support}

Equip $\mathbb T=\mathbb R/2\pi\mathbb Z$ with normalized Haar measure, and write $\widehat u(n)=\langle u,e^{-in\theta}\rangle$ for the Fourier coefficients of a distribution $u\in\mathcal D'(\mathbb T^d)$, with the distributional pairing taken complex-linear in the test function.

\begin{lemma}[Uniqueness from an open rectangle]
\label{lem:spectral-uniqueness}
Let $u\in\mathcal D'(\mathbb T^d)$ have Fourier support contained in $\ell+\mathbb N_0^d$ for some $\ell\in\mathbb Z^d$. If the restriction of $u$ to one nonempty open rectangle is zero, then $u=0$.
\end{lemma}

\begin{proof}
Multiplying $u$ by $e^{-i\ell\cdot\theta}$ reduces the claim to $\ell=0$ (with $0\in\mathbb N$). When $d=1$, set $\zeta=e^{i\theta}$ and consider the Cauchy transform
\[
 C(z)=\left\langle u,\frac{\zeta}{\zeta-z}\right\rangle,
 \qquad z\in\mathbb C\setminus\mathbb T.
\]
Expanding the kernel in geometric series shows that $C(z)=\sum_{n\geq 0}\widehat u(n)z^n$ for $|z|<1$, whereas $C(z)=-\sum_{n\geq 1}\widehat u(-n)z^{-n}=0$ for $|z|>1$. If $u$ vanishes on a nonempty open arc $I\subset\mathbb T$, choose a closed sub-arc $I_0\subset I$ disjoint from $\operatorname{supp} u$ and multiply the Cauchy kernel by a smooth cutoff on $\mathbb T$ equal to $1$ on a neighborhood of $\operatorname{supp} u$ and $0$ near $I_0$. Because the modified kernel depends holomorphically on $z$ in a neighborhood of $I_0$, $C(z)$ continues holomorphically from $\{|z|<1\}$ across $I_0$ into $\{|z|>1\}$, where it vanishes identically. By the identity theorem, $C(z)\equiv 0$ on the open unit disc, so $\widehat u(n)=0$ for all $n$ and hence $u=0$.

For $d>1$, suppose $u$ vanishes on the open rectangle $I_1\times\cdots\times I_d$. Pairing $u$ against an arbitrary smooth test function in $(\theta_2,\ldots,\theta_d)$ compactly supported in $I_2\times\cdots\times I_d$ produces a one-variable distribution on $\mathbb T$ whose Fourier support lies in $\mathbb N$ and which vanishes on $I_1$. By the one-dimensional case, this partial pairing vanishes on all of $\mathbb T$; by density of finite sums of tensor-product test functions, $u$ vanishes on $\mathbb T\times I_2\times\cdots\times I_d$. Repeating the argument successively in the remaining $d-1$ coordinates yields $u=0$ on $\mathbb T^d$.
\end{proof}

\subsubsection{The ordered spectral cone}

Fix homogeneous charge vectors, an admissible composable sequence of boundary fields $A_m,\ldots,A_1$, and homogeneous external energy eigenvectors $H_0\xi=E_0\xi$ and $H_m\eta=E_m\eta$. In cylindrical normalization,
\[
 A_j(\theta)=\sum_n A_j(n)e^{-in\theta},\qquad
 H_jA_j(n)-A_j(n)H_{j-1}=-nA_j(n),
\]
which differs from the planar smearing convention only by the fixed smooth factor $e^{ih_{u_j}\theta}$ on each argument chart. Every nonzero matrix coefficient of a mode word passes through intermediate energies $E_j\geq 0$ with $n_j=E_{j-1}-E_j$. Introducing the overall rotation variable and consecutive angular gaps
\[
 t=\theta_m,\qquad s_j=\theta_j-\theta_{j+1}
 \quad(1\leq j<m),
\]
we may rewrite the angular phase $\exp\bigl(-i\sum_{j=1}^m n_j\theta_j\bigr)$ via Abel summation as
\begin{equation}\label{eq:spectral-gap-factor}
 \exp\left(i(E_m-E_0)t+i\sum_{j=1}^{m-1}(E_j-E_0)s_j\right).
\end{equation}
After dividing by $\exp\bigl(i(E_m-E_0)t-iE_0\sum_{j=1}^{m-1}s_j\bigr)$, the amplitude is independent of $t$ and its gap frequencies lie in the nonnegative intermediate spectra. Since the affine ground weights are $h_a=a(a+2)/48$ and descendants have integral level, every such frequency belongs to $\frac1{48}\mathbb Z_{\geq0}$. On circles of length $96\pi$, the change $s_j=48\varphi_j$ gives integral frequencies in $\varphi_j$. Argument lifts and continuation paths remain separate geometric data.

\begin{theorem}[Rigidity of the ordered collision extension]
\label{thm:spectral-contact-rigidity}
Fix the homogeneous charges, the composable boundary sequence, the argument lifts, and the homogeneous external energy eigenvectors $\xi,\eta$. Within the class of distributions on the configuration space whose external rotation character and nonnegative intermediate-energy support have the form \eqref{eq:spectral-gap-factor}, the correlation amplitude is uniquely determined by its restriction to any nonempty open set of noncolliding configurations.

In particular, agreement of the VOA and net distributions on such an open set implies agreement across the collision diagonals once the same character and spectral condition have been established. A distribution in this class supported on the diagonals must vanish. Apply the assertion componentwise to the energy decompositions of finite-energy external vectors and take finite sums over multiplicity labels. Equality of the resulting operator-valued distributions extends to their stated Sobolev domains by continuity.
\end{theorem}

\begin{proof}
When $m=1$, factoring out the external character $e^{i(E_1-E_0)t}$ leaves a translation-invariant distribution on the circle, hence a constant determined by any nonempty open arc. Assume $m\geq 2$, take the difference of two distributions in the stated spectral class, and multiply by $\exp\bigl(-i(E_m-E_0)t+iE_0\sum_{j=1}^{m-1}s_j\bigr)$. On the $48$-fold angular cover, the resulting distribution is independent of $t$ and has Fourier support contained in $\mathbb N^{m-1}$ (with $0\in\mathbb N$) with respect to the rescaled gap angles $(\varphi_1,\ldots,\varphi_{m-1})$. Because any nonempty open subset of the noncolliding configuration space contains a product coordinate neighborhood in $(t,s_1,\ldots,s_{m-1})$, the difference vanishes on a nonempty open rectangle in the gap torus, and Lemma~\ref{lem:spectral-uniqueness} forces it to vanish identically—ruling out in particular any diagonal-supported contact distribution in this spectral cone. Linearity extends equality to all finite-energy external vectors and finite multiplicity sums, after which the Sobolev continuity bound \eqref{eq:joint-bound} extends operator equality to $\mathcal H_0^{s+R}$.
\end{proof}

Notice that Theorem~\ref{thm:spectral-contact-rigidity} characterizes the global extension on the $m$-variable configuration space among distributions sharing the ordered spectral cone of \eqref{eq:spectral-gap-factor}—so any iterate expression compared with it must be evaluated under the same ordered boundary prescription—without requiring pointwise evaluation of unregularized descendant sums on the collision locus itself.

\subsubsection{An energy-weight criterion for local determination}
\label{subsec:weighted-energy-rigidity}

Keeping the last angle as well as the gaps gives spectral information when
only one external state has controlled energy. On $\mathbb T_{48}^m$ put
\[
 x_j=\theta_j-\theta_{j+1}\quad(j<m),\qquad x_m=\theta_m,\qquad
 k_0=0,\qquad k_j=-\sum_{\ell=1}^j\nu_\ell\quad(1\leq j\leq m).
\]
This change of angular coordinates has an integral inverse. The phase of
the mode word $W_{\boldsymbol\nu}=\mathsf A_m[\nu_m]\cdots
\mathsf A_1[\nu_1]$ is $e^{i\boldsymbol k\cdot\boldsymbol x}$.
Starting from energy $E$, the word passes through energy $E+k_j$ at
the $j$th sector, including the output. Write
\[
 M(\boldsymbol k)=\max_{0\leq j\leq m}(-k_j),\qquad
 w_s(\boldsymbol\nu)=\prod_{j=1}^m(1+|\nu_j|)^{\kappa_j(s)}.
\]
By \eqref{eq:energy-transfer}, $W_{\boldsymbol\nu}$ annihilates
initial energies below $M(\boldsymbol k)$. The word estimate in
Theorem~\ref{thm:joint-distribution} therefore gives
\begin{equation}\label{eq:word-energy-tail}
 \|W_{\boldsymbol\nu}\xi\|_s
 \leq C_s w_s(\boldsymbol\nu)
 \big\|(1+H_0)^{s+R}
       \mathbf1_{[M(\boldsymbol k),\infty)}(H_0)\xi\big\|.
\end{equation}

Let $\omega:[0,\infty)\to[0,\infty)$ be finite and nondecreasing.
For a Banach space $X$, consider $X$-valued distributions in the $x$
coordinates whose Fourier coefficients $u_{\boldsymbol k}$ satisfy,
for some $C,D<\infty$,
\begin{equation}\label{eq:weighted-fourier-class}
 \|u_{\boldsymbol k}\|_X
 \leq C(1+|\boldsymbol k|)^D e^{-\omega(M(\boldsymbol k))},
 \qquad \boldsymbol k\in(\tfrac1{48}\mathbb Z)^m .
\end{equation}
No rotation character is prescribed in this class.

\begin{theorem}[One-sided energy criterion]\label{thm:weighted-energy-rigidity}
Restriction to any nonempty open set is injective on the class
\eqref{eq:weighted-fourier-class} if
\begin{equation}\label{eq:energy-log-integral}
 \int_1^\infty \frac{\omega(t)}{t^2}\,dt=\infty .
\end{equation}
In particular, fix a homogeneous field word, $s\in\mathbb N_0$, and an
input vector with $e^{\omega(H_0)}(1+H_0)^{s+R}\xi\in\mathcal H_0$.
Then $\mathsf B(\cdot)\xi$ is determined in this class by its
restriction to any nonempty open set. The same holds after pairing with
any continuous functional on $\mathcal H_m^s$.

Condition~\eqref{eq:energy-log-integral} is necessary for this conclusion
to hold for all such matrix coefficients. If the integral is finite,
the level-ten vacuum representation contains a vector $\psi$ with
$e^{\omega(H_0)}\psi\in\bigcap_{r\geq0}\mathcal H_0^r$ for which the
one-current matrix coefficient $\langle\psi,J(\theta)\psi\rangle$ is
nonzero and supported in an arbitrarily short arc of the physical circle.
\end{theorem}

\begin{proof}
First assume \eqref{eq:energy-log-integral}. The one-dimensional
Cartwright--Levinson theorem states that an integrable function on the
circle whose negative Fourier coefficients satisfy
$|c_{-n}|\leq C e^{-\rho(n)}$, $n\geq1$, for a nondecreasing $\rho$
with $\int_1^\infty\rho(t)t^{-2}\,dt=\infty$, vanishes identically
if it vanishes on an open arc
\cite[Ch.~V, \S18, pp.~73--74]{LevinsonGap} and
\cite[p.~339]{VolbergJoricke}.

Take a scalar distribution $u$ satisfying
\eqref{eq:weighted-fourier-class} and vanishing on an open box.
Convolve on the torus with a smooth approximate identity supported in
a box of radius $\varepsilon$. For sufficiently small $\varepsilon$,
the resulting $u_\varepsilon$ vanishes on a smaller open box, and for
every $L$ its Fourier coefficients have the bound
\[
 |(u_\varepsilon)_{\boldsymbol k}|
 \leq C_{L,\varepsilon}(1+|\boldsymbol k|)^{-L}
                 e^{-\omega(M(\boldsymbol k))}.
\]
Fix all but the $j$th coordinate and use the $2\pi$-periodic variable
$x_j/48$. In the coefficient of frequency $-n$, each summand has
$M(\boldsymbol k)\geq n/48$. Summation over the other $m-1$ frequencies
with $L>m$ gives a bound $C_\varepsilon e^{-\omega(n/48)}$, uniform
in the fixed coordinates. The change $t\mapsto t/48$ preserves divergence
in \eqref{eq:energy-log-integral}. Holding the other coordinates in
their respective arcs, the one-dimensional theorem extends vanishing
to the whole first circle. Repeating this argument in each successive
coordinate gives $u_\varepsilon=0$ on the torus. Letting
$\varepsilon\downarrow0$ proves $u=0$. Every nonempty open set contains
a box. Applying this argument to every element of $X^*$ gives the
Banach-valued assertion.

For the field word, the tail on the right of \eqref{eq:word-energy-tail}
is at most $e^{-\omega(M(\boldsymbol k))}
\|e^{\omega(H_0)}(1+H_0)^{s+R}\xi\|$. Since
$\nu_j=k_{j-1}-k_j$, $w_s(\boldsymbol\nu)$ is polynomially bounded
in $|\boldsymbol k|$. Thus \eqref{eq:weighted-fourier-class} holds
in $X=\mathcal H_m^s$.

Now suppose the integral in \eqref{eq:energy-log-integral} is finite.
For integers $n\geq1$ put $b(n)=\omega(n)+\sqrt n$ and, for
$\ell\geq1$, let $T_\ell=\min\{n\geq1:b(n)\geq\ell\}$.
By monotonicity and the integral assumption,
\[
 \sum_{\ell\geq1}\frac1{T_\ell}
 =\sum_{n\geq1}\frac{\lfloor b(n)\rfloor}{n(n+1)}<\infty .
\]
Indeed, $1/T_\ell=\sum_{n\geq T_\ell}1/[n(n+1)]$.
Choose $L$ so that $\sum_{\ell>L}e^2/T_\ell$ is less than half the
desired arc length. Convolve the uniform probabilities on the intervals
$[-e^2/T_\ell,e^2/T_\ell]$, $\ell>L$. The infinite convolution exists
as the law of the absolutely convergent sum of independent variables
with these laws. Its support lies in the prescribed length, and it
may be translated into the desired arc. At frequency $n$ with
$|n|\geq T_\ell$, the absolute value of the corresponding Fourier
factor is at most $T_\ell/(e^2|n|)\leq e^{-2}$.
There are at least $\lfloor b(|n|)\rfloor-L$ such factors, giving
a bound $C_L e^{-2b(|n|)}$ for $n\ne0$. Thus the probability has a
real smooth density $h$. Its derivative $g=h'$ is nonzero, is supported
in the same arc, and has mean zero.

Use the unit Cartan current of Proposition~\ref{prop:current-contact},
with $J_n^*=J_{-n}$ and level $\kappa=10$. The vectors
$e_n=J_{-n}\Omega/\sqrt{\kappa n}$, $n\geq1$, are orthonormal
and have energy $n$. Write
\[
 g(\theta)=\sum_{n\geq1}
 (g_n e^{-in\theta}+\overline{g_n}e^{in\theta}),
 \qquad
 \psi=\Omega+\sum_{n\geq1}\frac{g_n}{\sqrt{\kappa n}}e_n .
\]
The bound $|g_n|\leq C_L n e^{-2\omega(n)-2\sqrt n}$ gives the
stated weighted Sobolev regularity. For $n>0$,
$J_ne_l=\sqrt{\kappa n}\,\delta_{nl}\Omega$, and $J_0$ annihilates
$\Omega$ and every $e_l$. Consequently
$\langle\psi,J_n\psi\rangle=g_n$ for $n>0$, and the coefficients at
$-n$ are their conjugates. The current matrix coefficient equals $g$.
Lifting it to the angular cover gives the same failure of injectivity.
\end{proof}

For an input supported in $[0,\Lambda]$, \eqref{eq:word-energy-tail}
gives the sharper support $k_j\geq-\Lambda$ for all $j$, including
$j=m$. A lattice shift and Lemma~\ref{lem:spectral-uniqueness} then
give uniqueness with arbitrary output. For analytic inputs one may take
$\omega(t)=bt$ for any $b$ smaller than the available exponential
radius. The weight $\omega(t)=t/\log(e+t)$ also satisfies
\eqref{eq:energy-log-integral}. There is a corresponding assertion
for an output with $e^{\omega(H_m)}\eta\in\mathcal H_m$ and any
$\xi\in\mathcal H_0^{s+R}$. In the coordinates
$(\theta_1-\theta_2,\ldots,\theta_{m-1}-\theta_m,-\theta_1)$
the frequencies are
$(E_1-E_m,\ldots,E_{m-1}-E_m,E_0-E_m)$. In a fixed coefficient the
final energy is at least the largest negative frequency magnitude
$M$ in these coordinates. Projecting $\eta$ onto $[M,\infty)$ in the
pairing thus supplies the factor $e^{-\omega(M)}$.

\begin{corollary}[Comparison of vector-valued words]
\label{cor:vector-word-uniqueness}
Suppose two ordered words of the same length with the same output space, applied to inputs in their respective Sobolev domains, agree as vector-valued distributions on a nonempty open set of the common angular cover. Then they agree everywhere, with no exponential or quasianalytic weight on the inputs.
\end{corollary}

\begin{proof}
Pair the difference with each output vector of energy at most $\Lambda$. In the reversed coordinates above both spectra lie in the same translated orthant, with every frequency at least $-\Lambda$. A common lattice shift and Lemma~\ref{lem:spectral-uniqueness} give equality on the whole torus. The union of the output bands separates vectors. The counterexample in Theorem~\ref{thm:weighted-energy-rigidity} concerns a single scalar observation, where one cannot change the output test.
\end{proof}

\begin{corollary}[Local and global spans of smeared words]
\label{cor:local-energy-span}
Let $O\subset\mathbb T_{48}^m$ be nonempty and open. For any input
$\xi$ as in Theorem~\ref{thm:weighted-energy-rigidity} under
\eqref{eq:energy-log-integral}, the closed span of
$\mathsf B(F)\xi$ with $\operatorname{supp}F\subset O$ in
$\mathcal H_m^s$ equals its closed span for all smooth $F$.
The same equality holds in operator norm in
$\mathcal B(\mathcal H_0,\mathcal H_m^s)$ for the operators
$\mathsf B(F)S$, where
\[
 S=(1+H_0)^{-s-R}e^{-\omega(H_0)},\qquad
 S=\mathbf1_{[0,\Lambda]}(H_0),\quad\text{or}\quad
 S=e^{-aH_0}\quad(a>0).
\]
\end{corollary}

\begin{proof}
A functional annihilating all the locally tested vectors gives a scalar
distribution vanishing on $O$. Theorem~\ref{thm:weighted-energy-rigidity}
shows that it annihilates all the vectors. For the first operator
multiplier, \eqref{eq:word-energy-tail} gives
$\|W_{\boldsymbol\nu}S\|_{\mathcal B(\mathcal H_0,\mathcal H_m^s)}
\leq C_s w_s(\boldsymbol\nu)e^{-\omega(M(\boldsymbol k))}$.
For a spectral projection the support lies in the translated orthant
above, and for heat damping the same bound holds with $\omega(t)=bt$,
$0<b<a$, after absorbing $(1+t)^{s+R}$ in $e^{(a-b)t}$.
The respective uniqueness statements apply after composition with any
continuous functional on the operator space. The Hahn--Banach theorem
now gives the two closed-span equalities.
\end{proof}

\subsubsection{Fractional rates for joint regulators}

\begin{proposition}[Sharp heat and energy-cutoff rates]
\label{prop:fractional-joint-rates}
Let $s\in\mathbb N_0$, $q>0$, and $\alpha=\min(q,1)$.
Put $d_j=1+\max(k_j,0)$ for $0\leq j\leq m$. For every smooth $F$,
\begin{equation}\label{eq:fractional-joint-rates}
 \begin{aligned}
 &\|\mathsf B_{\boldsymbol\tau,\mathbf N}(F)-\mathsf B(F)\|
 _{\mathcal B(\mathcal H_0^{s+R+q},\mathcal H_m^s)}\\
 &\quad\leq C_s\sum_{\boldsymbol\nu}
    |\widehat F(\boldsymbol\nu)|w_s(\boldsymbol\nu)
    \sum_{j=0}^m
     \bigl[\tau_j^\alpha d_j^\alpha+(1+N_j)^{-q}d_j^q\bigr].
 \end{aligned}
\end{equation}
Both exponents are optimal for a bound valid for every field word on
this Sobolev scale.
\end{proposition}

\begin{proof}
On an initial eigenspace of energy $E$ that contributes to the word,
the inserted regulators multiply $W_{\boldsymbol\nu}$ by the scalar
\[
 r_{\boldsymbol\nu}(E)=
 \prod_{j=0}^m e^{-\tau_j(E+k_j)}
    \mathbf1_{\{E+k_j\leq N_j\}} .
\]
Define $r_{\boldsymbol\nu}=1$ on the remaining eigenspaces.
Then the regulated mode word is
$W_{\boldsymbol\nu}r_{\boldsymbol\nu}(H_0)$, by
\eqref{eq:energy-transfer}. On contributing energies,
$1+E+k_j\leq(1+E)d_j$. Since the factors belong to $[0,1]$, the
defect of their product is bounded by the sum of their individual
defects. The inequalities $1-e^{-x}\leq x^\alpha$ for $x\geq0$ and
$\mathbf1_{\{E+k_j>N_j\}}\leq(1+E+k_j)^q/(1+N_j)^q$ give
\[
 \frac{|1-r_{\boldsymbol\nu}(E)|}{(1+E)^q}
 \leq\sum_{j=0}^m\bigl[\tau_j^\alpha d_j^\alpha
                         +(1+N_j)^{-q}d_j^q\bigr].
\]
Use the word estimate on $(r_{\boldsymbol\nu}(H_0)-1)\xi$ and sum
against $|\widehat F(\boldsymbol\nu)|$ to obtain
\eqref{eq:fractional-joint-rates}. The Fourier sum converges absolutely since
all frequency weights have polynomial growth.

For sharpness take the vacuum identity field, $F=1$, the valid choice
$R=0$, and a single regulator. Every positive integer $n$ occurs in
the vacuum spectrum, as witnessed by $J_{-n}\Omega$. For
$0<q\leq1$ take $n=\lceil\tau^{-1}\rceil$. The heat error in
$\mathcal B(\mathcal H_0^{s+q},\mathcal H_0^s)$ is at least
$(1-e^{-\tau n})(1+n)^{-q}\geq c_q\tau^q$ for $0<\tau\leq1$.
For $q>1$ the energy $n=1$ gives a lower bound of order $\tau$.
For the spectral cutoff take $n=\lfloor N\rfloor+1$ to obtain a
lower bound of order $(1+N)^{-q}$. At $q=0$ either regulator has
error norm one for positive heat width or finite cutoff, respectively.
\end{proof}

\subsubsection{The contact term for two orderings of an affine current}

The two radial orderings of the Cartan-current vacuum correlation have opposite spectral half-lines in the angular gap. Their difference is a distribution supported on the diagonal.

\begin{proposition}[Ordering changes a collision term]
\label{prop:current-contact}
Let $J$ be the affine current in the base $\mathrm{SU}(2)_{10}$ VOA associated with a Cartan element of unit length for the invariant bilinear form normalized so that long roots have squared length $2$. Its modes satisfy
\[
 [J_n,J_l]=\kappa n\delta_{n+l,0},\qquad
 J_n\Omega=0\quad(n\geq 0),
 \qquad\kappa=10.
\]
Put $s=\theta_1-\theta_2$, write $J(\theta)=\sum_{n\in\mathbb Z}J_n e^{-in\theta}$ for the cylindrical current, and let $W_+(s)$ and $W_-(s)$ denote the distributional boundary values of $\langle\Omega,J(\theta_2)J(\theta_1)\Omega\rangle$ and $\langle\Omega,J(\theta_1)J(\theta_2)\Omega\rangle$, respectively, each taken from its own radially ordered tube. Then as $2\pi$-periodic distributions,
\[
 W_+(s)=\kappa\sum_{n\geq 1}n e^{ins},\qquad
 W_-(s)=\kappa\sum_{n\geq 1}n e^{-ins}.
\]
Although $W_+$ and $W_-$ share the same smooth restriction away from the collision diagonal $s\equiv 0\pmod{2\pi}$, their global difference is the nontrivial contact distribution
\begin{equation}\label{eq:current-contact-difference}
 W_+-W_-=\frac{\kappa}{i}\,\delta'_{\mathrm{per}},
\end{equation}
where $\delta_{\mathrm{per}}(s)=\sum_{n\in\mathbb Z}e^{ins}$ denotes the periodic Dirac delta for normalized Haar measure on $\mathbb R/2\pi\mathbb Z$.
\end{proposition}

\begin{proof}
Evaluating the mode expansion between vacuum states via $[J_n,J_{-n}]=\kappa n$ and $J_n\Omega=0$ ($n\geq 0$) gives $\langle\Omega,J_n J_{-n}\Omega\rangle=\kappa n$ for $n\geq 1$ and $0$ otherwise. At positive radial gap ($0<q<1$), the two tube correlation functions sum to $\kappa q e^{\pm is}/(1-qe^{\pm is})^2$. For $s\not\equiv 0\pmod{2\pi}$, letting $q\uparrow 1$ yields the common smooth function $\kappa e^{is}/(1-e^{is})^2 = \kappa e^{-is}/(1-e^{-is})^2$. In $\mathcal D'(\mathbb T)$, however, subtracting the two boundary series gives
\[
 W_+(s)-W_-(s)
 =\kappa\sum_{n\in\mathbb Z}n e^{ins}
 =\frac{\kappa}{i}\,\partial_s
            \sum_{n\in\mathbb Z}e^{ins},
\]
which is \eqref{eq:current-contact-difference}.
\end{proof}

Proposition~\ref{prop:current-contact} illustrates Theorem~\ref{thm:spectral-contact-rigidity} concretely: $W_+$ and $W_-$ coincide off the diagonal $s\equiv 0\pmod{2\pi}$ and have Fourier supports on opposite half-lines $\mathbb Z_{\geq 1}$ and $\mathbb Z_{\leq -1}$, so fixing either spectral half-line uniquely selects the corresponding global extension across the collision point.

\subsection{Charged exchanges and the boundary multiplication data}
\label{sec:braided-channel-transport}

Analytically continuing an ordered product of charged insertions along a braid or reassociation path acts unitarily on the space of fusion channels, so preserving the correlation amplitude requires the boundary channel coefficients to transform contragrediently. We establish compatibility of this finite-dimensional channel transport with the VOA--conformal-net tensorator and with zero-collar boundary distributions, and then evaluate the braiding defect on the two diagonal units of the $E_6$ linking algebra $Q$ to prove that no exchange-invariant boundary multiplication can discard channel transport.

\subsubsection{Transport in fusion-channel space}

Let $\mathcal C=\operatorname{Rep}^u(V)$ denote the unitary modular tensor category of $V=L_{\mathfrak{sl}_2}(10,0)$, equipped with its fixed unitary associator and braiding. Given a parenthesized ordered tuple of charge objects $\mathbf X=(X_n,\ldots,X_1)$ together with source and target objects $Z,Y\in\mathcal C$, define the finite-dimensional channel space
\[
 \mathcal M_\alpha(\mathbf X;Z,Y)
   =\operatorname{Hom}_{\mathcal C}(T_\alpha(\mathbf X,Z),Y),
\]
where $T_\alpha(\mathbf X,Z)$ denotes the $\alpha$-parenthesized tensor product in $\mathcal C$ with $Z$ in the rightmost slot, endowed with its canonical Hilbert inner product induced by the positive categorical trace. Any finite word $\gamma$ composed of associator moves, charged braidings, and ribbon twists determines a unitary isomorphism in $\mathcal C$,
\[
 B_\gamma:T_\alpha(\mathbf X,Z)
           \longrightarrow T_\beta(\mathbf X',Z),
\]
where we adopt the positive-braid convention matching the universal intertwiner exchange relation (reversing the braid orientation reverses the corresponding generators simultaneously on the VOA and conformal-net sides). The contragredient transport on channel functionals $t\in\mathcal M_\alpha(\mathbf X;Z,Y)$ is then defined by
\begin{equation}\label{eq:coefficient-transport}
 \tau_\gamma(t)=tB_\gamma^{-1}\in\mathcal M_\beta(\mathbf X';Z,Y).
\end{equation}

\begin{proposition}[Comparison of finite charged transport]
\label{prop:charged-comparison}
The channel transport \eqref{eq:coefficient-transport} is unitary for the categorical-trace inner product, respects composition of parenthesized framed braids, and depends only on the equivalence class of $\gamma$ modulo the pentagon, hexagon, and ribbon-twist relations (retaining any nontrivial braid or framing twist). Moreover, the fixed VOA--conformal-net braided monoidal tensorator intertwines $B_\gamma$ with the corresponding transport $B_\gamma^{\mathrm{net}}$ on completed base-net Connes fusion products: writing $\mathfrak W_\alpha$ and $\mathfrak W_\beta$ for the iterated tensorators, one has
\begin{equation}\label{eq:tensorator-square}
 \mathfrak W_\beta\,\mathfrak F(B_\gamma)
       =B^{\mathrm{net}}_\gamma\,\mathfrak W_\alpha.
\end{equation}

On any noncolliding ordered field chart, the VOA and conformal-net amplitudes satisfy the same finite exchange identities with transported coefficient \eqref{eq:coefficient-transport}, so their analytic continuations along $\gamma$ coincide; when continued into a common terminal radial tube, their fixed-field joint boundary distributions coincide across all collision diagonals as well.
\end{proposition}

\begin{proof}
Precomposition by the unitary $B_\gamma^{-1}$ preserves the categorical-trace inner product on $\operatorname{Hom}_{\mathcal C}(T,Y)$ because $(sB_\gamma^{-1})(tB_\gamma^{-1})^*=st^*$, and composing $\gamma$ with a subsequent word $\delta$ yields $\tau_\delta(\tau_\gamma(t))=tB_\gamma^{-1}B_\delta^{-1}=t(B_\delta B_\gamma)^{-1}=\tau_{\delta\gamma}(t)$. Coherence under the pentagon, hexagon, and ribbon-twist relations holds immediately in the ribbon category $\mathcal C$. The commutative square \eqref{eq:tensorator-square} follows by applying braided monoidal functoriality of the VOA--conformal-net equivalence \cite[Corollary 3.23 and Theorem 3.40]{GuiUnbounded} to each elementary generator of $\gamma$ and composing; note that the braiding $B_\gamma^{\mathrm{net}}$ acts in the representation category of the \emph{base} local net $\mathcal A_V$, whereas the boundary-relative Connes products enter through their ordered evaluations.

At the operator level, strong braiding of smeared universal intertwiners holds for $V=L_{\mathfrak{sl}_2}(10,0)$ by \cite[Corollary 3.26 and Theorem 3.41]{GuiUnbounded}. Writing $\mathcal U_\alpha$ and $\mathcal U_\beta$ for the analytically continued universal intertwiner products in the initial and terminal parenthesized frames on the common smooth domain, our braid convention reads $\mathcal U_\beta=B_\gamma\mathcal U_\alpha$; postcomposing with $t$ therefore gives
\[
 t\mathcal U_\alpha=(tB_\gamma^{-1})\mathcal U_\beta=\tau_\gamma(t)\mathcal U_\beta,
\]
recovering \eqref{eq:coefficient-transport}. Associator generators are governed by the VOA product--iterate identity of Theorem~\ref{fp-module-associativity}, and framing-twist generators by the fixed argument and rotation conventions. Because the smeared conformal-net fields are the operator closures of the same smeared VOA expressions by Theorem~\ref{comparison}, and because all auxiliary module morphisms in a finite channel expansion are bounded and commute with $L_0$, both the common-domain identities and the polynomial energy bounds persist across finite channel sums. Agreement on noncolliding charts of the continued branches thus carries over to the terminal distributional boundary values via Theorem~\ref{thm:OPE-boundary} (and is independently rigidified within the terminal positive-energy cone by Theorem~\ref{thm:spectral-contact-rigidity}, though distinct terminal radial orderings may differ by contact terms).
\end{proof}

In the setting of the $E_6$ linking algebra $Q$, each legal boundary word specifies a distinguished channel functional $t\in\mathcal M_\alpha(\mathbf X;Z,Y)$ obtained by composing the charge inclusions into $Q$, the iterated $Q$-module action, and the chosen corner projections. Under a braided exchange $\gamma$, Proposition~\ref{prop:charged-comparison} maps $t$ to $\tau_\gamma(t)=tB_\gamma^{-1}$ inside the full finite-dimensional channel space $\mathcal M_\beta(\mathbf X';Z,Y)$. In general, $\tau_\gamma(t)$ neither coincides with the original linking-multiplication functional nor factors through a single sequence of intermediate boundary labels; closure under charged exchanges therefore requires retaining the full channel space (or an explicitly braid-invariant subspace thereof).

\subsubsection{An explicit obstruction from the two boundary units}

To see concretely why channel transport cannot be suppressed, recall from Section~\ref{sec:linking} the two diagonal boundary unit components $e_i=\eta_i^Q:\mathbf 1\to Q$ ($i=0,1$), which project under left or right multiplication onto the corresponding target or source corners of $Q=\bigoplus_{i,j\in\{0,1\}}E_{ij}$ and have squared categorical-trace norms
\[
 \|e_0\|^2=t_0=\frac1{1+d},\qquad
 \|e_1\|^2=t_1=\frac d{1+d}.
\]
Write $m_Q:Q\otimes Q\to Q$ for the linking-algebra multiplication morphism and $c_{Q,Q}:Q\otimes Q\to Q\otimes Q$ for the braiding in $\mathcal C$.

\begin{proposition}[Charged exchange cannot discard its coefficient]
\label{prop:linking-braid-obstruction}
Let $x:X\to Q$ be an isometric inclusion of a nonzero subobject into the off-diagonal corner $E_{01}$, and let $y:Y\to Q$ be an isometric inclusion of a nonzero subobject into $E_{10}$. Then
\begin{align}
 (m_Q-m_Qc_{Q,Q})(e_1\otimes x)&=x,
       \label{eq:offdiag-defect-one}\\
 (m_Q-m_Qc_{Q,Q})(e_0\otimes y)&=y.
       \label{eq:offdiag-defect-zero}
\end{align}
In particular, the operator norm of the braiding defect satisfies
\begin{equation}\label{eq:defect-lower-bound}
 \|m_Q-m_Qc_{Q,Q}\|\geq\sqrt{1+d}>0.
\end{equation}
Consequently, no two-input assignment that realizes the linking multiplication $m_Q$ can remain invariant under braided exchange of its input ports without transporting the channel coefficient via \eqref{eq:coefficient-transport}.
\end{proposition}

\begin{proof}
Because $E_{01}$ has right (source) label $0$ and left (target) label $1$, left multiplication by $e_1$ acts as the identity while right multiplication by $e_1$ annihilates $E_{01}$: $m_Q(e_1\otimes x)=x$ and $m_Q(x\otimes e_1)=0$. Since $e_1:\mathbf 1\to Q$ factors through the monoidal unit $\mathbf 1$, naturality and unit compatibility of the braiding give $c_{Q,Q}(e_1\otimes x)=x\otimes e_1$ (with canonical unitors suppressed), proving \eqref{eq:offdiag-defect-one}; interchanging the roles of $0$ and $1$ on $E_{10}$ gives \eqref{eq:offdiag-defect-zero}. Both off-diagonal corners $E_{01}$ and $E_{10}$ contain $V_1$ as a direct summand, so isometric inclusions $x$ and $y$ exist. Because $\|y\|=1$ and $\|e_0\otimes y\|=\|e_0\|\|y\|=\sqrt{t_0}$, identity \eqref{eq:offdiag-defect-zero} implies
\[
 \|m_Q-m_Qc_{Q,Q}\|
 \geq\frac{\|y\|}{\|e_0\otimes y\|}
 =t_0^{-1/2}=\sqrt{1+d}>0.
\]
Any two-input amplitude retaining the untransported multiplication coefficient $m_Q$ across a braided port exchange would force $m_Qc_{Q,Q}=m_Q$, contradicting \eqref{eq:defect-lower-bound}.
\end{proof}

Proposition~\ref{prop:linking-braid-obstruction} confirms that any continuation across exchanged input ports must transport the boundary channel functional according to \eqref{eq:coefficient-transport}, while the insertion order, intermediate boundary labels, and central or deck lifts determine which field blocks and sewings are connected by the cut-atlas comparisons. In Sections~\ref{sec:ambient-coset-trinions}--\ref{sec:genus-zero-sewing}, we combine these analytic and categorical mechanisms to construct decomposition-independent sewing operators for mixed boundary labels on marked genus-zero surfaces with positive collars and one output.

\section{Charged trinions and multidiscs from the vacuum net}
\label{sec:charged-trinions}

The diagonal affine embedding $V=L_{\mathfrak{sl}_2}(10,0)\subset\mathcal U=L_{\mathfrak{sl}_3}(1,0)^{\otimes 10}$ and the commuting Virasoro algebra $C$ give the branches $V_x\otimes N_x$ of Section~\ref{sec:all-charge-bigons}. We use three branch embeddings for each admissible ordered triple $(a,b;c)$, choosing the embeddings separately at the three ports. Each triple then has a nonzero vacuum trinion coefficient. Affine Ward identities factor the compressed vacuum operator into charged and spectator factors. Both factors are trace class for strictly interior discs and bounded for the fixed partially thin embeddings considered below. For a general multidisc the affine block space can have dimension greater than one. Section~\ref{sec:charged-multidiscs} gives a basis of slices, proves the norm obstruction at contact and treats substitution. We then use circular uniformization to transport the charged trinion line to smooth strictly collared surfaces with three boundary circles.

\subsection{Vacuum compression for all charged trinion channels}
\label{sec:ambient-coset-trinions}

We first construct a nonzero ground-state coefficient for each admissible $\mathrm{SU}(2)_{10}$ channel. This coefficient fixes the normalization of the charged operator obtained by taking a spectator matrix element of the Henriques--Tener vacuum operator.

\subsubsection{A nonzero ambient coupling for every admissible triple}

Recall from Section~\ref{sec:all-charge-bigons} the diagonal coset inclusion $V\otimes C\hookrightarrow\mathcal U$, where $V=L_{\mathfrak{sl}_2}(10,0)$ embeds diagonally into $\mathcal U=L_{\mathfrak{sl}_3}(1,0)^{\otimes 10}$ via the horizontal $\mathfrak{sl}_2$ currents $e=E_{12}$, $f=E_{21}$, and $h=\operatorname{diag}(1,-1,0)$ (with normalized invariant bilinear form $\operatorname{Tr}(XY)$ in each level-one factor), and $C=L(35/2,0)$ is the Virasoro subalgebra generated by the difference of the ambient and affine stress tensors. For each integrable label $0\leq j\leq 10$, we retain the affine and coset conformal weights and spectator modules
\[
 h_j=\frac{j(j+2)}{48},\qquad
 \Delta_j=j-h_j,\qquad
 N_j=L(35/2,\Delta_j),
\]
together with fixed unit-norm highest-weight vectors $u_j\in V_j$ and $\xi_j\in N_j$.

An ordered triple $(a,b;c)$ of labels $0\leq a,b,c\leq 10$ is $\mathrm{SU}(2)_{10}$-admissible precisely when it obeys the triangle inequalities, $a+b+c$ is even, and $a+b+c\leq 20$. Equivalently, the pairwise contraction counts
\begin{equation}\label{eq:pair-counts}
 p=\frac{a+b-c}{2},\qquad
 q=\frac{a+c-b}{2},\qquad
 \ell=\frac{b+c-a}{2}
\end{equation}
are nonnegative integers satisfying $p+q+\ell\leq 10$, with inverse relations $a=p+q$, $b=p+\ell$, and $c=q+\ell$. Elementary stars-and-bars enumeration gives $\binom{13}{3}=286$ admissible ordered triples.

Whereas a single level-one doublet highest-weight vector sufficed to embed individual sectors in Section~\ref{sec:all-charge-bigons}, realizing general trivalent couplings with $p>0$ requires pairing two incoming insertions into the vacuum across $p$ shared tensor factors. In a single level-one factor $L_{\mathfrak{sl}_3}(1,0)$, we therefore consider the two unit-norm states
\[
 v^+=E_{13}(-1)\Omega,\qquad
 w^+=E_{32}(-1)\Omega.
\]
Both vectors are annihilated by $e(0)$ and by all positive diagonal affine modes, carry horizontal $\mathfrak{sl}_2$ weight $1$, and are primary of conformal weight $1$ for the total Sugawara Virasoro action. Under the horizontal lowering zero mode $f(0)$ they satisfy
\begin{equation}\label{eq:doublet-lowering}
 f(0)v^+=E_{23}(-1)\Omega,
 \qquad f(0)w^+=-E_{31}(-1)\Omega.
\end{equation}

Since $p+q+\ell\leq 10$, we may choose pairwise disjoint subsets $S_{ab},S_{ac},S_{bc}\subset\{1,\ldots,10\}$ of cardinalities $|S_{ab}|=p$, $|S_{ac}|=q$, and $|S_{bc}|=\ell$. Define three unit-norm vectors $w_a^+,w_b^+,w_c^+\in\mathcal U$ by placing $\Omega$ in every tensor factor outside $S_{ab}\sqcup S_{ac}\sqcup S_{bc}$ and assigning the occupied factors as follows.
\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lccc@{}}
\toprule
Vector & $S_{ab}$ & $S_{ac}$ & $S_{bc}$ \\
\midrule
$w_a^+$ & $v^+$ & $v^+$ & $\Omega$ \\
$w_b^+$ & $w^+$ & $\Omega$ & $v^+$ \\
$w_c^+$ & $\Omega$ & $v^+$ & $v^+$ \\
\bottomrule
\end{tabular}
\end{center}

\begin{lemma}[Nonzero vacuum matrix coefficients in every trivalent channel]
\label{lem:all-triples}
For each admissible triple $(a,b;c)$, there exist isometric $V\otimes C$-module embeddings
\[
 j_a:V_a\otimes N_a\longrightarrow\mathcal U,
 \quad j_b:V_b\otimes N_b\longrightarrow\mathcal U,
 \quad j_c:V_c\otimes N_c\longrightarrow\mathcal U
\]
sending $u_x\otimes\xi_x$ to $w_x^+$ at the respective ports. The embeddings may differ at two ports carrying the same label.

Let $F=f(0)$ denote the diagonal horizontal lowering operator, and set
\begin{equation}\label{eq:normalized-b-vector}
 u_b^{[p]}=
 \frac{F^p u_b}{\sqrt{p!\,b!/(b-p)!}},\qquad
 w_b^{[p]}=j_b(u_b^{[p]}\otimes\xi_b),
\end{equation}
where the denominator equals $1$ for $p=0$. Then the finite-energy ambient three-point matrix coefficient of these normalized states is
\begin{equation}\label{eq:explicit-nonzero}
 \left\langle w_c^+,
       Y_{\mathcal U}(w_a^+,1)w_b^{[p]}\right\rangle
 =\gamma_{abc}:=
       \frac{(-1)^p}{\sqrt{\binom bp}}\neq0.
\end{equation}
\end{lemma}

\begin{proof}
Because $[e,E_{32}]=0$, $[h,E_{32}]=E_{32}$, and $\operatorname{Tr}(xE_{32})=0$ for every $x\in\mathfrak{sl}_2$, the positive-mode calculation in the proof of Lemma~\ref{spectator-embeddings} applies verbatim to $w^+$ as well as to $v^+$. Tensoring across distinct level-one factors shows that each $w_x^+$ ($x\in\{a,b,c\}$) is a diagonal affine highest-weight vector of label $x$ and a total Virasoro primary of conformal weight $x$, hence a primary of weight $\Delta_x=x-h_x$ for the commuting coset $C$. Equipping $V_x\otimes N_x$ with the product of the normalized affine and Virasoro highest-weight Hermitian forms produces the isometric $V\otimes C$-module embeddings $j_a,j_b,j_c$ exactly as in Lemma~\ref{spectator-embeddings}. In particular, each branch image is preserved by the total Virasoro operators $L_n^{\mathcal U}$, which act on $V_x\otimes N_x$ as $L_n^V\otimes 1+1\otimes L_n^C$.

Standard $\mathfrak{sl}_2$ highest-weight normalization gives $\|F^p u_b\|^2=p!\,b!/(b-p)!$. When $F^p$ is applied to $w_b^+$, each of the $b=p+\ell$ occupied factors in $S_{ab}\sqcup S_{bc}$ transforms as a horizontal $\mathfrak{sl}_2$ doublet and can be lowered at most once; consequently, every $p$-element subset of lowered slots appears in $F^p w_b^+$ with coefficient $p!$.

Among these subsets, only $S_{ab}$ contributes nonvanishingly to the inner product \eqref{eq:explicit-nonzero}. Indeed, on each slot of $S_{bc}$, the first input is $\Omega$ and the output is $v^+=E_{13}(-1)\Omega$; lowering the second input $v^+$ produces $E_{23}(-1)\Omega$, which is orthogonal to $v^+$, whereas leaving $v^+$ unlowered contributes $\langle v^+,Y(\Omega,1)v^+\rangle=1$. Similarly, each slot of $S_{ac}$ has first input $v^+$, second input $\Omega$, and output $v^+$, contributing the creation coefficient $1$, and each unoccupied factor outside $S_{ab}\sqcup S_{ac}\sqcup S_{bc}$ contributes $\langle\Omega,Y(\Omega,1)\Omega\rangle=1$. Finally, at each of the $p$ slots of $S_{ab}$, the first input is $E_{13}(-1)\Omega$, the output is $\Omega$, and the lowered second input from \eqref{eq:doublet-lowering} is $-E_{31}(-1)\Omega$, whose level-one current contraction is
\[
 \bigl\langle\Omega,Y\bigl(E_{13}(-1)\Omega,1\bigr)
                  \bigl(-E_{31}(-1)\Omega\bigr)\bigr\rangle=-1.
\]
Multiplying across all ten tensor factors shows that $\langle w_c^+,Y_{\mathcal U}(w_a^+,1)F^p w_b^+\rangle=(-1)^p p!$, and dividing by the normalizing factor $\sqrt{p!\,b!/(b-p)!}$ in \eqref{eq:normalized-b-vector} yields \eqref{eq:explicit-nonzero}.

The same computation covers the degenerate triples. For $a=0$ one has $p=q=0$, $b=c$, and $\gamma_{0bb}=1$; for $b=0$ one has $p=\ell=0$, $a=c$, and $\gamma_{a0a}=1$; and for $c=0$ one has $q=\ell=0$, $a=b=p$, and $\gamma_{aa0}=(-1)^p$, where the output is the vacuum and each $E_{13}(-1)\Omega$ pairs against its conjugate $E_{31}(-1)\Omega$ with the sign recorded in \eqref{eq:doublet-lowering}.
\end{proof}

\subsubsection{Pure tensor factorization from affine Ward identities}

Fix an admissible triple $(a,b;c)$ and its three branch embeddings $j_a,j_b,j_c$ from Lemma~\ref{lem:all-triples}. Let $\varphi^V_{abc}$ be any nonzero genus-zero affine three-point block at $(1,0,\infty)$ for the module triple $(V_a,V_b,V_c')$ under our fixed argument convention, identified with an intertwiner of $V$ as in Section~\ref{sec:pants}; the space of such blocks is one-dimensional because $N_{ab}^{c}=1$.

\begin{lemma}[Factorization of the entire branch block]
\label{lem:Ward-factorization}
There exists a unique nonzero trilinear spectator block $\psi^C_{abc}$, antilinear in its third (output) argument to match the inner-product convention, such that for all algebraic vectors $u\in V_a$, $v\in V_b$, $w\in V_c$ and $\alpha\in N_a$, $\beta\in N_b$, $\gamma\in N_c$,
\begin{equation}\label{eq:pure-block}
 \begin{split}
 &\left\langle j_c(w\otimes\gamma),
   Y_{\mathcal U}\big(j_a(u\otimes\alpha),1\big)
   j_b(v\otimes\beta)\right\rangle\\
 &\qquad=
 \varphi^V_{abc}(u,v,w)\,
 \psi^C_{abc}(\alpha,\beta,\gamma).
 \end{split}
\end{equation}
The form $\psi^C_{abc}$ satisfies the $C$-Virasoro three-point Ward identities at $(1,0,\infty)$. Moreover, setting $\kappa_{abc}=\varphi^V_{abc}(u_a,u_b^{[p]},u_c)$, one has
\begin{equation}\label{eq:kappa-spectator}
 \kappa_{abc}\neq0,
 \qquad
 \psi^C_{abc}(\xi_a,\xi_b,\xi_c)
       =\gamma_{abc}/\kappa_{abc}\neq0.
\end{equation}
\end{lemma}

\begin{proof}
Fix algebraic spectator vectors $\alpha,\beta,\gamma$. Viewed as a form in $(u,v,w)$, the left-hand side of \eqref{eq:pure-block} obeys the genus-zero affine current Ward identities at $(1,0,\infty)$: each branch embedding $j_x$ intertwines every diagonal current mode while leaving the spectator factor untouched, and since the diagonal currents have conformal weight $1$ in $\mathcal U$, their contour-deformation residue identities coincide with the affine three-point Ward identities.

One sees directly that the space of current-coinvariant forms on $(V_a,V_b,V_c')$ is one-dimensional with $(\alpha,\beta,\gamma)$ held fixed. Let $U_x\subset V_x$ denote the irreducible horizontal $\mathfrak{sl}_2$ ground space of highest weight $x$; each integrable module $V_x$ is generated from $U_x$ by negative current modes. Any negative current mode $x(-n)$ ($n\geq 1$) acting at $1$, $0$, or $\infty$ can be moved to the remaining two insertions by applying the global current Ward identity associated with the meromorphic function $(z-1)^{-n}$, $z^{-n}$, or $z^n$, respectively. Because the Laurent expansions of this function at the other two insertions contain only nonnegative powers, the resulting terms involve only nonnegative current modes—which truncate on algebraic vectors—and have strictly lower total affine grade. Induction on total affine grade therefore shows that any current-coinvariant form is uniquely determined by its restriction to $U_a\times U_b\times U_c$. Invariance under constant global currents identifies that restriction with an element of
\[
 \operatorname{Hom}_{\mathfrak{sl}_2}
       (U_a\otimes U_b,U_c),
\]
which is one-dimensional for an admissible triple and spanned by the ground restriction of $\varphi^V_{abc}$. Consequently, for each fixed $(\alpha,\beta,\gamma)$, the restricted ambient three-point form is a unique scalar multiple of $\varphi^V_{abc}$; denoting the proportionality constant by $\psi^C_{abc}(\alpha,\beta,\gamma)$ establishes \eqref{eq:pure-block}.

To verify the spectator Ward identities, apply the Virasoro Ward identities of the commuting coset stress tensor $\omega_C=\omega_{\mathcal U}-\omega_V$ to the left-hand side of \eqref{eq:pure-block}. Since the modes of $\omega_C$ act on each branch $V_x\otimes N_x$ as $1\otimes L_n^C$, evaluating on any fixed affine triple $(u,v,w)$ with $\varphi^V_{abc}(u,v,w)\neq 0$ and dividing by that nonzero scalar yields the three-point $C$-Virasoro Ward identities for $\psi^C_{abc}$. Only the one-dimensional affine coinvariant space enters the factorization.

Finally, evaluating \eqref{eq:pure-block} on $(u_a\otimes\xi_a,u_b^{[p]}\otimes\xi_b,u_c\otimes\xi_c)$ and comparing with \eqref{eq:explicit-nonzero} gives $\kappa_{abc}\,\psi^C_{abc}(\xi_a,\xi_b,\xi_c)=\gamma_{abc}\neq 0$, whence both factors are nonzero and \eqref{eq:kappa-spectator} holds. Uniqueness of $\psi^C_{abc}$ is immediate from $\varphi^V_{abc}\neq 0$.
\end{proof}

Because \eqref{eq:pure-block} holds across all affine and spectator descendants, we henceforth normalize the affine block $\varphi^V_{abc}$ by imposing $\kappa_{abc}=1$. Any prescribed unitary Racah--Wigner fusion basis is recovered simply by multiplying by its specified nonzero ground-state coupling $\kappa_{abc}$.

\subsubsection{Trace-class charged trinions from vacuum matrix elements}

Write $\mathcal H_j$, $\mathcal K_j$, and $\mathcal H_{\mathcal U}$ for the Hilbert-space completions of $V_j$, $N_j$, and $\mathcal U$, and write $H_j$, $H_{N_j}$, and $H_{\mathcal U}$ for their respective conformal Hamiltonians ($L_0$). Throughout this section, tensor products of Hilbert spaces denote completed Hilbert-space tensor products $\widehat\otimes_2$ (as distinct from relative Connes fusion), and we retain the symbols $j_x:\mathcal H_x\widehat\otimes_2\mathcal K_x\to\mathcal H_{\mathcal U}$ for the continuous extensions of the isometric branch embeddings of Lemma~\ref{lem:all-triples}.

For an admissible round triple of positive radii $(r,s,t)$ satisfying
\[
 r+s<1,\qquad t(1+r)<1,
\]
let $\mathcal P^{\mathcal U}_{r,s,t}$ be the vacuum trinion operator constructed intrinsically from the conformal net $\mathcal A_{\mathcal U}$ by \cite[Theorem 3.6]{HTPants}. By \cite[Corollary 4.2]{HTPants}, $\mathcal P^{\mathcal U}_{r,s,t}$ is trace class, and \cite[Corollary A.2]{HTPants}—applied to the two affine disc embeddings $z\mapsto t+trz$ and $z\mapsto tsz$ of radii $tr,ts$ centered at $t,0$—identifies its action on finite-energy vectors with
\[
 t^{H_{\mathcal U}}Y_{\mathcal U}(r^{H_{\mathcal U}}\,\cdot\,,1)s^{H_{\mathcal U}}.
\]
Thus the vacuum net supplies the operator, and the VOA formula identifies its matrix coefficients.

Under the canonical permutation regrouping affine and spectator Hilbert factors, define the branch-compressed vacuum operator
\begin{equation}\label{eq:compressed-ambient-pants}
 S_{abc}(r,s,t)
 =j_c^*\mathcal P^{\mathcal U}_{r,s,t}(j_a\otimes j_b):
 (\mathcal H_a\widehat\otimes_2\mathcal H_b)
    \widehat\otimes_2(\mathcal K_a\widehat\otimes_2\mathcal K_b)
 \longrightarrow\mathcal H_c\widehat\otimes_2\mathcal K_c,
\end{equation}
where here and below the indicated tensor-factor permutation is understood. Let $\iota_{\xi_a\otimes\xi_b}:\mathcal H_a\widehat\otimes_2\mathcal H_b\to(\mathcal H_a\widehat\otimes_2\mathcal H_b)\widehat\otimes_2(\mathcal K_a\widehat\otimes_2\mathcal K_b)$ denote the isometry appending $\xi_a\otimes\xi_b$ to an affine input, and let $\pi_{\xi_c}=1_{\mathcal H_c}\otimes\langle\xi_c,\cdot\rangle:\mathcal H_c\widehat\otimes_2\mathcal K_c\to\mathcal H_c$ denote the coisometric spectator ground-state slice.

\begin{theorem}[A net operator for each admissible charged trinion]
\label{thm:independent-net-pants}
The normalized spectator slice
\begin{equation}\label{eq:net-slice-definition}
 \widehat{\mathcal P}^{V}_{abc}(r,s,t)
 =\frac{
   \pi_{\xi_c}S_{abc}(r,s,t)
          \iota_{\xi_a\otimes\xi_b}}
       {\gamma_{abc}\,r^{\Delta_a}s^{\Delta_b}t^{\Delta_c}}
\end{equation}
defines a nonzero trace-class operator $\mathcal H_a\widehat\otimes_2\mathcal H_b\to\mathcal H_c$, specified solely by the ambient vacuum net pants $\mathcal P^{\mathcal U}_{r,s,t}$, the branch isometries $j_a,j_b,j_c$, the spectator ground vectors, and the explicit scalar $\gamma_{abc}$ of Lemma~\ref{lem:all-triples}.

On finite-energy vectors, $\widehat{\mathcal P}^{V}_{abc}(r,s,t)$ agrees with the affine VOA pants operator normalized by $\kappa_{abc}=1$:
\begin{equation}\label{eq:net-VOA-pants}
 \widehat{\mathcal P}^{V}_{abc}(r,s,t)
 =t^{H_c}\widehat{\mathcal Y}_{abc}
       (r^{H_a}\,\cdot\,,1)s^{H_b},
\end{equation}
and the two sides coincide as completed trace-class operators. Moreover, there exists a unique nonzero trace-class spectator operator $\mathcal P^C_{abc}(r,s,t):\mathcal K_a\widehat\otimes_2\mathcal K_b\to\mathcal K_c$ such that
\begin{equation}\label{eq:pure-operator}
 S_{abc}(r,s,t)
 =\widehat{\mathcal P}^{V}_{abc}(r,s,t)
       \otimes\mathcal P^C_{abc}(r,s,t),
\end{equation}
and $\widehat{\mathcal P}^{V}_{abc}(r,s,t)$ is independent of the auxiliary slot-assignment choices used to build $j_a,j_b,j_c$.
\end{theorem}

\begin{proof}
The denominator in \eqref{eq:net-slice-definition} is explicit and nonzero, and composing the trace-class map $S_{abc}(r,s,t)$ with the bounded maps $\iota_{\xi_a\otimes\xi_b}$ and $\pi_{\xi_c}$ yields a trace-class operator. Because $H_{\mathcal U}$ restricts on each branch to $H_j\otimes 1+1\otimes H_{N_j}$, Lemma~\ref{lem:Ward-factorization} with $\kappa_{abc}=1$ shows that on finite-energy vectors the numerator of \eqref{eq:net-slice-definition} carries the spectator factor $\gamma_{abc}\,r^{\Delta_a}s^{\Delta_b}t^{\Delta_c}$ multiplying the right-hand side of \eqref{eq:net-VOA-pants}. In particular, the matrix coefficient of $\widehat{\mathcal P}^V_{abc}(r,s,t)$ on $(u_a\otimes u_b^{[p]},u_c)$ equals $r^{h_a}s^{h_b}t^{h_c}\neq 0$, proving nonvanishing, and density of finite-energy simple tensors (together with the positive-pants boundedness theorem) identifies the two completed operators in \eqref{eq:net-VOA-pants}.

Applying Lemma~\ref{lem:Ward-factorization} to arbitrary finite-energy spectator descendants shows that the matrix coefficients of $S_{abc}(r,s,t)$ factor on dense algebraic cores as the product of the affine pants form and a spectator pants form. Selecting finite-energy vectors $\zeta\in\mathcal H_a\widehat\otimes_2\mathcal H_b$ and $w\in\mathcal H_c$ with $\langle w,\widehat{\mathcal P}^V_{abc}(r,s,t)\zeta\rangle\neq 0$, the corresponding affine matrix-element slice of $S_{abc}(r,s,t)$ divided by $\langle w,\widehat{\mathcal P}^V_{abc}(r,s,t)\zeta\rangle$ defines a trace-class operator $\mathcal P^C_{abc}(r,s,t):\mathcal K_a\widehat\otimes_2\mathcal K_b\to\mathcal K_c$. Since $\widehat{\mathcal P}^V_{abc}(r,s,t)\otimes\mathcal P^C_{abc}(r,s,t)$ and $S_{abc}(r,s,t)$ are both bounded and share identical matrix coefficients on a dense algebraic core of simple tensors, \eqref{eq:pure-operator} holds on the full Hilbert tensor product, with $\langle\xi_c,\mathcal P^C_{abc}(r,s,t)(\xi_a\otimes\xi_b)\rangle=\gamma_{abc}\,r^{\Delta_a}s^{\Delta_b}t^{\Delta_c}\neq 0$. The nonzero affine slice proves uniqueness of the spectator operator once the affine normalization is fixed.

Finally, any two choices of auxiliary branch embeddings with nonvanishing ground-state coupling produce bounded normalized slices whose finite-energy matrix coefficients satisfy the same affine current Ward identities with $\kappa_{abc}=1$; hence they coincide on finite-energy simple tensors and therefore on all of $\mathcal H_a\widehat\otimes_2\mathcal H_b$.
\end{proof}

The same partial-matrix-element argument applies to any bounded operator whose coefficients factor on dense algebraic tensor cores. Lemma~\ref{lem:factor-line} records the resulting operator lines and their trace-class property.

\begin{corollary}[All positive integral $\mathrm{SU}(2)$ levels]
\label{cor:all-positive-levels}
The nonzero-witness construction, pure-tensor Ward factorization, and trace-class charged trinion realization extend verbatim to every integer level $k\geq 1$, using
\[
 V=L_{\mathfrak{sl}_2}(k,0),\qquad
 \mathcal U_k=L_{\mathfrak{sl}_3}(1,0)^{\otimes k},\qquad
 C_k=L\!\left(\frac{k(2k+1)}{k+2},0\right).
\]
For $0\leq j\leq k$, the spectator branch module has highest weight
\[
 \Delta_j^{(k)}=j-\frac{j(j+2)}{4(k+2)},
\]
admissible ordered triples are parametrized by nonnegative integers $(p,q,\ell)$ in \eqref{eq:pair-counts} with $p+q+\ell\leq k$—yielding $\binom{k+3}{3}$ triples in all—and the normalized witness coupling remains $\gamma_{abc}=(-1)^p/\sqrt{\binom bp}$.
\end{corollary}

\begin{proof}
Using the same three-row factor assignment inside $k$ tensor copies of $L_{\mathfrak{sl}_3}(1,0)$, the level-one current contractions, horizontal $\mathfrak{sl}_2$ norms, and current-Ward grade recursion are unchanged, while the coset central charge satisfies
\[
 2k-\frac{3k}{k+2}=\frac{k(2k+1)}{k+2}\geq 1.
\]
Taking the radical quotient of the positive-semidefinite highest-weight Hermitian form yields the isometric branch embeddings for every $k\geq 1$. At $k=1$ the coset central charge is $1$ and this quotient gives the irreducible unitary module $L(1,\Delta_j^{(1)})$. Because admissible $\mathrm{SU}(2)_k$ fusion multiplicities remain equal to $1$ and the $k$-fold tensor product net of $\mathcal U_k$ satisfies strong locality and the trace-class character condition, the vacuum-net slicing proof of Theorem~\ref{thm:independent-net-pants} applies without change, and stars-and-bars counting of $(p,q,\ell)$ with $p+q+\ell\leq k$ gives $\binom{k+3}{3}$ ordered triples.
\end{proof}

\subsubsection{Fixed partially thin two-disc embeddings}

We next extend the vacuum-slice construction from strictly interior round discs to partially thin two-disc configurations. Let $f_a,f_b:\overline{\mathbb D}\to\overline{\mathbb D}$ be holomorphic embeddings that extend smoothly up to $\partial\mathbb D$ with nowhere-vanishing derivatives and satisfy $f_a(\overline{\mathbb D})\cap f_b(\overline{\mathbb D})=\varnothing$. Then $f_a\sqcup f_b$ is a conformal multidisc embedding in the sense of \cite[Definition 1.1]{HTPants}, in which either incoming closed disc is permitted to touch the outgoing unit circle $\partial\mathbb D$. Set
\[
 z_a=f_a(0),\qquad z_b=f_b(0),\qquad d=z_a-z_b\ne0,
\]
with the standard outgoing coordinate at $\infty$, and fix compatible logarithms of $f_a'(0)$, $f_b'(0)$, and $d$ as part of the argument marking for fractional-weight modules. Let $\mathcal Y^{\mathcal U}_{f_a,f_b}$ denote the bounded Henriques--Tener vacuum multidisc operator associated with $(f_a,f_b)$.

\begin{proposition}[A fixed partially thin two-disc charged operator]
\label{prop:fixed-thin-two-discs}
For every admissible triple $(a,b;c)$, let $j_a,j_b,j_c$ be the branch embeddings of Lemma~\ref{lem:all-triples}. After regrouping affine and spectator Hilbert tensor factors, the branch compression
\[
 S_{abc}(f_a,f_b)
   =j_c^*\mathcal Y^{\mathcal U}_{f_a,f_b}(j_a\otimes j_b)
\]
is a nonzero pure tensor product of bounded affine and spectator operators. Its normalized affine factor is the bounded operator
\begin{equation}\label{eq:fixed-thin-slice}
 \widehat{\mathcal P}^{V}_{abc}(f_a,f_b)
 =\frac{\pi_{\xi_c}S_{abc}(f_a,f_b)
                     \iota_{\xi_a\otimes\xi_b}}
 {\gamma_{abc}\,
     f_a'(0)^{\Delta_a}f_b'(0)^{\Delta_b}
     d^{\Delta_c-\Delta_a-\Delta_b}},
\end{equation}
whose denominator is nonzero and whose finite-energy matrix coefficients coincide with those of the affine three-point block at $(z_a,z_b,\infty)$ in the local coordinate germs induced by $f_a,f_b$ and the standard coordinate at $\infty$ (normalized by $\kappa_{abc}=1$), thereby providing a bounded Hilbert-space completion of that block for the embedding $(f_a,f_b)$.

In particular, the ambient highest-weight witness coupling equals
\begin{equation}\label{eq:fixed-thin-witness}
 \left\langle w_c^+,
      \mathcal Y^{\mathcal U}_{f_a,f_b}
                    (w_a^+\otimes w_b^{[p]})\right\rangle
 =\gamma_{abc}\,f_a'(0)^a f_b'(0)^b
                  (z_a-z_b)^{c-a-b}\ne0.
\end{equation}
When both incoming images $f_a(\overline{\mathbb D})$ and $f_b(\overline{\mathbb D})$ lie strictly inside the open disc $\mathbb D$, both tensor factors of $S_{abc}(f_a,f_b)$ are trace class.
\end{proposition}

\begin{proof}
Boundedness of $\mathcal Y^{\mathcal U}_{f_a,f_b}$—including when $f_a(\overline{\mathbb D})$ or $f_b(\overline{\mathbb D})$ meets $\partial\mathbb D$—is established in \cite[Theorem 3.6]{HTPants}, and its finite-energy point-insertion matrix coefficients for such smooth-to-the-boundary embeddings are identified in \cite[Corollary A.1]{HTPants} without requiring holomorphic extension across the boundary circles.

Because the horizontal zero mode $F=f(0)$ commutes with the total Virasoro algebra, the states $w_a^+,w_b^{[p]},w_c^+$ are total Virasoro primaries of integer weights $a,b,c$. Transforming the two incoming primaries by the local coordinate germs $f_a$ and $f_b$ extracts the scalar factors $f_a'(0)^a$ and $f_b'(0)^b$; translation covariance combined with $L_1^{\mathcal U}w_c^+=0$ reduces the remaining $(z_a,z_b,\infty)$ matrix element to $(d,0,\infty)$, and dilation homogeneity scales it to $d^{c-a-b}$ times the $(1,0,\infty)$ coefficient $\gamma_{abc}$ of \eqref{eq:explicit-nonzero}, proving \eqref{eq:fixed-thin-witness}. (Equivalently, direct level-one current contraction contributes $-d^{-2}$ at each of the $p$ slots of $S_{ab}$ and $1$ elsewhere, matching $(-1)^p d^{-2p}=(-1)^p d^{c-a-b}$.)

For general algebraic branch vectors, the compressed matrix coefficients define current-coinvariant forms in the affine factors with respect to the local coordinate germs $(f_a,f_b,\mathrm{id}_\infty)$. Because the total Virasoro action splits additively as $L_n^V\otimes 1+1\otimes L_n^C$, all local coordinate-change operators factor across $V_x\otimes N_x$, and the one-dimensional coinvariant argument of Lemma~\ref{lem:Ward-factorization} again yields a pure product of affine and spectator coefficient forms. Under the normalization $\kappa_{abc}=1$, the top affine matrix coefficient on $(u_a\otimes u_b^{[p]},u_c)$ is
\[
 f_a'(0)^{h_a}f_b'(0)^{h_b}d^{h_c-h_a-h_b}.
\]
Comparing with \eqref{eq:fixed-thin-witness} and using the compatible logarithms (together with $h_x+\Delta_x=x\in\mathbb Z$) shows that the spectator ground-state coefficient is precisely the nonzero denominator of \eqref{eq:fixed-thin-slice}.

Since the numerator of \eqref{eq:fixed-thin-slice} is a bounded matrix-element slice of $S_{abc}(f_a,f_b)$, $\widehat{\mathcal P}^V_{abc}(f_a,f_b)$ is a bounded operator with the stated finite-energy coefficients. Slicing $S_{abc}(f_a,f_b)$ against a finite-energy affine pair with nonzero matrix element constructs the companion bounded spectator factor, and agreement on dense algebraic tensor cores establishes the pure Hilbert tensor-product factorization of $S_{abc}(f_a,f_b)$. Finally, when both incoming images lie strictly inside $\mathbb D$, \cite[Corollary 4.2]{HTPants} implies that $\mathcal Y^{\mathcal U}_{f_a,f_b}$ is trace class, whence both bounded slices are trace class as well.
\end{proof}

\begin{corollary}[Canonical collar removal for a fixed two-disc embedding]
\label{cor:fixed-thin-collar-removal}
For $0<r_a,r_b,t\leq 1$, define the radially dilated two-disc embeddings
\[
 f_a^{\mathbf r,t}(z)=t f_a(r_a z),\qquad
 f_b^{\mathbf r,t}(z)=t f_b(r_b z),
\]
with argument markings continued continuously along positive real dilations from $(f_a,f_b)$. Then the associated charged operators satisfy the exact collar identity
\begin{equation}\label{eq:fixed-thin-exact-collars}
 \widehat{\mathcal P}^{V}_{abc}
      (f_a^{\mathbf r,t},f_b^{\mathbf r,t})
 =t^{H_c}\widehat{\mathcal P}^{V}_{abc}(f_a,f_b)
                 (r_a^{H_a}\otimes r_b^{H_b}).
\end{equation}
In particular, every dilated operator has operator norm at most $\|\widehat{\mathcal P}^{V}_{abc}(f_a,f_b)\|$ and is strictly collared and trace class whenever $r_a,r_b,t<1$. As $r_a,r_b,t\uparrow 1$ at arbitrary relative rates, these trace-class regularizations converge in the strong operator topology to the bounded operator $\widehat{\mathcal P}^{V}_{abc}(f_a,f_b)$.
\end{corollary}

\begin{proof}
Using the canonical lifts of positive round annuli, the operadic sewing identity of \cite[Theorem 3.6]{HTPants} gives
\[
 \mathcal Y^{\mathcal U}_{f_a^{\mathbf r,t},f_b^{\mathbf r,t}}
 =t^{H_{\mathcal U}}\mathcal Y^{\mathcal U}_{f_a,f_b}
                   (r_a^{H_{\mathcal U}}\otimes r_b^{H_{\mathcal U}}).
\]
Compressing through $j_a,j_b,j_c$ and using $H_{\mathcal U}|_{j_x(\mathcal H_x\widehat\otimes_2\mathcal K_x)}\cong H_x\otimes 1+1\otimes H_{N_x}$ multiplies the spectator ground-state slice by $t^{\Delta_c}r_a^{\Delta_a}r_b^{\Delta_b}$. Meanwhile, precomposition by $z\mapsto r_x z$ multiplies $(f_x)'(0)$ by $r_x$ ($x=a,b$) and postcomposition by $w\mapsto tw$ multiplies $(f_a)'(0)$, $(f_b)'(0)$, and $z_a-z_b$ each by $t$, so the denominator in \eqref{eq:fixed-thin-slice} acquires the identical factor $r_a^{\Delta_a}r_b^{\Delta_b}t^{\Delta_a+\Delta_b+(\Delta_c-\Delta_a-\Delta_b)}=t^{\Delta_c}r_a^{\Delta_a}r_b^{\Delta_b}$. Canceling these matching spectator factors yields \eqref{eq:fixed-thin-exact-collars}.

Because the positive-energy heat semigroups $r_a^{H_a}$, $r_b^{H_b}$, and $t^{H_c}$ are contractions that converge strongly to the identity as $r_a,r_b,t\uparrow 1$, setting $P=\widehat{\mathcal P}^{V}_{abc}(f_a,f_b)$ and $R=r_a^{H_a}\otimes r_b^{H_b}$ gives, for every $\zeta\in\mathcal H_a\widehat\otimes_2\mathcal H_b$,
\[
 \|t^{H_c}PR\zeta-P\zeta\|
 \leq \|P\|\,\|(R-1)\zeta\|
          +\|(t^{H_c}-1)P\zeta\|,
\]
establishing both the uniform norm bound and joint strong convergence. Finally, for $r_a,r_b,t<1$, the dilated images $f_a^{\mathbf r,t}(\overline{\mathbb D})$ and $f_b^{\mathbf r,t}(\overline{\mathbb D})$ lie strictly inside $t\overline{\mathbb D}\subset\mathbb D$ with positive incoming and outgoing collars, so trace-class regularity follows from Proposition~\ref{prop:fixed-thin-two-discs}.
\end{proof}

\subsection{Charged multidiscs at every positive integral level}
\label{sec:charged-multidiscs}

For four or more marked points, a nonzero coefficient need not span the space of blocks. We construct a family of vacuum matrix elements indexed by the admissible labelings of a tree. It has full rank at generic positions. Derivatives in the commuting Virasoro factors then give full rank at \emph{every} configuration, with a finite bound on the orders of the derivatives.

Fix $k\geq1$, use $\cU_k,V,C_k$ as in Corollary~\ref{cor:all-positive-levels}, and take $n\geq2$ ordered inputs $a_1,\ldots,a_n$ and output $c$. Let $z_i$ be distinct finite points, with local parameters $z-z_i$, and use $1/z$ at the output. Write $\cB(\mathbf z)$ for the genus-zero affine block space with $V_c'$ at infinity. For a rooted binary tree $T$ with these leaves and root, let $\mathscr L$ be its set of level-$k$ admissible labelings of the internal edges. Rational factorization and the affine fusion rule give
\[
 d=\dim\cB(\mathbf z)=|\mathscr L|.
\]
Indeed, one may separate the leaves according to a planar drawing of the tree by disjoint simple closed curves on the marked sphere, then apply separating factorization. We use $d$ locally for the block dimension and assume $d>0$ in the construction. By the current-mode reduction of Lemma~\ref{lem:Ward-factorization}, restriction to horizontal top spaces is injective into
\[
 W=\Hom_{\mathfrak{sl}_2}\!
 \left(\bigotimes_{i=1}^n\operatorname{Sym}^{a_i}\mathbb C^2,
                  \operatorname{Sym}^{c}\mathbb C^2\right).
\]
The same reduction works with any number of marks. A rational function with prescribed principal part at one mark and regular at the others moves a negative mode off that leg and lowers total affine grade. For completeness, the inclusion of VOA blocks into the dual of the current coinvariants is an equality here. The latter has dimension $d$ by WZW factorization and the truncated $\mathfrak{sl}_2$ product \cite[Propositions~4.1 and~7.2, \S4.5]{Beauville}, equal to the dimension from rational VOA factorization. This argument uses the integrable modules, including their null relations.

\subsubsection{From a labeled tree to a family of vacuum coefficients}

Give an edge labeled $b$ a subset of $b$ colors from $\{1,\ldots,k\}$. At a vertex with children $a,b$ and parent $c'$, split the parent colors into sets of sizes $q,\ell$ from \eqref{eq:pair-counts} with $c'$ in place of $c$. Pass these sets to the respective children. Give both children the same $p$ additional colors outside the parent set. This is possible since $p+c'\leq k$. Starting at the root produces an assignment for every $\lambda\in\mathscr L$. Each color follows disjoint paths, since its degree at a vertex is zero or two.

Realize colors as tensor slots of $\cU_k$. At the finite endpoints of a path between inputs put opposite doublets $v,w$ from \eqref{eq:doublet-lowering}, in either order. On a path ending at the root put $v$ at the input and use the dual of the same doublet at infinity. Put vacua in the remaining slots. The tensor of highest vectors in the occupied slots of each leg defines an isometric branch embedding by the proof of Lemma~\ref{lem:all-triples}. On the horizontal top the map is symmetric inclusion into the occupied copies of the defining representation. We keep the output as a dual testing slot throughout this construction.

Take the ambient vacuum correlation function restricted to these branches. Slice it against the spectator ground vectors, or against arbitrary algebraic spectator vectors at the finite legs with the ground vector at infinity. The diagonal current identities give an affine block for each slice. Denote its tensor of horizontal top coefficients by $F_{\lambda,\alpha}(\mathbf z)\in W$, where $\alpha$ records the input spectator states. Write $F_\lambda$ for the ground slice. The coefficients are rational functions of the positions: all the states in the ambient vacuum module are finite sums of current descendants, and the current Ward recursion computes the correlator by its principal parts.

\begin{lemma}[Generic independence of the ground slices]
\label{lem:tree-ground}
The $d$ vectors $F_\lambda$ are linearly independent on a nonempty Zariski open subset of the configuration space.
\end{lemma}

\begin{proof}
Use an order of pairwise collisions that contracts the tree from the leaves toward the root. At each step let the first center tend to the second, keeping the other remaining centers fixed. In column $\lambda$ multiply by the difference of these two centers to the power $2p$ for that vertex. In a shared slot the two currents are in opposite doublets. Their double pole is the invariant pairing $\operatorname{Tr}(XY)$ times the vacuum, a nonzero multiple of the determinant on $\mathbb C^2$ by \eqref{eq:doublet-lowering}. In a slot occupied on just one side the limit retains the current itself. The limit exists by the current operator product expansion slot by slot. In taking the next limit one keeps the individual surviving doublets, without projecting at the new edge. Thus the iterated leading tensor $D_\lambda$ pairs the external doublets along the colored paths and restricts to symmetric tensors at the leaves and root.

To see independence, decompose the classical tensor product along $T$ by the ordinary Clebsch--Gordan rule. Cut the diagram of $D_\lambda$ at each internal edge $e$. The space carried by the cut is a tensor power of $\lambda_e$ doublets, with dual doublets identified by the invariant alternating form. Insert the identity in its irreducible decomposition. Hence only classical tree coordinates with edge weights $\mu_e\leq\lambda_e$ occur. For all equalities, the intermediate summand is the unique symmetric power at every cut. The corresponding projected vertex is nonzero: on pure powers its invariant polynomial is a nonzero multiple of
\[
 [x,y]^p[x,z]^q[y,z]^\ell,\qquad [x,y]=\det(x,y).
\]
Here the invariant form identifies the third representation with its dual. Each nonzero trivalent map onto its irreducible parent is surjective, so composing them along the tree gives a nonzero coordinate. In any linear extension of the componentwise order, the minor on admissible classical tree coordinates is therefore triangular with nonzero diagonal.

Apply the same minor to the original columns. The column scalings multiply its determinant by a scalar monomial in the successive differences. The iterated limit of this scaled determinant is nonzero. The original rational determinant consequently cannot vanish identically.
\end{proof}

\subsubsection{A finite bound on the spectator grades}

For the chosen assignment write $S_i^\lambda$ for the colors at leaf $i$, and put
\begin{equation}\label{eq:spectator-degree}
 D_\lambda^{\rm pol}=2\sum_{i<j}|S_i^\lambda\cap S_j^\lambda|
                  +c-\sum_i a_i,\qquad
 D_T=\sum_{\lambda\in\mathscr L}D_\lambda^{\rm pol}.
\end{equation}
The bound depends on the assignment. For example, a color occurring at $t$ finite leaves and at $\epsilon\in\{0,1\}$ root slots contributes $t(t-2)+\epsilon$ to $D_\lambda^{\rm pol}$. This is nonnegative since $t+\epsilon$ is even. Replacing each intersection size by $\min(a_i,a_j)$ gives a bound in terms of the external labels and $d$ alone.

\begin{theorem}[Finite spectator generation]
\label{thm:finite-spectators}
At every configuration the affine block space has a basis of $d$ slices from the above assignments. One may use each assignment once, with spectator states
\[
 \bigotimes_{i=1}^n(L_{-1}^{C_k})^{m_{\lambda i}}\xi_{a_i},
 \qquad \sum_{\lambda,i}m_{\lambda i}\leq D_T .
\]
The output spectator stays in its ground state. For arbitrary incoming coordinate germs with the same centers the statement holds after the triangular change of spectator coordinates, with the same upper bound on total grade.
\end{theorem}

\begin{proof}
A pair of finite ground insertions has pole order at most two per shared slot. Consequently
\[
 P_\lambda(\mathbf z)=
 \prod_{i<j}(z_i-z_j)^{2|S_i^\lambda\cap S_j^\lambda|}
 F_\lambda(\mathbf z)
\]
is polynomial. Its homogeneous degree is $D_\lambda^{\rm pol}$ by ambient dilation covariance (the weights are $a_i,c$). In particular these degrees are nonnegative by Lemma~\ref{lem:tree-ground}. The wedge of the $P_\lambda$ is a nonzero vector polynomial of degree $D_T$.

Fix the configuration $\mathbf z^0$ in question and take a line $\mathbf z(t)=\mathbf z^0+t\mathbf v$ reaching a point where this wedge is nonzero. At $t=0$ the wedge of the $F_\lambda$ vanishes to order at most $D_T$, since the clearing factors are units there. To recover this rank by differentiating only the spectator states, use the identity
\begin{equation}\label{eq:inhomogeneous-kz}
 \partial_i F_{\lambda,\alpha}
 = A_i F_{\lambda,\alpha}
   +F_{\lambda,L_{-1,i}^{C_k}\alpha},
 \qquad
 (A_i F)(u)=\frac{1}{k+2}\sum_{j\ne i}
       \frac{F(\Omega_{ij}u)}{z_i-z_j}.
\end{equation}
Here $\Omega_{ij}$ is the two-site Casimir for the trace form and $j$ ranges over the other finite legs. Indeed translation at the $i$th insertion acts by $L_{-1}^V+L_{-1}^{C_k}$. On a horizontal top vector the Sugawara expression for the first term is $(k+2)^{-1}\sum_b X_b(-1)X^b(0)$ for dual bases. Move the negative current by the Ward identity with function $(z-z_i)^{-1}$. Only zero modes at the other finite legs survive and the expansion at infinity has zero constant term. This proves \eqref{eq:inhomogeneous-kz} also for descendant spectators.

Near $0$ solve $G'=(\sum_i v_i A_i)G$ on $W$, with $G(0)=1$. Multiplying every column by $G^{-1}$ preserves the order of vanishing of the wedge. The $m$th derivative of each transformed column at zero is the slice with the spectator operator $(\sum_i v_i L_{-1,i}^{C_k})^m$ applied to its ground states, by repeated use of \eqref{eq:inhomogeneous-kz}. In the first nonzero derivative of the wedge at least one term of the expanded Leibniz and multinomial sums is nonzero. Its $d$ slices have the asserted total grade and form a basis by injectivity on tops. Finally, incoming changes of coordinate split into affine and spectator actions. Both are invertible on algebraic states and preserve the increasing grade filtration. Undo the spectator action and transport the affine blocks by the common affine action.
\end{proof}

For example, with three inputs of label $1$ and output $1$ at $k\geq2$, choose one color for a finite pair and a second for the remaining input and root. Pairing $12$ or $23$ gives two independent bracket tensors divided by $(z_1-z_2)^2$ or $(z_2-z_3)^2$, respectively. Both polynomial degrees are zero. At $k=1$ the intermediate label $2$ is excluded and the block space is a line.

\subsubsection{Continuity when the contact set moves}

Let $f=(f_1,\ldots,f_n)$ consist of smooth conformal embeddings of the closed disc into itself with nonvanishing derivatives and pairwise disjoint closed images. Put $z_i=f_i(0)$. We continue to allow contact with the outer boundary. The block space $\cB_f$ uses the incoming germs $f_i$ and the standard coordinate at infinity, with locally continuous choices of argument. A section of these spaces is continuous if its horizontal coefficients in the marked coordinates are continuous. Restriction to tops remains injective, since changes of incoming coordinates act on the tops by the leading derivative powers. The same convention applies to holomorphic families.

\begin{theorem}[Bounded charged multidiscs]
\label{thm:multi-contact}
Every $\beta\in\cB_f$ has a unique bounded realization
\[
 P_f(\beta):\widehat\bigotimes_{i=1}^n\cH_{a_i}\longrightarrow\cH_c
\]
with its prescribed algebraic coefficients. It is a sum of at most $d$ spectator slices of ambient vacuum operators, and is trace class when all closed images are strictly interior. For a continuous section $\beta_f$, the operators depend continuously on $f$ in the strong-$*$ topology for the $C^\infty$ topology of the embeddings. They are locally bounded in norm and vary continuously in trace norm on the strictly interior locus. For holomorphic families of embeddings over a finite-dimensional complex manifold without boundary and holomorphic sections, the operator family is norm holomorphic.
\end{theorem}

\begin{proof}
For each assignment let $j_{a_i},j_c$ be its branch isometries. The operator
\[
 \pi_{\xi_c} j_c^*\cY^{\cU_k}_f
       \left(\bigotimes_i j_{a_i}\right)\iota_\alpha
\]
appends the chosen spectator inputs $\alpha$ and tests against $\xi_c$ at the output. It is bounded by \cite[Theorem~3.6]{HTPants}, with norm at most $\|\alpha\|\,\|\cY^{\cU_k}_f\|$, and is trace class in the strict case by \cite[Corollary~4.2]{HTPants}. By \cite[Corollary~A.1]{HTPants} its finite-energy coefficients are precisely the indicated ambient insertions. Theorem~\ref{thm:finite-spectators} supplies a basis of such slices. Linearity gives existence and density gives uniqueness. The same assertions for $n=1$ follow by using the same branch at both ends of the only possible nonzero channel $c=a_1$ and dividing by the spectator factor $f_1^\prime(0)^{\Delta_{a_1}^{(k)}}$.

Choose a basis of slices at one embedding and keep their branch maps and spectator vectors fixed nearby. Their horizontal coefficients are continuous, since only the centers and finitely many coordinate jets enter. A nonzero $d$-row minor remains nonzero, so solving for the coefficients of $\beta_f$ gives continuous scalars. For holomorphic parameters the same argument is holomorphic and \cite[Proposition~3.9]{HTPants} applies. It remains to prove strong-$*$ continuity for the ambient vacuum operators, including real deformations through contact.

Locally one can choose fixed pairwise disjoint smooth closed discs $D_i$ in the outer disc containing all the nearby images, as in the factorization in the proof of \cite[Proposition~3.9]{HTPants}. Here is the detail at contact. In outward normal coordinates along each initial image boundary, the outer circle near the compact contact set is a graph of a smooth nonnegative height $h$, by tangency. Enlarge the image by moving its boundary out to height $\epsilon\phi(h/\epsilon)$ there, where $\phi(u)=u$ near $0$, $0<\phi(u)\leq u$ for $u>0$ and $\phi(u)=1$ for $u\geq2$. Away from the contact neighborhood use height $\epsilon$, choosing $\epsilon$ small enough to agree on the overlap and preserve disjointness. Each enlarged disc contains a relative neighborhood of the original image in the closed outer disc. For a single input one can simply take the outer disc.

In fixed smooth conformal charts on the $D_i$, factor $f$ into unary embeddings $g_i$ followed by the fixed inclusion $b$ of the larger discs. Thus
\[
 \cY^{\cU_k}_f=\cY^{\cU_k}_b\bigotimes_i\cY^{\cU_k}_{g_i}.
\]
The unary operators are the univalent annular operators with their vacuum lifts \cite[Section~2.1 and proof of Proposition~3.9]{HTPants}. The boundary curves vary in $C^\infty$, hence continuously in the annular topology. One can also use any local continuous lifts and divide by their vacuum coefficients: these are nonzero since the canonical unary operator fixes the vacuum. The annular representation is strongly continuous, as is its adjoint by reflection \cite[Sections~2 and~5, Theorem~6.4]{HTAnn}. Indeed, choose a point $z_0$ inside all nearby inner discs. In the coordinate $1/(\bar z-\bar z_0)$ the exchanged boundary curves of the reflected annulus vary smoothly in the same topology. A local continuous lift of this reflected family, normalized by its vacuum coefficient, represents the adjoint because the original canonical operator fixes the vacuum. On each convergent sequence the norms are bounded by uniform boundedness, which suffices both for finite tensor products and for local boundedness in this metrizable parameter space. This proves the strong-$*$ assertion. On the interior locus the larger discs can be chosen strictly interior. Then $\cY_b^{\cU_k}$ is trace class and finite-rank approximation, using strong continuity of the adjoints on the right, gives trace-norm continuity.
\end{proof}

\subsubsection{Essential norm at contact}

The distinction between these topologies can be read off from the singular part of a single current two-point function. Write $\|P\|_{\rm ess}=\inf_{K\ {\rm compact}}\|P-K\|$.

\begin{theorem}[Exact distance to compact operators]
\label{thm:essential-contact}
If some $f_i(\overline{\mathbb D})$ meets $S^1$, then every block in Theorem~\ref{thm:multi-contact} satisfies
\begin{equation}\label{eq:essential-contact}
                       \|P_f(\beta)\|_{\rm ess}=\|P_f(\beta)\|.
\end{equation}
In particular a nonzero block has compact realization if and only if all closed input discs are strictly interior.
\end{theorem}

\begin{proof}
Write $P=P_f(\beta)$. Take a self-adjoint Cartan current normalized by $J_n^*=J_{-n}$ and $[J_m,J_n]=k m\,\delta_{m,-n}$. For $|r|<1$ put
\[
 J_-(r)=\sum_{m\geq1}r^{m-1}J_{-m},\qquad
 J_+(q)=\sum_{m\geq1}q^{m-1}J_m.
\]
On any finite-energy vector $u$ in the input tensor product let the modes act at the touching leg. Commuting modes in finite partial sums and passing to the limit gives
\begin{equation}\label{eq:cartan-kernel}
 \|J_-(r)u\|^2
   =\frac{k}{(1-|r|^2)^2}\|u\|^2+\|J_+(\bar r)u\|^2 .
\end{equation}
The last sum truncates. In particular $(1-|r|^2)J_-(r)u/\sqrt{k}$ is asymptotically isometric on each such vector and tends weakly to zero, by testing against finite energies. The same calculation holds at the output.

Fix finite-energy $u,v$ at input and output. Choose $\zeta\in S^1$ with $p=f_i(\zeta)\in S^1$. As $r\to\zeta$ and $w\to p$ from inside, we claim that
\begin{equation}\label{eq:two-current-contact}
 \langle J_-(w)v,PJ_-(r)u\rangle
 =\frac{k f_i'(r)}{(1-\bar w f_i(r))^2}\langle v,Pu\rangle+O_{u,v}(1).
\end{equation}
To verify the claim, use $q=\bar w$ as an independent complex variable. Insert two currents in the sphere block at $y=f_i(r)$ and $z=1/q$. The resulting rational function of $y,z$ has polar divisors only at the fixed punctures and the diagonal. This follows by moving a current against the other current and the finitely many external descendants in the current Ward identity. Near $(p,p)$ its singular part is
\[
 \frac{k}{(z-y)^2}\langle v,Pu\rangle,
\]
since the Cartan bracket has no simple pole. Multiply by $q^{-2}f_i'(r)$. In the local expansion at the input, $f_i'(r)J(f_i(r))$ has creation part $J_-(r)$ and only finitely many additional modes on $u$. In the output pairing, $q^{-2}J(1/q)$ has positive-mode part $J_+(q)$, with only finitely many other terms against $v$. Subtract the latter finite parts in both variables, adding back their common subtraction. The single-current terms thus obtained are bounded near the contact because their remaining pole locations are fixed punctures. The double subtraction is bounded as well. For small nonzero $r,q$ the remaining double Taylor expansion is the stated matrix element by the mode identities. Both expressions continue throughout $0<|r|,|q|<1$: the current positions stay separated, and the vector series paired through $P$ converge locally by \eqref{eq:cartan-kernel}. This proves \eqref{eq:two-current-contact} without continuing either boundary parametrization through $S^1$.

Now take $r=\rho\zeta$, $w=f_i(r)$ and let $\rho\uparrow1$. The boundary tangent implies that $\bar p\,\zeta f_i'(\zeta)$ is real, and it is positive by interiority and the nonvanishing derivative. Hence
\[
 \frac{(1-|r|^2)|f_i'(r)|}{1-|f_i(r)|^2}\longrightarrow1.
\]
Use the normalized vectors in \eqref{eq:cartan-kernel} on both sides of \eqref{eq:two-current-contact}. The absolute value tends to $|\langle v,Pu\rangle|$. The contribution of any compact $K$ tends to zero by weak convergence on the input. Therefore
$\|P-K\|\|u\|\|v\|\geq|\langle v,Pu\rangle|$.
Taking the supremum over finite-energy unit vectors, including arbitrary finite sums of elementary input tensors, proves the assertion.
\end{proof}

\begin{corollary}[Removal of collars and its norm obstruction]
\label{cor:multi-collars}
Transport the block to $f_i^{\mathbf r,t}(z)=t f_i(r_i z)$ by the indicated round collars, with $0<r_i,t<1$. The transported operator is
\begin{equation}\label{eq:multi-collars}
 P_{\mathbf r,t}=t^{H_c}P_f(\beta)\Big(\bigotimes_i r_i^{H_{a_i}}\Big).
\end{equation}
It has norm at most $\|P_f(\beta)\|$ and converges strongly together with its adjoint as all parameters increase to $1$ at arbitrary relative rates. In the interior the convergence is in trace norm. At contact,
$\|P_{\mathbf r,t}-P_f(\beta)\|\geq\|P_f(\beta)\|$ for every such regularization.
\end{corollary}

\begin{proof}
On algebraic states positive dilations of the incoming germs insert $r_i^{H_{a_i}}$. Pulling the outgoing parameter $1/z$ back by $z\mapsto tz$ scales that parameter by $t^{-1}$, so the inserted state at infinity is acted on by $t^{H_c'}$ in the dual module (here $H_c'$ denotes the transpose of $H_c$). This gives \eqref{eq:multi-collars} on the dense core. The assertions follow by strong convergence of the heat contractions, finite-rank approximation in the trace ideal, and Theorem~\ref{thm:essential-contact} since every $P_{\mathbf r,t}$ is compact.
\end{proof}

\subsubsection{Substitution without an intermediate collar}

Consider the substitution of a multidisc into one input of another. Even when the inserted discs touch their output and that output touches the original outer circle, no heat operator is needed at this intermediate seam. The reason is that the marked \emph{centers} still have room for the analytic sewing of algebraic matrix elements.

\begin{theorem}[Substitution of charged multidiscs]
\label{thm:thin-substitution}
Let $f,g$ satisfy the hypotheses of Theorem~\ref{thm:multi-contact}. Substitute $g$ into slot $i$ of $f$, replacing $f_i$ by the maps $f_i\circ g_j$. Choose compatible lifts, and let $b$ denote the label at the seam. There is a sewing isomorphism
\[
 \bigoplus_{b=0}^k\cB_f(\ldots,b,\ldots;c)\otimes
           \cB_g(\mathbf a;b)
   \xrightarrow{\ \mathsf{SF}_i\ }\cB_{f\circ_i g}
\]
with the remaining labels fixed. On each elementary summand,
\begin{equation}\label{eq:thin-substitution}
 P_{f\circ_i g}\bigl(\mathsf{SF}_i(\beta\otimes\gamma)\bigr)
 =P_f(\beta)\bigl(1\otimes P_g(\gamma)\otimes1\bigr).
\end{equation}
The identity iterates along every finite rooted tree. Arbitrary intermediate orthogonal energy cutoffs tending to the identity may be removed jointly in the strong-$*$ topology.
\end{theorem}

\begin{proof}
The composite closed inputs are still mutually disjoint. On the sphere of $g$, the coordinate $1/z$ at infinity admits a disc of radius $R_+>1$ disjoint from sufficiently small charts around all $g_j(0)$, since $\max_j|g_j(0)|<1$. On the sphere of $f$, the chart $f_i$ admits a disc of radius $R_-$ with $1/R_+<R_-<1$ disjoint from small charts around the other centers and infinity. Shrinking the domains of the external germs does not rescale their parameters. Thus the sewing parameter $1$ is strictly interior for these pointed spheres. Each component retains a mark. Rational sewing \cite[Theorem~1.2]{GZI} gives the claimed isomorphism. On the overlap the plumbing relation is $w(1/z)=1$, where $w$ is the incoming parameter of $f_i$. The map $z\mapsto f_i(z)$ on the inserted region therefore identifies the sewn charts with the composite germs.

Test the right side of \eqref{eq:thin-substitution} on elementary finite-energy inputs and a finite-energy output. After fixing the other inputs, the exterior matrix element is a bounded functional on $\cH_b$. Its pairing with the output of $P_g(\gamma)$ is an absolutely convergent sum over any orthonormal basis by Cauchy--Schwarz. In a homogeneous basis this is the sewing series just described. Density gives the operator identity, including for inputs entangled across the chosen split. For a finite tree, successive substitution gives the same glued germs and the same contractions in every compatible order. With intermediate projections the resulting operators are finite products and Hilbert tensor products of uniformly bounded maps. Strong convergence of the projections, first on elementary tensors and then by density, proves joint strong convergence. Reversing the products proves it for adjoints. This last argument does not require absolute summability of a multiple basis expansion at contact.
\end{proof}

\subsection{Circular uniformization and charged trinion lines}
\label{sec:circular-trinion-lines}

For a smoothly parametrized trinion the boundary maps may fail to extend holomorphically across the filling discs. The vacuum net nevertheless determines an operator line. Circular uniformization relates this line to the round trinion, where the compression from Section~\ref{sec:ambient-coset-trinions} separates the charged and spectator factors. We compare the resulting lines under annular sewing and describe the branch projections at an internal seam.

\subsubsection{A unique circular normal form for an ordered trinion}

By an ordered trinion $\Sigma$ we mean a compact, smoothly bordered Riemann surface of genus zero whose three pairwise disjoint boundary circles are labeled by one output ($i=0$) and two ordered inputs ($i=1,2$), equipped with smooth orientation-preserving boundary parametrizations $\gamma_i:S^1\to\partial_i\Sigma$ (using the boundary orientation of an incoming filling disc for the inputs). Each boundary component therefore possesses a conformal collar of positive width, while the parametrizations $\gamma_i$ themselves are not required to extend holomorphically across filling discs.

For positive real radii $r,s,t$, define the standard round trinion domain
\begin{equation}\label{eq:round-pants}
 P(r,s,t)=\{z\in\mathbb C:|z|\leq t^{-1},\quad
                    |z|\geq s,\quad |z-1|\geq r\},
 \qquad r+s<1,\quad t(1+r)<1,
\end{equation}
equipped with the standard round boundary parametrizations
\[
 f_0(\zeta)=t^{-1}\zeta,\qquad
 f_1(\zeta)=1+r\zeta,\qquad f_2(\zeta)=s\zeta
 \qquad (\zeta\in S^1).
\]

\begin{proposition}[Unique ordered circular normal form]
\label{prop:unique-circular-pants}
Every ordered smoothly bordered trinion $\Sigma$ admits a unique labeled biholomorphism
\[
 F_\Sigma:\Sigma\longrightarrow P(r,s,t)
\]
onto a standard round trinion $P(r,s,t)$ for a uniquely determined admissible positive triple $(r,s,t)$. Both $F_\Sigma$ and $F_\Sigma^{-1}$ extend smoothly up to all three boundary components, so that the boundary parametrizations $\gamma_0,\gamma_1,\gamma_2$ induce uniquely determined orientation-preserving boundary diffeomorphisms
\begin{equation}\label{eq:rigging-arrows}
 \rho_i=f_i^{-1}\circ F_\Sigma\circ\gamma_i\in\operatorname{Diff}_+(S^1)
 \qquad (i=0,1,2).
\end{equation}
Central and argument lifts of $(\rho_0,\rho_1,\rho_2)$ constitute additional marked rigging data above the uniquely determined conformal uniformizer $F_\Sigma$.
\end{proposition}

\begin{proof}
Finite-connectivity circle-domain uniformization \cite[Theorems 0.1--0.2]{HeSchramm93} maps the interior of $\Sigma$ conformally onto the Riemann sphere minus three pairwise disjoint closed round discs; none of the three complementary discs degenerates to a point because $\Sigma$ is smoothly bordered with positive-width collars. Sending the output component to the exterior of the unit disc normalizes the outer boundary to $S^1$, leaving two disjoint round input discs compactly contained in the open unit disc $\mathbb D$.

Every Euclidean disc compactly contained in $\mathbb D$ is a hyperbolic ball for the Poincar\'e metric with a unique hyperbolic center. Applying a M\"obius automorphism of $\mathbb D$ that sends the hyperbolic center of the second input disc to $0$ makes that disc concentric with $\mathbb D$, while mapping the first input disc to a disjoint Euclidean disc centered at some $z_1\neq 0$. Rotating so that $z_1>0$ and rescaling the plane by $z\mapsto z/z_1$ places the two input centers at $1$ and $0$ with radii $r$ and $s$, and expands the outer boundary to $|z|=t^{-1}$. Disjointness of the inputs yields $r+s<1$, while containment of the first input inside the output disc yields $1+r<t^{-1}$ (together these inequalities give $s<1<t^{-1}$), matching \eqref{eq:round-pants}.

For uniqueness, any conformal equivalence between two triply connected circle domains is the restriction of a M\"obius transformation \cite[Theorem 0.1]{HeSchramm93}. Rescaling both outer circles back to $S^1$ yields an automorphism of $\mathbb D$ carrying the concentric second input circle onto the concentric second input circle; hence it fixes their common hyperbolic center $0$ and is a rotation. Undoing the outer rescalings shows that the original map has the form $z\mapsto az$ for some $a\in\mathbb C^\times$, and preservation of the first input center $1$ forces $a=1$, so both $(r,s,t)$ and $F_\Sigma$ are unique.

Boundary smoothness follows from elliptic regularity. Circle-domain uniformization extends homeomorphically across each smooth Jordan boundary circle, and in an interior collar of a target boundary circle $|w-c|=R$ the function
\[
 u=\log|F_\Sigma-c|-\log R
\]
is harmonic, vanishes along the corresponding boundary circle of $\Sigma$, and has strict sign in the interior. Local smooth boundary regularity for the Dirichlet problem implies that $u$ is smooth up to the boundary, and Hopf's boundary lemma ensures that its normal derivative vanishes nowhere along that circle. Integrating the Cauchy--Riemann equations locally supplies a harmonic conjugate smooth up to the boundary, showing that $F_\Sigma$ extends smoothly with nonvanishing boundary derivative; the inverse function theorem gives the same regularity for $F_\Sigma^{-1}$ (and when the boundaries are real-analytic, Schwarz reflection across analytic collars provides an immediate shortcut). Composing with the smooth parametrizations $\gamma_i$ yields \eqref{eq:rigging-arrows}.
\end{proof}

The normal form uses the ordering of the two inputs. Exchanging them changes the marking and acts on the charged channels by braiding. The boundary diffeomorphisms and their lifts in \eqref{eq:rigging-arrows} act on the circles themselves.

\begin{lemma}[Injectivity and dense range of annulus operators]
\label{lem:annulus-injective}
Let $\mathcal H$ be the Hilbert space of any positive-energy Virasoro representation occurring in our construction. For every smooth strict annulus $A$ equipped with a nonzero central lift—and likewise for every thin diffeomorphism annulus—the represented operator $\Pi_{\mathcal H}(A)$ is injective and has dense range.
\end{lemma}

\begin{proof}
Conformal uniformization of a smooth strict annulus, together with smooth boundary extension as in Proposition~\ref{prop:unique-circular-pants}, factors $A$ as a standard round annulus of modulus $q\in(0,1)$ composed on either side with thin diffeomorphism annuli. By the geometric annulus semigroup representation of \cite{HTAnn},
\[
 \Pi_{\mathcal H}(A)=\lambda\,U_{\mathcal H}(\widetilde\rho_0)^*
                      q^{L_0^{\mathcal H}}U_{\mathcal H}(\widetilde\rho_1),
 \qquad \lambda\in\mathbb C^\times,
\]
retaining the specified lifts and central scalar $\lambda$. By the spectral theorem, $q^{L_0^{\mathcal H}}$ is injective with dense range, and both properties are preserved under multiplication by $\lambda\neq 0$ and composition with the unitaries $U_{\mathcal H}(\widetilde\rho_0)^*$ and $U_{\mathcal H}(\widetilde\rho_1)$; the thin-annulus case corresponds to $q=1$, where $\Pi_{\mathcal H}(A)$ reduces directly to a nonzero scalar multiple of a unitary operator.
\end{proof}

\subsubsection{Factor lines of a compressed net operator}

Given input Hilbert spaces $X_1,X_2$ and output Hilbert spaces $Y_1,Y_2$, we call a bounded operator $C:X_1\widehat\otimes_2 X_2\to Y_1\widehat\otimes_2 Y_2$ a \emph{nonzero pure tensor} if $C=F\otimes G$ for nonzero bounded operators $F:X_1\to Y_1$ and $G:X_2\to Y_2$, without fixing individual scalar normalizations of $F$ and $G$.

\begin{lemma}[Unique factor operator lines]
\label{lem:factor-line}
Every nonzero pure tensor $C=F\otimes G$ determines unique one-dimensional operator lines $\mathbb C F\subset\mathcal B(X_1,Y_1)$ and $\mathbb C G\subset\mathcal B(X_2,Y_2)$, both constructible solely from bounded partial matrix-element slices of $C$; if $C$ is trace class, then every member of $\mathbb C F$ and $\mathbb C G$ is trace class.

More generally, suppose that on dense algebraic tensor cores the matrix coefficients of a bounded $C:X_1\widehat\otimes_2 X_2\to Y_1\widehat\otimes_2 Y_2$ factor as the product of two specified nonzero sesquilinear forms. Each form extends uniquely to a bounded operator. The two extensions $F,G$ satisfy $C=F\otimes G$ and are trace class whenever $C$ is trace class. The factorization of $C$ alone determines the pair up to reciprocal nonzero scalars.
\end{lemma}

\begin{proof}
Choose $x_2\in X_2$ and $y_2\in Y_2$ with $\langle y_2,Gx_2\rangle\neq 0$. The partial matrix-element slice
\[
 (1_{Y_1}\otimes\langle y_2|)C(1_{X_1}\otimes|x_2\rangle)
       =\langle y_2,Gx_2\rangle F
\]
is bounded—and lies in the trace-class ideal $S_1$ whenever $C\in S_1$, since pre- and post-composition with bounded operators preserve $S_1$—and spans $\mathbb C F$; interchanging the two tensor factors yields the analogous statement for $\mathbb C G$. When only an algebraic factorization on dense domains is given initially, slicing $C$ against dense-core vectors where each form is nonvanishing produces bounded (or trace-class) operators $F$ and $G$ whose tensor product agrees with $C$ on algebraic simple tensors, hence on all of $X_1\widehat\otimes_2 X_2$ by continuity and density. Finally, if $F\otimes G=F'\otimes G'\neq 0$, then a nonvanishing slice in the second factor expresses $F'$ as $aF$ for some $a\in\mathbb C^\times$, whereupon slicing the first factor gives $G'=a^{-1}G$.
\end{proof}

Returning to the ambient pair $(\mathcal U,\mathcal A_{\mathcal U})$ and its diagonal coset inclusion $V\otimes C\hookrightarrow\mathcal U$ from Subsection~\ref{sec:ambient-coset-trinions}, let $(a,b;c)$ be an admissible triple and write
\[
 i_x:\mathcal H_x\widehat\otimes_2\mathcal K_x\longrightarrow\mathcal H_{\mathcal U},
 \qquad x\in\{a,b,c\},
\]
for the Hilbert-space completions of the slot-specific isometric branch embeddings $j_x$ of Lemma~\ref{lem:all-triples}. Retaining the additively compatible central and argument lifts of Section~\ref{sec:all-charge-bigons} on $V_x\otimes N_x$, represented annuli and lifted boundary diffeomorphisms factor across each branch:
\begin{align}
 \Pi_{\mathcal U}(A)i_x
  &=i_x\bigl(\Pi_x(A)\otimes\Pi_{\mathcal K_x}(A)\bigr),
                  \label{eq:branch-annuli}\\
 U_{\mathcal U}(\widetilde\rho)i_x
  &=i_x\bigl(U_x(\widetilde\rho)
                \otimes U_{\mathcal K_x}(\widetilde\rho)\bigr).
                  \label{eq:branch-diffeomorphisms}
\end{align}

Geometric transport uses the total Virasoro generators $L_n^{\mathcal U}=L_n^V+L_n^{\mathrm{sp}}$ on each branch. In particular $L_{-1}^{\mathrm{sp}}$ may carry a spectator ground state to a descendant. Lemma~\ref{lem:Ward-factorization} applies to these descendants as well.

On the standard round trinion $P(r,s,t)$ of \eqref{eq:round-pants}, writing $Y^{\mathcal U}_{P(r,s,t)}=\mathcal P^{\mathcal U}_{r,s,t}$ for the canonical trace-class Henriques--Tener vacuum operator of \cite{HTPants}, we obtain after the canonical permutation of Hilbert tensor factors
\begin{equation}\label{eq:round-branch-factor}
 i_c^*Y^{\mathcal U}_{P(r,s,t)}(i_a\otimes i_b)
       =K^V_{r,s,t}\otimes B_{r,s,t},
\end{equation}
where Lemma~\ref{lem:factor-line} promotes the algebraic factorization \eqref{eq:pure-block} directly to nonzero trace-class operators $K^V_{r,s,t}:\mathcal H_a\widehat\otimes_2\mathcal H_b\to\mathcal H_c$ and $B_{r,s,t}:\mathcal K_a\widehat\otimes_2\mathcal K_b\to\mathcal K_c$ (reproducing \eqref{eq:pure-operator} up to reciprocal nonzero scalars; fixing the intertwiner normalization $\kappa_{abc}=1$ of Theorem~\ref{thm:independent-net-pants} sets $K^V_{r,s,t}=\widehat{\mathcal P}^V_{abc}(r,s,t)$ and $B_{r,s,t}=\mathcal P^C_{abc}(r,s,t)$, though the operator line $\mathbb C K^V_{r,s,t}$ is already determined intrinsically by the net compression prior to any VOA normalization).

\begin{theorem}[The charged operator line of a smooth trinion]
\label{thm:actual-charged-pants-lines}
For every strictly collared ordered smooth trinion $\Sigma$, the ambient vacuum net operator line $\mathscr L_{\mathcal U}(\Sigma)$ admits a nonzero branch compression
\begin{equation}\label{eq:compressed-net-line}
 \mathscr C_{abc}(\Sigma)
   =i_c^*\mathscr L_{\mathcal U}(\Sigma)(i_a\otimes i_b).
\end{equation}
After regrouping affine and spectator Hilbert factors, every nonzero element of $\mathscr C_{abc}(\Sigma)$ is a nonzero pure tensor whose uniquely determined trace-class factor lines
\[
 \mathscr L^V_{abc}(\Sigma)\subset S_1(\mathcal H_a\widehat\otimes_2\mathcal H_b,\mathcal H_c),\qquad
 \mathscr L^{\mathrm{sp}}_{abc}(\Sigma)\subset S_1(\mathcal K_a\widehat\otimes_2\mathcal K_b,\mathcal K_c)
\]
depend only on the labeled parametrized surface $\Sigma$, the selected branch embeddings, and the specified central and argument markings, and are constructible solely from bounded partial matrix elements of the compressed line $\mathscr C_{abc}(\Sigma)$.

Under the circular normal form $F_\Sigma:\Sigma\to P(r,s,t)$ and induced boundary diffeomorphisms $(\rho_0,\rho_1,\rho_2)$ of Proposition~\ref{prop:unique-circular-pants}, the charged $V$-line is given by
\begin{equation}\label{eq:charged-circular-comparison}
 \mathscr L^V_{abc}(\Sigma)
  =\mathbb C\left[
     U_c(\widetilde\rho_0)^*K^V_{r,s,t}
        \bigl(U_a(\widetilde\rho_1)
              \otimes U_b(\widetilde\rho_2)\bigr)\right],
\end{equation}
comparing the intrinsically defined net line \eqref{eq:compressed-net-line} with its circular-uniformization representative.
\end{theorem}

\begin{proof}
The ambient vacuum operator line $\mathscr L_{\mathcal U}(\Sigma)$ is constructed intrinsically in \cite[Theorem 3.6, Proposition 3.11 and Corollary 3.13]{HTPants}, and consists of trace-class operators in the strictly collared regime by \cite[Corollary 4.2]{HTPants}. Applying Proposition~\ref{prop:unique-circular-pants} to obtain $F_\Sigma:\Sigma\to P(r,s,t)$ and $(\rho_0,\rho_1,\rho_2)$, presentation independence of the ambient vacuum line gives
\[
 \mathscr L_{\mathcal U}(\Sigma)=\mathbb C\left[
 U_{\mathcal U}(\widetilde\rho_0)^*Y^{\mathcal U}_{P(r,s,t)}
    \bigl(U_{\mathcal U}(\widetilde\rho_1)
          \otimes U_{\mathcal U}(\widetilde\rho_2)\bigr)\right].
\]
Compressing through $(i_a,i_b,i_c)$ and applying \eqref{eq:branch-diffeomorphisms} together with \eqref{eq:round-branch-factor} shows that $\mathscr C_{abc}(\Sigma)$ is spanned by
\[
 \left[U_c(\widetilde\rho_0)^*K^V_{r,s,t}
       \bigl(U_a(\widetilde\rho_1)\otimes U_b(\widetilde\rho_2)\bigr)\right]
 \otimes
 \left[U_{\mathcal K_c}(\widetilde\rho_0)^*B_{r,s,t}
       \bigl(U_{\mathcal K_a}(\widetilde\rho_1)\otimes U_{\mathcal K_b}(\widetilde\rho_2)\bigr)\right].
\]
Both bracketed operators are nonzero and trace class because $K^V_{r,s,t}$ and $B_{r,s,t}$ are nonzero trace-class operators and each lifted boundary diffeomorphism acts by a nonzero scalar multiple of a unitary. We may use unitary representatives when computing these lines. Lemma~\ref{lem:factor-line} therefore yields the two uniquely determined trace-class factor lines $\mathscr L^V_{abc}(\Sigma)$ and $\mathscr L^{\mathrm{sp}}_{abc}(\Sigma)$, establishes \eqref{eq:charged-circular-comparison}, and guarantees independence from the ambient surface presentation (since any change of presentation scales the ambient generator by a nonzero scalar, leaving both factor lines invariant).
\end{proof}

Because branch compression maps $\mathscr L_{\mathcal U}(\Sigma)$ isomorphically onto $\mathscr C_{abc}(\Sigma)$, pure-tensor factorization induces a canonical isomorphism of one-dimensional complex lines
\begin{equation}\label{eq:anomaly-quotient}
 \mathscr L^V_{abc}(\Sigma)
    \cong\mathscr L_{\mathcal U}(\Sigma)
                \otimes\mathscr L^{\mathrm{sp}}_{abc}(\Sigma)^*.
\end{equation}
Thus the projective scalar of an ambient presentation combines with the inverse spectator scalar, and neither can be collapsed to $1$ without a compatible simultaneous trivialization. Likewise, when simple boundary sectors are summed into reducible boundary Hilbert spaces, the sectorwise fractional-spin deck actions must be retained on each channel prior to summation: integer spin in the ambient vacuum $\mathcal U$ reflects opposite fractional phases on $V_x$ and $N_x$, rather than triviality of either factor's deck action.

\subsubsection{Sewing charged trinions to annular collars}

Let $A_0$ be an annulus sewn to the output circle of $\Sigma$, and let $A_1,A_2$ be annuli sewn to its two input circles along matching boundary parametrizations equipped with compatible central and argument lifts, where each $A_i$ is either a smooth strict annulus or a thin diffeomorphism annulus (or the trivial identity collar when omitted on a leg). Write
\[
 \Sigma'=A_0\circ\Sigma\circ(A_1,A_2)
\]
for the resulting smoothly bordered trinion.

\begin{theorem}[Annular sewing of the charged operator lines]
\label{thm:charged-annular-sewing}
The charged and spectator operator lines satisfy the geometric collar-sewing identity
\begin{equation}\label{eq:annular-sewing-line}
 \mathscr L^V_{abc}(\Sigma')
  =\Pi_c(A_0)\mathscr L^V_{abc}(\Sigma)
         \bigl(\Pi_a(A_1)\otimes\Pi_b(A_2)\bigr),
\end{equation}
together with the analogous identity for $\mathscr L^{\mathrm{sp}}_{abc}(\Sigma')$, in such a way that the tensor product of the two line-sewing isomorphisms recovers the ambient vacuum line-sewing isomorphism on $\mathscr L_{\mathcal U}$. Successive annular attachments and collar subdivisions are coherent both with the annulus representation semigroup and with the anomaly-quotient isomorphism \eqref{eq:anomaly-quotient}.
\end{theorem}

\begin{proof}
In the ambient vacuum theory, \cite[Corollary 3.15]{HTPants} yields the operator-line sewing identity
\[
 \mathscr L_{\mathcal U}(\Sigma')
  =\Pi_{\mathcal U}(A_0)\mathscr L_{\mathcal U}(\Sigma)
                    \bigl(\Pi_{\mathcal U}(A_1)\otimes\Pi_{\mathcal U}(A_2)\bigr),
\]
with exact operator composition under compatible presentations and nonzero scalar transition maps between different presentations. By \eqref{eq:branch-annuli} and its adjoint, each branch projection $i_x i_x^*$ reduces every represented annular operator $\Pi_{\mathcal U}(A_k)$, so compressing the ambient sewing identity onto $(i_a,i_b,i_c)$ gives
\[
 \mathscr C_{abc}(\Sigma')
  =\left[\Pi_c(A_0)\mathscr L^V_{abc}(\Sigma)
                    \bigl(\Pi_a(A_1)\otimes\Pi_b(A_2)\bigr)\right]
   \otimes
   \left[\Pi_{\mathcal K_c}(A_0)\mathscr L^{\mathrm{sp}}_{abc}(\Sigma)
                    \bigl(\Pi_{\mathcal K_a}(A_1)\otimes\Pi_{\mathcal K_b}(A_2)\bigr)\right].
\]
By Lemma~\ref{lem:annulus-injective}, the incoming annulus operators have dense range—so their completed Hilbert tensor product has dense range—and the outgoing annulus operator is injective; hence both bracketed factors remain nonzero operator lines. Uniqueness of factor lines in Lemma~\ref{lem:factor-line} identifies these two brackets with $\mathscr L^V_{abc}(\Sigma')$ and $\mathscr L^{\mathrm{sp}}_{abc}(\Sigma')$, proving \eqref{eq:annular-sewing-line}.

Under successive collar attachments or subdivisions, ordinary composition of bounded operators together with the semigroup law for $\Pi_x$ and $\Pi_{\mathcal K_x}$ produces coherent line isomorphisms whose tensor product equals the ambient vacuum sewing map at every stage, preserving all central scalars and deck lifts in accordance with \eqref{eq:anomaly-quotient}.
\end{proof}

For an individual charged trinion, auxiliary-net compression thus implements arbitrary smooth boundary parametrizations and positive-width smooth collars directly at the operator-line level, without requiring familywise continuity of circle-domain uniformizers or holomorphic extension of boundary diffeomorphisms across filling discs.

\subsubsection{Intermediate branch projections and changes of decomposition}

Consider two charged trinions $\Sigma_1,\Sigma_2$ sewn along an internal boundary with intermediate simple label $d$. If both vertices use the same branch embedding $i_d:\mathcal H_d\widehat\otimes_2\mathcal K_d\to\mathcal H_{\mathcal U}$, put $P_d=i_di_d^*$. For chosen ambient representatives $Y^{\mathcal U}_{\Sigma_i}\in\mathscr L_{\mathcal U}(\Sigma_i)$, composition inserts $P_d$ on the internal ambient leg. Up to the canonical permutation of tensor factors,
\begin{equation}\label{eq:retained-branch-projection}
 \begin{split}
 &\bigl(i_c^*Y^{\mathcal U}_{\Sigma_1}(i_a\otimes i_d)\bigr)
        \bigl(1\otimes i_d^*Y^{\mathcal U}_{\Sigma_2}(i_b\otimes i_e)\bigr)\\
 &\qquad=i_c^*Y^{\mathcal U}_{\Sigma_1}
          \bigl(i_a\otimes P_dY^{\mathcal U}_{\Sigma_2}(i_b\otimes i_e)\bigr).
 \end{split}
\end{equation}
If the two vertices use different slot embeddings $i_{d,1}$ and $i_{d,2}$, the same calculation inserts $i_{d,1}i_{d,2}^*$, a partial isometry between their images. The affine factors compose in channel $d$. In either case the ambient formula retains the chosen intermediate branch, so the unprojected ambient sewing identity alone gives no comparison between different charged decompositions.

Comparing different pants decompositions instead requires matching these channel-projected net compositions against the intrinsic genus-zero $V$-conformal blocks and their fusion-matrix transport, using the trace-class charged net lines of Theorem~\ref{thm:actual-charged-pants-lines} and their annular sewing covariance from Theorem~\ref{thm:charged-annular-sewing}. In particular, whenever several simple fusion channels are summed to form a noncommutative boundary algebra multiplication, their channel operators cannot be scaled by independent arbitrary choices inside each simple line $\mathscr L^V_{abc}(\Sigma)$, but must be trivialized simultaneously within a single coherent conformal-block and anomaly system (or equivalently paired against the dual factor lines). This common block normalization is constructed in Section~\ref{sec:reflected-analytic-core}, enabling Theorem~\ref{thm:all-decompositions} to establish decomposition independence across all positive-collar pants decompositions of a marked genus-zero surface.

\section{Conformal blocks and genus-zero geometric sewing}
\label{sec:smooth-surfaces}

For a specified conformal block on a smoothly parametrized genus-zero surface with one output and strictly collared ports, Theorem~\ref{thm:main-geometry} identifies two operators in the chosen anomaly frame. One comes from reflection on an analytic core. The other comes from sewing calibrated net trinions along a marked pants decomposition with the factorization coefficients of the block.

Section~\ref{sec:reflected-analytic-core} gives the analytic Hilbert realization and identifies the annulus and trinion operators by their finite-energy coefficients. Section~\ref{sec:genus-zero-sewing} extends the realization to smooth boundary parametrizations. Annular sewing compares any two analytic cores through a larger core and gives the same operator on the original surface.

\subsection{Hilbert realization of analytic conformal blocks}
\label{sec:reflected-analytic-core}

Throughout the general reflected-block construction below, $V$ denotes a unitary $C_2$-cofinite VOA whose external port labels are positive-energy ordinary unitary $V$-modules equipped with fixed invariant contragredient pairings and positive-definite Hilbert inner products. In our primary application $V=L_{\mathfrak{sl}_2}(10,0)$, where every simple unitary module---and hence every finite direct sum thereof---has finite heat trace $\operatorname{Tr}(e^{-u L_0})<\infty$ for all $u>0$.

\subsubsection{Reflection with every external port sewn}

Let $X$ be a compact pointed Riemann surface carrying one outgoing module label $W_0$ and $n$ incoming module labels $W_1,\ldots,W_n$, with algebraic contragredient $W_0'$ at the outgoing point. Denote by $\mathcal H_j$ ($0\le j\le n$) the Hilbert completion of $W_j$, and take the Hilbert inner product $\langle\,\cdot\,,\,\cdot\,\rangle$ to be linear in its second argument. A conformal block on $X$ is a linear functional
\[
 \beta:W_1\otimes\cdots\otimes W_n\otimes W_0'\longrightarrow\mathbb C
\]
satisfying the VOA Ward identities. Choose local holomorphic coordinates $z_j$ centered at the marked points of $X$; shrinking the coordinate radii $R_j>0$ slightly if necessary, we may assume that the closed coordinate discs $\{|z_j|\le R_j\}$ lie strictly inside their coordinate charts and are pairwise disjoint. Fix collar radii $0<r_j<R_j$ for $0\le j\le n$, so that the circles $|z_j|=r_j$ bound a strictly collared analytic surface inside $X$. Throughout, all argument and central-charge determinations belong to the given geometric conformal block $\beta$ as a whole rather than to separately chosen phases on individual simple-channel summands.

For each $0\le j\le n$, choose a homogeneous orthonormal basis $\{e_{j,\alpha}\}$ of $W_j$ consisting of $L_0$-eigenvectors of conformal energies $E_{j,\alpha}$, and write $\{e_{0,\alpha}'\}$ for the dual basis of $W_0'$ corresponding to $\{e_{0,\alpha}\}$ under the fixed invariant contragredient pairing (equivalently, under the Riesz representation on $\mathcal H_0$). Given $\mathbf r=(r_0,r_1,\ldots,r_n)$, prescribe the finite-energy matrix coefficients of an operator $K_{\beta,\mathbf r}$ by
\begin{equation}\label{eq:general-block-coefficients}
 \left\langle e_{0,\alpha_0},
 K_{\beta,\mathbf r}(e_{1,\alpha_1}\otimes\cdots\otimes e_{n,\alpha_n})
 \right\rangle
 =\left(\prod_{j=0}^n r_j^{E_{j,\alpha_j}}\right)
 \beta(e_{1,\alpha_1}\otimes\cdots\otimes
       e_{n,\alpha_n}\otimes e_{0,\alpha_0}').
\end{equation}
Because the inner product on $\mathcal H_0$ is linear in its second slot, the left-hand side of \eqref{eq:general-block-coefficients} is multilinear in the input vectors and coincides with the contragredient pairing against $e_{0,\alpha_0}'$.

\begin{theorem}[Reflected-block Hilbert realization]
\label{thm:reflected-block-HS}
The matrix coefficients \eqref{eq:general-block-coefficients} define a unique Hilbert--Schmidt operator
\[
 K_{\beta,\mathbf r}:\widehat\bigotimes_{j=1}^n \mathcal H_j\longrightarrow \mathcal H_0,
\]
whose squared Hilbert--Schmidt norm is given by the convergent series
\begin{equation}\label{eq:general-HS-sum}
 \sum_{\alpha_0,\ldots,\alpha_n}
 \left(\prod_{j=0}^n r_j^{2E_{j,\alpha_j}}\right)
 \left|\beta(e_{1,\alpha_1}\otimes\cdots\otimes
 e_{n,\alpha_n}\otimes e_{0,\alpha_0}')\right|^2<\infty.
\end{equation}
For the given block, local coordinates, collar radii, and lifts, the realization is independent of the homogeneous orthonormal bases and of any pants decomposition.
\end{theorem}

\begin{proof}
Form the complex-conjugate Riemann surface $X^*$ equipped with the conjugate local coordinates, contragredient module labels, and the conjugate conformal block $\beta^*$ in the sense of \cite[Definition~4.11 and~(4.5)]{GuiPositive}. On the disjoint union $X\sqcup X^*$, sew each marked point of $X$ to its reflected partner on $X^*$ with plumbing parameter $q_j=r_j^2$, so that $\mathbf q=(q_0,\ldots,q_n)$ lies strictly inside the open sewing polydisc $\{|q_j|<R_j^2\}$. To satisfy the marked-component hypothesis of \cite[Theorem~4.9 and Remark~4.10]{GZII}, insert an additional unsewn vacuum point in the complement of the closed discs $\{|z_j|\le R_j\}$ on each connected component of $X$, and insert its conjugate point on $X^*$. Evaluate the auxiliary ports on the vacuum. Propagation preserves the coefficients of both $\beta$ and $\beta^*$ and leaves each component of the normalization marked.

By \cite[Theorem~4.9]{GZII}, the resulting reflected sewing series converges absolutely. Because each module $W_j$ is ordinary with finite-dimensional homogeneous subspaces, $L_0$ acts semisimply with real eigenvalues and neither logarithmic nor nilpotent energy terms arise. At each multi-degree $(E_{0,\alpha_0},\ldots,E_{n,\alpha_n})$, contracting $\beta$ against $\beta^*$ sums the nonnegative squared moduli of the coefficients of $\beta$, yielding precisely the series \eqref{eq:general-HS-sum}. Square-summability of the matrix elements relative to the orthonormal bases of $\widehat\bigotimes_{j=1}^n\mathcal H_j$ and $\mathcal H_0$ defines a Hilbert--Schmidt operator $K_{\beta,\mathbf r}$, which is uniquely determined by density of finite-energy algebraic tensors.
\end{proof}

Write $H_j$ for the self-adjoint closure of $L_0$ on $\mathcal H_j$ ($0\le j\le n$). Whenever the output module has finite heat trace, the collar reserve on the outgoing port upgrades $K_{\beta,\mathbf r}$ from the Hilbert--Schmidt class $S_2$ to the trace-class ideal $S_1\bigl(\widehat\bigotimes_{j=1}^n\mathcal H_j,\mathcal H_0\bigr)$.

\begin{corollary}[Trace class, energy smoothing, and analytic families]
\label{cor:reflected-block-trace}
Assume that $\operatorname{Tr}(e^{-uH_0})<\infty$ for every $u>0$. Then $K_{\beta,\mathbf r}$ is trace class, and for any intermediate radius $r_0<\widetilde r_0<R_0$ with $r_1,\ldots,r_n$ held fixed,
\begin{equation}\label{eq:general-trace-bound}
 \|K_{\beta,\mathbf r}\|_1
 \le
 \left[\operatorname{Tr}
  \left((r_0/\widetilde r_0)^{2H_0}\right)\right]^{1/2}
 \|K_{\beta,(\widetilde r_0,r_1,\ldots,r_n)}\|_2.
\end{equation}
Moreover, the form $(1+H_0)^{s_0}K_{\beta,\mathbf r}\bigl(\bigotimes_{j=1}^n(1+H_j)^{s_j}\bigr)$ on finite-energy vectors extends to a trace-class operator for any fixed nonnegative exponents $s_j$. Finally, for any holomorphic finite-dimensional family of conformal blocks and local coordinates sharing a common strict collar reserve, $K_{\beta,\mathbf r}$ and all of its fixed energy-weighted counterparts vary locally holomorphically in $S_1$.
\end{corollary}

\begin{proof}
Comparing matrix coefficients \eqref{eq:general-block-coefficients} at radii $r_0$ and $\widetilde r_0$ yields the operator factorization
\[
 K_{\beta,\mathbf r}
 =(r_0/\widetilde r_0)^{H_0}
   K_{\beta,(\widetilde r_0,r_1,\ldots,r_n)}.
\]
Since $0<r_0/\widetilde r_0<1$, the heat factor $(r_0/\widetilde r_0)^{H_0}$ is Hilbert--Schmidt by the trace hypothesis, while $K_{\beta,(\widetilde r_0,r_1,\ldots,r_n)}$ is Hilbert--Schmidt by Theorem~\ref{thm:reflected-block-HS}; the Schatten-ideal estimate $\|AB\|_1\le\|A\|_2\|B\|_2$ therefore gives \eqref{eq:general-trace-bound}. Enlarging each radius $r_j$ slightly within $(r_j,R_j)$ absorbs any fixed polynomial weight $(1+H_j)^{s_j}$, since $\sup_{E\ge 0}(1+E)^{s_j}\rho^E<\infty$ whenever $0<\rho<1$.

For a holomorphic family parameterized by a complex manifold $M$, apply the analytic sewing theorem to the family of blocks and its conjugate family over $M\times M^*$. Restricting to the conjugate diagonal produces locally uniform nonnegative majorants for the squared coefficients \eqref{eq:general-HS-sum}, so the finite-rank energy truncations of $K_{\beta,\mathbf r}$ converge locally uniformly in $S_2$. Since each finite-rank truncation has holomorphic matrix entries, the limit is locally holomorphic in $S_2$, and factoring out $(r_0/\widetilde r_0)^{H_0}$ upgrades this regularity to $S_1$. Repeating the factorization at slightly larger intermediate radii yields local $S_1$-holomorphy for the energy-weighted operators as well.
\end{proof}

Now let $C$ be a compact Riemann surface whose boundary circles are strictly separated and equipped with real-analytic parametrizations. Capping each boundary circle by the closed unit disc produces a compact pointed surface on which each boundary parametrization extends holomorphically across $|z_j|=1$ to a coordinate disc of radius $R_j>1$; shrinking the $R_j>1$ slightly ensures that these enlarged coordinate discs are pairwise disjoint. Theorem~\ref{thm:reflected-block-HS} consequently applies at unit radii $r_0=\cdots=r_n=1$ to every conformal block $\beta$ on the capped surface of $C$. When the output module has finite heat traces, Corollary~\ref{cor:reflected-block-trace} makes the resulting operator trace class. We denote the resulting direct Hilbert realization by $\mathcal E_C(\beta)$. The assignment $\beta\mapsto\mathcal E_C(\beta)$ is linear and faithful---its finite-energy matrix elements recover every coefficient of $\beta$---and endows all simple channels of the finite-dimensional block space with a single geometric normalization.

\subsubsection{The analytic annulus in the integration normalization}

To compare this direct block realization with conformal-net propagation on annuli, we specialize to the affine model $V=L_{\mathfrak{sl}_2}(10,0)$ and finite direct sums of its unitary simple modules (noting that Corollary~\ref{cor:all-positive-levels} provides the same ambient input at every positive integral $\mathrm{SU}(2)$ level). Fix the full central and argument extension of the semigroup of positive-collar annuli at central charge $c_V$. On each simple unitary affine module $V_a$ with Hilbert completion $\mathcal H_a$, let $\Pi_a$ denote the representation of the lifted annulus semigroup obtained by integrating the Virasoro action on $\mathcal H_a$, normalized so that a standard round annulus of modulus $q\in(0,1)$ acts by $q^{L_0}$. This annular representation is defined directly from the Virasoro algebra without reference to charged conformal blocks; by \cite{HTAnn}, the identified VOA and conformal-net Virasoro modes generate the same integrated operators, and on an isotypic summand $M_a\otimes\mathcal H_a$ with finite-dimensional multiplicity space $M_a$ the action is $\operatorname{id}_{M_a}\otimes\Pi_a$.

\begin{lemma}[The integrated annulus as an analytic two-point block]
\label{lem:analytic-annulus-comparison}
\label{lem:annulus-block-membership}
Let $A$ be a strictly collared, real-analytically parametrized annulus, and cap its two boundary components with analytic coordinate discs, interpreting the outgoing cap contragrediently. For every lift $\widetilde A$ of $A$ in the central-charge-$c_V$ annulus extension, the finite-energy matrix coefficient
\[
 (u,w)\longmapsto\langle w,\Pi_a(\widetilde A)u\rangle,
 \qquad u\in V_a,\ w\in V_a,
\]
is linear in $u$ and antilinear in $w$. As a functional on $V_a\otimes V_a'$ it defines an affine two-point conformal block on the resulting pointed sphere with labels $(V_a,V_a')$ and the prescribed cap coordinates, normalized by the scalar inherent in the lift $\widetilde A$.
\end{lemma}

\begin{proof}
Invoke the ten-factor ambient vacuum net $\mathcal A_{\mathcal U}$ from Section~\ref{sec:ambient-coset-trinions} together with a complete branch embedding
\[
 j_a:V_a\otimes N_a\longrightarrow\mathcal U,
\]
whose isometric extension to Hilbert completions we denote by the same symbol. We first verify that the ambient matrix coefficients of $\Pi_{\mathcal U}(\widetilde A)$ define a vacuum $\mathcal U$-conformal block with respect to arbitrary analytic cap coordinates, including a nonstandard outgoing cap; the same cap-shrinking argument will apply verbatim to three-port trinions in Lemma~\ref{lem:analytic-pants-membership}. Uniformize the capped sphere so that its marked points lie at $0$ and $\infty$ (or at $1,0,\infty$ in the three-port case), and choose disjoint round reference discs centered at these points using the reciprocal chart $1/z$ at $\infty$. Precomposing each given analytic cap with a sufficiently small positive dilation $r_j\in(0,1)$ places its closed image strictly inside the corresponding round reference disc. By the vacuum sewing law \cite[Corollary~3.15]{HTPants} in the fixed anomaly frame, the surface equipped with these shrunken caps decomposes into the round reference surface sewn to a unary disc operation at each port (using the reflected disc operation at the outgoing port).

For these shrunken embeddings, the vacuum point-insertion formula \cite[Corollary~A.1]{HTPants} and coordinate-germ covariance \cite[Lemmas~6.4, 6.10, and~6.12]{HTVOA}, combined with outgoing reflection \cite[Proposition~6.19]{HTVOA} and the identification of the reconstructed net VOA with $\mathcal U$ \cite[Theorem~8.9(ii)]{HTVOA}, show that the ambient matrix elements satisfy the $\mathcal U$-vacuum Ward identities in the shrunken coordinates. By annular composition, the dilation at port $j$ acts on finite-energy vectors by $r_j^{L_0}$ up to the nonzero scalar fixed by the lifts. This dilation is invertible on the algebraic module. Coordinate covariance of VOA conformal blocks therefore transports the vacuum Ward identities back to the original analytic cap coordinates.

Next, because the branch $j_a(V_a\otimes N_a)$ reduces all total Virasoro modes $L_n^{\mathcal U}=L_n^V+L_n^{N_a}$ and hence their integrated annular operators, additively compatible central and argument lifts satisfy
\[
 j_a^*\Pi_{\mathcal U}(\widetilde A)j_a
       =\Pi_a(\widetilde A)\otimes\Pi_{N_a}(\widetilde A).
\]
Under circular uniformization, the spectator operator $\Pi_{N_a}(\widetilde A)$ factors as a nonzero scalar times $U_1 q^{L_0} U_2$ with $U_1,U_2$ unitary and $0<q<1$, and is therefore nonzero. By density of algebraic vectors, there exist $\alpha,\gamma\in N_a$ such that
\[
 d_A:=\langle\gamma,\Pi_{N_a}(\widetilde A)\alpha\rangle\ne 0,
\]
and hence for all $u,w\in V_a$,
\[
 \left\langle j_a(w\otimes\gamma),
       \Pi_{\mathcal U}(\widetilde A)j_a(u\otimes\alpha)
       \right\rangle
       =d_A\langle w,\Pi_a(\widetilde A)u\rangle.
\]

Restrict the ambient current Ward identities to this slice and divide by $d_A$. Every diagonal affine current is primary of weight $1$ for both stress tensors and has the same coordinate Jacobian in the two theories. Its modes act on the affine factor of each branch. At the outgoing port, the transpose of $j_a^*$ embeds $V_a'\otimes N_a'$ into $\mathcal U'$. With the spectator covector fixed, the current modes act on $V_a'$ by the dual action. Identifying $\mathcal U'$ with $\mathcal U$ by PCT may send this dual branch to a conjugate copy.

A global meromorphic current has finite principal part in each cap coordinate, and its nonnegative modes truncate on a fixed algebraic vector. Changes of coordinate generated by nonnegative Virasoro modes factor across $V_a\otimes N_a$. Thus $(u,w')\mapsto\langle w,\Pi_a(\widetilde A)u\rangle$ is an element of the dual of the current coinvariants, the affine two-point block line, with the normalization prescribed by $\widetilde A$.
\end{proof}

\paragraph{Normalization and exact sewing.}
Adopting the two-point functional of Lemma~\ref{lem:analytic-annulus-comparison} as our normalized annular conformal block immediately identifies its direct Hilbert realization $\mathcal E_A$ with the bounded operator $\Pi_a(\widetilde A)$, since the two share all finite-energy matrix coefficients. Applying the analytic sewing theorem directly to two such normalized blocks on composable lifted annuli $\widetilde A$ and $\widetilde B$, we find that the Hilbert contraction of their block coefficients equals the finite-energy matrix element of
\[
 \Pi_a(\widetilde B)\Pi_a(\widetilde A)
          =\Pi_a(\widetilde B\widetilde A),
\]
and equality of finite-energy matrix coefficients identifies the completed operators.

The scalar action of the chosen central lift is the same in every sector. Multiplying $\widetilde A$ by $\lambda\in\mathbb C^\times$ multiplies each $\Pi_a(\widetilde A)$ by $\lambda$. An argument deck transformation, on the other hand, acts on $V_a$ by $e^{2\pi i h_a}$. On the ambient branch the spectator contributes the inverse phase $e^{2\pi i\Delta_a}$, since $h_a+\Delta_a=a\in\mathbb Z$. The specified annular lift thus records affine deck data lost in the ambient operator line. For a thin diffeomorphism annulus, a unitary lift acts by the Virasoro unitary and a further central factor rescales it.

\subsubsection{Normalizing the net trinion by its analytic block}

Let $P$ be a strictly collared, real-analytically parametrized pair of pants (trinion) with two incoming boundaries and one outgoing boundary. Capping its three boundary circles by unit discs fixes analytic coordinate germs on the resulting three-pointed sphere, with the outgoing label again interpreted contragrediently, while all central and argument lifts follow the annular convention established above. For each admissible simple charge triple $(a,b;c)$, write $\mathcal B_V(P;a,b;c)$ for the one-dimensional space of analytic VOA conformal blocks on the capped trinion and $\mathscr L^V_{abc}(P)$ for the one-dimensional conformal-net operator line extracted by ambient compression in Section~\ref{sec:circular-trinion-lines}.

\begin{lemma}[Normalization by a nonzero matrix coefficient]
\label{lem:analytic-pants-membership}
Restricting operators in $\mathscr L^V_{abc}(P)$ to finite-energy vectors induces an isomorphism of one-dimensional complex lines
\begin{equation}\label{eq:pants-coefficient-isomorphism}
 \mathscr L^V_{abc}(P)\longrightarrow\mathcal B_V(P;a,b;c),
 \qquad P_*\longmapsto\varphi_{P_*},
\end{equation}
where $\varphi_{P_*}(u,v,w'):=\langle w,P_*(u\otimes v)\rangle$ via the fixed contragredient/Riesz identification on $V_c$.

Consequently, given any $\beta\in\mathcal B_V(P;a,b;c)$, any nonzero generator $P_*\in\mathscr L^V_{abc}(P)$, and any algebraic probe vectors $e_a\in V_a$, $e_b\in V_b$, $e_c\in V_c$ satisfying
\[
 d_*:=\langle e_c,P_*(e_a\otimes e_b)\rangle\ne 0,
\]
the calibrated trace-class net operator
\begin{equation}\label{eq:pants-inverse-calibration}
 \mathcal P^{\mathrm{net}}_P(\beta)
   :=\frac{\beta(e_a,e_b,e_c')}{d_*}\,P_*
\end{equation}
is independent of both the generator $P_*$ and the probe triple $(e_a,e_b,e_c)$, and coincides with the direct reflected-block realization:
\begin{equation}\label{eq:calibrated-pants-equality}
 \mathcal P^{\mathrm{net}}_P(\beta)=\mathcal E_P(\beta).
\end{equation}
\end{lemma}

\begin{proof}
Select a nonzero representative $P_*^{\mathcal U}$ of the ambient vacuum trinion operator line and the complete branch embeddings $j_a,j_b,j_c$ of Lemma~\ref{lem:all-triples}. By Theorem~\ref{thm:actual-charged-pants-lines}, compressing $P_*^{\mathcal U}$ and permuting the affine and spectator Hilbert tensor factors produces a nonzero pure tensor
\[
 j_c^*P_*^{\mathcal U}(j_a\otimes j_b)=P_*\otimes Q_*,
\]
in which both $P_*$ and $Q_*$ are nonzero trace-class operators. Applying the cap-shrinking argument from the proof of Lemma~\ref{lem:analytic-annulus-comparison} across the three ports identifies the finite-energy matrix coefficients of $P_*^{\mathcal U}$ with a vacuum $\mathcal U$-conformal block on the capped sphere in the given analytic cap coordinates, with the outgoing cap acting contragrediently.

Since $Q_*\neq 0$ and finite-energy vectors are dense, there exist algebraic spectator vectors $\alpha\in N_a$, $\delta\in N_b$, and $\gamma\in N_c$ such that
\[
 d_{\mathrm{sp}}:=\langle\gamma,Q_*(\alpha\otimes\delta)\rangle\ne 0,
\]
along which the ambient matrix element restricts to $d_{\mathrm{sp}}\langle w,P_*(u\otimes v)\rangle$ for all $u\in V_a$, $v\in V_b$, $w\in V_c$. Because every diagonal affine current is weight-one primary for both $\mathcal U$ and $V$ and acts purely on the affine branch factors, dividing the ambient current Ward identities by $d_{\mathrm{sp}}$ shows that $\varphi_{P_*}$ satisfies the three-point affine current-coinvariant conditions in the prescribed analytic cap coordinates. As in Lemma~\ref{lem:analytic-annulus-comparison}, the outgoing branch embeds into $\mathcal U'$ via the transpose of $j_c^*$ (which under ambient PCT identification may correspond to a conjugate ambient branch), and analyticity of the cap coordinates ensures that all Ward-identity tests remain finite sums on algebraic vectors.

Thus $\varphi_{P_*}\in\mathcal B_V(P;a,b;c)$. Since $P_*\neq 0$ is bounded and finite-energy simple tensors are dense, $\varphi_{P_*}\neq 0$. Because the affine trinion block space has dimension $N_{ab}^c=1$ at every admissible triple, $P_*\mapsto\varphi_{P_*}$ is an isomorphism of one-dimensional lines. Any $\beta\in\mathcal B_V(P;a,b;c)$ is therefore a unique scalar multiple of $\varphi_{P_*}$, determined by evaluating at any probe with $d_*\neq 0$; this establishes \eqref{eq:pants-inverse-calibration} and its independence of $P_*$ and $(e_a,e_b,e_c)$ prior to any comparison with $\mathcal E_P(\beta)$. Finally, $\mathcal P^{\mathrm{net}}_P(\beta)$ and $\mathcal E_P(\beta)$ are both bounded (indeed trace-class) operators sharing identical matrix elements on all finite-energy vectors, yielding \eqref{eq:calibrated-pants-equality} by density.
\end{proof}

Extending this construction to ports labeled by finite direct sums of simple unitary modules is immediate: tensoring each simple-channel operator $\mathcal P^{\mathrm{net}}_P$ with the prescribed finite-dimensional multiplicity map and summing over the finitely many admissible charge triples produces a trace-class operator that matches $\mathcal E_P$ channel by channel, and hence realizes the entire multi-channel trivalent block. In particular, this applies directly to every multiplication corner of the $E_6$ linking algebra, such as $\mathcal H_{10}\widehat\otimes\mathcal H_{01}\to\mathcal H_{00}$.

Lemma~\ref{lem:analytic-pants-membership} compares the ground-state normalization of Theorem~\ref{thm:independent-net-pants} with the chosen unitary Racah fusion-basis block $\varphi^{\mathrm{fixed}}_{abc}$. In the round chart,
\[
 \kappa_{abc}
   =\varphi^{\mathrm{fixed}}_{abc}(u_a,u_b^{[p]},u_c)\ne 0,
 \qquad
 \mathcal P^{\mathrm{net}}_P(\varphi^{\mathrm{fixed}}_{abc,P})
   =\kappa_{abc}\,\widehat{\mathcal P}^{V}_{abc}(P),
\]
where $\varphi^{\mathrm{fixed}}_{abc,P}$ incorporates the input and output coordinate-scale factors of $P$. Because the inverse calibration \eqref{eq:pants-inverse-calibration} propagates this single geometric block convention consistently across every analytic trinion $P$, the corresponding channel coefficients have a common normalization. One may pair the original linking-algebra structure constants with the fixed-basis operators $\mathcal P^{\mathrm{net}}_P(\varphi^{\mathrm{fixed}}_{abc,P})$ or absorb the conversion constants $\kappa_{abc}$ into the coefficients of the ground-normalized slices $\widehat{\mathcal P}^V_{abc}(P)$.

\subsubsection{Sewing as an equality of completed operators}

Retaining $V=L_{\mathfrak{sl}_2}(10,0)$ and finite direct sums of its simple unitary modules as port labels, consider composable real-analytically parametrized, positive-collar genus-zero surfaces $C_1$ and $C_2$, each having a single outgoing boundary, with matched module labels at the sewn port so that the sewn surface remains in the one-output genus-zero class. Choose compatible analytic plumbing coordinates, strict sewing radii, and central/argument lifts, and denote the resulting convergent VOA block sewing operation by $\operatorname{Sew}(\beta_1,\beta_2)$ (summed over all simple intermediate labels and multiplicities). A change of central frame rescales all channels by the same central transition. Argument deck transformations retain their sector-dependent actions. In particular, when a family $\mathbf B=(B_0,B_1,\ldots,B_n)$ of strictly collared analytic annuli is sewn to the outgoing and incoming ports of an analytic surface $C$ to form $C'$, we write $\operatorname{Sew}_{\mathbf B}\beta$ for the resulting block on $C'$ obtained by sewing $\beta$ against the normalized annular two-point blocks of Lemma~\ref{lem:analytic-annulus-comparison}.

\begin{theorem}[Analytic block sewing on Hilbert spaces]
\label{thm:analytic-block-sewing}
For every positive-collar analytic genus-zero sewing with one external outgoing boundary, the direct Hilbert realization $\mathcal E$ of the sewn VOA conformal block coincides with the Hilbert-space contraction of the realizations of the component blocks. In particular, attaching analytic annuli $\mathbf B=(B_0,B_1,\ldots,B_n)$ to the external ports of $C$ yields
\begin{equation}\label{eq:analytic-annular-sewing}
 \mathcal E_{C'}(\operatorname{Sew}_{\mathbf B}\beta)
 =\Pi_{0}(\widetilde B_0)\,\mathcal E_C(\beta)
     \left(\widehat\bigotimes_{j=1}^n
                 \Pi_j(\widetilde B_j)\right),
\end{equation}
where $\Pi_j$ denotes the integrated annular representation on the $j$-th port module, ordered according to port orientation. More generally, across any finite analytic pants decomposition of $C$ under strict collar hypotheses, absorbing each internal seam propagator into its outgoing trinion vertex yields a diagonal sum over intermediate descendant states that converges absolutely in trace norm to $\mathcal E_C(\beta)$, retaining all intermediate charge and multiplicity sums and giving the identical completed operator for every analytic decomposition of the same block $\beta$.
\end{theorem}

\begin{proof}
By Corollary~\ref{cor:reflected-block-trace}, the Hilbert realization of every positive-collar analytic component is trace class. The Hilbert-space contractions across internal seams and the absolute trace-norm convergence of their diagonal state sums are controlled by Lemma~\ref{lem:absolute-sewing} and Theorem~\ref{ctx-graph-sewing} of Section~\ref{sec:graph-sewing}, with each bounded propagator included in the outgoing vertex of its seam. Inserting auxiliary unsewn vacuum spectators outside the plumbing discs on normalized components whenever required by the marked-component condition, we find that on all finite-energy external test vectors the Hilbert contraction reproduces term by term the absolutely convergent analytic VOA sewing series of \cite[Theorem~4.9]{GZII}.

By the VOA sewing-factorization and transitivity theorems \cite[Theorems~3.13--3.15 and Section~3.4.2]{GZIII}, this sewn series evaluates the prescribed conformal block on the glued analytic surface, whose direct realization $\mathcal E$ was constructed intrinsically prior to any decomposition. Agreement on the dense subspace of finite-energy vectors therefore identifies the completed bounded operators. Specializing the outer components to analytic annuli and invoking Lemma~\ref{lem:analytic-annulus-comparison} yields \eqref{eq:analytic-annular-sewing}. Iterating along any finite analytic pants decomposition and summing over all simple intermediate channels recovers $\mathcal E_C(\beta)$; under any change of factorization basis, the VOA factorization isomorphism transports the full coefficient vector of $\beta$, so that associators, braidings, twists, and central factors are inherited coherently from the single global conformal block $\beta$.
\end{proof}

In genus zero the conformal-block fibers and their coordinate and sewing maps also admit the modular-functor description of \cite[Theorem~4.2]{HuangGenusZero}. Here the Virasoro representation $\Pi$ fixes the annular operator for each specified lift. This common normalization permits the trinion channels of a given boundary multiplication to be added with their prescribed relative coefficients.

\subsection{Analytic cores and geometric sewing in genus zero}
\label{sec:genus-zero-sewing}

Throughout this subsection we retain $V=L_{\mathfrak{sl}_2}(10,0)$ and label external ports by finite direct sums of its simple unitary modules. When the boundary algebra is noncommutative, a surface operation carries an explicit conformal-block decoration. To realize such decorated operations on a genus-zero Riemann surface $\Sigma$ whose boundary circles are only smoothly parametrized, we exhaust $\Sigma$ from the interior by rigged real-analytic cores, transport the VOA conformal-block fibers across the intervening analytic annuli, and pass to the directed colimit. All scalar identities are tracked within the corresponding central-charge and argument anomaly fibers, becoming ordinary operator equalities once compatible lifts are selected.

\subsubsection{Analytic collars inside a smooth surface}

Let $\Sigma$ be a compact connected genus-zero Riemann surface with pairwise disjoint smooth boundary circles---one outgoing and $n$ incoming---equipped with smooth orientation-compatible boundary parametrizations. A \emph{rigged analytic core} $C\subset\Sigma$ is the closure of the complement of $n+1$ pairwise disjoint open annular collars of strictly positive modulus, one adjacent to each boundary component of $\Sigma$, together with real-analytic boundary parametrizations of $\partial C$ that extend holomorphically to two-sided annular neighborhoods in $\Sigma$. Write $A_0(C)$ for the exterior annulus running from the outgoing circle of $C$ to the outgoing circle of $\Sigma$, and $A_j(C)$ ($1\le j\le n$) for the exterior annulus running from the $j$-th incoming circle of $\Sigma$ to the $j$-th incoming circle of $C$.

Given two rigged analytic cores $C$ and $C'$, we write $C\prec C'$ if $C$ lies in the interior of $C'$ and the corresponding pairs of boundary circles bound $n+1$ disjoint annuli of positive width. Together with identity morphisms, these strict refinements form a category in which the boundary riggings are part of the object data. Two riggings of the same underlying core can be compared in a common strict refinement. The boundary curves of $C$ may be chosen inside any prescribed neighborhood of $\partial\Sigma$.

\begin{lemma}[Analytic collar refinement]
\label{lem:analytic-core-refinement}
Let $\Sigma$ be a smoothly parametrized compact connected genus-zero surface as above.
\begin{enumerate}
\item The surface $\Sigma$ admits a rigged analytic core.
\item Every finite collection of rigged analytic cores admits a common strict refinement: there exists a rigged analytic core $C_*$ such that $C\prec C_*$ for every core $C$ in the collection, and for each such $C$ the closure $\overline{C_*\setminus C}$ is a disjoint union of $n+1$ real-analytically parametrized positive-width annuli.
\item Every finite smooth pants decomposition of $\Sigma$ can be deformed into a collection of rigged analytic trinion cores separated by real-analytically parametrized annuli of positive width, while keeping any preassigned sufficiently thin exterior collars with analytically rigged inner boundaries.
\end{enumerate}
\end{lemma}

\begin{proof}
Choose pairwise disjoint smooth annular neighborhoods of the $n+1$ boundary components of $\Sigma$. Each neighborhood is a doubly connected Riemann surface and therefore admits a conformal uniformization onto a standard round annulus $\{r<|z|<1\}$. Because the uniformizer is biholomorphic with nonvanishing derivative on the open annulus, the inverse image of any interior concentric circle $\{|z|=\rho\}$ ($r<\rho<1$) is a real-analytic Jordan curve in $\Sigma$ whose angular parametrization extends holomorphically to a two-sided annular neighborhood. Selecting $\rho$ sufficiently close to the outer boundary proves~(1).

Given finitely many rigged analytic cores, the intersection of their exterior collars at each component of $\partial\Sigma$ contains a thinner smooth annular neighborhood of that boundary circle lying strictly outside all of the given cores. Applying the concentric-circle construction inside these thinner neighborhoods produces a rigged analytic core $C_*$ whose boundary curves separate $\partial\Sigma$ from every core $C$ in the collection. For each such $C$, the region $\overline{C_*\setminus C}$ consists of $n+1$ disjoint positive-width annuli whose inner and outer boundaries both carry real-analytic parametrizations, establishing~(2) and showing that directedness requires only common larger cores closer to $\partial\Sigma$.

To prove~(3), choose pairwise disjoint open annular neighborhoods around the finitely many internal smooth sewing curves of the pants decomposition, disjoint from the preassigned thin exterior collars. Under a conformal uniformization of each seam neighborhood onto a round annulus, the original smooth sewing curve corresponds to an essential smooth Jordan curve, whose minimum and maximum radii both lie strictly between the two boundary radii. Selecting one concentric circle of radius strictly below that minimum and a second of radius strictly above that maximum yields two disjoint real-analytic curves flanking the original seam; the region between them is a positive-width analytic annulus containing the smooth seam, while trimming each incident pair of pants along these flanking curves produces rigged analytic trinion cores simultaneously across all seams.
\end{proof}

The construction uses the uniformizing maps only along circles in the interiors of fixed annuli.

\subsubsection{Analytic conformal-block fibers and annular comparison}

Fix a tuple $\mathbf X=(X_0,X_1,\ldots,X_n)$ of finite unitary $V$-module labels on the external ports of $\Sigma$. For each rigged analytic core $C\subset\Sigma$, capping its real-analytic boundary circles by unit coordinate discs yields a pointed genus-zero surface carrying the finite-dimensional VOA conformal-block space $\mathcal B_V(C;\mathbf X)=\mathcal B_V(C;X_0,\ldots,X_n)$, where $X_0$ is interpreted contragrediently. In any fixed marked fusion frame, its dimension is
\[
 N=\dim\operatorname{Hom}_{\operatorname{Rep}^u(V)}
          (X_n\boxtimes\cdots\boxtimes X_1,X_0),
\]
with all argument and central-charge data retained; changes of marked frame are governed by genus-zero factorization through the finite-dimensional unitary fusion, braiding, and twist matrices of $\operatorname{Rep}^u(V)$ acting on the full multiplicity spaces.

Because the real-analytic boundary parametrizations of $C$ extend holomorphically across the unit cap circles to pairwise disjoint discs of radii $R_j>1$, Theorem~\ref{thm:reflected-block-HS} and Corollary~\ref{cor:reflected-block-trace} furnish a faithful linear realization into trace-class operators,
\[
 \mathcal E_C:
 \mathcal B_V(C;\mathbf X)
 \longrightarrow
 S_1\!\left(\widehat\bigotimes_{j=1}^n\mathcal H_{X_j},
                         \mathcal H_{X_0}\right),
\]
whose finite-energy matrix elements recover every coefficient of a block directly.

Now let $C\prec C'$ be a strict core refinement, and denote by $B_0:C_{\mathrm{out}}\to C'_{\mathrm{out}}$ and $B_j:C'_{\mathrm{in},j}\to C_{\mathrm{in},j}$ ($1\le j\le n$) the intervening positive-width analytic annuli constituting $\overline{C'\setminus C}$. Equipping each intervening annulus with the normalized analytic two-point block of Lemma~\ref{lem:analytic-annulus-comparison}---whose Hilbert realization is the integrated Virasoro operator $\Pi$ in the fixed central-charge-$c_V$ extension, shared uniformly across all module labels---and applying analytic VOA block sewing defines a canonical linear transition map
\[
 s_{C'C}:\mathcal B_V(C;\mathbf X)
                  \longrightarrow\mathcal B_V(C';\mathbf X)
\]
purely at the level of VOA conformal blocks, prior to passing to Hilbert spaces.

\begin{proposition}[Annular refinement is an isomorphism of block fibers]
\label{prop:annular-block-isomorphism}
For every strict refinement $C\prec C'$, the annular sewing map $s_{C'C}$ is a linear isomorphism satisfying the transitive composition law $s_{C''C'}\circ s_{C'C}=s_{C''C}$ in the specified anomaly fibers, and intertwines the trace-class realizations via
\begin{equation}\label{eq:analytic-annular-realization}
 \mathcal E_{C'}(s_{C'C}\beta)
 =\Pi_{X_0}(\widetilde B_0)\,
       \mathcal E_C(\beta)\,
       \left(\widehat\bigotimes_{j=1}^n
                   \Pi_{X_j}(\widetilde B_j)\right).
\end{equation}
\end{proposition}

\begin{proof}
Lemma~\ref{lem:analytic-annulus-comparison} identifies the direct Hilbert realization of each normalized annular two-point block with the corresponding operator of $\Pi$ under the same central and argument lift, whereupon Theorem~\ref{thm:analytic-block-sewing} yields \eqref{eq:analytic-annular-realization} and transitivity of analytic VOA sewing gives the composition law with all central factors preserved.

To see that $s_{C'C}$ is an isomorphism, observe that every positive-width annulus is conformally equivalent to a standard round annulus, so its represented operator under $\Pi$ takes the form $c\,U_1 q^{L_0} U_2$ with $c\in\mathbb C^\times$, $0<q<1$, and $U_1,U_2$ unitary boundary reparametrization operators. Every such operator is injective with dense range. Consequently, if $s_{C'C}\beta=0$, the right-hand side of \eqref{eq:analytic-annular-realization} vanishes; injectivity of $\Pi_{X_0}(\widetilde B_0)$ and density of the image of $\widehat\bigotimes_{j=1}^n\Pi_{X_j}(\widetilde B_j)$ force $\mathcal E_C(\beta)=0$, whence $\beta=0$ by faithfulness of $\mathcal E_C$. Since $\mathcal B_V(C;\mathbf X)$ and $\mathcal B_V(C';\mathbf X)$ share the same finite dimension $N$, injectivity implies surjectivity.
\end{proof}

\subsubsection{A block realization on a smoothly parametrized surface}

By Lemma~\ref{lem:analytic-core-refinement}(2), the underlying geometric analytic cores of $\Sigma$ form a directed set under strict inclusion $\prec$. Choose a real-analytic boundary rigging on each geometric core in a directed cofinal family (any two analytic riggings on the same boundary curves are compared via annular morphisms into a common strictly larger core). To express operator identities in scalar form, choose lifts $\widetilde A_0(C)$ and $\widetilde A_j(C)$ of the exterior annuli at each core within a fixed anomaly frame of $\Sigma$. Whenever $C\prec C'$, the lifts $\widetilde B_0$ and $\widetilde B_j$ of the intervening annuli are uniquely determined in the lifted annulus semigroup by the factorization equations
\[
 \widetilde A_0(C')\,\widetilde B_0=\widetilde A_0(C),
 \qquad
 \widetilde B_j\,\widetilde A_j(C')=\widetilde A_j(C)
 \quad (1\le j\le n),
\]
because the fiber of lifts over a fixed geometric annulus is a torsor for the central-and-deck group; uniqueness gives compatibility across triple refinements $C\prec C'\prec C''$. Replacing the chosen exterior lifts by another coherent lift system transforms the resulting frames equivariantly by the prescribed central and deck action.

We define the conformal-block fiber of the smoothly parametrized surface $\Sigma$ as the directed vector-space colimit over these annular refinement isomorphisms:
\[
 \mathcal B_V(\Sigma;\mathbf X)
   :=\underset{C}{\operatorname{colim}}\,
                 \mathcal B_V(C;\mathbf X).
\]
This definition rests intrinsically on the analytic VOA block spaces $\mathcal B_V(C;\mathbf X)$ and their geometric annular sewing maps $s_{C'C}$, prior to constructing any operator on $\Sigma$. Because quotienting by arbitrary central automorphisms $\lambda\operatorname{id}$ would collapse a nonzero vector space, the colimit is taken strictly over the selected directed diagram of coherent annular lifts; changing the lift frame produces a canonically isomorphic anomaly-equivariant fiber rather than a projective quotient. By Proposition~\ref{prop:annular-block-isomorphism}, every canonical map $\mathcal B_V(C;\mathbf X)\to\mathcal B_V(\Sigma;\mathbf X)$ is an isomorphism onto an $N$-dimensional complex vector space.

For any smooth-surface block $\beta=[\beta_C]\in\mathcal B_V(\Sigma;\mathbf X)$ represented by $\beta_C\in\mathcal B_V(C;\mathbf X)$ on a rigged analytic core $C$, set
\begin{equation}\label{eq:core-operator}
 \mathcal E_\Sigma(\beta)
  :=\Pi_{X_0}(\widetilde A_0(C))\,
       \mathcal E_C(\beta_C)\,
       \left(\widehat\bigotimes_{j=1}^n
                    \Pi_{X_j}(\widetilde A_j(C))\right).
\end{equation}

\begin{theorem}[Smooth realization and independence of the analytic core]
\label{thm:core-extension}
Formula \eqref{eq:core-operator} defines a faithful linear realization
\[
 \mathcal E_\Sigma:
 \mathcal B_V(\Sigma;\mathbf X)
 \longrightarrow
 S_1\!\left(\widehat\bigotimes_{j=1}^n\mathcal H_{X_j},
                         \mathcal H_{X_0}\right)
\]
in the stated anomaly fiber, independent of the choice of rigged analytic core $C$, its real-analytic boundary parametrizations, and any subdivision of the exterior annuli. The assignment $\Sigma\mapsto\mathcal E_\Sigma$ is natural under marked conformal isomorphisms and covariant with respect to smooth boundary reparametrizations and their lifted annular morphisms. For $n\ge2$, on the analytic core $C$ the operator $\mathcal E_C(\beta_C)$ coincides with the finite Hilbert contraction of calibrated charged conformal-net trinions and internal annular propagators, while the exterior factors in \eqref{eq:core-operator} belong to the integrated annular representation $\Pi$.
\end{theorem}

\begin{proof}
Since $\mathcal E_C(\beta_C)$ is trace class by Corollary~\ref{cor:reflected-block-trace} and the annular operators $\Pi_{X_j}(\widetilde A_j(C))$ are bounded, $\mathcal E_\Sigma(\beta)$ belongs to $S_1$. For any strict refinement $C\prec C'$, substituting $\beta_{C'}=s_{C'C}\beta_C$ and Proposition~\ref{prop:annular-block-isomorphism} into \eqref{eq:core-operator} computed at $C'$ yields
\begin{align*}
 &\Pi_{X_0}(\widetilde A_0(C'))\,\Pi_{X_0}(\widetilde B_0)\,
  \mathcal E_C(\beta_C)\,
  \left(\widehat\bigotimes_{j=1}^n
        \Pi_{X_j}(\widetilde B_j)\,\Pi_{X_j}(\widetilde A_j(C'))\right) \\
 &\qquad =\Pi_{X_0}(\widetilde A_0(C))\,
  \mathcal E_C(\beta_C)\,
  \left(\widehat\bigotimes_{j=1}^n
        \Pi_{X_j}(\widetilde A_j(C))\right)
\end{align*}
by the semigroup representation law for $\Pi$ and the coherent lift relations $\widetilde A_0(C')\widetilde B_0=\widetilde A_0(C)$ and $\widetilde B_j\widetilde A_j(C')=\widetilde A_j(C)$. Given two arbitrary rigged analytic cores $C_1$ and $C_2$ (including two different analytic boundary parametrizations supported on the same geometric curves), Lemma~\ref{lem:analytic-core-refinement}(2) supplies a common strict refinement $C_*$ with $C_1\prec C_*$ and $C_2\prec C_*$; comparing both $C_1$ and $C_2$ to $C_*$ establishes complete independence of the rigged core.

Invariance under subdividing the exterior annuli follows immediately from the semigroup law of $\Pi$, while smooth reparametrizations of $\partial\Sigma$ act on the outer boundaries of the exterior annuli through their lifted Virasoro operators, which are unitary for unitary lifts and acquire the prescribed scalar under a central change. Any marked conformal isomorphism $\Sigma\xrightarrow{\sim}\Sigma^\sharp$ carries a rigged analytic core $C\subset\Sigma$ and its lifted exterior annuli to a rigged analytic core $C^\sharp\subset\Sigma^\sharp$ and the corresponding lifted exterior annuli, so naturality of $\mathcal E_\Sigma$ follows from coordinate naturality of VOA conformal blocks together with conformal invariance of $\Pi$. Furthermore, if $\mathcal E_\Sigma(\beta)=0$, injectivity of $\Pi_{X_0}(\widetilde A_0(C))$ and density of the range of $\widehat\bigotimes_{j=1}^n\Pi_{X_j}(\widetilde A_j(C))$ force $\mathcal E_C(\beta_C)=0$, whence $\beta_C=0$ by faithfulness of $\mathcal E_C$; thus $\mathcal E_\Sigma$ is faithful.

To verify the conformal-net realization of $\mathcal E_C(\beta_C)$, assume first that $n\ge 2$ and choose any real-analytic pants decomposition of the analytic core $C$. Genus-zero VOA factorization expands $\beta_C$ as a finite sum over simple intermediate charges and trinion multiplicity channels. In each channel, Lemma~\ref{lem:analytic-pants-membership} identifies the analytic VOA trinion realization with the calibrated charged conformal-net trinion operator $\mathcal P^{\mathrm{net}}$, while Lemma~\ref{lem:analytic-annulus-comparison} identifies internal seam annuli with $\Pi$. By Theorem~\ref{thm:analytic-block-sewing}, the diagonal contraction of the trace-class vertices, with the bounded seam propagators absorbed into their outgoing vertices, converges absolutely in trace norm to an operator matching $\mathcal E_C(\beta_C)$ on all finite-energy vectors, and hence equal to $\mathcal E_C(\beta_C)$ on the completed Hilbert space prior to attaching the exterior annuli in \eqref{eq:core-operator}. In the base case $n=1$, a block corresponds to a module morphism $f\in\operatorname{Hom}_{\operatorname{Rep}^u(V)}(X_1,X_0)$, yielding the trace-class operator $f\Pi_{X_1}(\widetilde A)=\Pi_{X_0}(\widetilde A)f$ on any positive-width annulus $A$. Finally, for a disc ($n=0$), a block $f\in\operatorname{Hom}_{\operatorname{Rep}^u(V)}(\mathbf 1,X_0)$ maps $1\in\mathbb C$ to $f(\Omega)$ in a round disc chart followed by the lifted boundary action on $\mathcal H_{X_0}$ (and vanishes whenever $X_0$ contains no vacuum summand).
\end{proof}

As an immediate consequence of core independence, suppose smooth positive-width annuli $\mathbf D=(D_0,D_1,\ldots,D_n)$ are glued to the external ports of $\Sigma$ to form an enlarged smooth surface $\Sigma'$. Because any rigged analytic core $C$ of $\Sigma$ serves simultaneously as a rigged analytic core of $\Sigma'$ with composed exterior annuli $D_0 A_0(C)$ and $A_j(C) D_j$, this gluing induces an annular transfer isomorphism $\operatorname{Ann}_{\mathbf D}:\mathcal B_V(\Sigma;\mathbf X)\xrightarrow{\sim}\mathcal B_V(\Sigma';\mathbf X)$ obeying the exact covariance identity
\begin{equation}\label{eq:smooth-annular-covariance}
 \mathcal E_{\Sigma'}(\operatorname{Ann}_{\mathbf D}\beta)
 =\Pi_{X_0}(\widetilde D_0)\,
     \mathcal E_\Sigma(\beta)\,
     \left(\widehat\bigotimes_{j=1}^n\Pi_{X_j}(\widetilde D_j)\right),
\end{equation}
with all scalar factors governed by the chosen annular lifts.

Observe that Theorem~\ref{thm:core-extension} realizes the \emph{entire} $N$-dimensional conformal-block fiber $\mathcal B_V(\Sigma;\mathbf X)$. On a smoothly parametrized trinion $P$ labeled by a simple triple $(a,b;c)$, compressing the ambient vacuum operator of Section~\ref{sec:ambient-coset-trinions} determines a one-dimensional operator line, within which \eqref{eq:core-operator} singles out the exact representative matching any specified block $\beta\in\mathcal B_V(P;a,b;c)$ through the shared analytic-core calibration. It is precisely this common geometric normalization that locks the relative phases and moduli when several simple charge triples contribute simultaneously to a noncommutative boundary operation.

\subsubsection{All positive-collar pants decompositions}

Having established the core-independent smooth realization $\mathcal E_\Sigma$ (with the disc $n=0$ and annulus $n=1$ already treated as base cases), assume $n\ge 2$ and let $D$ be any finite smooth pants decomposition of $\Sigma$ into smooth trinions $\{P_v\}_{v\in D}$. As $\mathbf a$ ranges over tuples of simple unitary $V$-module labels on the internal sewing curves of $D$, denote by $\mathbf X_v(\mathbf a)$ the induced port labels on $P_v$ (interpreting each local outgoing port contragrediently). Deforming the internal seams of $D$ into rigged analytic trinion cores separated by positive-width analytic annuli via Lemma~\ref{lem:analytic-core-refinement}(3) and sewing across those annuli with the normalized two-point blocks of Lemma~\ref{lem:analytic-annulus-comparison} defines the smooth factorization map
\begin{equation}\label{eq:smooth-factorization}
 \mathsf{SF}_D:
 \bigoplus_{\mathbf a}
       \bigotimes_{v\in D}\mathcal B_V(P_v;\mathbf X_v(\mathbf a))
 \longrightarrow\mathcal B_V(\Sigma;\mathbf X).
\end{equation}
Our main geometric sewing theorem establishes that $\mathsf{SF}_D$ is a canonical isomorphism---so that the smooth factorization coefficients $\mathsf{SF}_D^{-1}\beta$ of any global block $\beta$ are intrinsically defined before passing to Hilbert spaces---and proves that contracting the corresponding calibrated net trinions yields $\mathcal E_\Sigma(\beta)$ independently of $D$, thereby completing the proof of Theorem~\ref{thm:main-geometry}.

\begin{theorem}[Geometric sewing and decomposition comparison]
\label{thm:all-decompositions}
For every finite smooth pants decomposition $D$ of a smoothly parametrized, positive-collar genus-zero surface $\Sigma$ with one outgoing and $n\ge 2$ incoming boundaries, the smooth factorization map \eqref{eq:smooth-factorization} is a linear isomorphism, independent of the auxiliary analytic seam straightening and retaining all central, argument, and marked channel data.

Given module labels $\mathbf X$ and a conformal block $\beta\in\mathcal B_V(\Sigma;\mathbf X)$ with its central, argument, and marked channel data, form the contraction over $D$ using $\mathsf{SF}_D^{-1}\beta$, the calibrated charged net trinions, and the represented annuli. After each internal propagator is absorbed into its outgoing vertex, the diagonal sum over descendant states converges absolutely in trace norm to $\mathcal E_\Sigma(\beta)$ for every such decomposition.

Consequently, finite positive-collar genus-zero sewings commute with the Hilbert realization $\mathcal E$, and under any marked change of factorization channel the coefficient vector transforms by $t\mapsto t B_\gamma^{-1}$ as in \eqref{eq:coefficient-transport}, governed by the finite-dimensional unitary fusion, braiding, and twist matrices of $\operatorname{Rep}^u(V)$. These equalities hold canonically within the shared anomaly fiber, becoming ordinary operator equalities once compatible lifts are chosen.
\end{theorem}

\begin{proof}
Given two finite smooth pants decompositions $D_1$ and $D_2$ of $\Sigma$, choose common thin exterior collars disjoint from every internal sewing curve. By Lemma~\ref{lem:analytic-core-refinement}(1), we may choose their inner boundaries with analytic riggings. Their complement defines a common rigged analytic core $C_0\subset\Sigma$. Within $C_0$, apply Lemma~\ref{lem:analytic-core-refinement}(3) separately to the internal seams of $D_1$ and of $D_2$, replacing each decomposition by rigged analytic trinion cores connected across positive-width real-analytic annuli, and identify each smooth trinion fiber $\mathcal B_V(P_v;\mathbf X_v(\mathbf a))$ with its analytic trinion-core fiber via the refinement isomorphism of Proposition~\ref{prop:annular-block-isomorphism}.

Retain every intervening seam annulus as an explicit analytic two-point component carrying the normalized block of Lemma~\ref{lem:analytic-annulus-comparison}. Because each real-analytic core boundary parametrization extends holomorphically to a coordinate disc of radius $R_\pm>1$ on the corresponding capped component---with all such enlarged discs chosen pairwise disjoint---gluing two adjacent analytic components along their unit circle corresponds to plumbing parameter $q=1$, which lies strictly inside the convergence disc $|q|<R_+ R_-$ since $R_+ R_->1$ (rescaling the coordinates by $R_\pm^{-1}$ gives unit chart radii and plumbing parameter $(R_+R_-)^{-1}<1$). Every seam in the straightened network therefore enjoys a simultaneous strict convergence reserve without requiring smooth boundary reparametrizations to extend holomorphically across filling discs. Inserting auxiliary unsewn vacuum points outside the plumbing discs on normalized components whenever needed for the marked-component condition does not alter any block coefficient.

We may therefore apply the analytic VOA sewing theorem \cite[Theorem~4.9 and Remark~4.10]{GZII} together with the sewing-factorization theorems \cite[Theorems~3.7 and~3.15]{GZIII}. Because $\operatorname{Rep}^u(V)$ is a semisimple rational tensor category, the categorical coend in \cite[Theorem~3.7]{GZIII} reduces to the finite direct sum over simple intermediate labels $\mathbf a$, with all trinion multiplicity spaces retained. The block of an intervening annulus with simple end labels is zero for distinct labels and one-dimensional for equal labels. In the latter case the represented annulus supplies a nonzero generator. Iterating along the genus-zero cut tree shows that $\mathsf{SF}_D$ in \eqref{eq:smooth-factorization} is a linear isomorphism. Moreover, any two analytic seam straightenings of the same smooth decomposition $D$ admit common larger analytic cores inside each smooth trinion $P_v$ by Lemma~\ref{lem:analytic-core-refinement}(2); transitivity of analytic sewing across the intervening normalized two-point annular blocks identifies the two resulting factorization maps, establishing independence of $\mathsf{SF}_D$ from the auxiliary straightening.

Now evaluate the Hilbert-space contraction of $D_1$ on the factorization tensor $\mathsf{SF}_{D_1}^{-1}\beta$. By smooth annular covariance \eqref{eq:smooth-annular-covariance} and Lemma~\ref{lem:analytic-pants-membership} at every trinion vertex, the contraction restricted to $C_0$, with the exterior annuli omitted, agrees with the analytic contraction of the straightened trinion cores and intervening seam annuli. Absorbing each internal annular propagator into its outgoing trinion vertex, Theorem~\ref{ctx-graph-sewing} guarantees that the diagonal sum over intermediate descendant states converges absolutely in trace norm, while its finite-energy matrix elements reproduce the sewn VOA block coefficients of $\beta_{C_0}$ on the common core $C_0$. By density of finite-energy vectors, the internal contraction over $D_1$ equals $\mathcal E_{C_0}(\beta_{C_0})$. Since the identical argument applies to $D_2$ inside the same external core $C_0$, both contractions equal $\mathcal E_{C_0}(\beta_{C_0})$, and attaching the common exterior annular factors $\Pi_{X_0}(\widetilde A_0(C_0))$ and $\widehat\bigotimes_{j=1}^n\Pi_{X_j}(\widetilde A_j(C_0))$ recovers $\mathcal E_\Sigma(\beta)$ for both decompositions.

Compatibility with an additional positive-collar sewing of two smooth surfaces $\Sigma_1$ and $\Sigma_2$ follows by choosing rigged analytic cores inside $\Sigma_1$ and $\Sigma_2$ and straightening the newly formed smooth seam by the same procedure: sewing before or after applying $\mathcal E$ produces the same sewn analytic block composed with the same bounded annular factors, so Theorem~\ref{thm:analytic-block-sewing} and trace-class continuity identify the completed operators.

Finally, an elementary four-point crossing or braiding move is a special case of decomposition comparison. Along a prescribed marked deformation path, the two factored analytic series agree on an initial overlap domain by VOA associativity and continue analytically as sections of the same block bundle to the terminal surface, where both admit the trace-class Hilbert realization just established. As shown in Proposition~\ref{prop:charged-comparison}, changing the marked factorization channel transports the coordinate vector by $t\mapsto t B_\gamma^{-1}$ while preserving the underlying geometric block $\beta$ and its operator $\mathcal E_\Sigma(\beta)$, thereby realizing the full associator, braiding, and Dehn-twist relations---including nontrivial monodromy around noncontractible loops---with all marked and central data intact.
\end{proof}

Finite disjoint unions of one-output positive-collar genus-zero surfaces are realized by completed Hilbert tensor products, preserving both the trace-class property and all sewing identities. The identity morphism acts as the identity operator. A thin diffeomorphism annulus with a unitary lift acts unitarily, and a further central factor rescales that unitary. For the strictly collared surfaces above, the output collar supplies the trace-class bound. Taken together, Theorems~\ref{thm:core-extension} and~\ref{thm:all-decompositions} complete the genus-zero geometric sewing construction for all one-output surfaces and their finite disjoint unions.

\subsubsection{Which boundary geometry the noncommutative algebra determines}

It is instructive to clarify precisely which geometric data are fixed intrinsically by the noncommutative linking $Q$-system $Q$ and which require a chiral conformal-block decoration. Along the boundary of an open-string disc equipped with cyclically ordered boundary punctures, the noncommutative multiplication, corner projections, and module actions of $Q$ uniquely determine the algebraic coefficient attached to every composable sequence of boundary conditions. Associative recoupling of these boundary sequences expresses the open-string product--iterate identities, matching the open-string algebra correspondence of \cite[Theorem~4.3]{HK} and its boundary-disc partial-operad formulation \cite[Theorem~5.4]{HK}: physical boundary labels live on the intervening boundary arcs, boundary-changing fields sit at the junctions, and reflected doubling supplies the chiral conformal-block data analyzed above.

On a chiral Riemann surface with closed circular boundary ports, by contrast, there is no canonical linear ordering of the incoming circles, and a single noncommutative multiplication tensor of $Q$ is not invariant under arbitrary permutation or braiding of its inputs---an obstruction demonstrated explicitly for the $\mathrm{SU}(2)_{10}$--$E_6$ linking algebra in Proposition~\ref{prop:linking-braid-obstruction}. Accordingly, on a chiral surface $\Sigma$ with circular ports, a conformal block $\beta\in\mathcal B_V(\Sigma;\mathbf X)$ (or an equivalent ribbon-network decoration) forms an essential part of the geometric input: Theorem~\ref{thm:all-decompositions} tracks the exact transport $t\mapsto t B_\gamma^{-1}$ of this decoration across every pants decomposition of the same decorated surface, rather than assigning a decoration-independent scalar amplitude to topologically distinct ribbon markings.

This analytic Riemann-surface realization also complements the topological surface theory of finite-index conformal nets developed by Bartels, Douglas, and Henriques \cite[Theorems~2.18 and~2.29]{BDHII}. Topological conformal-net state spaces depend only on the smooth underlying surface and are canonical up to phase, furnishing a projective modular functor that leaves the central cocycle unresolved \cite[Remark~2.47]{BDHII}. For each specified block on a marked surface of the class considered here, an analytic core and the represented annuli determine a trace-class operator in the chosen anomaly frame.

\section{Several outputs and sewing in finite genus}
\label{sec:finite-genus-sewing}

We keep $V=L_{\mathfrak{sl}_2}(10,0)$ and allow a finite direct sum of its
unitary simple modules at each port. Fix the boundary riggings, central
lifts and arguments of the plumbing parameters. An incoming port with
physical label $X$ carries the algebraic module $X$ at its cap, and an
outgoing one carries $X'$. The operations below depend linearly on a
specified chiral block. Section~\ref{sec:ambient-coset-trinions}
supplies their charged trinion operators in the two-input, one-output
orientation. The same finite-energy coefficients determine what happens
when a port changes orientation or when two ports of one component are
sewn together.

\subsection{Energy estimates for all ports}
\label{subsec:projective-port-tensors}

Let $X$ be a connected compact Riemann surface with a nonempty finite
set $J$ of analytically coordinated marked points. Write $M_j$ for the
algebraic module inserted at the $j$th point, $H_j=L_{0,M_j}$ for its
conformal Hamiltonian, and $\cH_{M_j}^{\vee}$ for the space of
continuous complex-linear functionals on its Hilbert completion.
The projective tensor norm $\|\cdot\|_\pi$ is the infimum of
$\sum_k\prod_{j\in J}\|\ell_{jk}\|$ over decompositions as sums of
elementary tensors $\bigotimes_j\ell_{jk}$. We use the completion
\[
 \mathscr P_J=\widehat{\bigotimes}_{\pi,\,j\in J}\cH_{M_j}^{\vee}.
\]
Choose pairwise disjoint closed coordinate discs of radii $R_j$ inside
their charts, and radii $0<r_j<\widetilde r_j<R_j$. In a homogeneous
orthonormal basis $e_{j,\alpha_j}$ write $E_{j,\alpha_j}$ for its
energy and $e_{j,\alpha_j}^{\vee}$ for the dual basis vector. For a
conformal block $\beta$, put
\[
 b_{\boldsymbol\alpha}(\mathbf r)=
       \beta\!\left(\bigotimes_j e_{j,\alpha_j}\right)
       \prod_j r_j^{E_{j,\alpha_j}},\qquad
 B_\beta=\left(\sum_{\boldsymbol\alpha}
            |b_{\boldsymbol\alpha}(\widetilde{\mathbf r})|^2
              \right)^{1/2}.
\]
For $\rho_j=r_j/\widetilde r_j$, $s_j\geq 0$, and a real energy
cutoff $N_j\geq0$, define the two finite heat traces
\[
 Z_j=\Tr\big((1+H_j)^{2s_j}\rho_j^{2H_j}\big),\qquad
 Z_j^{>N_j}=\Tr\big(\mathbf1_{(N_j,\infty)}(H_j)
                   (1+H_j)^{2s_j}\rho_j^{2H_j}\big).
\]
Their finiteness follows from $\Tr(e^{-u H_j})<\infty$ for $u>0$.

\begin{theorem}[Projective tensor and simultaneous energy cutoffs]
\label{thm:all-port-tensor}
For every such block, $B_\beta<\infty$. Its weighted coefficient tensor
\[
 T^{\mathbf s}_{\beta,\mathbf r}=
 \sum_{\boldsymbol\alpha} b_{\boldsymbol\alpha}(\mathbf r)
    \bigotimes_{j\in J}(1+E_{j,\alpha_j})^{s_j}e_{j,\alpha_j}^{\vee}
       \ \in\ \mathscr P_J
\]
is independent of the homogeneous bases. If $T^{\mathbf s}_{\mathbf N}$
keeps only the terms with $E_{j,\alpha_j}\leq N_j$ at every port, then
\begin{align}
 \|T^{\mathbf s}_{\beta,\mathbf r}\|_\pi
 &\leq B_\beta\prod_{j\in J} Z_j^{1/2},\label{eq:projective-allport}\\
 \|T^{\mathbf s}_{\beta,\mathbf r}-T^{\mathbf s}_{\mathbf N}\|_\pi
 &\leq B_\beta\left(\sum_{j\in J}Z_j^{>N_j}
                     \prod_{k\ne j}Z_k\right)^{1/2}.
 \label{eq:allport-energy-tail}
\end{align}
\end{theorem}

\begin{proof}
Sew $X$ to its complex conjugate at all the marked points, using
parameters $\widetilde r_j^{\,2}$ and conjugate blocks as in
\cite[Definition~4.11 and (4.5)]{GuiPositive}. Propagate one extra
vacuum mark on each copy outside the closed discs, leaving it unsewn.
At a fixed tuple of energies the dual-basis contraction is the sum of
the squared moduli of the corresponding coefficients. The strictly
interior sewing theorem \cite[Theorem~4.9 and Remark~4.10]{GZII}
therefore gives $B_\beta<\infty$, by the argument of
Theorem~\ref{thm:reflected-block-HS}. This reflection uses only the
coordinates and contragredient modules at the marked points and allows
any genus. Each coefficient at $\mathbf r$ equals its value at
$\widetilde{\mathbf r}$ times $\prod_j\rho_j^{E_{j,\alpha_j}}$.
Cauchy--Schwarz bounds the sum of the projective norms of the
individual terms by the right-hand side of
\eqref{eq:projective-allport}. Applying the same inequality on the
union of the events $E_{j,\alpha_j}>N_j$ gives
\eqref{eq:allport-energy-tail}. The finite tensor on each rectangular
energy cutoff represents the restriction of the same multilinear
functional to finite-dimensional subspaces, so it is basis independent.
The norm limit has this property as well.
\end{proof}

For $\rho_j<\sigma_j<1$, one has
\[
 Z_j^{>N_j}\leq
  (\rho_j/\sigma_j)^{2N_j}
  \Tr\big((1+H_j)^{2s_j}\sigma_j^{2H_j}\big).
\]
Thus independent cutoffs at the analytic ports have exponential error
bounds in their respective energies. Every strictly collared analytic
boundary has a cap coordinate extending past the unit circle, so these
estimates apply to the geometric tensor itself at $r_j=1$.

Fix a split $J=I\sqcup O$. If $M_j=X_j$ for $j\in I$ and $M_j=X_j'$
for $j\in O$, evaluation identifies
$\cH_{M_j}^{\vee}$ complex-linearly with $\cH_{X_j}$ at an output.
Thus an elementary tensor of coefficients gives a rank-one operator
from $\widehat\bigotimes_{i\in I}\cH_{X_i}$ to
$\widehat\bigotimes_{o\in O}\cH_{X_o}$, with trace norm the product of
the norms of its factors. Empty Hilbert tensor products mean
$\mathbb C$. By continuity the same construction sends $\mathscr P_J$
contractively to this rectangular trace class. Write
$\cE_X^{I,O}(\beta)$ for the resulting operator at the specified radii
and zero weights. Its matrix elements on algebraic tensors recover
$\beta$, since positive dilations are invertible on each energy space.
Changing the split while keeping the algebraic insertion $M_j$ fixed
replaces the physical label at a moved port by its contragredient.
The induced action on a dual leg is the complex-linear transpose. In
particular $(q^{H})^{\mathrm t}=q^{H'}$ with the same argument of $q$.
The Hilbert adjoint instead occurs under conjugation of the whole
surface. Keeping the pair $M_j,M_j'$ explicit also retains the
pseudoreal duality signs of the level-ten theory.

\subsection{Separating and nonseparating seams}
\label{subsec:all-genus-pants}

Let $\Sigma$ have finite genus $g$ and a nonempty finite set of
smoothly rigged, strictly collared boundary circles. A finite marked
pants decomposition includes the parametrizations at the seams and the
central and argument lifts used in sewing. As in
Section~\ref{sec:genus-zero-sewing}, an analytic core is obtained by
removing a positive-width annular collar at each external circle. The
construction and common-refinement proof of
Lemma~\ref{lem:analytic-core-refinement} take place in disjoint annular
neighborhoods and apply in any genus. In particular, flanking a
nonseparating seam by two analytic circles produces distinct boundary
ports even when they lie on the same remaining component.

\begin{theorem}[Block-decorated sewing in finite genus]
\label{thm:finite-genus-sewing}
For each partition of the external ports, every block $\beta$ in the
smooth block fiber of $\Sigma$ determines a trace-class operator
$\cE_\Sigma^{I,O}(\beta)$. The assignment is linear, faithful and
independent of the analytic core, with the central and argument lifts
fixed. For every finite marked pants decomposition $D$, the
factorization map
\begin{equation}\label{eq:finite-genus-factorization}
 \mathsf{SF}_D:\ 
 \bigoplus_{\mathbf a}\bigotimes_{v\in D}
      \cB_V(P_v;\mathbf M_v(\mathbf a))
       \ \xrightarrow{\ \simeq\ }\ \cB_V(\Sigma;\mathbf M)
\end{equation}
sums over the eleven simple labels at each seam, with dual labels at
its ends. Contracting the calibrated trinion tensors and represented
annuli with coefficients $\mathsf{SF}_D^{-1}\beta$ gives
$\cE_\Sigma^{I,O}(\beta)$. Descendant cutoffs at finitely many seams
can be removed jointly in trace norm, including along loops in $D$.
\end{theorem}

\begin{proof}
First suppose the boundary riggings are analytic. Cap them and apply
Theorem~\ref{thm:all-port-tensor} at the unit radii. On a trinion,
choose any one puncture to be outgoing, using the dual physical label
there. Lemma~\ref{lem:analytic-pants-membership} identifies the block
with the uniquely calibrated member of the compressed net line in that
orientation. Each such choice gives the same coefficient tensor:
evaluation on the three algebraic insertion modules recovers the
prescribed multilinear functional. The tensor realizes all the other
input-output splits by the rank-one extension above. For a two-point
annulus use the block of Lemma~\ref{lem:analytic-annulus-comparison}.
On a simple through-sector its operator is
$\Pi_a(\widetilde A)$, with round normalization $q^{L_0}$. Finite
multiplicity spaces carry the identity in this normalized propagation.

To sew, take analytic trinion cores in the pieces and retain the
analytic annuli between their boundary circles. On a normalized
component that needs an external mark, insert a vacuum point outside
the coordinate discs and leave it unsewn. Propagation identifies the
original spaces by vacuum evaluation \cite[(3.83)]{GZI}. At every
step all components have an unsewn mark, and every pair of sewing
coordinates admits radii $R_-,R_+$ with $0<|q|<R_-R_+$. These are the
marked-component and strict-radius hypotheses used here
\cite{GZIIIErrata}. For gluing unit circles the enlarged charts allow
$q=1$ strictly inside this domain. For general $q$, its modulus may
equivalently be divided between two radii $r_\pm<R_\pm$ with
$r_-r_+=|q|$; the remaining phase acts by
$\exp(i\,\arg(q)L_0)$ on the internal label.

For the rational $C_2$-cofinite affine VOA, the sewing map of
\cite[Theorem~1.2 and Remark~1.3]{GZI} is an isomorphism from the
direct sum over simple $a$ of the normalized spaces with insertions
$V_a,V_a'$ to the sewn block space. This holds for two points on one
component as well as for points on distinct components. For disjoint
multi-sewing the same finite sum is the semisimple coend of
\cite[Theorem~3.7]{GZIII}. Applying the single-pair theorem
successively gives \eqref{eq:finite-genus-factorization}: a two-point
annulus has zero block space unless its insertion labels are dual, and
in the dual case its normalized block spans the line. A choice of
sewing order gives the same finite-energy coefficients. Indeed, on
each finite set of homogeneous energy spaces sewing is contraction
against the canonical duality tensors. For a loop this contracts two
slots of the same multilinear functional. The analytic multi-sewing
series agrees degree by degree with these contractions and converges
on the strict polydisc \cite[Theorem~4.9]{GZII}.

For the corresponding Hilbert contraction, a junction between dual
ports pairs two Hilbert-space factors by evaluation, of norm one.
The product of these pairings is bounded on elementary tensors by the
product of the vertex norms and extends by the projective norm,
including for two factors of one vertex. It therefore gives an
external projective tensor. More explicitly, for elementary vertex
tensors, absolute summation in any orthonormal basis at a seam is
bounded by Cauchy--Schwarz on its two factors. Summing absolute values
over all seams and then over projective decompositions gives the bound
$\prod_v\|T_v\|_\pi$ on the sum of the exterior projective norms.
The finite sum over simple sectors also converges. This proves that
the Hilbert contraction has exactly the finite-energy coefficients of
the sewn block, with its full factorization vector, and that reordering
the sums preserves its value.

For a fixed elementary channel write $\epsilon_v$ for the right-hand
side of \eqref{eq:allport-energy-tail} at a vertex with the selected
analytic cutoffs (zero for an uncut vertex). The difference between
the complete and truncated contractions is bounded in exterior
projective norm, hence in trace norm for any external split, by
\begin{equation}\label{eq:finite-genus-network-tail}
       \sum_v\epsilon_v\prod_{w\ne v}\|T_w\|_\pi .
\end{equation}
This follows by telescoping the vertex replacements, since tensor
products of orthogonal projections are contractions in projective
norm. A seam cutoff may be inserted on one leg or, with the dual
projection on its mate, on both. For a general block, multiply each
channel bound by the absolute value of its coefficient and sum.
Keeping each intervening annulus as a two-point vertex expresses this
estimate in the analytic seam frames. Additional bounded maps on the
external legs multiply it by the product of their norms.

For a smooth rigging, use the directed analytic cores and the coherent
lifts of their exterior annuli as in
Section~\ref{sec:genus-zero-sewing}. Sewing a normalized analytic
two-point block on a boundary induces an isomorphism on the block
fibers: for a fixed simple label only its matching annular channel
survives the rational factorization isomorphism, and the normalized
generator is nonzero. Finite sums of labels follow by additivity.
Sewing two successive annuli composes their represented operators, so
the transition isomorphisms also compose. Their directed colimit
defines $\cB_V(\Sigma;\mathbf M)$.

Given a representative on a core $C$, form its operator and compose
on each external leg with the physical annulus operator, before $C$
at inputs and after $C$ at outputs. On an isotypic summand such an
operator is a nonzero scalar multiple of $U_1 q^{L_0}U_2$ for
$0<q<1$ and unitary boundary changes. Thus the input maps have dense
range, the output maps are injective, and the composite detects every
block on $C$. Annular composition and the transition isomorphisms
identify these composites on a common strict refinement. This proves
core independence and covariance with respect to lifted smooth
annuli.

Finally choose common thin exterior collars for any two proposed
decompositions. Within the remaining analytic core, straighten each
set of seams by the flanking-circle construction. For a fixed smooth
seam the annuli on the two sides compose to the represented intervening
annulus, with the chosen lifts. Two straightenings can also be
compared in a common strict refinement in each smooth piece, using
annular transitivity. Hence \eqref{eq:finite-genus-factorization}
is intrinsic to the marked decomposition, and both decompositions
give the operator of the same global block. In positive genus the
change of channel is the comparison of the two factorization
isomorphisms. It includes changes of the nonseparating cut on a
one-holed torus.
\end{proof}

The elementary conformal-net input in
Theorem~\ref{thm:finite-genus-sewing} consists of the compressed
two-input trinion line and the integrated annulus operators. The other
orientations are defined by dualizing individual legs of the calibrated
tensor. The proof forms higher-genus operators out of those elementary
operations and a specified VOA block.

\subsection{Caps, closed surfaces and the torus}
\label{subsec:closed-scalar}

A disc with physical output $X$ sends $1$ to the chosen vacuum vector
in the vacuum multiplicity space of $X$, transported by its marked
boundary action. The opposite split gives a covector on the dual
physical label by the same pairing. A positive annulus with one input
and one output acts by its represented operator on the matching simple
label. Its two-input and two-output versions are the corresponding
bilinear functional and tensor. These disc and annulus descriptions
cover the connected bordered surfaces that have no pants decomposition
because $2g-2+|J|\leq 0$.

\begin{proposition}[Vacuum evaluation on a closed surface]
\label{prop:closed-sewing}
Let $X$ be a connected closed Riemann surface in the chosen anomaly
frame. Its block fiber can be defined by retaining one auxiliary
vacuum point $p$ with a local coordinate. The functional
$Z_X(\beta)=\beta_p(\Omega)$ is independent of $p$ and its coordinate
under the propagation identifications. Every marked positive-collar
sewing of $X$ with the coefficients of $\beta$ gives this scalar.
\end{proposition}

\begin{proof}
For distinct $p,p'$ compare their one-vacuum spaces through the block
space with both vacuum insertions. Propagation identifies each
one-point representative with a unique common two-point block, under
which either vacuum evaluation is its value on $\Omega\otimes\Omega$.
Comparisons of three points follow by propagating to their union.
Regular changes of local coordinate fix $\Omega$. To compare sewn
expressions, keep one vacuum point unsewn on the final surface and
place any further spectators needed on the normalized pieces. The
rational sewing isomorphism identifies the whole one-vacuum block
before evaluation. For stable closed surfaces this is contraction
along the pants and intervening annuli as above, with the additional
mark propagated on its piece. The sphere may instead be formed by
pairing two discs in the vacuum sector, with value one for the
normalized vacuum block. The torus may be formed by self-sewing
the two ends of a positive annulus. In both cases one may retain the
vacuum insertion until the last step.
\end{proof}

For example, cut a torus with one marked external insertion
$V_\lambda$, $0\leq\lambda\leq10$, along a nonseparating circle.
The three-point blocks on its normalization have multiplicities
$N_{\lambda a}^{\,a}$. Admissibility requires $\lambda$ even and
$\lambda/2\leq a\leq 10-\lambda/2$, and in that range the
multiplicity is one. Hence
\begin{equation}\label{eq:torus-one-point-rank}
 \dim\cB_V(T^2;V_\lambda)
   =\sum_{a=0}^{10}N_{\lambda a}^{\,a}
   =\begin{cases}11-\lambda,&\lambda\ \text{even},\\[2pt]
                  0,&\lambda\ \text{odd}.
     \end{cases}
\end{equation}
The eleven-dimensional one-vacuum fiber realizes the full one-point
functional on $V$, while evaluation on $\Omega$ alone gives one
scalar. In a round annular frame with complex parameter $0<|q|<1$
and fixed argument, the $a$th normalized summand contributes
$\Tr_{\cH_a}(q^{L_0})$ to this vacuum evaluation. Thus for
factorization coefficients $t_a$ it gives
$\sum_{a=0}^{10} t_a\Tr_{\cH_a}(q^{L_0})$. The common factor
$q^{-c_V/24}$ in the usual character convention corresponds to
changing the scalar frame for all summands together. In particular,
the scalar evaluation on a fixed torus cannot be faithful on its
block fiber.

\subsection{How much of a torus block is visible at finite energy?}
\label{sec:torus-recovery}

Felder and Wieczerkowski realize elliptic WZW blocks inside a space of Weyl-invariant theta functions \cite{FelderWieczerkowski}. Here we ask how the energy filtration at one vacuum mark is reflected in the Taylor coefficients of the characters. Keep the vacuum mark on the torus and test the block on \emph{all} vacuum states of energy at most $D$. At which energy does this recover every channel? The answer depends only on the level.

\begin{theorem}[Exact rank at a vacuum port on a torus]
\label{thm:torus-recovery}
Let $V=L_{\mathfrak{sl}_2}(k,0)$, $k\geq1$ integral, and let $X$ be a smooth complex torus with one vacuum mark in any regular coordinate. Write $V_{\leq D}$ for the sum of the energy spaces of degree at most $D\in\mathbb N_0$. Then
\begin{equation}\label{eq:torus-recovery}
 \operatorname{rank}\bigl(\cB_V(X;V)\longrightarrow V_{\leq D}^*\bigr)
      = \min\{k+1,\lfloor D/2\rfloor+1\}.
\end{equation}
In the multiplicative coordinate centered at $1$, the $k+1$ states
\[
       h(-1)^{2j}\Omega,\qquad 0\leq j\leq k,\qquad
       h=\operatorname{diag}(1,-1)
\]
separate all blocks. In particular, $20$ is the smallest sufficient energy cutoff at level ten.
\end{theorem}

\begin{proof}
Use $X=\mathbb C^\times/q^{\mathbb Z}$, $0<|q|<1$, and the parameter $z-1$ at the mark. Choose an argument of $q$. Cutting between the two ends of the cylinder gives the $k+1$ functionals
\begin{equation}\label{eq:torus-probes}
 B_a(v)=\Tr_{\cH_a}\bigl(o(v)q^{L_0}\bigr),\qquad 0\leq a\leq k,
\end{equation}
where $o(v)$ denotes the degree-preserving mode, extended by linearity. Indeed, apply rational self-sewing to $0,\infty$ on the sphere, with a vacuum insertion at $1$. Choose radii $\sqrt{|q|}<R<1$ at both ends and a sufficiently small disc at $1$, so the sewing is strictly interior. The normalized three-point block is the module vertex operator at $1$. Only its degree-preserving part enters the graded trace. This use of \cite[Theorem~1.2]{GZI} applies at every positive integral level. It suffices to compute the span of the columns $(B_a(v))_a$.

\smallskip
\noindent\emph{Reduction to horizontal moments.}
Put $M_j=(\Tr_{\cH_a}(h(0)^{2j}q^{L_0}))_{a=0}^k$. We claim that the span obtained through degree $D$ is precisely the span of $M_j$ for $2j\leq D$.

Consider first a word of $\ell$ current modes of total index zero. If one index $n$ is nonzero, move that mode to the front by a cyclic permutation in the trace, at the cost of a nonzero power of $q$. For the remaining product $A$ the relation
\[
 (1-q^n)\Tr(X(n)Aq^{L_0})=\Tr([X(n),A]q^{L_0})
\]
follows by cycling one mode and using $q^{L_0}X(n)=q^{-n}X(n)q^{L_0}$. Each commutator reduces the word length, and $q^n\ne1$. This gives a reduction with coefficients independent of the sector. For a product of zero modes, reorder into symmetrized products and shorter commutators. The trace of the symmetrized product is the polarization of the invariant polynomial $X\mapsto\Tr(X(0)^\ell q^{L_0})$. Semisimple elements conjugate to multiples of $h$ are dense, and $h$ is conjugate to $-h$. Thus the polynomial vanishes for odd $\ell$ and for even $\ell$ is determined by its value at $h$, with the same polarization constants in every sector. This proves the desired upper bound for finite words.

A state of degree $D'$ is a linear combination of current monomials $X_1(-b_1)\cdots X_\ell(-b_\ell)\Omega$, with $b_i\geq1$, $\sum_i b_i=D'$. Its vertex operator is the iterated normal product of the divided derivatives of the currents. Truncate its degree-preserving mode to finitely many mode indices and apply the preceding reduction. The resulting columns converge in $\mathbb C^{k+1}$, so the finite-dimensional span is preserved. Here are details of convergence. In the nested normal products the negative current indices lie to the left of the nonnegative ones: for a divided derivative of order $b-1$ the mode coefficient $\binom{-n-1}{b-1}$ vanishes for $-b<n<0$. On initial energy $E$ the sum of the positive indices cannot exceed $E$, and the negative indices have the same total absolute value. Hence there are polynomially many terms in $1+E$, all intermediate energies are at most $E$, and derivative coefficients are polynomially bounded. Current energy bounds give a polynomial bound for the norm of each term. The finite heat trace therefore dominates the absolute sum at $|q|<1$ (absorb the polynomial at a slightly larger modulus). This also justifies the trace permutations for fixed words, where intermediate energies differ from $E$ by bounded shifts.

For $v=h(-1)^{2j}\Omega$ the all-zero term occurs once and contributes $M_j$. Every other term has a nonzero index and reduces to shorter words. The column of $v$ is consequently $M_j$ plus a linear combination of $M_0,\ldots,M_{j-1}$. This proves the span claim.

\smallskip
\noindent\emph{Independence at every modulus.}
Write $q=e^{2\pi i\tau}$, $\operatorname{Im}\tau>0$. The even characters
\[
 \chi_a(u)=\Tr_{\cH_a}\!
       \left(e^{2\pi i u h(0)}q^{L_0-c_V/24}\right),
 \qquad c_V=3k/(k+2)
\]
have even derivatives at zero proportional to the corresponding moments, with nonzero factors common to all $a$. At grade $n$ all horizontal weights have absolute value at most $a+2n$, by generation by negative currents. Thus the defining traces converge normally for $4\pi|\operatorname{Im}u|<-\log|q|$ and can be differentiated there. Use the affine $A_1$ Weyl--Kac formula \cite[Chapter~10]{KacBook}, in the convention
\begin{align*}
 \Theta_{m,L}(u)&=\sum_{b\equiv m\ (2L)}
                    q^{b^2/(4L)}e^{2\pi i b u},\\
 (\Theta_{1,2}-\Theta_{-1,2})\chi_a
      &=\Theta_{a+1,k+2}-\Theta_{-a-1,k+2}.
\end{align*}
The numerator indices are the two finite Weyl images of $a+1$ modulo the translations $2(k+2)\mathbb Z$, and the denominator uses the vacuum shift at level zero. The functions on the right are independent for fixed $\tau$ by their disjoint Fourier supports.

If a linear combination of the characters has zero even derivatives through order $2k$, it vanishes to order at least $2k+2$ at zero. Multiplication by the odd denominator gives an odd entire function $F$ vanishing to order at least $2k+3$. With $L=k+2$, reindexing the theta series gives
\[
 F(u+1)=F(u),\qquad
 F(u+\tau)=q^{-L}e^{-4\pi i L u}F(u).
\]
If $F$ is nonzero, integration of $F'/F$ around a translated period parallelogram avoiding its zeros on the boundary counts exactly $2L$ zeros with multiplicity: the vertical integrals cancel and the logarithmic derivatives on the horizontal sides differ by $4\pi i L$. Oddness and the displayed multipliers give further zeros at $1/2,\tau/2,(1+\tau)/2$, three distinct nonzero classes. This would give at least $2k+6>2L$ zeros. Thus $F=0$, and disjoint Fourier supports force every coefficient to vanish. We have proved independence of $M_0,\ldots,M_k$. The rank formula follows. Any other local parameter acts by an invertible filtration-preserving operator, so the rank at each cutoff is unchanged.
\end{proof}

\section{Open problems}
\label{sec:remaining}

\subsection{Boundary contact, topology, and other models}

\begin{problem}[Contact between distinct inputs]
\label{prob:thin-families}
Theorem~\ref{thm:multi-contact} allows a moving contact set on the outer circle, while the closed input discs stay mutually disjoint. When two different inputs approach one another, determine the growth of the norm in each channel as a function of the gap and the order of tangency. Under which rescalings do the operators have nonzero weak or strong limits?
\end{problem}

The fixed larger discs in the proof of Theorem~\ref{thm:multi-contact} cease to exist at mutual contact. The essential norm computation treats a current approaching the output. Two incoming currents act on the same side of the operator, so that argument gives no corresponding upper bound.

\begin{problem}[Independent net realization of the mapping-class action]
\label{prob:higher-genus}
Compare the marked factorization isomorphisms of Theorem~\ref{thm:main-genus} with the topological conformal-block spaces of finite-index conformal nets \cite{BDHII}. Construct a comparison intertwining the one-holed torus change of cut and the central extensions. Determine its compatibility with the open and closed operations in \cite{GuiCardy}.
\end{problem}

Theorem~\ref{thm:main-genus} takes the coefficients of a specified chiral block as data. An independent construction of the positive-genus change of basis on the net side would make this comparison possible without importing those coefficients.

\begin{problem}[Other rational boundary theories]
\label{prob:other-models}
Develop an intrinsic categorical or conformal-net replacement for the explicit ambient coset witnesses and multiplicity-one affine Ward factorization in an arbitrary unitary rational conformal field theory. When fusion multiplicities satisfy $N_{ab}^c>1$, construct a nondegenerate matrix of spectator slices and prove compatibility of the resulting multi-channel calibrated trinions with the full noncommutative boundary $Q$-system and its unitary tensorator.
\end{problem}

Theorem~\ref{thm:finite-spectators} treats multidimensional block spaces by using the multiplicity-free trivalent fusion rule of $\mathrm{SU}(2)_k$ at every positive integral level $k$. For a given boundary algebra one must also identify its Hilbert norms and compare its local extension fields with the VOA fields. In models whose chiral fusion multiplicities exceed one, the scalar slice must be replaced by a matrix of slices.

\subsection{Collision operations and removal of trace regulators}

\begin{problem}[Stronger collision and cyclic limits]
\label{prob:boundary-changing-collisions}
Determine analytic regularity criteria under which ordered boundary distributions admit pullbacks to coincidence diagonals, or construct renormalized composite boundary fields governed by explicit short-distance subtraction rules. Characterize when an unregularized descendant operator-product expansion can be passed term by term to the unit-circle boundary, and identify uniform spectral estimates permitting removal of the final trace-class regulator in cyclic Hilbert-space sewings.
\end{problem}

Pulling an ordered boundary distribution back to a collision diagonal demands regularity beyond the tempered boundary values available in a spectral cone: indeed, Proposition~\ref{prop:current-contact} exhibits an explicit affine-current contact term distinguishing two opposite radial orderings even though each ordering admits a unique boundary value from its own tube domain. Removing the last positive-width collar regulator from a closed sewing cycle poses a complementary analytic challenge, as controlling an unregularized trace over an entire infinite-dimensional representation sector requires an estimate controlling the trace as the cycle width approaches zero.

\appendix
\section{Computational verification of finite identities}
\label{sec:reproducibility}

The computational supplement (\href{https://doi.org/10.5281/zenodo.24939763}{Zenodo, \texttt{E6\_computations.zip}}) contains nine Python programs and ten reference files in JSON or CSV format. Table~\ref{tab:verification-suite} summarizes their scope. The algebraic checks use exact integers, rationals, radicals, and trigonometric values. Numerical KZ comparisons use high-precision floating-point arithmetic without interval bounds. The convergence of the infinite state sums follows from the sewing and energy estimates in the text.

\begin{table}[htbp]
\centering
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}llp{0.54\textwidth}@{}}
\toprule
Module & Text ref. & Exact symbolic and numerical verification scope \\
\midrule
\path{e6_exact_algebra.py} & \S\ref{sec:boundary-algebras} & $E_6$ $Q$-system ($16$ associativity, $16$ $\dagger$-Frobenius, $121$ $\mathrm{SU}(2)_{10}$ fusion, $36$ internal-Hom checks; $5\times 5$ Racah and $2\times 2$ multiplicity matrices) \\
\path{four_v1_exact.py} & \S\ref{sec:four-v1-test} & $68$ exact checks of the $V_1$ boundary tensor and Morita, linking, and invariant-tensor conversions \\
\path{e6_current_algebra.py} & \S\ref{cur-section} & Principal $\mathfrak{sl}_2\hookrightarrow\mathfrak{sp}_4$ embedding: $224$ scalar and $134$ matrix identities; exact conversion to \cite{MST92} \\
\path{e6_current_fourpoint.py} & \S\ref{ward-section} & $231$ zero-weight charge configurations; KZ, crossing, Frobenius, and rank-$34$ ($42\times 35$) rational-solution system \\
\path{mixed_v1_v6_kz.py} & \S\ref{sec:mixed-kz} & $474$ exact mixed $(V_1,V_6)$ KZ, recurrence, Racah, and duality checks; two-channel connection calibration \\
\path{kz_four_spin_half.py} & \S\ref{sec:kz} & Symbolic $V_1^{\otimes 4}$ KZ equation; $721$-term Frobenius series vs.\ hypergeometric connection ($110$ digits, $<10^{-75}$) \\
\path{spectator_embedding.py} & \S\ref{sec:all-charge-bigons} & Explicit root-current spectator branch vectors in $\mathcal U$ and exact affine and Virasoro weights \\
\path{collared_tree_geometry.py} & \S\ref{sec:planar-tree-geometry} & Rational $5$-point plumbing parameters and disc separation for all five planar trees (the same geometry for all $32$ labelings) \\
\path{trivalent_witnesses.py} & \S\ref{sec:ambient-coset-trinions} & All $\binom{13}{3}=286$ triples and $4083$ lowered terms: $\gamma_{abc}^{\,2}=\binom{b}{p}^{-1}$ and $h_j+\Delta_j=j$ \\
\bottomrule
\end{tabular}
\caption{Summary of the nine computational verification modules.}
\label{tab:verification-suite}
\end{table}

\subsection{Exact algebraic and KZ residue verifications}

The program \path{e6_exact_algebra.py} implements the Racah gauge of Section~\ref{sec:boundary-algebras}. It checks unitality, specialness, associativity, the dagger-Frobenius identity, and the braiding eigenvalues that enter commutativity. From the Racah sum it constructs the $5\times5$ matrix, checks orthogonality and its fixed associativity vector, and compares the $2\times2$ exceptional multiplicity matrix with its radical expression. It also checks the fusion-action and internal-Hom identities. The $68$ exact checks in \path{four_v1_exact.py} include the Frobenius--Schur indicator, the oriented snake signs, the pair and action coefficients, and conversion among the Morita, linking, and classical invariant-tensor normalizations.

For $U=L_{\mathfrak{so}_5}(1,0)$, \path{e6_current_algebra.py} constructs the principal $\mathfrak{sl}_2$ in $\mathfrak{sp}_4\cong\mathfrak{so}_5$. Its $224$ scalar and $134$ matrix checks cover brackets, invariant forms, current normalizations, and the conversion to the conventions of Michel, Stanev, and Todorov~\cite{MST92}. Independently, \path{e6_current_fourpoint.py} reconstructs the current matrices and KZ residues from angular-momentum action. It evaluates invariant tensors on all $231$ zero-weight charge configurations and checks the KZ, crossing, rational-solution and resonant Frobenius identities. The $42\times35$ rational-solution system has exact rank $34$.

The $474$ exact checks in \path{mixed_v1_v6_kz.py} cover the mixed $(V_1,V_6)$ KZ residues and invariant tensors, scalar reduction, Frobenius recurrence, and Racah and duality coefficients. The program evaluates the gamma-function connection coefficients and the absolute normalization numerically. The proof that the two boundary blocks are independent, and their absolute calibration, are in Section~\ref{sec:mixed-kz}.

\subsection{Frobenius series, ambient branch witnesses, and tree geometry}

For the four-spinor KZ system of Section~\ref{sec:kz}, \path{kz_four_spin_half.py} derives the scalar Fuchsian equation symbolically and computes a separate $721$-term Frobenius series at the origin. It compares the series, hypergeometric solutions and gamma-function connection at three interior points using $110$-digit arithmetic and a tolerance of $10^{-75}$. The mixed KZ program uses the same precision and tolerance for the corresponding interior check.

The five-point test in \path{collared_tree_geometry.py} checks rational plumbing parameters, strict disc separation and internal seam parameters for all five planar trees. The test geometry is independent of the boundary labels; the five labels have $2^5=32$ ordered assignments. The program \path{spectator_embedding.py} checks explicit root-current branch vectors and their affine and Virasoro weights. The structural arguments appear in Sections~\ref{sec:all-charge-bigons} and~\ref{sec:planar-tree-geometry}. For the construction in Section~\ref{sec:ambient-coset-trinions}, \path{trivalent_witnesses.py} enumerates all $\binom{13}{3}=286$ admissible ordered triples. It evaluates $4083$ lowered terms with sparse matrix-unit brackets and exact rational squared norms. For each triple exactly one term contributes $(-1)^pp!$ to the matrix coefficient. The squared norm of the full lowered vector is $p!\,b!/(b-p)!$. The resulting squared amplitude and total conformal weight are
\[
 \gamma_{abc}^{\,2}=\binom{b}{p}^{-1},
 \qquad h_j+\Delta_j=j.
\]

\subsection{Reproducing the calculations}

The supplement includes a runner and a dependency list. With Python~3, \texttt{SymPy}~1.14.0, and \texttt{mpmath}~1.3.0, run the following command from the unpacked supplement with Python assertions enabled.
\begin{verbatim}
python3 code/run_reproduce.py --output verification/rerun
\end{verbatim}
The runner writes all generated artifacts to the specified target directory and checks JSON outputs for exact structural equality and CSV outputs byte for byte against the reference files. In a reference execution under Python~3.14.7, all nine programs passed every assertion and all ten generated files matched the reference archive byte for byte.

\printbibliography
\end{document}